\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.04in,headheight=15pt,headsep=18pt]{geometry}
\usepackage{xcolor,fancyhdr,tikz,booktabs}
\usepackage[bookmarksnumbered=true,bookmarksdepth=2,colorlinks=true,linkcolor=blue!42!black,citecolor=green!30!black,urlcolor=blue!45!black,pdfauthor={Rishi Ulin},pdftitle={Voronoi's conjecture for parallelohedra II. Local scalings and dimension seven}]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}
\newcommand{\vol}{\operatorname{vol}}\newcommand{\Vor}{\operatorname{Vor}}
\newcommand{\relint}{\operatorname{relint}}\newcommand{\inter}{\operatorname{int}}
\newcommand{\lin}{\operatorname{span}}\newcommand{\D}{\mathcal D}
\newcommand{\F}{\mathbb F}\newcommand{\T}{\Delta^2}\newcommand{\TT}{\T\times\T}

\newcommand{\U}{\mathcal U}
\newcommand{\C}{\mathcal C}
\newcommand{\Span}{\operatorname{span}}

\newcommand{\TA}{\T\times\Delta^3}

\newcommand{\dd}{\partial}

\makeatletter
\def\toclevel@division{1}
\let\l@division\l@section
\renewcommand*\l@section[2]{\addvspace{.68em}\@dottedtocline{1}{1em}{2.2em}{#1}{#2}}
\makeatother
\newcommand{\division}[1]{\clearpage\phantomsection
\addcontentsline{toc}{division}{#1}\begin{center}\large\scshape #1\end{center}}
\title{Voronoi's conjecture for parallelohedra II\\[4pt]\large Local scalings and dimension seven}
\author{Rishi Ulin}
\date{\small Draft of December 28, 2026}
\begin{document}
\maketitle
\begin{abstract}
We study the equations for a canonical scaling on the tiles through
one face of a translational tiling. We present a proposed proof that
these equations have a positive solution at every face of codimension
five, in any ambient dimension. For codimension six we obtain a solution
if the tile centers have affine rank at most six modulo twice the
translation lattice. We treat the additional case at an edge in
dimension seven by comparing the incident tiles at its two endpoints.
We then give an argument at the vertices and a periodic compatibility
argument. Together with the six-dimensional result of the first paper,
these give a proposed proof of Voronoi's conjecture in dimension seven.
\end{abstract}

\section{Introduction}\label{sec:Introduction}
A parallelohedron is a full-dimensional convex polytope which tiles
Euclidean space by translations with pairwise disjoint interiors.
It is \emph{affinely Voronoi} if an invertible affine transformation
takes it onto the set of points at least as close to zero as to any
other point of a full lattice. Voronoi \cite{Vor} asked whether
every parallelohedron has this property. He proved it for primitive
tilings. Zhitomirskii \cite[Satz~II]{Z} treated tilings in which
three tiles meet at every face of codimension two. Ordine
\cite[Theorem~1]{O} proved it under the weaker hypothesis that
no dual three-cell is a cube or a triangular prism. Our main aim
is the following statement.

\begin{thm}\label{main}
For every seven-dimensional parallelohedron $P_0$ there are an
invertible affine map $A$ and a full lattice $\Lambda'\subset\R^7$
such that $A(P_0)=\Vor(\Lambda')$.
\end{thm}

This paper continues \cite{I}. We use its six-dimensional theorem
as an input. Here and below, all the new results are proposed proofs
in AI-assisted drafts and require independent review. In particular,
the argument for Theorem~\ref{main} depends on the correctness of
the first paper. The two local results below use geometric lemmas of \cite{I} without taking
its six-dimensional conclusion as a hypothesis.

\subsection{Two local questions}
In the centered face-to-face tiling $P+\Lambda$, write $\D(J)$ for
the cell dual to a tiling face $J$. Its vertices are the centers of
the tiles through $J$, with incidences in reverse order. A local
scaling assigns a positive weight to each unoriented edge of the
cell. On an oriented edge take the unit normal pointing from the
first tile to the second, multiplied by its weight. These vectors
must sum to zero around each two-face. See Section~\ref{setup}.
In particular a solution on one cell imposes no a priori conditions
on the choices made for a neighboring cell.

\begin{thm}\label{fiveintro}
Let $P$ be a parallelohedron in $\R^d$, $d\ge5$. For every face $J$
of codimension five in the canonical tiling by $P$, the cell $\D(J)$
admits a local scaling.
\end{thm}

\begin{thm}\label{sixintro}
Let $J$ have codimension six in the canonical tiling by a
parallelohedron in $\R^d$, $d\ge6$. Let $X$ be the centers of the
tiles containing $J$. A local scaling exists on $\D(J)$ if
\[
 \dim_{\F_2}\lin\{[x-y]:x,y\in X\}\le6,\qquad
 [v]=v+2\Lambda\in\Lambda/2\Lambda .
\]
It also exists without this rank assumption when $d=7$.
\end{thm}

The first assertion of Theorem~\ref{sixintro} concerns the actual
lattice centers. The transverse picture at $J$ has dimension six by
definition. Projection to that picture can lower the affine rank of
the set of centers. Thus we have no justification for
assuming that all the centers lie in a six-dimensional affine space.

The distinction between a dual cell and a Delaunay polytope is
important here. Dutour \cite[Theorem~2]{Dut} enumerated the
$6\,241$ combinatorial types of six-dimensional Delaunay polytopes.
Using that list for $\D(J)$ would require a lattice realization
with an empty circumsphere. Neither the order of $\D(J)$ nor the
displayed parity bound supplies such a realization.

In dimension seven, Garber \cite[Theorem~1.1]{GRoot} proves the
conjecture when the full dual complex is strongly combinatorially
equivalent to a Delone subdivision of $D_7^*$ or $E_7^*$.
This hypothesis concerns the whole tiling. A list of the possible
types of an individual cell would give different information.

\subsection{Where the difficulty lies}
Garber's proof in dimension five \cite[Theorem~4.1]{G} uses the
classification of the possible dual three-cells. In dimension seven
the cell dual to a polygon has dimension five. There is no corresponding
classification in our argument. Instead we keep track of the freedom
in assigning weights. On a triangle the three weights have prescribed
ratios. On a parallelogram we only know equality on opposite edges.
Thus a single parallelogram already permits two independent choices.
In a product of triangles the same freedom persists even though
every edge is on a triangle.

Gavrilyuk \cite[Theorem~3.5 and Proposition~3.7]{Fans} relates the
existence of a local scaling to polytopality of the transverse fan
and discusses extending the result for codimension three to higher
codimensions. Theorem~\ref{fiveintro} would give this polytopality
at every face of codimension five of a parallelohedral tiling. Only
fans arising from actual tilings enter the argument.

Grishukhin \cite[Theorem~1]{GrO} shows that one obtains a global
scaling if every star in each of two consecutive codimensions admits
a scaling unique up to a common factor. See also \cite{GrU}.
The gap between existence and uniqueness matters here. Two
scalings on a product of triangles can agree on the first factor
and differ on the second.

There is also a criterion in terms of cycles. The half-belt
hypothesis of \cite[Theorem~4.6]{GGM} implies vanishing of the
first real cohomology of the Venkov complex
\cite[Lemmas~4.3 and~6.4]{V}. For $d\ge4$ that vanishing suffices
by \cite[Theorem~3.7]{V}. The proof uses logarithms of the
geometric ratios on edges and checks the cocycle equation on
triangles prescribed by the dual three-cells
\cite[Proposition~2.8 and Lemma~3.6]{V}. Here we compare the logarithms of two local
scalings on a common face. An essential distinction
is that a single change on one cell can affect several of its faces.
For example, scaling the triangular factor of a triangle times a
tetrahedron changes the relative scale on four products of triangles.
Choosing four corrections separately would miss this constraint.

\subsection{Plan of the proofs}
\paragraph{Five-cells.}
The facets of a five-cell admit local scalings. Compare them across
their common three-faces. Their discrepancies give a cycle on the
parallelograms of the boundary four-sphere. There are two elementary
ways in which a cycle can arise. A box has a boundary of six
parallelograms. Two triangles $A,B$ give the nine parallelograms of
the torus $\partial A\times\partial B$. In the latter case, changing
one factor of $A\times B$ removes a multiple of that cycle. This
operation requires an actual product face. The central geometric
question is when the nine parallelograms suffice to produce the face.
Figure~\ref{boxcycles} shows the two cycles. After treating this question we assemble the argument in
Section~\ref{sec:Five_Cell_Obstruction}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=.79, font=\small]
\begin{scope}[yshift=.16cm]
 \fill[blue!7] (0,0) rectangle (2.5,2.5);
 \fill[blue!13] (2.5,0)--(3.42,.7)--(3.42,3.2)--(2.5,2.5)--cycle;
 \fill[blue!4] (0,2.5)--(.92,3.2)--(3.42,3.2)--(2.5,2.5)--cycle;
 \draw[thick] (0,0) rectangle (2.5,2.5);
 \draw[thick] (0,2.5)--(.92,3.2)--(3.42,3.2)--(2.5,2.5);
 \draw[thick] (2.5,0)--(3.42,.7)--(3.42,3.2);
 \draw[dashed] (0,0)--(.92,.7)--(3.42,.7) (.92,.7)--(.92,3.2);
 \node at (1.7,-.75) {$\partial K$};
\end{scope}
\begin{scope}[xshift=6.9cm]
 \draw[step=1.15,thin] (0,0) grid (3.45,3.45);
 \foreach \j in {0,1,2} {
 \draw[->,thick,blue!65!black] (1.15*\j,0) -- ++(1.15,0);
 \draw[->,thick,blue!65!black] (1.15*\j,3.45) -- ++(1.15,0);
 \draw[->,thick,red!60!black] (0,1.15*\j) -- ++(0,1.15);
 \draw[->,thick,red!60!black] (3.45,1.15*\j) -- ++(0,1.15);
 }
 \foreach \j in {0,1,2,3}{
 \pgfmathtruncatemacro{\jj}{mod(\j,3)}
 \node[left] at (0,1.15*\j) {$b_{\jj}$};
 \node[above] at (1.15*\j,3.45) {$a_{\jj}$};}
 \node at (1.725,-.59) {$\partial A\times\partial B$};
\end{scope}
\end{tikzpicture}
\caption{Two cycles made of parallelograms. On the left the six
faces carry the boundary orientation. On the right identify the
opposite sides in the indicated directions. Each of the nine squares
is the product of one edge of $A$ and one edge of $B$.}
\label{boxcycles}
\end{figure}

\paragraph{Six-cells.}
Choose scalings on the five-dimensional facets so as to minimize
the number of common four-faces at which two relative scales
disagree. Such a four-face must be a product $A+B$ of two
triangles. The differences of its nine sites represent every element
of a binary four-space. In binary rank six there are at most three
other cosets. In rank seven there may be seven. The extra geometric
information in dimension seven is that the six-cell is dual to an
edge. Each endpoint brings in additional sites, and an equality of
parities between the two ends forces a pair of new sites. We use
these forced pairs to show that the translations of $A$ or $B$
would form a tetrahedron, and then eliminate this case.

\paragraph{Seven-cells.}
At a vertex the two available factors can have dimensions two and
three. The translations of the three-dimensional factor lead to
two three-cells $U,V$. All sums $u+v$ can occur as sites before
one knows whether they form an actual face. We prove the required
incidences for precisely the products where a correction is needed.
We then show that distinct corrections preserve one another.
This step uses a minimum subject to an extra condition, explained
in Section~\ref{sec:S7_Crossings}.

\paragraph{From vertices to the lattice.}
Even a solution at every vertex leaves a question of periodicity.
Fix a triangle. Changes in its relative scale on successive cells give
a closed one-cochain in a five-dimensional section. One must prove
that its sum on a path from a point to its translate vanishes.
We examine the corresponding four-cycles. When neighboring terms
span different subspaces they lie on the boundary of a simplex.
In a single subspace we compare the contributions of different
triangles along a common edge. This gives a periodic correction.
Proposition~\ref{metric} then gives the affine realization.

\paragraph{Use of the first paper.}
The preliminary reductions for products and for a free direction use
\cite[Theorem~1.1]{I}. In the latter case, the projection along the
free direction is a parallelohedron \cite[Theorem~1]{Hor}.
Magazinov \cite[Theorem~3 and Lemma~16]{M} passes from an affinely
Voronoi tile to an affinely Voronoi projection. Here we need the
reverse implication. Grishukhin and Danilov \cite[Theorems~2--3]{GD}
treat lifting with a generic displacement. We use \cite[Theorem~3.1]{I}
with a metric on the projection and no restriction on the displacement.
The six-dimensional theorem is used again on a central section
in Lemma~\ref{width}. The calculation for
that section is needed before the local analysis of seven-cells.
It assumes no local scaling on a seven-cell. We isolate this order of
dependence below.
\subsection{How the proofs fit together}\label{sec:guide}
The argument has two parts. With the conventions of Section~\ref{setup}
and the four-cell results of \cite{I}, Divisions I--III give the local
theorem in codimension five in every ambient dimension $d\ge5$.
This part can be read without the width criterion in \S\ref{widsec}.
Divisions IV--VII take up six-cells, vertices and periodicity.
The binary rank bound in Theorem~\ref{sixintro} still applies in
arbitrary dimension $d\ge6$. The argument without that bound uses the
two endpoints of a primal edge in dimension seven.

\par\medskip
\noindent
The following four questions locate the ends of the arguments. In each
case one can start with the indicated proof and return to the geometric
lemmas as needed.

\begin{center}
\small
\renewcommand{\arraystretch}{1.28}
\begin{tabular}{@{}p{.31\linewidth}@{\hspace{.03\linewidth}}p{.49\linewidth}@{\hspace{.025\linewidth}}r@{}}
\toprule
Question & Decisive step & Page\\
\midrule
Can a five-cell be scaled? &
Cancel the square cycle on its boundary
(Theorem~\ref{OrderFiveMain}). & \pageref{OrderFiveMain}\\
What changes in order six? &
Separate the parity bound from the argument using endpoints
(\S\ref{proof:edge}). & \pageref{proof:edge}\\
Can one correct several ridges at once? &
Group marked ridges by the array on which their scales change
(Lemma~\ref{top}). & \pageref{top}\\
Why do the choices descend to the lattice? &
Eliminate the periods in the section of a triangle
(\S\ref{S7_Periodic:ss3}), then pass to the metric.
& \pageref{S7_Periodic:ss3}\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\subsubsection*{Dependencies of the main results}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small,
  cell/.style={draw=black!52,inner xsep=3pt,inner ysep=5pt,
    align=center,text width=4.6cm,minimum height=1.57cm},
  core/.style={cell,draw=blue!55!black,fill=blue!4,text width=5.15cm},
  side/.style={cell,draw=black!45,fill=black!2},
  use/.style={->,>=stealth,line width=.65pt,draw=blue!55!black},
  aux/.style={->,>=stealth,line width=.65pt,draw=black!68}]
\node[side,text width=6.6cm] (one) at (-3.9,0)
  {\textbf{I. Cubical cycles and gluing}\\
   Formal fillings and periods\\
   Criterion for agreement (Theorem~\ref{Torus_Relations:step})};
\node[side,text width=6.6cm] (two) at (3.9,0)
  {\textbf{II. The boundary of a five-cell}\\
   Four-cell scalings and square links\\
   Theorems~\ref{Mixed_Products:prod} and~\ref{Five_Cube_Cycles:main}};
\node[core,text width=7cm] (three) at (0,-2.44)
  {\textbf{III. Products of triangles}\\
   Realize the required grids and cancel the cycles.\\
   Theorem~\ref{OrderFiveMain} gives Theorem~\ref{fiveintro}.};
\node[side] (four) at (-5.47,-4.95)
  {\textbf{IV. Local tools}\\
   Hemisphere potentials,\\
   primitive heights and\\rounding};
\node[core] (five) at (0,-4.95)
  {\textbf{V. Six-cells}\\
   Compare five-facet scalings.\\
   Use parity or the endpoints.\\
   Theorem~\ref{sixintro}};
\node[side] (width) at (5.47,-4.95)
  {\textbf{Paper I}\\
   The six-dimensional theorem\\
   gives the width criterion\\
   in Lemma~\ref{width}.};
\node[core] (six) at (0,-7.55)
  {\textbf{VI. Vertices}\\
   Lemma~\ref{top} supplies scalings\\
   for indecomposable tiles\\
   without a free direction.};
\node[side] (condition) at (-5.47,-10.15)
  {\textbf{IV. Conditional tools}\\
   Rank and index theorems\\
   \ref{GlobalExt_RankSeven:rank} and~\ref{GlobalExt_Determinants:main}\\
   with vertex scalings};
\node[core] (seven) at (0,-10.15)
  {\textbf{VII. Periods}\\
   Match the vertex scalings\\
   periodically (Theorem~\ref{S7_Periodic:main}).\\
   Use Proposition~\ref{metric}.};
\node[side] (red) at (5.47,-10.15)
  {\textbf{Other cases}\\
   Take a direct sum for a\\
   product or lift the metric\\
   along a free direction.};
\node[core,text width=7.7cm,minimum height=1.22cm] (last) at (0,-12.59)
  {\textbf{Theorem~\ref{main}}\\
   Affine Voronoi realization in dimension seven};
\draw[use] (one.south) -- ([xshift=-1.7cm]three.north);
\draw[use] (two.south) -- ([xshift=1.7cm]three.north);
\draw[use] (three) -- (five);
\draw[use] (five) -- (six);
\draw[use] (six) -- (seven);
\draw[use] (seven) -- (last);
\draw[aux] (four) -- (five);
\draw[aux] (four.south) |- (six.west);
\draw[aux] (width) -- (six.east);
\draw[aux] (width.east) -- ++(.14,0) |- (red.east);
\draw[aux] ([xshift=-1.85cm]six.south) -- ++(0,-.41) -| (condition.north);
\draw[aux] (condition) -- (seven);
\draw[aux] (red.south) |- (last.east);
\end{tikzpicture}
\caption{Principal dependencies. The middle column follows the argument
from five-cells to the metric. Section~\ref{sec:MainProofs} assembles the
four results. Division~I also supplies the last gluing step at an edge.}
\label{fig:plan}
\end{figure}

\noindent
The two boxes for Division~IV in Figure~\ref{fig:plan} distinguish two uses of its results.
The local arguments use the geometry of a product and one extra site
or a calculation in its lattice. Only after Lemma~\ref{top} supplies
vertex scalings do we use the rank and index conclusions for
six-cells. In particular the comparison at a vertex in Division~VI uses
scalings on its six-facets, without presupposing a scaling on the
seven-cell itself.
\clearpage\begingroup\small\tableofcontents\endgroup\clearpage

\section{Dual cells and the quadratic form}\label{setup}
\subsection{The canonical tiling}
Minkowski \cite{Min} established central symmetry of the tile and
its facets in the face-to-face setting. Venkov \cite{Ven} and,
independently, McMullen \cite[Theorems~1--2]{Mc} treated arbitrary
translational tilings. See also McMullen's acknowledgement of
priority \cite{McP}. A convex polytope tiles by translations if and
only if it and all its facets are centrally symmetric and projection
along the direction space of each ridge gives a parallelogram or a
centrally symmetric hexagon. The theorem also gives the following
reduction to a lattice tiling.

After translating the center $o$
of the given tile $P_0$ to zero, the resulting tile $P=-P$ has a
face-to-face tiling $P+\Lambda$ by a full lattice, with one tile at
zero. Face-to-face means that any two intersecting tiles meet in a
face of each. See \cite[\S2, after Definition~2.1]{G}.

In these coordinates the tiling is unique. Indeed the neighbor across
a facet with center $t/2$ must have center $t$ by central symmetry.
Every tile can be reached by crossing facets successively along a
polygonal path avoiding the faces of codimension at least two.
Consequently these vectors, called \emph{facet vectors}, generate
$\Lambda$ and determine the tiling. We use this lattice throughout.
The translation set in the original tiling can be different.

For a tiling face $J$ of codimension $j$ let $\D(J)$ have one vertex
for each tile containing $J$. We identify the vertex with the center
of the tile and call it a \emph{site}. Faces of $\D(J)$ correspond to
tiling faces containing $J$, with inclusions reversed. We sometimes
refer to faces of the tiling as primal faces to distinguish them from
dual faces. The dual cell has dimension (or order) $j$. To see its
topology, take a small transverse sphere at a relative interior point
of $J$ and reverse the order of the faces on the sphere. Their chains
give the barycentric subdivision of the boundary of $\D(J)$.
Coning this subdivision gives a ball. Equivalently one takes the dual
blocks in the barycentric subdivision of the tiling. These blocks
together fill $\R^d$. In particular we can use incidence numbers,
oriented boundaries and links. We make no assumption that the
convex hull of the sites realizes this face lattice.

We say that a parallelohedron is \emph{decomposable} if it is
affinely a product of two positive-dimensional parallelohedra.
We use \emph{indecomposable} and \emph{irreducible} in the same
sense here, excluding such products. The term $3$-irreducible in
the literature refers to a separate local condition. For the
product criterion for tiling and canonical scaling see
\cite[Propositions~2--3]{GrS}. There is also a combinatorial test.
Join two opposite facet pairs when they occur in a common six-belt,
that is, among the six facets parallel to a ridge with hexagonal
projection. By Ordine's criterion \cite{Ot,OM}, this red Venkov graph
is disconnected exactly when the tile is decomposable. See
\cite[Theorem~8.2]{G} for this formulation.

A \emph{free direction} is spanned by a nonzero vector $e$ such
that $P+[-a,a]e$ is a parallelohedron for some $a>0$.
Grishukhin's six-belt criterion \cite[Theorem~1]{GrF}, with a
complete proof in \cite[Theorem~1]{DGM}, says that each six-belt
must have a facet parallel to $e$ and that this suffices. Equivalently,
on every dual triangle at least one of the three facet normals
vanishes on $e$ \cite[Lemma~2.14]{G}.

For a facet vector $t$ let $F_t=P\cap(P+t)$ and let $n_t$ be its
outward unit normal, viewed also as the linear functional $x\mapsto
\langle n_t,x\rangle$. Thus $n_{-t}=-n_t$. On some occasions it is
simpler to normalize this functional by $n_t(t)=1$ instead. We indicate
this explicitly. The multiplier on $n_t/n_t(t)$ is the multiplier on
$n_t$ times $n_t(t)$, so the vector being compared is unchanged.

\subsection{Local equations}
A \emph{local scaling} assigns a number $s_{xy}=s_{yx}>0$ to each
edge of a dual cell. The increments
$q_{xy}=s_{xy}n_{y-x}$ must have sum zero around each oriented
two-face. Before any gluing, the weights on different occurrences
of the same facet vector may be different. The two possibilities
for a two-face give particularly simple equations.
\begin{enumerate}
\item On a triangle of directed steps $t,u,v$ the three sectors of
the transverse fan are pointed, so their successive oriented wall
normals admit a positive relation $a n_t+b n_u+c n_v=0$.
They span a plane. Thus $a:b:c$ is unique.
\item On the parallelogram with successive steps $t,u,-t,-u$
the equation is $(a-c)n_t+(b-d)n_u=0$. Since the two normals are
independent this says exactly $a=c$ and $b=d$. We often call a
parallelogram a square, with no condition on angles or lengths.
\end{enumerate}
In particular the equations for $\log s_{xy}$ prescribe differences.
Put two edges in the same class if one can pass between them by moves
within a triangle or between opposite sides of a parallelogram.
The difference of two logarithmic scalings is constant on each class.
Conversely, arbitrary such constants may be added independently.
A class containing a triangle will be called active.
Agreement up to scale on a face means that \emph{one} constant works
on all its edges.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=.88,every node/.style={font=\small}]
\foreach \i/\x/\y in {0/0/0,1/1.85/0,2/.72/1.32}{
 \foreach \j/\u/\v in {0/0/0,1/3.2/.65,2/1.9/2.45}{
  \coordinate (p\i\j) at (\x+\u,\y+\v);
 }}
\foreach \i in {0,1,2}{
 \draw[thick,blue!65!black] (p0\i)--(p1\i)--(p2\i)--cycle;
 \draw[thick,dashed,red!65!black] (p\i0)--(p\i1)--(p\i2)--cycle;
}
\foreach \i in {0,1,2}{\foreach \j in {0,1,2}{
 \fill (p\i\j) circle (1.85pt);
}}
\node[right] at (6,2.35) {solid:\ $A\times\{b_j\}$};
\node[right] at (6,1.6) {dashed:\ $\{a_i\}\times B$};
\end{tikzpicture}
\caption{The graph of $A\times B$ for two triangles $A$ and $B$.
The nine dots are the vertices $(a_i,b_j)$. Line crossings have no
incidence meaning. The two styles indicate the two classes of edges.}
\label{grid}
\end{figure}

For example, write $\Delta^j$ for a $j$-simplex. Fix one scaling
on each of two triangles $A,B$. In their product
$\TT$, the squares carry the same scaling to all copies of each
factor (Figure~\ref{grid}). A scaling on the product has the form
$\alpha s_A,\beta s_B$. Agreement up to scale means precisely
agreement of $\alpha/\beta$. This one number accounts for much of the
work below.

\subsection{The metric}
The canonical-scaling criterion is classical. For the equivalence
with a positive quadratic form see Deza and Grishukhin
\cite[Theorem~2, (i)--(iv)]{DG}. For the formulation on a tiling
see Ordine \cite[Theorem~4]{O} and Gavrilyuk
\cite[Theorem~3.11]{Gav}. Even if a global scaling initially
depends on the individual facets of the tiling, one can choose
a translation-invariant one \cite[Lemma~3.1]{Gav}. We give the
argument for the facet-pair formulation used below.

\begin{prop}\label{metric}
The tile $P$ is affinely Voronoi if and only if the tiling admits
a scaling depending only on the opposite facet pair.
\end{prop}
\begin{proof}
Under an affine realization, let $L$ be the linear part. Uniqueness
of the centered face-to-face tiling implies that $L$ takes the centers
to the Voronoi lattice. The bisectors pull back to normals $L^TLt$.
Their lengths give the required positive multipliers.

Conversely put $q_t=s_t n_t$ for such a choice, with $s_t=s_{-t}$.
Sum these increments on a path from zero to a lattice point.
The answer is independent of the path since every cellular loop
in the dual complex bounds a two-chain in $\R^d$. This is the
additive case of the path-independence principle of Ryshkov
and Rybnikov \cite[Theorem~3]{RR}.
Translation of a path preserves the increments, so the resulting
function is additive on $\Lambda$. Extend it linearly to $Q$ on
$\R^d$. Thus $Qt=q_t$ for every facet vector.
Integrating $x n^T$ over $\partial P$, where $n$ is the outer unit
normal, and pairing opposite facets of centroids $\pm t/2$, we find
\[
 \vol(P) I=\sum_{\{\pm t\}} |F_t|\,t n_t^T,\qquad
 \vol(P) Q=\sum_{\{\pm t\}} |F_t|\,s_t n_t n_t^T .
\]
Each sum uses one representative per pair and $|F_t|$ denotes facet
area. The first identity is the divergence theorem and the second
follows by multiplication by $Q$. The normals span, so $Q$ is
symmetric positive definite. The $Q$-Voronoi cell, defined using
squared norm $x^T Qx$, satisfies all the inequalities
\[
                  (Qt)^T x\le t^T Qt/2
\]
for facet vectors $t$. Their intersection is $P$. Both cells are
full dimensional and their volumes equal the covolume of $\Lambda$,
so they are equal. Take
$A(x)=Q^{1/2}(x-o)$ and $\Lambda'=Q^{1/2}\Lambda$.
\end{proof}

\subsection{Three-cells}
Delaunay \cite[part~I, pp.~98--99, Fig.~8]{Del} found the five
types of dual three-cells. In modern terminology they are the
tetrahedron, octahedron, pyramid over a parallelogram, triangular
prism and cube \cite[Theorem~2.7]{G}. Here one may also use the
geometry of the actual sites. Magazinov
\cite[Theorems~1.1 and~5.1]{MC} shows that their convex hull
has dimension three and realizes the dual incidences. This statement
is specific to the order under consideration.

Local scaling in orders two and three is due to Delaunay.
See \cite[Lemma~3]{O} and \cite[Theorem~1.9]{Gav}.
We recall a short proof that the three-dimensional dual cells have
local scalings. For a cube use the same multiplier on all copies of
each of its three directions. For a triangular prism scale both bases
alike and assign a common positive multiplier to the three remaining
edges. The other possibilities are a tetrahedron, a pyramid over a
parallelogram and an octahedron. At any vertex $v$ incident only with
triangles, list its neighbors $v_1,\ldots,v_s$ in cyclic order.
In the tetrahedron these neighbors form a triangle. In the other two
cases they form a parallelogram, using central symmetry for the
octahedron. The covectors on the edges $v_iv_{i+1}$ therefore span
a plane $W$, by the triangle relation or by translation of opposite
sides. All covectors are taken in the transverse three-space.

Write $q_i$ for the unit normal directed from $v$ to $v_i$.
The $q_i$ span the dual three-space, since they cut out a pointed
chamber at $v$. The triangle on $v,v_i,v_{i+1}$ prescribes positive
multipliers $a,b$ with $a q_i-b q_{i+1}\in W$. In particular all
the images of the $q_i$ modulo $W$ are nonzero and lie on the
same ray. Requiring their scaled images to coincide gives exactly
the prescribed successive ratios, so their product around $v$ is
one.

In a tetrahedron or octahedron choose a scaling separately on each
triangle. The logarithms of the factors required to match adjacent
triangles on their common edge sum to zero around each vertex by
the preceding argument. The dual graph of the boundary sphere has
its cycle space generated by these face boundaries. Hence one can
multiply each triangular scaling by a positive constant to match
them all. In a pyramid one need only match the four triangles in
order around the apex. The resulting oriented sum along the base
vanishes by adding the four triangle equations, which gives equal
scales on opposite sides of its parallelogram.

\subsection{Conventions for the proofs}
We use real coefficients for chains unless a coefficient field is
specified. The boundary of an oriented cell is the signed sum of its
facets. A cycle has zero boundary. A cochain assigns numbers to
oriented cells, changing sign under reversal. Its coboundary on a cell
is the sum of these numbers on the oriented boundary. For example,
a closed one-cochain has sum zero on each face boundary, and comes
from vertex differences if its sum vanishes on every closed path.

We write $[x]$ for the class of $x\in\Lambda$ modulo $2\Lambda$.
We use the classical parity observation of Delone and Sandakova
\cite{DS} in the form of \cite[Lemma~2.10]{G}, together with
Garber's midpoint argument \cite[Lemmas~3.3--3.5]{G}.
Distinct sites in one cell have different classes, since otherwise
their midpoint would be a lattice point in the intersection of two
distinct tiles. Such a point is interior to its own tile. If two
pairs have equal sums modulo $2\Lambda$, their midpoints differ by a
lattice translation. The contact of each pair is centrally symmetric
about its midpoint. Its relative interior determines the contact
uniquely. Thus the two contacts, with all incident tiles, are translates.
We will use this observation both for facet contacts and for pairs
farther apart in the graph of a dual cell.

\subsection{Some elementary tools}\label{toolbox}
\paragraph{The transverse fan.}
Take a point $z$ in the relative interior of a face $J$. Translate
the tiles through $z$ by $-z$ and replace each by its cone at zero.
The cones contain the vector space $\lin(J-J)$ as their common
space of lines. In the quotient by this space they are pointed
cones which cover the quotient and meet along common faces.
This collection, together with its faces, is the transverse fan.
Intersecting with a sufficiently small transverse sphere gives
the link of $J$. We use the usual convention of identifying a
functional on the quotient with a functional zero on $\lin(J-J)$.
Gavrilyuk \cite[Theorem~3.5]{Fans} proves that the star of $J$
admits a local scaling exactly when this fan is the normal fan of
a polytope. The polytope in that statement lives in the dual of the
quotient space. Its vertices need not be identified in advance with
the centers of the incident tiles.

\paragraph{A strip.}
Normalize the covector $p$ of a facet step $u$ by $p(u)=1$.
The tile lies between the two hyperplanes $p=\pm1/2$.
If $x$ and $x+u$ are sites at $J$, then for every other site $y$
there we have
\[
                   0\le p(y-x)\le1.
\]
Indeed $p(z-x)=1/2$ and $|p(z-y)|\le1/2$. If the lower bound is
attained then $y+u$ is a site as well, since $z-y\in F_u$.
At the upper bound $y-u$ is a site. This pairing at an extreme
level is used frequently. In particular a step $v$ for a different
facet pair satisfies $|p(v)|<1$, because $v/2$ lies in the relative
interior of a different facet. Thus in a triangular face with vertices
$x,x+u,y$ both bounds on $p(y-x)$ are strict.

\paragraph{Chains and complements.}
For an oriented cell $F$ and a facet $R$, the incidence number $[F:R]$
is $1$ if the chosen orientation of $R$ agrees with its boundary
orientation and $-1$ otherwise. Orient a product by listing the first
factor's coordinates first. For oriented chains $a,b$ we use
\[
 \partial(a\times b)=(\partial a)\times b+
                        (-1)^{\dim a}a\times\partial b.
\]
Homology is the space of cycles modulo boundaries. Cohomology is
defined by the transpose maps. A tilde denotes the reduced groups,
so in degree zero we discard one copy of the coefficient field.
For example, if $K$ is a nonempty proper finite subcomplex of a
triangulated $n$-sphere, Alexander duality \cite[Corollary~3.45]{H} gives
\[
       \widetilde H_i(S^n\setminus K;\R)
           \simeq \widetilde H^{n-i-1}(K;\R).
\]
In this setting one can see the formula directly. In the barycentric
subdivision erase the coordinates of vertices belonging to $K$
and renormalize the rest. Interpolating from the identity gives a
deformation retraction of the complement onto the union of the
dual blocks of simplices outside $K$. Its chains are the relative
cochains of $(S^n,K)$ in complementary degrees, with orientations
chosen dually. The formula follows from the exact sequence of the
pair and the homology of the sphere.

We also use the nerve of a finite cover by subcomplexes. Its vertices
are the members of the cover, and a subfamily is a simplex when its
intersection is nonempty. If each such intersection is contractible
then the union and the nerve have the same homology. One proof takes
the chain groups of all the intersections, with the ordinary boundary
in one direction and the alternating sum of the inclusions obtained
by dropping one index in the other. Taking homology first in the
ordinary direction leaves the chains of the nerve in degree zero.
Taking it first in the other direction leaves the chains of the
union, since the sets containing any one simplex form a simplex in
the nerve. The two computations give the same homology by successive
elimination of the exact rows or columns of this finite double complex.

\subsection{How to compare two scalings}\label{compare}
Here are the conventions used in the longer proofs. We usually record
a local scaling by the logarithms of its weights. Adding a number to
a class means multiplying its weights by the exponential of that number.
For a face contained in two facets, let $s$ and $s'$ denote the two
logarithmic scalings restricted to it. If $e,f$ belong to its two
active classes, the quantity that matters is
\[
                   (s'_e-s_e)-(s'_f-s_f).
\]
It depends only on the ordered classes, and reverses sign if the
two facets are interchanged. Call a ridge \emph{supported} if some
such difference is nonzero. Thus the supported ridges are simply the
support of a collection of differences. No discrepancy is recorded for
a face with fewer than two active classes. The justification is
Theorem~\ref{Torus_Relations:step}, including its proof for cells of
order at least six.

The notation $A+B$ for two sets of sites means the set of sums
$a+b$ with $a\in A$, $b\in B$. We will distinguish two assertions.
One is that a cell has among its sites all the entries of this array.
The stronger assertion is that they are the sites of a face with
the incidences of $A\times B$. We refer to the latter as an actual
or genuine product. In particular we cannot infer a face merely by
seeing the graph of the product among the sites. A similar caution
applies to a box of sites whose square faces are known.
For a nonempty pattern $A$ of sites, write
\[
           Y_A=\{y:A+y\subseteq\D(J)\},
\]
where containment here concerns only sites. A nonempty $Y_A$ is the
site set of a dual face, up to translation. Indeed the tile $P+y$
must contain $J-a$ for all $a\in A$. Intersect the tiles with this
property. Their intersection is a face, and a tile contains the face
if and only if it has the property. Translation by any $a\in A$
now exhibits the required face of $\D(J)$. We also call $Y_A$ a
layer of translates. We call the entries of the chosen array old sites and refer to
the other sites of the cell as exterior sites. A top cell means one
of order $d$, dual to a vertex. The affine rank of a set of sites,
over $\R$ or modulo $2\Lambda$, is the dimension spanned by their
differences over the indicated field. The lattice generated by these
differences is \emph{saturated} if it consists of all lattice points
in their real span. A nonzero element in a lattice is \emph{primitive}
if it is no positive integer multiple, other than one, of a lattice
element. In a lattice quotient by a saturated sublattice the term has
the same meaning.

Letters for lattices and layers used only in a
single calculation are specified there.

We use the notation $\Delta^j$ for a simplex of dimension $j$.
An ordinary three-cell in the comparisons below means one of the
three types whose edges are all in one active class, namely a
tetrahedron, a square pyramid or an octahedron. This follows by
listing the triangular faces. In a triangular prism the parallel edges
joining the bases form a separate class. In a cube there is no
triangle at all.

\paragraph{Order of dependence.}
The arguments through five-cells use the four-cell results and the
description of classes in \cite[Sections~5--7]{I}. The next two
groups of arguments treat six-cells and seven-cells. The strict width
criterion in Lemma~\ref{width} uses the first paper and
elementary facts about a single triangle. Its proof is independent
of the subsequent argument concerning periods. The statements about a
product in Section~\ref{sec:GlobalExt_RankSeven} are used in two
different ways. Its elementary calculation for small factors only
uses the product and an extra site. Its conclusion for a whole
six-cell assumes scalings on all seven-cells and is used only in
the periodic argument. At the end we collect the implications, first
at an edge, then at a vertex, and finally on the lattice.

\subsection{A width criterion in dimension seven}\label{widsec}
The next lemma is used at two different stages. Its only dimensional
input is the proposed theorem in six dimensions.

If $g$ is integral on the lattice and $|g|<1$ on the tile, then
$g(t)\in\{-1,0,1\}$ for every facet step $t$, since $t/2\in P$. Compare the lattice layers
in \cite[\S5]{GD}. We will obtain the direction by working in the
central section, without assuming in advance that the tile is a lift.

\begin{lem}\label{width}
Let $P=-P$ tile $\R^7$ face-to-face by the lattice $\Lambda$.
If some nonzero linear functional $g$, integral on $\Lambda$,
satisfies $|g(z)|<1$ on $P$, then $P$ has a free direction.
In particular, let $A=\{0,a,b\}$ be a dual triangle. Project along the
common kernel of its facet normals onto $E=\lin A$. If the image of
$\Lambda$ modulo $\Z a+\Z b$ has at most two elements, $P$ has a free
direction.
\end{lem}
\begin{proof}
Write $\Lambda^*$ for the lattice of functionals integral on $\Lambda$.
If $0\ne g\in\Lambda^*$ and $|g|<1$ on $P$, let $H=\ker g$. Only sites of height zero meet this section, which consequently tiles face-to-face by $Q=P\cap H$ and $\Lambda\cap H$. Every ambient wall step $t$ of height zero gives a section facet since $t/2$ is in the relative interior of the ambient facet. Conversely each section facet comes from such a wall. At its relative interior exactly two section tiles meet, and these are the only ambient tiles there. The normalized wall covector $n_t$, with $n_t(t)=1$, restricts to the normalized covector of the section facet.

Every dual triangle of the section gives an actual ambient triangle. Its three sites are pairwise facet neighbors and meet along a set of dimension at least four, so they occur in a dual cell of order at most three. Every three-clique in the edge graph of any of the five possible three-cells is an actual triangle \cite[Theorem 2.7]{G}. Use \cite[Theorem~1.1]{I} on $Q$ to obtain a positive definite symmetric map $B:H\to H^*$ with $Bt=c_t n_t|_H$ for positive $c_t=c_{-t}$, by pulling back the Voronoi metric. The positive relation on each triangle is unique up to common scale, so the $c_t n_t$ sum to zero on these triangles even before restriction. Indeed the ambient relation restricts to a nontrivial positive one on the section.

Choose $e_0$ with $g(e_0)=1$. The signed increments $c_t n_t(e_0)$ integrate on the dual complex of the section since they also cancel on parallelograms. By translation invariance this gives a linear functional on $H$ and thus a vector $u\in H$ such that $(Bt)(u)=c_t n_t(e_0)$ for every such step. Then $e_0-u$ is annihilated by all the height-zero facet covectors. Every ambient dual triangle has a height-zero side since the integral step heights belong to $\{-1,0,1\}$ and sum to zero. This gives a free direction as claimed.

For a triangle type up to translation choose $A=\{0,a,b\}$. Put
\[
 E=\lin A,\qquad W=\ker n_a\cap\ker n_b,\qquad
 L=\Z a+\Z b,\qquad K=\Lambda\cap W .
\]
Choose positive multiples $N_a,N_b$ of the two wall covectors so $N_b-N_a$ is positive on the step $b-a$ and normal to its wall. Evaluation at the common ridge, using the midpoint equations of the three walls, gives
\[
            0<N_a(b)=N_b(a)<\min\{N_a(a),N_b(b)\}.
\]
Strictness follows by testing the two other facet midpoints at the endpoints of an edge against its two strip bounds. Thus we have a positive metric on $E$ with these as the metric covectors of $a,b$, and $\R^7=E\oplus W$. Project to $E$ along $W$. The three pairs of side inequalities bound the hexagon with corners $\pm h,\pm(h-a),\pm(h-b)$ for the triangle circumcenter $h$. Indeed the three adjacent bisector pairs and their negatives give these six feasible intersections. Its area is the covolume of $L$ by the determinant formula in the cyclic order $h,a-h,h-b,-h,h-a,b-h$, so it is the Voronoi cell of $L$. This hexagon is exactly the image of $P$. Translating the common ridge into $P$ gives all three indicated positive corners, and inversion gives their negatives. The corner fibers have dimension five, hence all fibers do by convexity.

In particular, writing the projection as $xa+yb$, each of $x,y,x+y$ has absolute value strictly less than one on $P$ since $h$ is strictly inside the acute triangle. If the image of $\Lambda$ modulo $L$ has order at most two, at least one of these coordinates is integral on $\Lambda$, since a subgroup of order at most two in $(\R/\Z)^2$ is generated by $(0,0)$, $(1/2,0)$, $(0,1/2)$ or $(1/2,1/2)$. The first part of the lemma now gives a free direction. The calculation of the hexagon and its widths uses only the three wall normals of $A$ and the preceding hyperplane-section argument.

\end{proof}

\clearpage\subsection{Notation and standing conventions}\label{sec:notation}
The first group of entries applies throughout. In the second group
the surrounding calculation determines the meaning of a letter.
The two uses of $L_A$ are especially important when passing from
edge arguments to lattice arguments.

\begin{center}
\small
\renewcommand{\arraystretch}{1.21}
\begin{tabular}{@{}p{.21\linewidth}@{\hspace{.03\linewidth}}p{.75\linewidth}@{}}
\toprule
\multicolumn{2}{@{}l}{\textbf{Throughout the paper}}\\
\midrule
$P_0,\ P,\ \Lambda$ & Original tile, centered tile, and lattice of the canonical face-to-face tiling. \\
$J,\ \D(J)$ & Primal face and dual cell. The order of $\D(J)$ is the codimension of $J$. Sites are actual tile centers.\\
$[x]$ & Residue of a site or step modulo $2\Lambda$. The parity rank of a set is the dimension of the span of its residue differences.\\
$F_t,\ n_t$ & Facet shared by $P$ and $P+t$ and its outward unit normal from $P$. In strip calculations we specify the normalization $n_t(t)=1$.\\
$[F:R]$ & Oriented incidence of a facet $R$ in the boundary of $F$. Chain coefficients are real unless specified otherwise.\\
$A+B,\ Y_A$ & Array of sums and layer of placements of $A$. A genuine product also requires the face incidences of $A\times B$.\\
Active class & Edge class containing a triangle. A ridge is supported if the changes of logarithmic scale across it differ on two active classes (\S\ref{compare}).\\
\midrule
\multicolumn{2}{@{}l}{\textbf{Local notation}}\\
\midrule
$s$ & Positive weight in the local equations. In comparisons $s$ usually records its logarithm, so a change of scale is additive.\\
$D$ & Usually the dual cell under study. In \S\ref{S7_Periodic:ss3} it can denote the direction space of a four-cell.\\
$U,\ V$ & Often factors of an array in Divisions V and VI. In a transverse calculation $V$ may instead denote $\R^d/\lin(J-J)$.\\
$L_A$ & In the edge arguments of Division V, the layer $Y_A$. In lattice calculations, for example in Section~\ref{sec:GlobalExt_Determinants}, the lattice generated by differences in $A$.\\
$b,\ b_A$ & In Lemma~\ref{Torus_Relations:rel}, $b$ is a four-chain. In Lemma~\ref{Triangular_Sections:potential}, $b$ prescribes edge differences. In \S\ref{S7_Periodic:ss3}, $b_A$ is the cochain for a fixed triangle.\\
\bottomrule
\end{tabular}
\end{center}

\division{I. Gluing local scalings}
\noindent
We use the dual cells and weights of Section~\ref{setup} in arbitrary
ambient dimension. We first fill cycles of cubes and identify the
products on which a cycle may remain. Theorem~\ref{Cubical_Periods:main}
passes from agreement on products of two triangles to a scaling of
the cell under its symmetry hypothesis. When the facets of a cell of order at least six admit scalings,
Theorem~\ref{Torus_Relations:step} expresses the
remaining condition as the vanishing of a class of differences.

\section{Cubical cycles of codimension three}\label{sec:Cubical_Cycles}
\noindent We classify cycles of top-dimensional cubes in a dual cell three dimensions larger, when the cubes have dimension at least four. The argument uses the actual facet displacements and their widths, a filtration by vertices, and antipodal sets in one and two dimensions. We do not require a geometric realization or a scaling on the large dual cell.

\subsection{The result}\label{Cubical_Cycles:ss1}
Use the canonical face-to-face lattice tiling by a centered parallelohedron $P$ in $\R^d$. Write $D=\D(J)$ for the dual cell at a primal face $J$ of codimension $j$, using its actual incidence poset and identifying its sites with the centers of its tiles. A genuine cube is a dual cell with the face lattice of a cube. Every coordinate step in such a cell is a facet vector and is constant on the parallel class of coordinate edges, by its parallelogram faces. A \emph{formal cube} uses a collection of those facet steps and all of their subset sums as sites, with a common initial site. Its precise orthogonality condition is given in \S\ref{Cubical_Cycles:setup}. Its higher-dimensional faces need not be genuine. Put $I=[0,1]$ and let $\Delta$ denote a triangle.

\begin{thm}\label{Cubical_Cycles:num1}\label{Cubical_Cycles:main}
Suppose $j=r+3$, $r\ge4$, and $D$ has no genuine $(r+1)$-cube. Every $r$-cycle of genuine cubes in $D$, with real or integral coefficients, is a sum of the following cycles.
\begin{enumerate}
\item The oriented boundary of a formal $(r+1)$-cube $B$, all of whose facets are genuine $r$-cubes. The contact of its opposite sites has dual dimension $r+2$ or $r+3$.
\item A product $\partial K\times\partial\Delta$, where $K$ is a formal $r$-cube with genuine facets. In this case $D$ itself is the product of $\Delta$ with an $(r+1)$-dimensional bipyramid over the cube $K$. Only the boundary of $K$ occurs as genuine cube faces. The box $K$ is the equator, and for each side of $\Delta$ its product with that side is a formal $(r+1)$-cube.
\end{enumerate}
\end{thm}

Here the product assertion refers both to incidences and to sums of actual site sets with independent spans. As usual, an $r$-cycle means a cellular chain with zero oriented boundary. Oriented boundaries of formal boxes whose facets are actual cells are interpreted as chains of those cells. The theorem concerns the first possible upper-link obstruction of \cite[Section~13]{I} when the largest cube has dimension $r$. The geometric period of a specified cocycle around one of these cycles is an additional question.

\subsection{Contacts, projections and formal cubes}\label{Cubical_Cycles:setup}\label{Cubical_Cycles:ss2}
Use $V=\R^d/\lin(J-J)$, of dimension $j$, and write a bar for projection. For any distinct sites $a,b$ the contact $(P+a)\cap(P+b)$ contains $J$, is centrally symmetric about $(a+b)/2$ and has this point in its relative interior. Its dual is the smallest dual face containing $a,b$, and is centrally symmetric with the same center. Any other pair with this same midpoint has the same contact. Each proper dual face comes from a primal coface of $J$.

The projected sites are distinct and antipodal. Indeed a separating hyperplane between the two tiles contains $J$, and its normal on $V$ attains its minimum on one site and maximum on the other, with distinct values. Their difference realizes the width of $P$, and every difference of sites belongs to $P-P$. Each projected site is therefore extreme in their convex hull. The same separation argument applies in the transverse quotient of any dual subcell. See also \cite[\S6.1]{I}.

For a signed facet vector $t$, normalize the outward covector $n_t$ by $n_t(t)=1$. For a label occurring in $D$ this covector vanishes on $\lin(J-J)$. Its width on $P$ is one, and
\[
                |n_t(u)|<1
\]
for every different unoriented facet label $u$, since $u/2$ lies in the relative interior of its own facet. Whenever two sites have difference $t$, they are genuine facet neighbors. All sites at the lower level of $n_t$ are paired with sites at displacement $t$, and conversely at the upper level. Indeed the level condition puts $J$ in the corresponding supporting facet.

A formal $s$-cube is specified by a site $a$ and $s$ distinct incident facet steps $t_i$ such that
\[
                        n_{t_i}(t_l)=0\qquad(i\ne l).
\]
All $2^s$ subset sums added to $a$ occur in $D$, by repeated facet pairing. They are distinct even after projection since the displayed covectors are dual to the steps on their span. Use the usual faces obtained by fixing a subset of the coordinates. This description is independent of the initial corner, with signs adjusted. Every genuine cube is a formal cube because the two translated facets in every coordinate square contain the same primal face. The axes of a formal cube mean its unsigned facet labels. We may use formal cubical chains, with the usual oriented facets as their boundaries. Each formal cube is counted just once, identifying different descriptions of the same box. Indeed the convex hull of these sites is a parallelotope, whose edges recover the axes and steps. Its faces are formal subcubes, so the cubical boundary squares to zero.

For a formal cube $B$ let $H_B$ denote the dual of the contact of any two opposite sites of $B$. Every corner is in $H_B$ by the common midpoint, so $H_B$ is the smallest genuine dual face containing $B$. The following observations will be useful.
\begin{enumerate}
\item $\dim H_B\ge s$ by the $s$ independent facet normals. If equality holds, then $B$ is genuine. In fact all projected sites of $H_B$ in its transverse $s$-space are in the box cut out by the $s$ width strips, whose corners are already present. Extremality gives no other sites.
\item Conversely if the sites of $H_B$ are precisely those of $B$, then $B$ is genuine. A nonedge diagonal of $B$ cannot be a facet step, since its midpoint is already that of another pair. Hence each tile cone at the primal face of $H_B$ has just the $s$ coordinate walls. In the transverse space these cones are pointed and their wall normals must span. Their dimension is therefore $s$, and their actual inequalities give the orthant fan, whose dual is the cube. This also completes the first observation.
\end{enumerate}

There is a useful further restriction when $\dim H_B=s+1$. Take the quotient by the direction space of its primal face and then by the $s$ step directions of $B$, leaving a line. Use coordinates $(\delta_1,\ldots,\delta_s,b)$, where the $\delta_i$ are given by the $s$ strip covectors measured from a corner, and $b$ is a coordinate on that line with the box at zero. Thus $0\le\delta_i\le1$. The only sites at $b=0$ are the box vertices by extremality. Whenever a strip coordinate is on the boundary, both boundary choices occur by pairing. Reduce each such coordinate to zero.

\begin{lem}\label{Cubical_Cycles:num2}\label{Cubical_Cycles:rankone}
If $\dim H_B=s+1$, there is just one reduced site on each of the two open sides of the box. The two groups are exchanged by the central symmetry of $H_B$. The coordinates strictly inside their strips are the same set $L$ for both groups, and $L$ is nonempty. A facet of $B$ obtained by fixing coordinate $i$ is genuine exactly when $i\in L$.
\end{lem}
\begin{proof}
Suppose two reduced sites on the positive side are separated by an extremal functional $\ell(\delta)+cb$, one maximizing and the other minimizing over all sites. Comparison with the full box gives $c\ge0$ at the first and $c\le0$ at the second. Hence $c=0$. But the two reduced tuples in $[0,1)^s$ cannot be opposite extrema of any nonzero linear functional on the unit box. This proves uniqueness and the other side follows by inversion. The extra groups exist because $B$ is not genuine. If all coordinates were tied, all their sites would occur in both groups. A reduced site of the original box would then lie between its counterparts on the two sides in the transverse quotient, impossible.

For $i\in L$, the sites at either fixed level of coordinate $i$ are just the corresponding box facet. Its opposite-pair contact is contained dually in that level, since it is a centrally symmetric face of $H_B$ whose center has the extremal level. Hence the facet is genuine. If $i\notin L$, the extra two groups provide another opposite pair at the same level with the same midpoint, by pairing the $i$-coordinates in both groups to that level. Hence the facet is not genuine.
\end{proof}

When $L$ is the full set, $H_B$ is a bipyramid over $B$. Indeed, in the boundary of $H_B$ every genuine box facet $C$ has exactly two incident facets of $H_B$. Any such facet contains a further site. If it contained a box vertex off $C$, joining that vertex to its opposite on $C$ would force all of $H_B$. Likewise a facet cannot contain both apices. The two incident facets must therefore have site sets $C$ and one apex each.

We detail the elementary incidence argument. A dual cell with a facet $C$ and only one vertex outside it is a pyramid over $C$. For each facet $G$ of $C$, the second facet through $G$ must meet $C$ in $G$ and have the remaining vertex as its only extra site. Induction starting with segments shows these other facets are pyramids over the $G$. Each ridge on their sides belongs to the two pyramids from the two corresponding adjacent facets of $C$, by the common-face property. Indeed their intersection contains the entire ridge vertex set, so is that ridge. No further facets are possible by connectedness of facet adjacency. Applying this argument to the two pyramids on each $C$ in $H_B$, again all ridges are already paired, proving the bipyramid assertion. Here the common-face property for dual cells follows by reversing inclusion in the local fan. Equivalently the smallest primal face containing two faces inside a common tile is the carrier of the open segment between their relative interior points.

One consequence under Theorem~\ref{Cubical_Cycles:main} is that there is no formal $(r+2)$-cube in $D$. If it were genuine it would have genuine $(r+1)$-faces, and if not then Lemma~\ref{Cubical_Cycles:rankone} supplies such a face.

\subsection{Filling with formal cubes}\label{Cubical_Cycles:ss3}
The next argument works whenever $2r>j$, independently of any upper bound on genuine cubes.

\begin{lem}\label{Cubical_Cycles:num3}\label{Cubical_Cycles:fill}
If $2r>j$, every $r$-cycle of genuine cubes in $D$ bounds a chain of formal $(r+1)$-cubes. Indeed if there is at least one genuine $r$-cube, then every $r$-cycle of formal cubes admits such a filling.
\end{lem}
\begin{proof}
Fix a genuine $r$-cube $A$. For any facet label $v$ outside its axes,
\[
                         \sum_{a\in A}|n_v(a)|<1 ,
\]
where the sum is over one signed step per axis. For a formal cube the same bound holds with a weak inequality. Indeed the maximum is achieved on a difference of opposite sites, bounded by the width of $P$. For a genuine cube the midpoint of such a difference is in the relative interior of its primal contact after translating one endpoint to zero. The only tile facets there are the coordinate ones, so the inequality is strict. This generalizes the contraction in \cite[\S6.1]{I}.

The projected axes in the union of $A$ and any formal cube $B$ are independent. Given a linear dependence, first evaluate on the normals of the common axes to see that their coefficients vanish. The maximum absolute coefficient on the remaining $A$ axes is at most that on the remaining $B$ axes by the weak bound for $B$. In the other direction the strict bound applies if the maximum on $A$ is positive. This forces all coefficients to be zero. Hence any formal $r$-cube has at least one axis in common with $A$.

Choose a generic linear height on $V$ distinguishing all sites. At a site $x$ make a simplicial complex from the incident edge steps going down in height. Its simplices are exactly the sets of pairwise mutually annihilating steps in the sense of \S\ref{Cubical_Cycles:setup}. This is a flag complex, meaning every clique spans a simplex. Each simplex of $s$ steps gives a formal $s$-cube with highest vertex $x$, and conversely. The available steps with a label from $A$ form a simplex $\sigma$, since each orientation is forced by descent and these axes mutually annihilate. Every $(r-1)$-simplex meets $\sigma$ by the independence argument.

The union of the closed stars of the vertices of $\sigma$ is contractible when $\sigma$ is nonempty. Intersections of these stars are stars of the corresponding faces by the flag property, and the nerve of this finite cover is a simplex. Equivalently one may add the stars successively and use the same argument on their intersections. Thus every $(r-1)$-cycle of this link bounds. If $\sigma$ is empty there are no $(r-1)$-simplices.

Now take the highest vertex of the given formal $r$-cycle. Its incident cubes with their signs form an $(r-1)$-cycle in this link. To fix signs, orient each cube by its ordered steps out of the highest vertex. The boundary terms still at that vertex are the negative of the ordinary oriented simplex boundary on those steps. A link filling therefore allows subtraction of formal $(r+1)$-cube boundaries canceling all terms at that vertex. All remaining new terms lie strictly below it. Iteration through the finite set of sites proves the lemma, including with integer coefficients.
\end{proof}

In particular, orienting parallel cubes by the same order and signs on their axes, the total coefficient in each axis set is zero for any $r$-cycle in this range. This follows one formal $(r+1)$-cube at a time from opposite facets.

\subsection{Cancellation of a nongenuine facet}\label{Cubical_Cycles:missing}\label{Cubical_Cycles:ss4}
We now work with $j=r+3$ and $r\ge4$. For the moment allow genuine $(r+1)$-cubes. Let $b$ be a formal $(r+1)$-chain whose boundary consists of genuine $r$-cubes. Suppose a formal $r$-cube $K$ that is not genuine occurs as a facet of some term with nonzero coefficient in $b$. Write $H=H_K$. Put a corner of $K$ at zero.

For a facet step $y$ extending $K$ to a formal box $K+[0,y]$, all sites of $H$ are at the lower extreme of $n_y$. Indeed the midpoint of $K$ is at that extreme and is the center of $H$. Thus all sites of $H$ have their translates by $y$ in $D$, and these translates form the dual face $H+y$ by translation of the contact. The facet normals for the edges of $H$ therefore annihilate $y$, by comparing the two translated facet equalities through $J$. They span the annihilator of the direction space of the primal face of $H$, since its transverse fan has pointed cones.

Consider the graph of the translates of $K$ reachable from $K$ by crossing terms of $b$ from one facet to its opposite of these same axes. Its edges are those terms with these opposite facets. Each reached translate $K+p$ is still nongenuine, with contact dual $H+p$, because translation takes the entire opposite-pair contact to the new one. All step vectors project in $V$ into the same space $W$, of dimension $j-\dim H$, annihilated by every edge normal of $H$. The positions $\bar p$ are distinct, since they are projections of actual sites from one translated corner, and are antipodal in $W$ by restriction.

The coefficients of these graph edges form a nonzero circulation. Orient all translates of $K$ consistently, and use each translated box orientation to read the sign from its two opposite faces. At each of these nongenuine faces the boundary coefficient vanishes by assumption. This graph has no loops or multiple edges, since its endpoints specify the formal cube. Consequently it contains a cycle. As $\dim H\ge r+1$, we have $\dim W\le2$. A line contains at most two antipodal points. Thus
\[
                         \dim H=r+1,\qquad \dim W=2.
\]
There are three or four positions. We recall the planar argument of
Danzer and Gr\"unbaum \cite{Ant}. The convex hull of an antipodal set in a plane is a polygon whose copies scaled by $1/2$ toward each vertex have disjoint interiors, by the separating functionals. Comparison of areas gives at most four vertices.

In the four-position case they form a parallelogram. For a direct proof write the cyclic vertices as $0,a,xa+yb,b$ with $x,y>0$ and $x+y>1$. The extremal functionals at $0,a$ and $0,b$ give $x,y\le1$. An affine functional having minimum zero at $a$, maximum one at $xa+yb$ implies $1\le y$ by evaluating the affine combination with coefficient $1-x-y<0$ on zero. Likewise $1\le x$.

Any cycle among four parallelogram vertices includes a side. Whenever two pairs of projected sites have the same displacement and the first pair is a facet pair, the second pair has the same actual displacement. Indeed its projected step achieves the width on the same facet covector. Facet pairing gives the required actual site, unique by distinctness of projections. Thus here the actual four translations form a parallelogram. No diagonal can be a facet step by the shared midpoint, so the cycle uses all four sides. The two side steps $y,z$ at zero annihilate one another's normals by translation across the opposite sides. Hence $K+[0,y]+[0,z]$ is a formal $(r+2)$-cube. In the three-position case all three pairs are actual facet neighbors, and the positions form a triangle. We denote either the triangle or the parallelogram of translations by $T$, also using $T$ for its vertex set when listing sites.

\subsection{The full product forced by cancellation}\label{Cubical_Cycles:product}\label{Cubical_Cycles:ss5}
\begin{lem}\label{Cubical_Cycles:num4}\label{Cubical_Cycles:productlem}
Under \S\ref{Cubical_Cycles:missing}, $D$ is exactly the product of $H$ with $T$ in incidences and sites.
\end{lem}
\begin{proof}
The span $E$ of the projected sites of $H$ has dimension $r+1$. Indeed the $r$ axes of $K$ and one extra reduced site are independent even after passing to the transverse space of $H$ by Lemma~\ref{Cubical_Cycles:rankone}. Every other site is obtained by translations on the axes and central inversion, so this also gives the actual affine dimension. Moreover $V=E\oplus W$, since the normals of $H$ annihilate $W$ and their common kernel becomes zero in the transverse quotient of $H$. Every facet normal of a step of $T$ annihilates $E$ by the repeated copies of that step over all sites of $H$. In particular the steps of $T$ span $W$.

Use coordinates $(\delta,s,u)$ on $V$ with the strip coordinates $\delta$ of $K$, the additional coordinate $s$ of Lemma~\ref{Cubical_Cycles:rankone} on $E$ normalized to levels $0,\pm1$, and $u\in W$. There is no mixing in the strip coordinates since the normals of $H$ annihilate $W$. Known sites comprise the product of $T$ with
\begin{itemize}
\item the full box $\{0,1\}^r$ at $s=0$,
\item the two extra groups at $s=\pm1$, with the common set $L$ of interior coordinates from Lemma~\ref{Cubical_Cycles:rankone}.
\end{itemize}
We show that every site has $u$ equal to one of the positions in $T$.

Suppose $g=(\delta,s,u)$ is a site with $u$ different from all of them, and first let $s>0$. Choose a member $(\alpha,1)$ of the upper group. On coordinates where this group allows the two endpoint choices, choose the same endpoint as $\delta$ whenever $\delta$ is an endpoint. For every vertex $a$ of $T$ take a separating functional
\[
                      B(\delta)+cs+N(u)
\]
maximized at $g$ and minimized at $(\alpha,1,a)$, with distinct extrema. Comparison at the minimum with the level zero box over $a$ gives
\[
                   c\le\min_{\xi\in[0,1]^r}B(\xi)-B(\alpha)\le0.
\]
Also $N(a)=\min_T N$ by comparing the same upper member at all vertices of $T$. At the maximum comparison with the box gives
\[
                  N(u)-\max_T N\ \ge\ \max_{[0,1]^r}B-B(\delta)-cs
                  \ \ge\ 0 .
\]
The extremal values of $N$ on $T\cup\{u\}$ are distinct. Otherwise $N=0$ since the vertices of $T$ affinely span $W$.
Since $s>0$ the last inequality then gives $c=0$ and $B(\delta)=\max B$. But $B(\alpha)=\min B$, and the two coordinates never have opposite endpoint values by the choice of $\alpha$. This forces $B=0$ as well, inconsistent with strict separation. Negative $s$ works by interchanging the two levels. For $s=0$ separate against a corner at level zero over $a$, choosing in each coordinate the same endpoint as $\delta$ if possible. Then $N$ still has minimum at $a$ and maximum at $u$, by comparison with all level zero sites. If $N=0$ the coordinate choices again rule out strict separation.

It follows that the vertices of $T$ together with $u$ are antipodal. For the old pairs this follows from the step normals of $T$, which annihilate $E$ and attain the full width. For the parallelogram, diagonal pairs use sums of the two signed step normals. Five positions are impossible by the area bound. If $T$ is a triangle, four positions would be a parallelogram. But the normal of the facet step between any two triangle vertices is strictly intermediate on the third vertex, by the strict inequalities on other facet steps and their differences. Two of the old vertices form a side of this parallelogram. The opposite side would repeat one extremal value of its step normal at the third old vertex, since the projected side steps agree after orientation. This contradiction proves the claim about positions.

Every site over one vertex of $T$ has copies over all the others by facet pairing. If the projected difference in $W$ between two sites is a step of $T$, their adjacency is possible only at that exact step, by strict width on every other facet label. A parallelogram diagonal likewise rules out adjacency since it attains two widths. All other edges have fixed $T$-position, and these edges repeat over $T$ by translation between their endpoint sites. Their normals therefore annihilate $W$.

Thus the local fan splits. At every site its facet inequalities separate into those of the triangle or parallelogram in $W$ and a fixed set of inequalities on $E$ independent of its position in $T$. These are products of cones, complete since the original fan is complete. The cones in $W$ have the three or four indicated sectors, as is also seen by restricting to a generic interior direction of one of the horizontal cones. The horizontal dual cell at position zero has dimension $r+1$ and is a genuine face of $D$, by moving into an open sector in $W$. It contains all of $H$ and therefore equals $H$ by dimension. This proves the claimed product, and the site spans are independent already in the transverse quotient.
\end{proof}

\subsection{Finishing the cycle classification}\label{Cubical_Cycles:finish}\label{Cubical_Cycles:ss6}
If $H$ has a coordinate $t$ outside $L$, all its sites occur in pairs in direction $t$. This gives a direct interval factor in the dual incidences. Indeed all facet steps other than the pairing itself must join corresponding levels by strict width. They occur at both levels, so their normals annihilate $t$ by the translated facet equalities. This splits the local cones into products as before. Repeating on all coordinates outside $L$ gives $H=I^{r-|L|}\times H_0$, where $H_0$ is the bipyramid of Lemma~\ref{Cubical_Cycles:rankone} over the remaining $|L|$-box, with two extra sites. In fact $|L|=1$ is impossible, since then joining the two axis endpoints gives a facet pair as well as a second opposite pair with the same midpoint.

For a cell $X$ write $\mathcal C(X)$ for its cubical subcomplex including the full cell if cubical. Under products, $\mathcal C(X\times Y)=\mathcal C(X)\times\mathcal C(Y)$ by the face lattices. For a bipyramid over a box of dimension $l\ge2$, the only genuine cube faces are the proper faces of the box and the additional vertices and edges to the apices. Indeed every higher face using an apex is a pyramid with a triangular face. Consequently for $r\ge4$,
\[
 H_r(\mathcal C(H);\Z)=0,\qquad
 H_{r-1}(\mathcal C(H);\Z)=
 \begin{cases}
     \Z[\partial K],& |L|=r,\\
     0,& |L|<r.
 \end{cases}
\]
The interval factors are contractible and the extra edges do not affect homology in these degrees.

If any nongenuine facet occurs in the formal filling of Lemma~\ref{Cubical_Cycles:fill}, Lemma~\ref{Cubical_Cycles:productlem} applies to the entire $D$. For the parallelogram the cubical subcomplex of $T$ is contractible. For the triangle it is a circle. By the product formula for homology the only nonzero possibility in degree $r$ is the triangle with $|L|=r$, and its generator is $\partial K\times\partial\Delta$. Under the hypotheses of Theorem~\ref{Cubical_Cycles:main} there are no genuine $(r+1)$-cubes, so there are no cubical boundaries in degree $r$ and this describes cycles themselves.

Otherwise the formal filling consists entirely of boxes with genuine facets. Each such box gives its boundary. Since the box itself cannot be genuine, the two remaining dimensions for its contact dual are $r+2$ and $r+3$. This proves Theorem~\ref{Cubical_Cycles:main}. \hfill$\square$

\begin{cor}\label{Cubical_Cycles:num5}\label{Cubical_Cycles:larger}
Even when $D$ contains genuine $(r+1)$-cubes, the same cycles, when present, generate $H_r(\mathcal C(D))$ for $j=r+3$, $r\ge4$. In fact in this case the possible nontrivial generators are only boundaries of nongenuine formal $(r+1)$-cubes with all facets genuine.
\end{cor}
\begin{proof}
The filling, cancellation and product proofs allowed larger genuine cubes. In the product case the only candidate with nonzero homology has cubical dimension $r$. In the other case discard the boundaries of genuine $(r+1)$-cubes when passing to homology.
\end{proof}

\subsection{Transition constants at the obstruction}\label{Cubical_Cycles:ss7}
We describe the corresponding classes of real cocycles on the complex $\mathcal N$ of chains of proper noncubical faces of a noncubical $D$. By deleting the cubical vertices in the barycentric subdivision as in \cite[Section~13]{I}, $\mathcal N$ is a deformation retract of $\partial D\setminus|\mathcal C(D)|$. By Alexander duality in the $(r+2)$-sphere $\partial D$,
\[
                H^1(\mathcal N;\R)\ \simeq\
                   H_r(\mathcal C(D);\R).
\]
In particular the following rules concern the ambiguity of a potential on noncubical faces, not the affine realization itself.

\paragraph{A proper contact in the first case.}
If $\dim H_B=r+2$, then $H_B$ is a facet of $D$ and a bipyramid over $B$ by Lemma~\ref{Cubical_Cycles:rankone}. Choose one apex as negative. On an inclusion $F\subset G$ of the vertices of $\mathcal N$ put value one if $G=H_B$ and $F$ contains the negative apex, and zero otherwise. Extend by antisymmetry. This is a cocycle. Every proper noncubical face of $H_B$ contains exactly one apex, and nested such faces contain the same one.

Up to orientation the class corresponds to $\partial B$. One way to see the identification is to take the oriented chain of one half of $\partial H_B$ made of the pyramids on the box facets at the chosen apex. It has boundary $\partial B$. Its algebraic intersection with any loop in the complement computes linking with $\partial B$. For a loop on barycentric edges, moving into the interior of $H_B$ from a proper face on the chosen side counts one inward crossing, and moving out counts its negative. For precision, perturb a loop slightly to meet $\partial H_B$ transversely and away from the equator. Near a vertex of the barycentric loop in $\partial H_B$ use the side outside $H_B$ for the perturbation. Segments lying in $\partial H_B$ may be pushed out using the collar of this polyhedral sphere in $\partial D$. The remaining edges intersect the chosen chain exactly on the indicated entries and exits, as asserted. This computes the stated Alexander dual class.

\paragraph{The product in the second case.}
Write $D=H\times\Delta$ with $H$ the bipyramid over $K$, and choose a negative apex of $H$. Call $H\times v$ and $H\times e$ for vertices $v$ and edges $e$ of $\Delta$ the designated faces. On inclusions $F\subset G$ of proper noncubical faces put one if $G$ is designated and the projection of $F$ onto $H$ contains the negative apex but not the positive one. Put zero otherwise, and extend by reversal. This assigns a simultaneous change at both the vertex and edge levels of $\Delta$.

Indeed every noncubical face below a designated face either is designated or lies over precisely one apex. Every coface in $\mathcal N$ of a designated face is designated. It follows on each three-term chain that the prescribed differences sum to zero. To see that the class is nonzero take a box facet $C$ of $K$ and write $G^+,G^-$ for the pyramids over $C$ on the respective sides. For a fixed vertex $v$ of $\Delta$ use the loop
\[
 \begin{split}
 G^+\times v\ \longrightarrow\ H\times v\ \longrightarrow\
 G^-\times v\ \longrightarrow\ G^-\times\Delta\\
 {}\longrightarrow\ C\times\Delta\ \longrightarrow\
 G^+\times\Delta\ \longrightarrow\ G^+\times v .
 \end{split}
\]
All its vertices are proper noncubical faces. The sum is $-1$. Since the homology in degree $r$ is one-dimensional this cocycle spans $H^1(\mathcal N;\R)$.

\paragraph{The whole contact in the first case.}
If $H_B=D$, the cycle $\partial B$ still has the interpretation by Alexander duality. There is no proper bipyramid to use for the first rule. The geometric value on a linking loop then needs a separate argument. The cycle theorem alone does not assert that any of these periods vanish.

\section{Filling cycles of cubes}\label{sec:Six_Cell_Cycles}
\noindent The formal filling argument for cycles of $r$-cubes in a dual cell of dimension less than $2r$ extends to dimension $2r$ with one exception. In that exception the entire dual cell is a product of $r$ triangles. In particular we obtain the missing case of cubical cycles in dual six-cells in arbitrary ambient dimension.

\subsection{The result and the setting}\label{Six_Cell_Cycles:ss1}
Use the canonical face-to-face lattice tiling by $P+\Lambda$, $P=-P$. Let $D=\D(J)$ be a dual cell at a primal face $J$ of codimension $2r$, $r\ge2$. Its sites are the centers of the tiles containing $J$. We use only the actual dual incidence structure. We quotient the ambient space by $\lin(J-J)$, writing $V$ for the resulting $2r$-space. Facet steps are taken with their actual lattice representatives and their signs. For such a step $a$ occurring in $D$ write $n_a$ for the outward facet covector normalized by $n_a(a)=1$. The axis of a step is its unsigned label.

A genuine cube is a dual cell with cubical face lattice. A formal cube is a set of sites
\[
             p+\sum_{i=1}^s\{0,a_i\},\qquad n_{a_i}(a_k)=0\quad(i\ne k),
\]
where the $a_i$ are distinct incident facet steps from $p$. Every genuine cube has this form because of its parallelogram faces. We use the ordinary oriented cubical boundary on formal cubes. An actual cube appears just once in this chain system. See \S\ref{Cubical_Cycles:ss2} for the details.

\begin{thm}\label{Six_Cell_Cycles:num1}\label{Six_Cell_Cycles:main}
Let $D$ be a dual $2r$-cell. Every $r$-cycle of genuine cubes bounds a chain of formal $(r+1)$-cubes, unless $D$ is a product of $r$ triangles. This product means actual incidences, with sites given by sums from the $r$ triangles in independent two-planes. In the product case the cubical subcomplex is a product of the triangle boundaries and its top cycle is their oriented product. The statements hold with integral or real coefficients.
\end{thm}

Here are facts from \S\S\ref{Cubical_Cycles:ss2}--\ref{Cubical_Cycles:ss3} that we use throughout. Each $n_a$ descends to $V$. The sites have distinct projections and form an antipodal set, meaning that every pair realizes the two different extrema of some linear functional over the whole set. The levels of $n_a$ lie in an interval of length one and all sites at its extreme levels are paired by the step $a$. In particular all subset sums of mutually annihilating incident steps are present. For another facet step $v$ with distinct axis one has $|n_a(v)|<1$. For a genuine cube $A$ we have the stronger bound
\begin{equation}\label{Six_Cell_Cycles:width}
             \sum_{a\in A}|n_v(a)|<1
\end{equation}
when $v$ is external to its axes. Here the sum uses one step on each axis. Indeed one signed sum attains the left side, and the midpoint of the corresponding diagonal is in the relative interior of the primal face of the cube. Only the coordinate facets of the tile of that corner contain it.

At a common site, two outgoing steps $u,v$ satisfy $n_u(v)\ge0$. Moreover $n_u(v)=0$ implies $n_v(u)=0$, since the step $u$ at the end of $v$ then gives the fourth corner by pairing. These facts require no metric.

\subsection{Cubes with disjoint axes}\label{Six_Cell_Cycles:ss2}
Fix a genuine $r$-cube $A$. Call a genuine $r$-cube $B$ disjoint in axes if it uses none of the axes of $A$.

\begin{lem}\label{Six_Cell_Cycles:num2}\label{Six_Cell_Cycles:meet}
Every $B$ disjoint in axes from $A$ has precisely one site in common with $A$.
\end{lem}
\begin{proof}
The projected steps of the two boxes together form a basis of $V$. Indeed if $\sum_i x_i a_i=\sum_j y_j b_j$ in $V$, then applying the $n_{a_i}$ and using \eqref{Six_Cell_Cycles:width} for $B$ gives $\max |x_i|<\max|y_j|$ unless all $y_j=0$. The reverse argument with $A$ proves the assertion. Thus there is at most one common site.

Consider the complete fan of tangent cones to the tiles at a point of $\relint J$, in the quotient $V$. Write $E_A,E_B$ for the two complementary spans. The primal face of $A$ gives an $(\dim V-r)$-dimensional cone $K$ in
\[
                        W=\bigcap_i\ker n_{a_i}.
\]
The cone is full dimensional in $W$, and $V=E_A\oplus W$. The union of the tile cones belonging to the corners of $A$ contains $K+E_A$. Indeed for each corner $x$ the cone of its tile contains $K$ and the directions $x-y$ as $y$ ranges over the other corners. This follows by translating $J\subset P+y$ by $x-y$. Those directions generate the coordinate orthant pointing out from that corner. The same argument gives coverage of $E_B$ by the tile cones of $B$.

Projection along $E_A$ maps $E_B$ onto $W$. Choose a vector of $E_B$ projecting into the interior of $K$ in $W$. It belongs to a tile cone of $B$ and to the open set $\operatorname{int}(K+E_A)$. The interior of that same tile cone meets the open set. Avoiding all walls there, we find a cone of $A$ with overlapping interior. By the fan property these two cones are from the very same tile.
\end{proof}

\subsection{Reading one boundary coefficient}\label{Six_Cell_Cycles:ss3}
Fix a cycle $z$ of genuine $r$-cubes and a term $B$ disjoint in axes with nonzero coefficient. At the common site $p$ direct the coordinate steps $a_i,b_j$ into $A,B$, respectively. Define
\[
             M_{ij}=n_{a_i}(b_j),\qquad S_i=\{j:M_{ij}>0\},
             \qquad Z=\{i:S_i=\varnothing\}.
\]
All entries are nonnegative. By \eqref{Six_Cell_Cycles:width} each row has sum strictly less than one. The reverse pairings have the same zero pattern. For each $j$ let $F_j$ be the facet of $B$ at coordinate one on step $b_j$, so it lies opposite $p$.

\begin{lem}\label{Six_Cell_Cycles:num3}\label{Six_Cell_Cycles:neighbor}
Suppose another genuine $r$-cube $B'$ contains $F_j$.
\begin{enumerate}
\item If $B'$ uses any axis of $A$, it is the extrusion of $F_j$ along some $a_i$ with $i\in Z$.
\item Otherwise let $q$ be its common site with $A$. The step from $q$ to $p+b_j$ is a facet step of $B'$. Write $q-p=\sum_{i\in I}a_i$. Each $i\in I$ has $S_i\subseteq\{j\}$, and at least one of them has $S_i=\{j\}$.
\end{enumerate}
\end{lem}
\begin{proof}
In the first case every vertex of $F_j$ has an extreme level for $n_{a_i}$. Measured from $p$ the levels are in $[0,1)$ by the strict row bound. They must all be zero. In particular the row sum at the far corner is zero. Pairing is along the positive step $a_i$.

In the second case Lemma~\ref{Six_Cell_Cycles:meet} applies. The site $q$ lies outside $F_j$, since $p$ is the only site of $A$ in $B$. For every $k\ne j$, the level $n_{b_k}(q-p)$ is in $[0,1)$ by \eqref{Six_Cell_Cycles:width} for $A$, and is extreme since $B'$ uses this axis. Thus it vanishes. By nonnegativity and reciprocal vanishing, $S_i\subseteq\{j\}$ for every $i\in I$. The incident edge of $B'$ from $q$ into $F_j$ preserves all these $b_k$ levels. Its endpoint is necessarily $p+b_j$, the unique such site of $F_j$. If every $i\in I$ belonged to $Z$, then $n_{b_j}(p+b_j-q)=1$. Only $b_j$ itself is a facet step of this level. This would force $q=p$ and $B'=B$.
\end{proof}

\subsection{Two outcomes of cancellation}\label{Six_Cell_Cycles:ss4}
First suppose that for every $j$ there is an $i$ with $S_i=\{j\}$. There are just $r$ rows, so after permutation we have $S_i=\{i\}$ for all $i$. In particular $Z$ is empty. The coefficient of $B$ is nonzero, so at each $F_j$ some other cube occurs by the cycle condition. Lemma~\ref{Six_Cell_Cycles:neighbor} yields $q=p+a_j$. Thus each of the three pairs in
\[
                              T_i=\{0,a_i,b_i\}
\]
gives a genuine facet step. All the sites in $p+\sum_i T_i$ are present. Indeed any choice of at most one nonzero step per factor is a mutually annihilating set of steps at $p$. Further, the normal for the step $b_i-a_i$ annihilates all the other planes $E_k=\lin(a_k,b_k)$, since the facet pair occurs translated by $a_k$ and $b_k$. The same holds for the other two step normals by the zero pattern.

\begin{lem}\label{Six_Cell_Cycles:num4}\label{Six_Cell_Cycles:product}
Under this first outcome $D$ is the product of the triangles $T_i$ in Theorem~\ref{Six_Cell_Cycles:main}.
\end{lem}
\begin{proof}
Take $p=0$ and work first in $V=\bigoplus_i E_i$ with projected sites. Suppose some site $x=\sum x_i$ is outside the displayed product of vertex sets. For each $i$ we can choose a vertex $v_i$ of $T_i$ such that every nonzero functional $\ell$ on $E_i$ minimized at $v_i$ on $T_i$ has
\[
                                  \ell(x_i)<\max_{T_i}\ell .
\]
For $x_i$ itself a vertex, take $v_i=x_i$. Otherwise if no choice worked, each old vertex could be separated from $x_i$ by a supporting pair of parallel lines for $T_i\cup\{x_i\}$. Every old pair already has such lines even with $x_i$ included, using its facet covector, which vanishes on the other factors. This would give four antipodal points in the plane, necessarily a parallelogram by \S\ref{Cubical_Cycles:ss4}. A side with both endpoints in $T_i$ would have its step normal taking an extremal value also at the third old vertex, since the opposite side has equal projected displacement. This is impossible. The third vertex is strictly intermediate because its two incident steps are different facet labels from that side.

For any nonzero functional on $V$ minimized over the product at $\sum_i v_i$, sum the inequalities over the nonzero restrictions. Its value at $x$ is strictly below its maximum on the product. This contradicts antipodality for $x$ and $\sum_i v_i$, proving there are no further sites.

A step between two sites differing in more than one coordinate cannot be a facet step. It achieves full width on the facet covector of a changed coordinate, so if it were a facet step it would equal that very displacement. Every pair differing in a single coordinate is a facet pair. The defining walls of the tangent cone of each tile therefore separate into the $r$ independent coordinate systems. The three sectors in each two-plane form a complete fan by completeness of the whole fan, with disjoint interiors since the products have disjoint interiors. Thus the dual incidences give the product of triangles. The site sums and independence of their planes hold already for the actual lattice representatives.
\end{proof}

Now suppose there is a $j$ for which no row satisfies $S_i=\{j\}$. For $U\subseteq Z$ put
\[
                     B_U=B+\sum_{i\in U}a_i,\qquad
                     F_U=F_j+\sum_{i\in U}a_i .
\]
All these cubes occur by facet pairing. They are genuine by translation of the original opposite-pair contact, since the translated opposite sites still have tiles containing $J$. The $B_U$ meet $A$ at the corresponding translates of $p$. At each such common site the $a_i$ for $i\in U$ have their signs reversed, which leaves the zero rows and all the $S_i$ unchanged.

Orient all $B_U$ alike and use their induced orientations on the $F_U$. Sum the boundary equations of $z$ over all $F_U$. Lemma~\ref{Six_Cell_Cycles:neighbor} excludes all other contributors except cubes extruding $F_U$ along a step on some axis $i\in Z$. Each such cube contributes with opposite signs at the two facets indexed by $U$ and $U\mathbin{\triangle}\{i\}$. Thus if $c_U$ denotes the coefficient on $B_U$, including zero when absent,
\[
                                    \sum_U c_U=0 .
\]
Consequently $\sum_U c_U B_U$ is a sum of differences of adjacent translates. Each difference can be removed by subtracting a multiple of a formal $(r+1)$-cube boundary. Use the box extending one translate to the other by the changing axis. Its remaining facets all use that axis of $A$.

The translation sets here partition the cubes under consideration. Indeed the zero rows and the directions $b_j$ from the common site persist under these translations, and the same operation recovers the whole set from any member. Thus unless $D$ is the product in Lemma~\ref{Six_Cell_Cycles:product}, subtracting such boundaries leaves a formal $r$-cycle in which every term uses at least one axis of $A$. All tests of Lemma~\ref{Six_Cell_Cycles:neighbor} were on the original genuine cubes.

\subsection{Filling terms using a fixed set of axes}\label{Six_Cell_Cycles:ss5}
We give the final chain argument, retaining the condition that each term uses an axis of $A$. If $z$ was nonzero, the choice of $A$ could be made among its terms.

Choose a linear height in $V$ distinguishing the sites. At the highest remaining site $x$, the incident terms define an $(r-1)$-cycle in the complex of descending steps. This complex has one vertex for each step down from $x$, and a simplex for every mutually annihilating set. Each simplex gives a formal cube with highest site $x$. As in \S\ref{Cubical_Cycles:ss3}, orienting a cube by its ordered steps down from $x$ gives the negative of the simplex boundary on its facets still through $x$.

Color a step marked if its axis is in $A$. All marked vertices form a simplex. Our cycle uses only simplices with a marked vertex. It bounds a chain of simplices each with at least two marked vertices. Indeed take the largest number $h$ of unmarked vertices in any term, and fix a set $I$ of $h$ unmarked vertices occurring. Order these first and look at the coefficients on the remaining marked vertices. They give an augmented cycle on the simplex of all marked vertices compatible with $I$. This is exactly the boundary equation on terms retaining $I$, since no term has more than $h$ unmarked vertices. If the remaining terms are single vertices their coefficients sum to zero. Fill this cycle by coning to one compatible marked vertex. Restoring $I$ in front and adjusting the sign by $(-1)^h$ cancels these terms by a boundary with at least two marked vertices in each filling simplex. Other new terms have fewer unmarked vertices. Continue to $h=0$.

Subtract the corresponding formal cube boundaries, canceling all terms at $x$. Every new term strictly below $x$ still has a marked axis because at most one axis was dropped. Iteration through the finite list of sites proves the filling assertion. In the product exception every cubical face is a product of vertices and sides of the triangle factors, so the cubical complex is the product of their boundaries. This proves Theorem~\ref{Six_Cell_Cycles:main}. \hfill$\square$

\subsection{Consequences in order six}\label{Six_Cell_Cycles:ss6}
\begin{cor}\label{Six_Cell_Cycles:num5}\label{Six_Cell_Cycles:six}
For a dual six-cell, the classification of $H_3$ of its cubical subcomplex in Theorem~\ref{Cubical_Cycles:num1} and the corollary on larger cubes holds with $r=3$, with one additional possibility. In that possibility the cell is a product of three triangles and the generator is the product of the three oriented triangle boundaries.
\end{cor}
\begin{proof}
Outside the additional possibility Theorem~\ref{Six_Cell_Cycles:main} gives the formal filling. \S\S\ref{Cubical_Cycles:ss4}--\ref{Cubical_Cycles:ss6} apply without change. Explicitly, cancellation at a nongenuine three-cube in the filling forces a product with a triangle or square. The bipyramid calculation uses $H_3$ and $H_2$, both unchanged by adjoining the extra edges. Hence the same generators result. If all facets of the filling terms are genuine, discard the boundaries of genuine four-cubes when passing to homology.
\end{proof}

For applying the argument in Section~\ref{sec:Cubical_Periods}, any two formal four-cubes with genuine facets in $D$ share an axis. If their axes were disjoint, apply \eqref{Six_Cell_Cycles:width} to a genuine three-facet of the first and its weak version for the full second box. The weak bound follows directly from the widths of corner differences. As in Lemma~\ref{Six_Cell_Cycles:meet}, the two projected spans would be independent, impossible since $3+4>6$. All other inequalities used in the local extension argument of Section~\ref{sec:Cubical_Periods} remain valid for $r=3$. In particular adjacent facets of a three-cube share an edge.

In the extra product of three triangles each factor can be given any one scaling, repeated throughout the product. For prescribed uniform comparisons on products of two triangles, use fixed references on all three factors as in Section~\ref{sec:Cubical_Periods}. A scaling inducing these ratios exists exactly when the logarithmic ratios taken cyclically sum to zero. Indeed they must be the three differences of the three factor logarithms. Conversely these differences determine logarithms up to a common constant, and the resulting product scaling realizes them. This condition concerns prescribed comparisons only.

\section{Periods of cubical boundaries}\label{sec:Cubical_Periods}
\noindent A cubical cycle can survive in homology without supporting a period of the logarithmic normal scalings. We treat the transition to local scalings in every order at least six. We use the classification of cycles in Section~\ref{sec:Cubical_Cycles}. Outside two product cases we show that all geometric periods vanish. Each exceptional product has its own scaling. Extending \emph{prescribed} ratios on that product is a separate issue, made explicit below.

\subsection{A local extension theorem}\label{Cubical_Periods:ss1}
Work in the canonical tiling by $P+\Lambda$ with $P=-P$. Use dual blocks of the tiling with their actual incidences. A square is a dual parallelogram. In a logarithmic scaling on a cell, exponentiate the edge values and multiply by the outward unit normals oriented along the edges. Require the cyclic sums to vanish on triangles and opposite scales to agree on squares. Initially the values are on unoriented edge occurrences. Agreement means equality up to one additive constant on the specified set of occurrences.

\begin{thm}\label{Cubical_Periods:num1}\label{Cubical_Periods:main}
Let $r\ge3$, $j=r+3$, and $D=\D(J)$ a dual $j$-cell. On every facet of $D$ suppose given a logarithmic scaling, with agreement of all restrictions to each $\T\times\T$ in $D$. If $D$ is centrally symmetric require that the data, up to constants, be equivariant under its central inversion. Then $D$ has a local scaling.

Moreover, except possibly for the product of a triangle with a bipyramid over an $r$-cube or the product of three triangles, a scaling of $D$ exists agreeing on every triangle product with the given prescriptions. For the bipyramid product this last conclusion holds if and only if the two relative scales specified on opposite apex sides coincide, measured with respect to a single fixed scaling of each of the two factors. For three triangles it holds exactly when the three relative scales multiply to one in cyclic order.
\end{thm}

Central inversion in the hypothesis is the actual tiling involution of a contact cell. To infer existence alone, average the logarithmic data with their images if necessary. The comparison in each product exception is described in \S\ref{Cubical_Periods:product}. The theorem uses no assumption on the real dimension of the set of centers of $D$.

\subsection{The transition class}\label{Cubical_Periods:ss2}
A cubical $D$ has a scaling by choosing one value for each direction and the product condition is vacuous. Suppose henceforth that $D$ is noncubical. Let $\C$ be the cubical subcomplex of $\partial D$ including sites and edges. Write $\U$ for the complex of chains of noncubical proper faces of $D$. It is a deformation retract of the complement of $\C$ in the $(j-1)$-sphere, by discarding barycentric weights of cubical faces and renormalizing. We do not need connectedness of this space. Alexander duality \cite[Corollary~3.45]{H} gives
\[
               H^1(\U;\R)\simeq H_r(\C;\R).
\]
If there is no cubical $(r+1)$-cell, the coefficient at a given oriented $r$-cube $C$ is the period on a small oriented meridian of its relative interior. In the order complex this is the circle of proper strict cofaces of $C$, alternating between dimensions $r+1$ and $r+2$. This is the usual linking-number description of Alexander duality. Equivalently extend the cocycle to the dual subdivision of the sphere and evaluate its coboundary on the dual disk of $C$. When larger cubes occur we use homology classes, with the linking computation from the end of Section~\ref{sec:Cubical_Cycles}.

Call a class of edges in a scaled face active if it contains a triangle, using the equivalence generated by triangles and opposite square sides. All remaining classes are interval factors by \cite[Theorem~7.1]{I}. Choose a scaling $s_F$ on each proper noncubical face $F$ by restriction from a facet. For any $F\subset G$ in $\U$, put
\[
                      c(F,G)=s_G(a)-s_F(a)
\]
for any edge in an active class of $F$. This is independent of $a$. A difference of logarithmic scalings is constant on each class. Two active classes are witnessed by a product of two triangles by \cite[Theorem~7.1]{I}, and the two restrictions agree there by hypothesis. There is at least one active class in a noncubical face. Additivity on chains follows by using one edge throughout. We can choose all data invariant under the central symmetry of $D$ when present, by averaging, which preserves the differences on active classes within each scaling.

We will also use two direct consequences of \cite[Section~7]{I}. All occurrences of one unoriented facet step $t$ in a locally scaled face have equal scales. Indeed orient two occurrences with the same displacement. Their normal covectors are positive multiples of one another. The linear map $S$ of \cite[Lemma~7.2]{I} sends both to the same nonzero projected displacement. Hence they coincide. Further they are in the same class, since changing just one class would violate that equality. If a cell with a $t$-edge has a site at a strictly intermediate height for the $t$ normal, the $t$-class is active, since an interval factor pairs every site.

If $c$ is exact, subtract its primitive from the scalings. All their values on active classes then agree under inclusion. The local integration argument of \S\ref{Cubical_Periods:finish} will give the conclusion. First we prove exactness outside the product exceptions.

\subsection{Where the class could be supported}\label{Cubical_Periods:ss3}
Put $n=r+1$. Until \S\ref{Cubical_Periods:product} exclude the product exceptions. By Theorem~\ref{Cubical_Cycles:num1} and the corollary on larger cubes, supplemented for $r=3$ by the corollary in Section~\ref{sec:Six_Cell_Cycles}, the homology class of $c$ under this duality is a linear combination of boundaries of nongenuine formal $n$-cubes $B$ with all facets genuine. Such a box has all its sites in $D$ and its axes are mutually annihilating facet steps. Normalize each facet covector to take value one on its step. The contact dual $H_B$ of any opposite pair in $B$ is either $D$ or a facet of $D$. In the latter case $H_B$ is a bipyramid over $B$, with two apices strictly intermediate on every axis of $B$, by the rank-one analysis in Section~\ref{sec:Cubical_Cycles}. The equator $B$ itself is absent as a cell.

We record two elementary facts.
\begin{enumerate}
\item Any two such boxes have a common axis. Take a genuine $r$-facet of the first and the whole second box. If their axes were disjoint, their projected spans would be independent in the transverse $j$-space. For a step $s$ outside a genuine cube with axes $a_1,\ldots,a_r$ the normalized facet covector satisfies
\[
                  \sum_i|n_s(a_i)|<1,\qquad n_s(s)=1,
\]
by the relative interior of the primal face centered at the diagonal midpoint. Opposite corners in all sign choices give that inequality. For a formal box the weak inequality follows from the width on opposite sites. Applying these inequalities to the largest coefficients of a common vector gives a strict comparison in one direction and a weak one in reverse, proving independence. But $r+n>j$.
\item A box with $H_B=D$ has no sites in $D$ at an extreme level of any of its axes apart from the box vertices. For an axis $t$, the bottom sites are precisely the centers of tiles containing both $J$ and $J-t$, by facet pairing. The box center $z$ lies in $\relint J$. The midpoint $z-t/2$ is the contact center for the actual bottom facet of the box, so precisely its sites are incident to that point. All bottom sites contain this midpoint. This proves the assertion for both levels.
\end{enumerate}

If some $H_B=D$, every other such box, including any genuine $n$-cube, has an axis in common with $B$, hence all its sites lie in $B$. It must be $B$ by cardinality. In particular no genuine $n$-cube occurs and the meridian test applies. Take any $r$-facet $C$ of $B$ and any axis $t$ of $C$. Every proper strict coface of $C$ contains an intermediate site for $t$, since otherwise it would use only box sites and would have to contain a corner off $C$, forcing the full contact $D$. Thus $t$ is active in every scaling on the meridian. Evaluate all transitions at the same $t$-edge of $C$. The sum is zero, proving $[c]=0$ in this case.

For each remaining $Q=H_B$ choose an order $a,b$ of its two apices. Each noncubical proper face of $Q$ contains exactly one of them. Define a cocycle on inclusions in $\U$ by
\[
 u_Q(F,G)=
 \begin{cases}
 1& G=Q\text{ and }a\in F,\\
 0&\text{otherwise}.
 \end{cases}
\]
Extend by antisymmetry. In any chain ending at $Q$ the smaller noncubical faces have the same apex. Its dual homology class is the oriented boundary of $B$ up to sign. Indeed, the union of the pyramids with apex $a$ is a chain with this boundary. Counting signed crossings through that side of $\partial Q$ gives precisely $u_Q$, as in the end of Section~\ref{sec:Cubical_Cycles}. Every $Q$ determines its box uniquely, since a second such box would have a common axis and only the same extreme sites. Consequently
\begin{equation}\label{Cubical_Periods:split}
             c= \sum_Q \lambda_Q u_Q + dp
\end{equation}
for some vertex function $p$ on $\U$. For central $D$ use the average of this equality and its central inverse. In this case the proper contacts are permuted in pairs, as a proper primal coface cannot have the same center as $J$. Choose their apex orders correspondingly. We then have invariant $p$ and coefficients.

Replace $s_F$ by $s_F-p(F)$. The scalings on all triangular faces now agree with a single scaling on each proper face except at $Q$ with $\lambda_Q\ne0$, called a split face. There they agree with one scaling on each side, with log scales on the $a$ side reduced by $\lambda_Q$ relative to that scaling. In particular the restriction to any dual three-cell is still a single local scaling on its triangles.

\subsection{Comparing the intermediate sites}\label{Cubical_Periods:section}\label{Cubical_Periods:ss4}
Fix a facet step $t$ occurring in $D$. Translate a bottom site to zero. Write $\eta=n_t$ for its normalized facet covector and $H=\{\eta=1/2\}$. In $D$ the sites have heights in $[0,1]$. The extreme sites are paired across facets in $H$. Those of height strictly between zero and one are called intermediate. As in \cite[Section~9]{I}, section the tiling by $H$ at a point of $\relint J$, quotient out $\lin(J-J)$ and use the spherical link in this section. It is a sphere of dimension $j-2$, with regions from paired facets and intermediate tiles. All incidences below are local to this sphere. A wall between a paired region and an intermediate region is the trace of a true triangular ridge. Indeed a square with a $t$-edge has all its sites paired.

Give that wall the increment equal to the adjusted logarithmic value of $t$ on its triangle, directed from the intermediate side to the paired side. Give zero increments across all same-type adjacencies. These integrate to a potential $h$ on the regions. In fact at any codimension-two link face with a labeled wall, the corresponding ambient face is of codimension three since it lies in a paired facet. Its scaling has equal scales on repeated $t$-edges, so all incident entries into the paired regions have the same value. Entries and exits cancel. The dual $2$-skeleton of the sphere has vanishing first cohomology. If $D$ is central, central inversion preserves the increments, hence the potential, by applying the involution twice.

At a point of the link meeting no paired region all incident regions have the same value. At a point meeting a paired region the dual $R$ of the corresponding ambient face contains a $t$-edge. If $R$ is not split, all entries into paired regions there have the same value by its local scaling. Thus all incident intermediate regions have equal potential, and so do all incident paired regions. Both assertions follow by paths through the chambers of the local star. One cannot assume this equality merely because two closed regions meet.

\begin{lem}\label{Cubical_Periods:num2}\label{Cubical_Periods:inter}
If two intermediate sites $x,y$ have distinct potential values, their contact has dual a split face with $x,y$ its apices and $t$ one of its box axes.
\end{lem}

\begin{proof}
First rule out different potentials for a pair whose contact $C=(P+x)\cap(P+y)$ has codimension at most $j-2$. Choose such a pair of least codimension. There is no third intermediate site incident to $C$. Indeed its contact with at least one of $x,y$ would give different values and strictly contain $C$, since equal contacts have equal midpoints.

If $C\subset H$, a relative interior point near $\relint J$ gives a link direction at which the two intermediate regions meet. The dual there has dimension at most $j-2$, so is not split. The preceding local star argument gives a contradiction.

Otherwise take a point $z\in\relint C$ close to a fixed point of $\relint J$, outside $H$, and project it to $H$ along $t$. If this projection belongs to a paired facet, one of its two tiles contains $z$ because the two contain the facet plus $[-1,1]t$ in their union. The sign of the displacement specifies which one, by the strip bounds. Thus there is at least one further tile at $C$, and all sites there except $x,y$ are at the same extreme height, since a height-zero and height-one tile cannot meet off $H$. Reflection in the midpoint of $x,y$ preserves $C$ and permutes these remaining sites. This forces the sum of the heights of $x,y$ to be zero or two, impossible.

If the projection meets no paired facet it defines a direction in the complement of the paired regions. Its potential equals that of $x$ and also that of $y$. To justify this assertion, the interiors of the intermediate tiles near the fixed point project away from the closed paired facets by the same segment inclusion and disjointness of tile interiors. Their projected directions form connected sets meeting the corresponding section interiors, since an intermediate tile crosses $H$ in its interior arbitrarily near that point. The potential is locally constant off the closed paired regions. Take limits from each interior to $z$, whose projection is still off the paired regions. This is the projection argument of \cite[Lemma~9.1]{I}. The resulting contradiction settles this first range.

When $C$ has codimension $j-1$, a third intermediate site is again impossible by the result just proved. The argument off $H$ is unchanged. Thus $C\subset H$ and the local star forces a split face. This face contains exactly two intermediate sites. If $t$ is a box axis they are the two apices. Otherwise any $t$-edge must join an apex to a box vertex. Every paired site belongs to such an edge, so there are at most four paired sites, leaving more than two intermediate sites. This rules out the latter case. Finally, if $C=J$, central inversion of $D$ interchanges the two sites and preserves the potential, a contradiction.
\end{proof}

\subsection{Eliminating splits}\label{Cubical_Periods:ss5}
Suppose $Q$ is split, with box $B$ and apices $a,b$. Fix any axis $t$ of $B$. At the link vertex corresponding to $Q$, each of the two intermediate regions borders the same paired region. Indeed an edge of $B$ of direction $t$ together with either apex forms a triangle of $Q$. The two values on that edge in these triangles differ by $\lambda_Q$ up to sign, using equality on repeated occurrences in the original scaling of $Q$. Hence $h(a)\ne h(b)$.

Every intermediate site must therefore be an apex of some split face having $t$ as an axis, by comparison with $a$ or $b$ using Lemma~\ref{Cubical_Periods:inter}. But no vertex of any split box can be an apex of any split face. The two boxes have a common axis, along which this vertex is extreme and that apex is intermediate. We conclude that all vertices of every split box lie at extreme $t$ levels. This holds for every axis $t$ of $B$.

If a second split face $Q'$ shares an apex with $Q$, its box must have every axis $t$ of $B$. Indeed on a different step $v$ of that box the $t$ height changes by less than one, hence by zero since all its vertices are extreme. If $t$ is absent, the entire box is at one extreme, hence so are its center and both opposite apices. The shared apex forbids this. Thus the boxes are translates by a lattice vector $u$. Their centers differ by $u$, so the two sites opposite the shared apex differ by $2u$. Sites of $D$ have different lattice parities, as the midpoint of two distinct sites cannot be a lattice center. Therefore $u=0$ and $Q'=Q$.

It follows that on every axis of $B$ the only intermediate sites are $a,b$. For if there were any other, Lemma~\ref{Cubical_Periods:inter} would give another split sharing $a$ or $b$. Because $Q$ is proper, some further site exists. Being extreme on all axes, it lies in a translate $B+u$ of the full box by repeated pairing, with $u\ne0$. The two boxes are disjoint since their corresponding corners have the same strip coordinates and these distinguish the corners in each box. Pair every vertex in $B$ with the opposite corner in $B+u$. Their common midpoint gives a centrally symmetric contact dual containing both boxes. It must contain $Q$, the least genuine cell containing $B$, and strictly contains $Q$. Hence it is $D$. This inversion preserves the two intermediate sites on any box axis as a set. It therefore has the same center as $Q$, impossible since $u\ne0$. This contradiction rules out every split.

\subsection{From the potential to a scaling}\label{Cubical_Periods:finish}\label{Cubical_Periods:ss6}
With no splits left, run \S\ref{Cubical_Periods:section} for each facet step $t$ in $D$. All intermediate values of $h$ coincide by Lemma~\ref{Cubical_Periods:inter}. So do all paired values. In fact if two pairs have bottom sites $x,y$, the contact of $x$ and $y+t$ is in $H$ by the strip bounds. It lies in both paired facets. If larger than $J$ it gives a point of the link where both paired values agree by the local star argument. If it is $J$ the two pairs are interchanged by central inversion of $D$, with invariant potential. Thus every triangular occurrence of $t$ has one and the same adjusted value. Assign it to all edges with that label. A label absent from triangles gets any logarithmic value. All triangle equations hold, and opposite square edges agree. This gives a scaling on $D$ extending the given comparisons on triangle products. Indeed all edges of such a product lie in triangles and its internal differences have been preserved. This completes the nonproduct case.

\subsection{The product exceptions}\label{Cubical_Periods:product}\label{Cubical_Periods:ss7}
Let $D=H_0\times\T$, where $H_0$ is the bipyramid over an $r$-cube $K$ with all its boundary facets genuine. A copy of $H_0$ is a proper face, hence has a scaling, as does the triangle. Give the parallel copies of each edge in the product its factor scale. The displacement is unchanged up to sign by the intervening squares. All two-faces are factor faces or squares, so this gives a scaling of $D$.

In $H_0$, each apex and each box edge form a triangle. On one side all these triangles are connected by shared edges via the graph of $K$. The two sides meet along all box edges. Thus the whole factor has just one scale class. Each product of two triangles in $D$ consists of the full triangle factor times a triangle of $H_0$, since a proper face of $H_0$ is a cube or a pyramid over one. A pyramid over a cube cannot contain a product of triangles as a face, by its list of faces.

The triangle products on one apex side have one common relative scale. Indeed all products whose box edges lie in a fixed facet of $K$ belong to the pyramid on that facet times $\T$, a proper face with a scaling. All the edges of the pyramid are in a single triangular class. The facets of $K$ are connected by adjacency, and two adjacent ones share a box edge since $r\ge3$. Thus the ratio propagates across that side. A full scaling must give the same relative scale on both sides by connectivity of the triangles in $H_0$. Conversely equality allows rescaling the factors to realize it. 
In $\T\times\T\times\T$ the full scaling is just a choice of one scale per factor, propagated by squares. Parallel products for each pair of factors have identical given ratios since they are contained in products of two triangles with an edge and the three copies are connected by such faces. Thus three numbers are prescribed, each the ratio of the multipliers on a pair of factors relative to fixed triangle scalings. They can be realized if and only if their cyclic product is one. Without prescriptions, any choice of scales works. This proves Theorem~\ref{Cubical_Periods:main}. \hfill$\square$

\subsection{A reduction in arbitrary ambient dimension}\label{Cubical_Periods:ss8}
Fix a reference normal scaling for each unordered triple of facet labels occurring on a triangle. Take positive coefficients of cyclic outward unit normals as in \S\ref{Cubical_Periods:ss1} and normalize their sum to one. This depends only on the triple, since the absolute coefficients of its unique dependence are independent of representatives. For an actual product of two triangles in the tiling, a scaling prescribes two factor multipliers relative to those references. The ratio of the second to the first changes to its reciprocal on exchanging the factors. Call a prescription uniform if it uses just the two ordered triples of unsigned labels, ignoring which translates or inversions of either triangle occur.

\begin{cor}\label{Cubical_Periods:num3}\label{Cubical_Periods:finite}
In every dimension $d\ge6$, affine Voronoi realization is equivalent to the existence of a logarithmic scaling on every actual dual five-cell with uniform ratios on all actual products of two triangles in these cells, subject to one additional condition. For each actual product of three triangles the three prescribed ratios must multiply to one in cyclic order.
\end{cor}

\begin{proof}
Necessity follows from a single global metric, since its scales are attached to unsigned facet labels. For sufficiency, keep the prescribed ratios fixed. Choose the scalings periodically and average their logarithms with central inverses. This preserves the prescriptions since they are uniform. At any order $j\ge6$, Theorem~\ref{Cubical_Periods:main} now applies to a $j$-cell with these data on its facets. For a product of three triangles the cyclic equality is a hypothesis. The equality needed for the bipyramid product is automatic. Reflect the triangle in the bipyramid factor to the opposite side while keeping the other factor unchanged. Both products have the same ordered triples of unsigned labels. A fixed scaling on the bipyramid gives equal reference multipliers on these opposite triangles, since the opposite steps have equal lengths and the same scale by \S\ref{Cubical_Periods:ss2}. Thus the ratio in the product comparison is the same. We can therefore extend with all the prescriptions, then choose periodically and average as before. Iteration supplies such scalings in every order through $d$.

Let $m$ be the maximum dimension of a genuine cubical dual cell. If $m\le d-3$, apply \cite[Theorem~13.1]{I} with $k=d$. Otherwise a cubical subface of dimension $d-3$ is dual to an actual three-face in the tiling, and \cite[Theorem~5.1]{I} applies directly.
\end{proof}

This reduces the order of the individual local systems without bounding the number of global variables. More explicitly, attach one real logarithmic ratio to each ordered pair of triangular triples that occurs, antisymmetrically. For each translation orbit of dual five-cells use separate variables on its edge occurrences. Impose the triangle equations, opposite square equalities and the prescribed differences on each actual triangle product, with the extra cyclic log sums at triple products. These are affine linear equations. The corollary gives a sufficient system in these variables regardless of $d$. It does not assert that the system is always consistent. The fact that a dual five-cell is cut out by local incidence in arbitrary dimension does not make it a five-dimensional translative tile.

\section{Torus relations and global agreement}\label{sec:Torus_Relations}
\noindent We give a second incidence test for translative tiles. Its columns are two-dimensional cycles built from actual products of triangles inside a dual six-cell. We allow arbitrary cubical subcells. We also describe successive linear obstruction spaces in which the actual discrepancies can be tested.

\subsection{A local sufficient test}\label{Torus_Relations:ss1}
Use the canonical lattice tiling by $P=-P$ with all the dual incidences from that tiling. Fix a dual six-cell $D$. Let $\C(D)$ consist of all its cubical faces, including the whole cell if cubical. For each four-face $G=A\times B$ that is a product of two triangles form
\[
                      \tau_G=\partial A\times\partial B .
\]
It is the oriented fundamental cycle of a torus made of nine squares. Choose the orientation of $G$ to be the product of those of its factors. Only the signs of the columns depend on these choices. Let $B_D$ have columns the oriented boundaries of the actual cubical three-faces of $D$, and $T_D$ the columns $\tau_G$, both with rows indexed by its actual oriented squares. The test is
\begin{equation}\label{Torus_Relations:test}
            \operatorname{rank}_{\mathbb Q}[B_D\ \ T_D]
             =\operatorname{rank}_{\mathbb Q}B_D+\#\{G\}.
\end{equation}
Equivalently the indicated torus classes are independent in $H_2(\C(D);\R)$. Indeed the columns of $T_D$ are cycles and the first matrix alone spans the two-boundaries. Passing between the fields does not change the ranks by the minor criterion. Condition \eqref{Torus_Relations:test} is automatic when $D$ has no such four-face.

\begin{thm}\label{Torus_Relations:num1}\label{Torus_Relations:global}
Let $d\ge6$. Suppose every dual five-cell admits a scaling, and every dual six-cell satisfies \eqref{Torus_Relations:test}. Then $P$ is affinely Voronoi.
\end{thm}
\begin{cor}\label{Torus_Relations:num2}
For $d\ge6$, if every dual six-cell satisfies \eqref{Torus_Relations:test}, then $P$ is affinely Voronoi.
\end{cor}
\begin{proof}
Apply Theorem~\ref{Torus_Relations:global} and the five-cell theorem proved below
(Theorem~\ref{OrderFiveMain}).
\end{proof}

\subsection{A boundary identity}\label{Torus_Relations:ss2}
Orient $\partial D$. Give each facet $F$ the induced orientation and use arbitrary orientations of smaller faces, with the product choice for $G$ above. Denote the incidence numbers by $[F:G]$. Choose a scaling $s_F$ independently on every facet. Call the equivalence classes of edges generated by triangles and opposite sides of squares \emph{active} when they contain triangles. A difference of scalings is constant on each class. The number of active classes on a four-cell is zero or one except on a product $G=A\times B$, where there are two. This follows from \cite[Theorem~7.1]{I}, since the product witnessing two active classes has dimension four.

For each noncubical four-face $G$ form the signed difference
\[
                        s(G)=\sum_{F\supset G}[F:G]\,s_F|_G .
\]
When there are two active classes write $\delta_G=s(G)_B-s(G)_A$. This is the signed difference of the two log ratios prescribed on the triangle product.

\begin{lem}\label{Torus_Relations:num3}\label{Torus_Relations:rel}
For arbitrary choices of the scalings on the facets,
\[
               \sum_{G=A\times B}\delta_G\tau_G
                      \ \in\ \operatorname{im}_{\R}B_D .
\]
\end{lem}
\begin{proof}
Take the real four-chain $b$ that assigns to $G$ the value of $s(G)$ on its unique active class, choosing the $A$ class when there are two. Put zero on cubical four-faces. For a noncubical three-face $R$, choose a triangular edge $t$ in it. Then
\[
                 \sum_{G\supset R}[G:R]\,s(G)(t)=0
\]
by $\partial^2=0$ on each facet, since every intervening face is noncubical. The discrepancy of this sum from the coefficient of $R$ in $\partial b$ comes only from products $G$ in which $R$ has the form $\text{edge}\times B$. Thus
\[
                \partial b= -\sum_{G=A\times B}\delta_G
                                        (\partial A\times B)+C
\]
for some three-chain $C$ of genuine cubes. Taking the boundary again and using $\partial(\partial A\times B)=-\partial A\times\partial B$ proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{Torus_Relations:global}]
By \eqref{Torus_Relations:test} and Lemma~\ref{Torus_Relations:rel}, each $\delta_G$ vanishes. For an actual triangle product $G$, the incident five-cells correspond to the facets of the primal face of $G$, of dimension $d-4\ge2$. Consecutive facets adjacent along a ridge have a common dual six-cell. Facet adjacency is connected, so all incident scalings give the same ratio. This holds for periodic choices as well. Importantly this is agreement at one actual occurrence, without identifying products by their two lists of directions.

No dual five-cell can have two active classes. Otherwise some triangle product in it witnesses them by \cite[Section~7]{I}. In a single incident six-cell change the scale of one class on just this one facet. It changes at least one $\delta_G$, contradicting the identity for arbitrary choices. Consequently neither exceptional product of Theorem~\ref{Cubical_Periods:num1} can occur in any higher dimension. In a triple product of triangles one may take two factors and an edge. In the product of a triangle with a bipyramid over an $r$-cube, take the triangle times the pyramid over a square on one apex side. Both five-cells have two active classes.

It follows that we can extend these agreed comparisons successively through order $d$ by Theorem~\ref{Cubical_Periods:num1}. Indeed at each stage choose the scalings periodically, invariant under the overall inversion of the tiling by averaging their logarithms. Begin this averaging at order five. It preserves agreement and at subsequent stages preserves the prescribed comparisons as well. If the maximum cubical dimension $m$ is at most $d-3$, use \cite[Theorem~13.1]{I} with $k=d$. Otherwise take a genuine $(d-3)$-cube face and use \cite[Theorem~5.1]{I}. This proves the affine conclusion.
\end{proof}

\subsection{When there are relations}\label{Torus_Relations:coeff}\label{Torus_Relations:ss3}
We give a more flexible test. It does not posit agreement on any individual triangle product. For a dual face $E$ define the real vector space
\[
 L(E)=\R^{\{\text{active classes of }E\}}/\{\text{constant vectors}\}.
\]
Take $L(E)=0$ if there is no active class. For an inclusion $R\subset E$ the restriction map $\rho^E_R$ copies the value of each active class of $E$ to the active classes in $R$ contained in it. This is well defined modulo constants and these maps compose. A difference of scalings is naturally an element of $L(E)$ if we forget interval factors and an overall constant. Every element of $L(E)$ is realizable as a change of scaling whenever one scaling exists.

For any dual $j$-cell $D$, $j\ge6$, make a complex on $\partial D$ with
\[
 C_i(\partial D;L)=\bigoplus_{\dim E=i,\ E\subsetneq D} L(E),\qquad
 (\partial_L v)_R=\sum_{E\supset R}[E:R]\,\rho^E_R(v_E) .
\]
Composition of the restrictions gives $\partial_L^2=0$. If every facet has a scaling, introduce an element $\omega$ in degree $j-2$ by taking the difference of the scalings on each ridge $G$, with incidence signs as for $s(G)$, and retaining the value in $L(G)$. This is a cycle. In fact on each active edge of each codimension-three face the calculation of Lemma~\ref{Torus_Relations:rel} gives zero before quotient by constants. Changing the scalings on the facets changes this cycle by any chosen boundary in that degree, and only by a boundary. Thus
\[
                 [\omega]\in H_{j-2}(\partial D;L)
\]
is intrinsically defined by the geometric scaling equations.

\begin{thm}\label{Torus_Relations:num4}\label{Torus_Relations:step}
If all facets admit scalings, $D$ has a scaling if and only if $[\omega]=0$.
\end{thm}
\begin{proof}
A scaling on $D$ gives zero by restriction. Conversely change the scalings on the facets to make $\omega=0$. At each ridge the changes between adjacent scalings are now constant across all active classes. For any $\TT$ contained in that ridge this gives agreement on both factors together. For any fixed $\TT$ inside $D$, the facets containing it are connected through the ridges containing it, by the link of the face. Thus all incident facets give the same ratio on it. If necessary average the choices with the central symmetry of $D$ to retain agreement. By Theorem~\ref{Cubical_Periods:num1} we get a scaling on $D$. The exceptional cases in that theorem concern extending particular prescriptions. Only existence on $D$ is needed here.
\end{proof}

A torus version finishes the test without assigning uniform ratios by label. Use the same restriction complex on the dual cellulation of $\R^d/\Lambda$, with incidence sums over occurrences, translating the restrictions to the chosen representatives of each orbit. Orient all top cells consistently. When every top cell has a scaling, take periodic choices. Their signed differences on the $(d-1)$-cells give an intrinsic class
\[
                  [\omega_{\rm per}]\in H_{d-1}(\R^d/\Lambda;L).
\]
The verification of independence of choices is unchanged. Its vanishing is equivalent to the existence of a global canonical scaling. Indeed if it vanishes one may adjust the top choices periodically so that the restrictions agree on the active classes at every common facet. By connectedness around any subface they agree up to one constant on every triangle product. Apply \cite[Section~13]{I} or the high-cube argument as at the end of Theorem~\ref{Torus_Relations:global}. The converse is immediate by restriction. This proves a successive obstruction test starting with arbitrary scalings of order five.

\division{II. The boundary of a five-cell}
\noindent
Fix a dual five-cell $D=\D(J)$ as in Section~\ref{setup}, with $d\ge5$.
A square is a genuine parallelogram two-face, and a prism is a triangular
prism. Lemma~\ref{Five_Cell_Charts:cube4} completes the list of cases
needed to scale the facets of $D$. We use supporting hyperplanes to
control the square links and obtain the graph products of
Theorem~\ref{Mixed_Products:prod}. When $D$ contains a cube,
Theorem~\ref{Five_Cube_Cycles:main} gives the required decomposition
into box boundaries and cycles on products of triangles.

\section{Four-cell scalings and square links}\label{sec:Square_Links}
\subsection{A four-cell with a cubical facet}\label{sec:Five_Cell_Charts}
To pass from order three to order four, as suggested after
\cite[Proposition~3.7]{Fans}, distinguish three cases. If the
cell contains a triangular prism, use \cite[Theorem~5.2]{I}.
If it contains neither a prism nor a cube, use \cite[Theorem~6.1]{I}.
The following lemma handles the remaining case.

\begin{lem}\label{Five_Cell_Charts:num1}\label{Five_Cell_Charts:cube4}
Every dual four-cell with a cubical three-face in a canonical face-to-face parallelohedral tiling has a positive local scaling.
\end{lem}
\begin{proof}
Let $R$ be such a cell. Use the transverse four-space of $R$, with normalized strip coordinates $0\le x_i\le1$ for the three box directions and one coordinate $h$ vanishing on the cube. Put a box corner at zero. The direction in the common kernel of these strip covectors toward the primal coface dual to the cube has negative $h$, by choice of sign. Every other site has strictly positive $h$. To check this, choose for its strip tuple a box corner matching it on every endpoint coordinate. Take a separating functional $\ell(x)+b h$, maximized on this extra site and minimized on the chosen corner. It has $b\ge0$ since the corner tile contains the indicated displacement toward the coface. If $h\le0$, the extra tuple must maximize $\ell$ on the box while the chosen corner minimizes it. The matched coordinates force $\ell=0$, now contradicting strict separation.

Pairing gives both choices on every endpoint coordinate. Set these all to zero. There is just one reduced extra site, by the argument on reduced sites in Section~\ref{sec:Cubical_Cycles}. Indeed a functional separating two reduced extras has height coefficient both nonnegative and nonpositive by comparison with the box. The two reduced tuples in $[0,1)^3$ cannot be opposite extrema of a nonzero strip functional. This uses the antipodality and distinctness of the projected sites.

Each coordinate with both choices throughout splits off as an interval. An edge changing its level must be the corresponding facet step by strict width. All other edges occur on both levels, so their covectors annihilate that step by translation. The local cones split, as do the incidences. If no box coordinates remain, the complementary cell is an interval. Otherwise the remaining factor is a pyramid over a box, with one extra site as apex, by the elementary incidence argument in \S\ref{Cubical_Cycles:ss2}. On the edges directed from box vertices $v$ to the apex normalize the oriented normals $q_v$ to have height coefficient one. The coefficient is positive before normalization since the supporting face of the pyramid base has direction toward negative height in the primal fan. More explicitly the common negative height ray of the base chambers is outside the apex chamber, and each base-to-apex wall excludes it strictly since its relative primal coface is not in the apex tile. On a triangular side over the edge $v$ to $v+e_i$ the cyclic dependence gives
\[
                       q_v-q_{v+e_i}=\alpha_{i,v}\,dx_i,
                         \qquad \alpha_{i,v}>0.
\]
The $i$-component of $q_v$ is unchanged on each move in any other coordinate. Thus $\alpha_{i,v}$ depends only on $i$. This assigns all base scales and verifies every triangle and square. Extend to the interval factors by any positive constant scales. 
\end{proof}

\subsection{Paths in the square link}\label{Square_Links:ss1}
\noindent The projection at a face of codimension five takes values in a five-space even when the sites span a larger affine space. We first bound the lengths of paths in the graph of squares at a site.

At a site $x$ in $D$, let $\mathcal G_x$ be the graph with vertices the dual edges leaving $x$, represented by their oriented displacements $t$. Join two vertices if they lie on a square at $x$. The graph includes all square incidences, even if one later studies just a subcomplex.
\begin{thm}\label{Square_Links:num1}\label{Square_Links:paths}
At any site of a dual five-cell, $\mathcal G_x$ has no simple path on seven vertices. A simple path on six vertices is the unique Hamilton path on its six vertices, up to reversal. In particular there is no simple six-cycle, and any simple five-cycle is a connected component, possibly with chords.
\end{thm}

\noindent In the five-cycle assertion, a further vertex joined to the cycle would give two different Hamilton paths by going around it in the two directions. The theorem restricts the links of square two-cycles in the boundary of $D$.

\subsection{Geometry of a path}\label{Square_Links:ss2}
Translate $x$ to zero and write $t_1,\ldots,t_n$ for consecutive distinct directions on a simple path. Use $n=6$ or $7$. The sites
\begin{equation}\label{Square_Links:sites}
             0,\quad t_i\ (1\le i\le n),\quad
             t_i+t_{i+1}\ (1\le i<n)
\end{equation}
are present and distinct. Indeed the last sites are opposite zero in true square contacts. The midpoint of a contact is in its relative interior by symmetry, so it determines the full contact and all incident tiles. Each adjacent sum therefore determines exactly its two summands.

Use the transverse space $V=\R^d/\Span(J-J)$ and write bars for projections. A supporting functional separating the two tiles of an incident pair annihilates $\Span(J-J)$. Their difference realizes the full width, so other sites project between their levels. This also proves distinctness of all projected sites. More precisely, for any ordered pair of sites $p,q$ choose a functional attaining its maximum at $p$ and minimum at $q$ among the sites, with distinct values, so that
\begin{equation}\label{Square_Links:transfer}
           r\text{ also maximizing}\ \Longrightarrow\
                        q+r-p\text{ is a site in }D,
\end{equation}
and likewise for minima with the roles exchanged. To see this use a positive sum of all facet normals cutting out the contact in $P+q$. If $z\in J$, the functional on $z-P$ is minimized at $q$ and maximized at $p$. By central symmetry the opposite supporting face of $P$ is exactly the contact translated by $-p$. Equality at $r$ therefore gives $z-r$ in that translated contact, which proves \eqref{Square_Links:transfer}. This is the elementary contact property used in \cite[Lemma~4]{O}.

Normalize the facet normal $n_i$ of the step $t_i$ by $n_i(t_i)=1$. For $j\ne i$ we have
\begin{equation}\label{Square_Links:strict}
 0\le n_i(t_j)<1,\quad
 n_i(t_{i\pm1})=0,\qquad
 n_i(t_j)+n_i(t_{j+1})<1\quad(i\notin\{j,j+1\}).
\end{equation}
The lower bound uses the tile at $0$ and the tile at $t_i$. The upper bound uses the relative interior of the facet at $t_j/2$. The zeros follow by translation across the squares. The last strict bound holds since $(t_j+t_{j+1})/2$ is in the relative interior of the actual ridge of $P$ in that square.

\begin{proof}[Proof of Theorem~\ref{Square_Links:paths}]
The list \eqref{Square_Links:sites} consists of distinct sites with all the indicated square contacts. It therefore satisfies the hypotheses of the path comparisons in Section~\ref{sec:A7_Hand}. For six positions, any nonzero dependence on the projected steps, after a possible reversal and sign change, has coefficients
\[
             (a,b,c,-d,-e,-f),\qquad a>e>c>f>b>d>0 .
\]
A dependence exists by dimension and is unique up to scale, since otherwise a linear combination could eliminate a position. The order of the absolute coefficients recovers the path up to reversal. For seven positions, the two dependences on overlapping subpaths of six positions contradict the supporting inequalities, as proved in \S\ref{A7_Hand:ss6}. A six-cycle or a five-cycle with an additional neighbor would give distinct Hamilton paths on the same six vertices.
\end{proof}

\subsection{Opposite pairs in four-cycles}\label{Square_Links:ss3}
We give a second, geometric restriction. Use the classification of actual dual three-cells \cite[\S2]{G}. These are tetrahedra, octahedra, square pyramids, triangular prisms and cubes. A genuine cube is an actual dual three-face of this last type. A formal cube is a set of eight sites consisting of a translate of the subset sums of three independent mutually annihilating facet steps $a,b,c$, that is, $n_i(j)=0$ for distinct steps among them.
Call a pair of outgoing steps $u,v$ at zero triangular if $0,u,v$ are the sites of an actual dual triangle. In particular the three differences are facet steps and
\[
             0<n_u(v)<1,\qquad 0<n_v(u)<1,
\]
by the strict facet inequalities on $v-u$, $u$ and $v$.

\begin{thm}\label{Square_Links:num2}\label{Square_Links:four}
Assume $D$ contains no genuine cube. Consider a four-cycle in $\mathcal G_0$ with opposite pairs $u,v$ and $t,s$. If neither pair gives a chord in the full graph, then either both pairs are triangular or $D$ is a product of a triangle and an octahedron.
\end{thm}

\paragraph{Joint lower layers.}
For any two different outgoing steps $u,v$, the joint lower layer
\[
                    L_{uv}=\{p\in D:n_u(p)=n_v(p)=0\}
\]
is an actual dual face, of dimension at most three. Indeed the sites at the lower extreme of the strip of $n_u$ are precisely the sites whose tiles contain both $J$ and $J-u$. They have partners at displacement $u$ across the $u$-facet, by equality in its supporting inequality. Hence $L_{uv}$ is the set of sites containing $J,J-u,J-v$ in their tiles. Inside the tile at zero, take the least face containing their union. A relative interior point of the convex hull of the union belongs to the relative interior of that face. This gives the same carrier in the entire face-to-face tiling, proving the assertion about a dual face.

All sites of $L_{uv}$ have copies translated by $u$ and by $v$ in $D$. Each edge therefore has these translated copies too, since its displacement is a facet step. Comparing the two supporting equalities through $J$ shows that every edge normal of $L_{uv}$ annihilates both steps. The normals span a space of dimension $\dim L_{uv}$ by pointedness of the local transverse fan. The projections $\bar u,\bar v$ are independent by the two-by-two matrix of evaluations, whose diagonal entries are one and whose off-diagonal entries are in $[0,1)$. This proves the dimension bound.

Suppose $L_{uv}$ contains $0,t,s$ with $t,s$ opposite in the specified four-cycle, neither triangular nor adjacent in $\mathcal G_0$. Then $L_{uv}$ has dimension three. The two edges at zero are in no common two-face. By the classification, $L_{uv}$ is an octahedron or a square pyramid with apex zero. There are two further outgoing steps $a,b$ there, with
\[
                              t+s=a+b.
\]
For a pyramid this is the parallelogram base. In an octahedron this is its central equator. To see the central symmetry directly, any pair of opposite octahedron vertices must have the whole octahedron as contact dual since no proper face contains both.

The four steps project to a space of dimension three even on passing to the transverse quotient of $L_{uv}$ itself. Indeed that quotient contains at least five antipodal sites, which cannot be planar. In dimension $k$ an antipodal set has size at most $2^k$, by halving the convex hull toward each site and comparing the disjoint interior volumes in the affine span. The four steps span all sites, since the remaining vertex of the octahedron is $t+s$. The edge normals at zero span the dual of the transverse three-space, by pointedness.

Thus the same failure for the pair $u,v$ is impossible. Otherwise use the two further steps $c,d$ in $L_{ts}$. For each of $i=u,v,c,d$, the covector $n_i$ annihilates $t,s$, so
\[
                         n_i(a)+n_i(b)=0.
\]
Both terms are nonnegative. The three-dimensional span of $\bar t,\bar s,\bar a,\bar b$ would then be annihilated by three independent covectors on $V$, impossible. This part needs no exclusion of cubes.

\paragraph{A triangle of copies.}
We record a fact also useful when there is a chord. Suppose $A=\{0,u,v\}$ is a dual triangle, $H=L_{uv}$ has dimension three and $D$ has no genuine cube. Then $H$ cannot have a genuine square face. If $H$ is an octahedron, $D$ is exactly $A\times H$.

To prove this, consider the alternatives with a square face $Q$ of $H$ or an octahedral square equator $Q$. In the latter case the edges of the equator are genuine, but the equator itself is not a face. We have all copies $H+A$. The projected steps of $A$ span a plane $W$ and the projected differences of $H$ span a three-space $E$. Indeed in the pyramid, prism and octahedron the square and one further site span all sites by their parallelogram or central symmetries. The antipodal bound gives rank three even in the transverse quotient of $H$. Its edge normals annihilate $W$ and span the full dual in this quotient. Thus $V=E\oplus W$. The normals for the sides of $A$ annihilate $E$ by the translated facets.

Measure the coordinates on $E$ from a corner of $Q$, using two strip coordinates $\delta_1,\delta_2$ of its sides and one further affine coordinate $h$ with $Q$ at zero. The strip bounds on all sites are $0\le\delta_i\le1$. The known sites of $H$ consist of the four unit box vertices at $h=0$ and
\begin{itemize}
\item for a pyramid, one point at $h=1$ with both strip coordinates interior,
\item for a prism, two points at $h=1$, with one strip coordinate interior and the other taking both endpoint values,
\item for an octahedron, one point each at $h=1,-1$ with both strip coordinates interior.
\end{itemize}
In a prism choose the coordinate $h$ zero on the side plane and one on its parallel remaining edge. The assertions on strip interiors follow from the triangular faces on the square edges. In particular, steps towards a further point from the two ends of such an edge are facet steps and have strict inequalities on its normal. The octahedral case uses the symmetry at the center of $Q$.

We claim that every site $g=(\delta,h,w)$ with $h\ge0$ has $w\in A$, identifying $A$ with its projection to $W$. For any $a\in A$ take an old site $p=(\alpha,h_0,a)$, using the group at $h_0=1$ for $h>0$ and using $Q$ at $h_0=0$ for $h=0$. For every available binary choice of a coordinate of $\alpha$ match the endpoint of $\delta$ if it is an endpoint. If $w\notin A$, separate $g,p$ by a functional
\[
                            B(\delta)+ch+N(w)
\]
maximized at $g$ and minimized at $p$ with strictly distinct extrema. We have $N(a)=\min_A N$ and $B(\alpha)+ch_0\le\min_{[0,1]^2} B$. Thus $ch\le0$, and
\[
             N(w)-\max_A N\ \ge\
                   \max_{[0,1]^2}B-B(\delta)-ch\ \ge0 .
\]
Here $N\ne0$. Otherwise equality would force $B(\delta)=\max B$ and $B(\alpha)=\min B$, impossible for nonzero $B$ since no two corresponding coordinates are opposite endpoints. The two extrema of the whole functional would then coincide.

It follows that $A\cup\{w\}$ is antipodal, using the facet normals of $A$ for its old pairs. Four planar antipodal points form a parallelogram. For example write the cyclic vertices as $0,a,xa+yb,b$, where $x,y>0$ and $x+y>1$. Supporting functionals minimizing at zero and maximizing at $a$ or $b$ give $x,y\le1$. An affine functional minimized at $a$ with value zero and maximized at $xa+yb$ with value one gives $1\le y$, and likewise $1\le x$. But an old side of this parallelogram has a facet covector attaining the full width, so the remaining old vertex would also be at an extreme. This contradicts strict intermediacy for the triangle. This proves the claim.

Every site with position in $A$ has copies over all of $A$ by facet pairing, so the copy over zero belongs to $H=L_{uv}$. In the octahedral case reverse $h$ to cover both signs. Thus the entire site set is $H+A$. Every edge either has constant $A$ position or is a copy of an edge of $A$. Indeed a change of position attains the full width of the corresponding side covector, impossible on a different facet step. The horizontal edges at fixed position are the edges of the corresponding translate of $H$. Their normals annihilate $W$, and the side covectors of $A$ annihilate $E$. Hence the defining inequalities of every tile cone separate as a product. This proves the asserted product also in incidences.

For a genuine square $Q$ take the formal cube comprising its copies at $0,u$. Its opposite-pair contact is centrally symmetric and contains all eight sites in its dual. Any extra site of this contact dual with $n_u$ at an extreme is impossible. Indeed, for a lower site, the reflected upper site translated by $-u$ would give it an opposite partner at the midpoint of $Q$, and a genuine square contact has only its four sites. Apply inversion for the upper level. The assertion about translating the reflected site uses facet pairing in $D$ and does not require it to be a vertex of the same contact after translation.

Any extra opposite pair has one site with $h\ge0$ and hence $A$ position $0,u$ or $v$. Its strict $n_u$ level forces position $v$. The other site would have $n_v$ value $n_v(u)-1<0$, a contradiction. Thus the contact has precisely the eight sites. No diagonal can be an edge, by its other pair with the same midpoint. The three coordinate walls are therefore the only walls of each transverse cone there, and are independent. Pointedness gives a three-dimensional orthant fan, so this is a genuine cube, excluded by hypothesis. This proves the claim about $H$.

\begin{proof}[Conclusion of Theorem~\ref{Square_Links:four}]
If one opposite pair is not triangular, the first argument gives a triangle for the other pair. Its joint lower layer is a pyramid or octahedron. The second argument excludes the pyramid and gives the stated product in the octahedral case.
\end{proof}

\subsection{Excluding a five-cycle in a mixed link}\label{sec:Pentagonal_Patch}\label{Pentagonal_Patch:ss1}
\noindent We use five independent displacements at a site and a sixth site forced by the neighboring squares. The two hypotheses below hold for the mixed part of a binary even family of prisms.

The axis of a triangular prism is the direction of its three edges joining the bases.

Select some squares of $D$, under the two hypotheses below.
\begin{enumerate}
\item At every site, every edge of the subgraph of $\mathcal G_x$ corresponding to selected squares lies on a simple cycle of that subgraph.
\item At each selected square, for each of its two directions there is an incident prism in $D$ with that axis.
\end{enumerate}
\begin{thm}\label{Pentagonal_Patch:num1}\label{Pentagonal_Patch:main}
No selected subgraph at a site contains a simple cycle of length five. All its edges therefore lie on cycles of length three or four.
\end{thm}

For example let $\mathcal P$ be a family of prisms in $D$ meeting each square an even number of times. Select a square if the number for each separate axis is odd. At any dual edge the number of selected squares through it is even. Indeed each prism of that edge's axis through that edge contributes two squares there. The resulting even degrees in every selected subgraph give hypothesis 1, while hypothesis 2 is immediate. Likewise hypothesis 1 holds for the support of a real square two-cycle, by the circulation at each site. In that case the second hypothesis is a separate requirement.

Our graph input is the result of Theorem~\ref{Square_Links:num1}. Every simple cycle of $\mathcal G_x$ has length at most five, and one of length five is a connected component, possibly with chords. We also use its contact and width arguments. Write $V=\R^d/\lin(J-J)$ and denote projection to $V$ by a bar. We can translate any site to zero. For a facet step $u$ from zero, its outward covector $n_u$, normalized by $n_u(u)=1$, factors through $V$ and takes values in $[0,1]$ on all sites. For distinct steps $u,v$ from zero, $n_u(v)<1$ by the relative interior of the facet midpoint $v/2$. A square on $u,v$ gives $n_u(v)=n_v(u)=0$ by the translated opposite edges. A triangle on $u,v$ gives $n_u(v),n_v(u)>0$ by the strict facet inequalities at $(u-v)/2$. Two sites at displacement $u$ in $D$ are actual facet neighbors, since the contact is a translate of the given facet.

\subsection{A forced configuration}\label{Pentagonal_Patch:ss2}
Suppose there is a five-cycle at zero with successive displacements $t_i$ indexed modulo five. No other vertex attaches to the five-cycle in the full graph $\mathcal G_0$. In fact there is no chord. Suppose $t_{i-1}$ and $t_{i+1}$ are adjacent in the full graph. At the selected square on $t_i,t_{i+1}$ take a prism with axis $t_i$. Its other lateral square through zero uses $t_i$ and some other neighbor $t_j$. Then $0,t_{i+1},t_j$ is a triangle. This excludes $j=i-1$ by the chord and $j=i+2$ by the cycle. Hence $j=i-2$. We have forced the chord on $t_{i-2},t_i$, so repeating forces all chords. The required triangles would now be impossible.

Consequently each prism just chosen must use $j=i-1$. We have all five prisms
\[
                  \{0,t_{i-1},t_{i+1}\}+\{0,t_i\}.
\]
In particular the two non-neighbors of each $t_i$ on the cycle both have strictly positive $n_{t_i}$ values. Their sum has value strictly less than one. Indeed they are consecutive on the cycle, and half their sum lies in the relative interior of their square's primal ridge in $P$. The only two facets of $P$ through that ridge are those of the two summands. The five-by-five matrix $n_{t_i}(t_j)$ is therefore strictly row diagonally dominant. It follows that the five projections $\bar t_i$ are independent in $V$.

Write $a,b,c,d,e$ for the five steps in cyclic order. At the site $a$ the graph of all squares contains the path
\[
                         c-a,\quad b,\quad -a,\quad e,\quad d-a .
\]
Its two outer edges follow from the prisms of axes $b,e$. It has no chord. In fact $b,e$ have nonzero cross evaluations. The step $-a$ has strictly positive cross evaluations on $c-a,d-a$ by the strict bounds above. Also $n_e(c-a)=n_e(c)>0$ and $n_b(d-a)=n_b(d)>0$. Finally a square on $c-a,d-a$ at $a$ would give the site $c+d-a$. This and $a$ would have the same midpoint as the opposite vertices $0,c+d$ of a true square, impossible since its diagonal contact has only the four square sites and $a$ is not one of them.

At $a$ the only neighbors of $-a$ are $b,e$, since any such square contains zero. Both edges there are selected. A selected cycle through them has length at most five. Length three is excluded by the missing chord. Length five would have to contain every vertex of the displayed path since it forms a component, contrary to the absence of chords. Thus there is a fourth step $T$ adjacent to $b,e$ at $a$, closing a four-cycle. Set $y=a+T$. Besides the eleven sites at the origin, namely zero, the five steps and their consecutive sums, we have three more sites
\[
                                  y,\quad y+b,\quad y+e.
\]
These are distinct from the first eleven. Indeed $n_b(y)=n_e(y)=0$ by the two new squares. Among the first eleven only $0,a$ have both values zero, while $y$ is neither. For $y+b$ the value of $n_b$ is one. Only $b,a+b,b+c$ among the eleven have this value, by the strict bounds on the other adjacent sums. Equality with any of the three is excluded by the values of $y$ or the already excluded coincidences. The check for $y+e$ is identical.

This is the pentagon configuration of \S\ref{A7_Hand:ss4}. All nonconsecutive pairs on the original cycle form triangles with zero by the five prisms above. The additional step $y-a$ is a facet step and the squares at $a$ with sides $y-a,b$ and $y-a,e$ are actual faces. The pentagon comparison in that section excludes this configuration, proving Theorem~\ref{Pentagonal_Patch:main}. \hfill$\square$

\subsection{Three squares with three further neighbors}\label{sec:Triangular_Patch}\label{Triangular_Patch:ss1}
Translate the site to zero and let $\mathcal G=\mathcal G_0$ be its full square link. The following restriction applies before any selection of squares.
\begin{thm}\label{Triangular_Patch:num1}
If $a,b,c$ form a triangle of $\mathcal G$, they cannot have three distinct neighbors $u,v,w$ outside that triangle, respectively.
\end{thm}
\begin{proof}
Write $J$ for the primal face of the five-cell, $V=\R^d/\lin(J-J)$ and use bars for projections. Normalize the three facet covectors $n_i$ for $i\in\{a,b,c\}$ by $n_i(i)=1$. These covectors annihilate the other two displacements by the square equations. Hence $\bar a,\bar b,\bar c$ are independent. All eight subset sums of $a,b,c$ are present. In fact $n_c(a+b)=0$ places $J$ in the $c$-facet of the tile at $a+b$ by the facet equation for $c$ at zero. Thus $a+b+c$ is present. All six sides of the box are genuine squares by translation of the first three. We do not require the box itself to be a dual three-face.

Together with the six further sites
\[
                          u,\ v,\ w,\ a+u,\ b+v,\ c+w
\]
we have fourteen distinct sites. None of $u,v,w$ can be a box diagonal from zero, since such a diagonal has the same midpoint as another pair, impossible for a facet. Each of the last three sites is opposite zero in an actual square with its own four incident sites, so these sites are distinct and cannot be facet neighbors of zero. If $a+u$ were a box point then by $n_a(a+u)=1$ it would be a sum containing $a$, making $u$ a box site. This also excludes the other two coincidences.

The six projected steps are dependent since $\dim V=5$. The three old steps are independent, so some coefficient of $u,v,w$ in this dependence is nonzero. The comparison for a triangle with three external neighbors in Section~\ref{sec:A7_Hand} excludes such a dependence on the fourteen distinct sites just exhibited.
\end{proof}

\subsection{Consequence for the mixed part of a prism family}\label{Triangular_Patch:ss2}
\begin{cor}\label{Triangular_Patch:num2}
Choose squares in a dual five-cell as in \S\ref{Pentagonal_Patch:ss1}. Thus every selected link edge lies on a selected simple cycle, and for each selected square both axes occur in incident prisms. Then all selected simple cycles in all the site graphs have length four.
\end{cor}
\begin{proof}
It remains only to exclude a selected triangle $a,b,c$ of $\mathcal G$, since Theorem~\ref{Pentagonal_Patch:num1} excludes the longer cycles. For $i=a,b,c$ let $N_i$ be the neighbors of $i$ in the full graph outside the triangle. For $i,j$ distinct in that triangle, take the required prism of axis $i$ through the square on $i,j$. The third site $x$ of its triangular base at zero and $j$ shares a square with $i$ at zero. It cannot share a square with $j$ there since the triangle gives $n_j(x)>0$. Hence $x\in N_i\setminus N_j$.

The three finite sets are pairwise incomparable and nonempty. Two have union of size at least two, and all three have union of size at least three since a two-element set has at most two incomparable subsets. Hall's theorem gives distinct representatives, contradicting the exclusion just proved.
\end{proof}

In particular for a binary family of prisms meeting every square an even number of times, the squares having odd incidence from each separate axis have links decomposing into four-cycles. Their global comparison still requires more than this local restriction. Figure~\ref{fig:links} shows the two exclusions, the resulting link components and the order of the six coefficients used in the path argument.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,
  sqstep/.style={circle,fill=black,draw=white,line width=.35pt,
               inner sep=0pt,minimum size=4.7pt},
  link/.style={draw=blue!55!black,line width=.8pt},
  excluded/.style={draw=orange!80!black,line width=.8pt}]
  \begin{scope}
    \foreach \y in {-.88,-.29,.29,.88}{
      \draw[link] (-1.17,0)--(0,\y)--(1.17,0);
      \node[sqstep] at (0,\y) {};
    }
    \foreach \x in {-1.17,1.17}{\node[sqstep] at (\x,0) {};}
    \node at (0,-1.63) {$K_{2,m}$, $m=4$};
  \end{scope}
  \begin{scope}[xshift=3.36cm]
    \draw[excluded] (90:.97)--(162:.97)--(234:.97)--(306:.97)--(18:.97)--cycle;
    \foreach \i/\p in {a/90,b/162,c/234,d/306,e/18}{
      \node[sqstep] at (\p:.97) {};
      \node at (\p:1.26) {$\i$};
    }
    \node at (0,-1.63) {Selected $C_5$};
  \end{scope}
  \begin{scope}[xshift=6.96cm]
    \draw[excluded] (90:.64)--(210:.64)--(330:.64)--cycle;
    \foreach \p in {90,210,330}{
      \draw[excluded] (\p:.64)--(\p:1.21);
      \node[sqstep] at (\p:.64) {};
      \node[sqstep] at (\p:1.21) {};
    }
    \node[left] at (90:.64) {$a$}; \node[left] at (90:1.21) {$u$};
    \node[below] at (210:.64) {$b$}; \node[below] at (330:.64) {$c$};
    \node[left] at (210:1.21) {$v$}; \node[right] at (330:1.21) {$w$};
    \node at (0,-1.63) {Three neighbors};
  \end{scope}
  \begin{scope}[xshift=9.74cm]
    \draw[link] (0,.1)--(4.6,.1);
    \foreach \i/\x in {1/a,2/b,3/c,4/{-d},5/{-e},6/{-f}}{
      \node[sqstep] at ({.92*(\i-1)},.1) {};
      \node at ({.92*(\i-1)},.52) {$\x$};
      \node at ({.92*(\i-1)},-.31) {$t_{\i}$};
    }
    \node at (2.3,-1.63) {$a>e>c>f>b>d>0$};
  \end{scope}
\end{tikzpicture}
\caption{Each vertex represents an outgoing step and each edge a square.
Under the two selection hypotheses of \S\ref{Pentagonal_Patch:ss1},
a selected five-cycle is impossible and each selected component
with an edge has the form $K_{2,m}$ with $m\geq2$. The triangle with three
distinct outside neighbors is forbidden even in the full link.
The last panel gives the coefficients of a dependence on the projected
steps of a path, up to sign and reversal, as in \eqref{A7_Hand:order}.}
\label{fig:links}
\end{figure}

\section{Supporting hyperplanes and mixed square families}\label{sec:A7_Hand}
\noindent The following arguments use only the supporting planes of a finite set of sites in the transverse five-space. They prove the restrictions on paths and on the triangle and pentagon configurations used above. We also prove a sign restriction used below for a product of triangles meeting a cube.

\subsection{Support and comparison}\label{A7_Hand:ss1}
Let $D$ be a dual five-cell at a primal face $J$ in the canonical face-to-face tiling by a centered parallelohedron $P$. Use the transverse quotient $V=\R^d/\lin(J-J)$. A site is a tile center in $D$. All incidence conditions are on actual sites. All linear relations are taken after projection to $V$. Write $Q(p,u,v)$ for the genuine dual square with corners $p,p+u,p+v,p+u+v$. An edge is a facet contact.

Use a list of letters denoting vectors and label sites by subsets, with concatenation denoting sums and the empty set denoting zero. In each application all indicated labels are present and distinct. These hypotheses are verified where each comparison is applied. The only lists of sites needed here are as follows.
\begin{itemize}
\item In a path use zero, the singletons and consecutive pairs.
\item In the triangle case use all subsets of $abc$ and the six additional labels $u,v,w,au,bv,cw$.
\item In the grid case use all subsets of $abc$, the singletons $d,e,y$ and $cd,de,ea$.
\item In the pentagon use zero, the six singletons $a,b,c,d,e,y$ and the pairs $ab,bc,cd,de,ea,by,ey$.
\end{itemize}
The required edges and squares are specified in the following arguments.

For two distinct sites $p,q$ take a linear functional on $V$ with maximum at $p$, minimum at $q$ and width one on the sites. Use a positive sum of the supporting facet normals exposing the contact in the tile at $q$, normalized to this width. Indeed the contact contains $J$ and is centrally symmetric about $(p+q)/2$. Its translates by $-q,-p$ are opposite exposed faces of $P$. Evaluating on $z-P$ for $z\in J$ gives the extrema at $p,q$ and shows the functional descends to $V$. If $r$ also maximizes then $z-r$ lies in the second exposed face, so $z-(q+r-p)$ lies in the first. Hence $q+r-p$ is a site. The corresponding transfer holds for minima.

The midpoint of an edge pair belongs to the relative interior of its facet contact. The same applies to a square diagonal and its ridge contact. All sites in any pair with a specified such midpoint must lie in that known contact dual. A midpoint which is itself a site belongs to the interior of just its own tile.

\paragraph{Signed indicators.}
Let $h$ be the values of the functional on the letters. Let $\mathcal U$ contain $\pm{\bf1}_I$ for each nonempty subset $I$ meeting every listed site in at most one letter. For the pentagon include also $\pm\frac12{\bf1}_I$ for the full set of letters and its two subsets obtained by omitting $a$ or $y$. Each indicator has width at most one on the listed sites. We claim $h$ lies in the convex hull of $\mathcal U$ and zero.

In fact the positive and absolute negative parts of $h$ can be divided by their respective width bounds from zero, omitting a part with zero bound. These two bounds sum to one. Each normalized nonnegative array $z$ has sum at most one on every listed subset, since every subset of a listed site occurs. We give its convex decomposition.
\begin{itemize}
\item On a path take a uniform parameter in $[0,1]$ and select odd positions below their thresholds $z_i$ and even positions above $1-z_i$. Adjacent positions are never selected together, and the marginals are $z_i$.
\item In the triangle case choose at most one of $a,b,c$ with the prescribed marginals. Add each external letter only when its partner among $a,b,c$ is absent, using conditional probability $z_i/(1-z_{\mathrm{partner}})$. A zero denominator means that the external letter is omitted.
\item In the grid case use the path construction on the four-cycle $acde$, with $a,d$ on one side. Add $b$ only when $a,c$ are both absent, with probability $z_b/(1-z_a-z_c)$ under the same convention. Choose $y$ independently.
\item In the pentagon consider a vertex of the polytope defined by these inequalities and nonnegativity. On coordinates strictly between zero and one the tight pair inequalities give a graph with no bipartite component, since opposite perturbations on its two classes would preserve all equalities. Thus each component contains an odd cycle and all its entries equal one half. The only odd cycles are $abcde$ and $ybcde$. The remaining letter is adjacent to the respective cycle and cannot be one. This yields exactly the additional possibilities listed above.
\end{itemize}
This proves the claim. Consequently $h$ is a convex combination of the eligible indicators
\[
                 U_{pq}=\{v\in\mathcal U:v(p)-v(q)=1\}.
\]
Here $v(p)$ denotes the sum over the letters in $p$. Equality of width forces every term of positive weight to be eligible. 

\paragraph{The test.}
In a six-letter configuration take a nonzero relation $x$ on the letters. For two listed sites $p,q$ let $L(p,q)$ be the list of sums of the $x_i$ over those subsets whose \emph{positive} indicators in $\mathcal U$ take the value one at $p$ and zero at $q$. A half indicator needs two letters at $p$ and none at $q$. Its sum may be recorded without the positive factor $1/2$. We write $ab$ for the site $a+b$.

\begin{lem}\label{A7_Hand:num1}\label{A7_Hand:rule}
It is impossible that $L(p,q)$ be strictly positive and $L(q,p)$ strictly negative. Either side of the test may be weakened as follows.
\begin{itemize}
\item If $q\ne0$ and $p$ is outside the contact dual of $0,q$, the second list can be weakly negative.
\item If $p\ne0$ and $q$ is outside the contact dual of $0,p$, the first list can be weakly positive.
\end{itemize}
Use at most one weakening at a time. Strict and weak conditions on an empty list hold vacuously.
\end{lem}
\begin{proof}
A width-one supporting functional with maximum at $p$ and minimum at $q$ on the sites is a convex combination of the eligible signed indicators by the decomposition above. Its evaluation on $x$ is zero, and the terms have signs from $L(p,q)$ and $-L(q,p)$. Thus two strict lists are impossible. With only the second list weak, all terms must be negative indicators from that list. Then $0$ maximizes with $p$, so the contact transfer gives the site $q-p$. Its midpoint with $p$ is the contact center of $0,q$, impossible under the extra hypothesis. Interchange $p,q$ for the other weakening.
\end{proof}

Write $n_i$ for the normal of an outgoing facet step $i$ normalized by $n_i(i)=1$. It takes values in $[0,1]$ on every site, and its value at a different outgoing step is strictly below one by the relative interior of the other facet midpoint. On the other axis of a genuine square through $i$ its value is zero. On a sum of two other outgoing steps forming a genuine square its value is strictly below one, by the ridge midpoint.

\subsection{The triangle with three external neighbors}\label{A7_Hand:ss2}
Write $a,b,c$ for the three box steps and $u,v,w$ for the respective extra neighbors. Thus every subset of $abc$ gives a site, as do $u,v,w,au,bv,cw$. The six old side squares and $Q(0,a,u),Q(0,b,v),Q(0,c,w)$ are genuine. The indicator subsets use at most one old letter and can never include a matched pair such as $a,u$. In particular no half indicators occur.

Suppose there is a relation with a nonzero external coefficient. The coefficients of $a,b,c$ will be $A,B,-C$. We split according to the three external signs, allowing a permutation of the matched pairs and overall reversal. Once such relations are excluded the configuration is impossible, since the three old steps are independent by the strip covectors and six steps in five dimensions are dependent.

\paragraph{Three strictly positive external coefficients.}
Write $U,V,W>0$ in the order $u,v,w$ with $U$ largest. The box covectors force $A,B,-C\le0$. For each external coefficient some \emph{other} old magnitude is strictly larger. For instance applying $n_u$ to the relation gives
\[
         U\le (-B)n_u(b)+C n_u(c)<\max(-B,C)
\]
by $n_u(a)=0$ and $n_u(b)+n_u(c)<1$, where at least one old magnitude is positive by the first inequality. Exchange $v,w$ and $b,c$ if needed so $-B>U$.
In comparing $u$ with $bc$, the first list is strictly positive, while the largest value in the reverse list is $\max(B+W,-C+V)$. Thus $C<V$ by Lemma~\ref{A7_Hand:rule}, since $u$ is outside the genuine square on $b,c$. The preceding strip bound at $v$ gives $-A>V$. But now comparing $w$ with $ab$ gives a positive first list and reverse maximum $\max(A+V,B+U)<0$.

\paragraph{All remaining cases.}
After reversal and permutation write the external coefficients as $U,V,-W$ with $U>0$, $U\ge V\ge0$ and $W\ge0$. This also covers any zero among the external coefficients. The box covectors give
\[
  B=-U n_b(u)+W n_b(w)>-U,\qquad B\le W,\qquad
  C=U n_c(u)+V n_c(v)\ge0 .
\]
In the next comparisons when $q\ne0$ the contact of $0,q$ is an edge or a genuine square excluding the first site. Consequently a strictly positive first list forces a strictly positive entry in the reverse list. When $q=0$ the reverse list is empty and the strict first list alone is impossible.

If $W\ge V$, take $q=cw$ for $C\ge V$ and $q=w$ for $C<V$. In $L(u,q)$ every sum is positive. Indeed the only possible negative old contributions are $B$ or $-C$, at most one of these can occur, and $c$ is allowed only for $C<V$. In $L(q,u)$ a subset containing $c$ when $q=cw$ contributes at most $V-C\le0$. For a subset containing $w$ the only possible positive contribution requires $a$, since $V\le W$, $B\le W$ and $b,v$ cannot occur together. It follows that $A+V>W$, in particular $A>0$. Now compare $au$ with this same $q$. The first list is still strictly positive, as the additional subsets containing $a$ can use only $v$ besides $a$. The reverse list has lost all positive entries, a contradiction.

If $W<V$, take $q=bc$ for $C\ge V$ and $q=b$ for $C<V$. Again $L(u,q)$ is strictly positive, since $c,w$ cannot occur together and each allowed negative magnitude is less than $U$. The reverse list now requires $B>0$. Indeed a subset containing $c$ if $q=bc$ gives at most $V-C$, and a subset containing $b$ at most $B$. Finally compare $u$ with $c$ for $C\ge V$, or with $0$ for $C<V$. In the first case the first list is positive since $B>0,W<U$, and the reverse list is bounded above by $V-C\le0$. In the second case every subset containing $u$ has positive sum. Both are impossible.

\subsection{The grid and a box}\label{A7_Hand:ss3}
Use the nine sites $\{0,a,d\}+\{0,c,e\}$, with all three pairs in each factor facet pairs, the square on $d,e$ genuine, and the six genuine boundary squares of the box on $a,b,c$. Suppose $a,b,c,d,e$ are independent in the five-space. For a further site write
\[
                        y=Aa-Bb+Cc+Dd+Ee .
\]
Thus the relation uses coefficient $-1$ on $y$. We prove $B<0$.

First $B\ne0$. Indeed in the four-space of the grid, projections onto each factor plane satisfy that triangle's strip inequalities, since the repeated facets annihilate the other factor. At a triangle vertex the two other barycentric coordinates $s,t$ satisfy $s+\alpha t,\beta s+t\ge0$ with $0<\alpha,\beta<1$. A positive linear combination gives $s+t\ge0$ with equality only if both vanish. Thus each coordinate is at most one with equality only at its vertex. Choose a vertex of positive coordinate in each triangle. In each factor the sum of the positive parts of the other two coordinates is strictly below one. A nonconstant affine functional minimized at the chosen vertex therefore evaluates strictly below the triangle maximum at the projected position of $y$. This makes it impossible for a support minimized at the chosen grid site to be maximized at $y$ in the grid four-space, proving the claim.

Suppose $B>0$. Exchange $a,c$ and $d,e$ if needed so $D\ge E$. The $b$ strip yields
\[
             0<B\le D n_b(d)+E n_b(e)< D
\]
by $n_b(d)+n_b(e)<1$. In particular $D>0$ and the $a$ strip gives
\[
                      0\le A+n_a(d)D\le1,\qquad A<1,\quad A+D>0 .
\]
Here $0<n_a(d)<1$ follows from the three facet steps in the first triangle.

The old indicator subsets are singletons and $ad,bd,be,ce$. Any of them can also include $y$. If $E>B$, the $c$ strip gives $C<1,C+E>0$. Compare $de$ with $y$. The first list consists of
\[
                 D,\ D+A,\ D-B,\ E,\ E+C,\ E-B ,
\]
all positive. The reverse list consists of $-1$ plus zero or one of $A,-B,C$, all giving strictly negative values. Therefore $E\le B$.

If $D>1$ compare $d$ with $q=b$ for $A\ge0$ and with $q=ab$ for $A<0$. Then $L(d,q)$ has lower bound $D-1>0$. Every entry of $L(q,d)$ is nonpositive since $-B+E\le0$, and $a$ can occur there only for $A<0$. This is impossible by the contact of $0,q$, so $D\le1$. In particular $E<1$.

Next compare $d$ with $y$. The first list is strictly positive. If $C\le0$ all old subsets avoiding $d$ have sums strictly below one by $A,E<1$, impossible by the reverse list. Thus $C>0$. The $e$ strip now gives
\[
             E+n_e(c)C-B n_e(b)\ge0,\qquad C+E>0 .
\]
Finally $L(cd,y)$ consists of $C,C+E,D,D+A,D-B$, all positive. The reverse list uses $-1$ plus one of $0,A,-B,E,-B+E$, giving only negative values. This contradiction proves the claim. In this last comparison there is no need for $cd$ to be the diagonal of a genuine square.

\subsection{The pentagon}\label{A7_Hand:ss4}
Use the configuration in \S\ref{Pentagonal_Patch:ss2}. The five outgoing steps $a,b,c,d,e$ have consecutive genuine squares. Each nonconsecutive pair forms a triangle with zero. The additional sites $y,y+b,y+e$ occur in the two squares $Q(a,b,y-a)$ and $Q(a,e,y-a)$, with $y-a$ a facet step. The five old steps are independent by strict diagonal dominance of their strip matrix. Write
\[
                            y=Aa+Bb+Cc+Dd+Ee .
\]
Every old strip row has diagonal one, zeros on consecutive letters, and two positive coefficients with sum strictly below one elsewhere. The two nonconsecutive entries are positive because their differences from the row letter are facet steps. The strict sum bound uses the genuine square on the two remaining letters.

The $b,e$ levels at $y$ are zero. The $a$ level is strictly positive, since $y-a$ is a facet step distinct from $\pm a$. Use the $c$ strip also at $y+e$ and the $d$ strip at $y+b$. Thus with $r,s,u,v,\alpha,\beta,\kappa,\lambda,\mu,\nu$ positive and each indicated pair of coefficients summing to less than one,
\[
\begin{gathered}
          B=-rD-sE,\qquad E=-uB-vC,\qquad
                   A+\alpha C+\beta D>0,\\
     0\le C+\kappa A+\lambda E\le1-\lambda,\qquad
     0\le D+\mu A+\nu B\le1-\nu .
\end{gathered}
\]
The configuration is invariant under interchanging $b,e$ and $c,d$ simultaneously.

\paragraph{Case $A\ge0$.}
Suppose first $A+C,A+D\ge0$. Comparing $a$ with $y$, the lists are
\[
                  A,A+C,A+D\quad\text{and}\quad -1,C-1,D-1.
\]
Since $y$ is outside the edge at $a$, we must have $\max(C,D)\ge1$. By symmetry take $C\ge1$. Then the upper $c$ bound gives
\[
                 -E\ge 1+(C-1+\kappa A)/\lambda\ge C .
\]
The equation $-E=uB+vC$ forces $B>-E$, and $B=r(-D)+s(-E)$ then forces $-D>B$. Thus $A\ge-D>1$. But the comparison of $a$ with $d$ gives
\[
             A,A+C,A-1,A+C-1\quad\text{and}\quad D,D+B,D-1,
\]
a strict contradiction.

Otherwise assume $A+D<0$ by symmetry. Then $-D\le\mu A+\nu B$ forces $B>-D>A$. Successively $-E>B$ and $C>-E$ follow from the two equalities. The upper $c$ bound forces $C<1$, since otherwise $-E\ge C$ as above. Compare $c$ with $y$. Its list $C,C+A,C+E$ is positive. The reverse list $-1,A-1,D-1,A+D-1$ is negative by $A<C<1$ and $D<0$, again impossible.

\paragraph{Case $A<0$.}
The $a$ strip gives $\max(C,D)>-A$. At least one of $B,E$ is negative since otherwise both $C,D$ are nonpositive by the two equalities. Arrange $E<0$. Both $C+E$ and $D+B$ are positive, and $B+E<0$. Indeed $C>-\lambda E$ and $D>-\nu B$ by the lower bounds. If $B\le0$, then $-E=uB+vC<C$, $-B=rD+sE<D$ by the equalities. If $B>0$, use $D>-\nu B$ to get
\[
                B=r(-D)+s(-E)<r\nu B+s(-E),
\]
so $B<-E$ and $-E=uB+vC<C$, while $D+B>0$ directly.

Compare the larger of $C,D$ with $y$, meaning the corresponding singleton. Its first list is strictly positive by the preceding bounds and $\max(C,D)>-A$. The second list consists of $-1,A-1$ and these same two entries increased by $\min(C,D)$. Thus $\min(C,D)\ge1$. Now compare $cd$ with $ae$. The two lists are
\[
           C,D,D+B,C-1,D-1\quad\text{and}\quad A,E,B+E,A-1.
\]
The first is nonnegative and the second strictly negative, impossible because $ae$ is outside the genuine square at $cd$. This completes the pentagonal exclusion. No half indicators enter any displayed comparison here, as is checked directly from the three subsets with half indicators in the comparison rule above.

\subsection{A path of six positions}\label{A7_Hand:ss5}
Number six distinct outgoing steps $1,\ldots,6$, with consecutive pairs forming genuine squares. Consider a nonzero relation $x$ and write $m_i=|x_i|$. We show that after an overall sign and possibly reversing the path it has the form
\begin{equation}\label{A7_Hand:order}
             (a,b,c,-d,-e,-f),\qquad
       a>e>c>f>b>d>0,\qquad a<d+f .
\end{equation}

\subsubsection{How to read the comparisons}
A clique here means one position or two consecutive positions. The empty set is allowed. It corresponds to the site $0$. Ignore zero coefficients when forming the sets of positive and negative positions. For a nonzero position $i$, its competitors are the positions of opposite sign not adjacent to $i$. If they form a clique, then
\begin{equation}\label{A7_Hand:strip}
                      m_i<\max_{j\ \mathrm{competitor}}m_j ,
\end{equation}
where the empty maximum is zero. Indeed apply $n_i$ to the relation. The entries at its neighbors vanish, and the sum of its values on a competing clique is strictly below one.

For two disjoint cliques $p,q$ of opposite signs, compare the corresponding site sums. Take $p$ positive and $q$ negative, or reverse the whole relation. Write $R_i(q)$ for the competitors of $i$ outside $q$. Whenever this is a clique for each $i\in p$, put
\[
               s(p,q)=\min_{i\in p}
                   \left(m_i-\max_{j\in R_i(q)}m_j\right),
            \qquad s(\varnothing,q)=+\infty .
\]
This is the minimum of $L(p,q)$ since an independent set containing $i$ uses at most one of those competitors, and the best one can be taken alone with $i$. The reverse margin $s(q,p)$ is similarly the negative of the maximum of $L(q,p)$. In particular for nonempty $p,q$ both margins cannot be nonnegative unless both vanish, by Lemma~\ref{A7_Hand:rule}. Indeed each clique gives a genuine edge or square contact with zero excluding the other site. A strictly positive margin on one side forces a strictly negative margin on the other. The same conclusion applies with an empty clique when comparing a singleton by \eqref{A7_Hand:strip}. In the arguments below the notation $12/45$, for instance, compares $\{1,2\}$ with $\{4,5\}$.

\subsubsection{Each sign occurs at least three times}
A nonzero relation must use both signs by the strip equations. The nonneighbors of any one position, excluding itself, are covered by two disjoint cliques. For positions $1,2,3$ take respectively $(34,56)$, $(4,56)$ and $(1,56)$, and use reversal for the others.

If just one position $u$ is positive, all negative magnitudes are strictly less than $m_u$ by \eqref{A7_Hand:strip}. Compare $u$ with the negative part of one covering clique. The other clique supplies only smaller competitors, and the reverse list has no available positive letter. This contradicts the comparison rule.

Now suppose only $u,v$ are positive, of magnitudes $U,V$. Every negative position is a competitor of at least one of them by \eqref{A7_Hand:strip}.

\paragraph{Adjacent $u,v$.}
Each negative magnitude is strictly below $\max(U,V)$ by \eqref{A7_Hand:strip}. When a negative clique is specified below, keep only its negative positions, dropping any zeros.
\begin{itemize}
\item For $(u,v)=(1,2)$ we have $m_3<U$ since the sole possible competitor of $3$ is $1$. If $U\ge V$, comparison $1/34$ forces $m_4<V$, since $5,6$ form a smaller clique and $3$ cannot use $2$. If $V>U$, comparison $2/4$ forces $m_4<U$. Thus in either case $12/56$ is impossible, as $3,4$ cannot compensate either positive letter.
\item For $(u,v)=(2,3)$ use $23/56$ directly. Positions $1,4$ each have at most one competitor, respectively $3,2$, of strictly larger magnitude. Neither positive letter can use both.
\item For $(u,v)=(3,4)$ take $U\ge V$ by reversal. Comparison $3/1$ forces $m_1<V$ since $5,6$ form a smaller clique. Also $m_2<V$ by \eqref{A7_Hand:strip}. Now $34/56$ is impossible.
\end{itemize}
Whenever the second clique in a proposed contradiction is empty, the same strict first-list test of Lemma~\ref{A7_Hand:rule} applies. In a forced inequality an absent position already has magnitude zero.

\paragraph{Nonadjacent $u,v$.}
Let $Z$ be their common competitors and $Y_u,Y_v$ their respective exclusive competitors. Each member of $Y_u$ is a neighbor of $v$ and has magnitude strictly below $U$. The analogous assertion holds for $Y_v$. The set $Z$ is a clique because the path has no independent set of four positions. For each of $u,v$ one can remove a clique of exclusive competitors so that the remaining competitors form a clique containing $Z$. Here are the details for $u$.
\begin{itemize}
\item If $|Y_u|\le1$, remove all of $Y_u$.
\item If $|Y_u|=2$, its two members are the neighbors of $v$ and are not adjacent to one another. We cannot have $|Z|=2$ since this would exhaust all six positions without leaving a neighbor of $u$. For $Z$ a singleton, one member of $Y_u$ is adjacent to it, since otherwise $u,Z,Y_u$ would give four independent positions. Remove the other member. For $Z$ empty remove either one.
\end{itemize}
Compare $u$ with the removed clique. The removed negatives have no competitor other than $u$ itself. If all magnitudes in $Z$ were at most $U$, the first margin would be nonnegative and the reverse strictly positive, impossible. For an empty removed clique use \eqref{A7_Hand:strip}. Thus the largest magnitude in $Z$ strictly exceeds $U$, and likewise $V$.

If $|Z|=1$, at least one of $Y_u,Y_v$ has at most one member by counting positions. Compare that positive position with $Z$. The first margin is positive, while the sole member of $Z$ exceeds both positive magnitudes, a contradiction.

If $|Z|=2$, both $Y_u,Y_v$ have size at most one. Comparing each positive position with $Z$ shows that the smaller magnitude in $Z$ is strictly below both $U,V$. Denote the positions in $Z$ by $z,z'$ in decreasing magnitude. We can select the positive position $u$, after exchange if needed, so that either $Y_u$ is empty or its member touches $Z$ in the path. Indeed if both exclusive sets are singletons the six positions are exhausted, and the consecutive pair $Z$ has an outside neighbor, necessarily exclusive. Compare $u$ with $z$, adding that exclusive member to the second clique if adjacent to $z$. The remaining competitors of $u$ are a clique consisting of $z'$ and possibly an exclusive member adjacent to it of magnitude below $U$. The first margin is positive. The reverse is also positive since $z$ exceeds $V$ and the exclusive member cannot use $v$. This finishes the contradiction.

\subsubsection{Three of each sign}
We now have all six coefficients nonzero. Write $a,b,c,d,e,f$ for their positive magnitudes in order. Up to reversal and sign the positive positions are
\[
                   123,\ 124,\ 125,\ 126,\ 135,\ 145,\ 146.
\]
Indeed take $1$ positive and choose its two companions. The remaining choices $134,136,156$ reduce to $125,146,126$, respectively. We first exclude the last six cases of the list. All comparisons below follow from the two margins already given.

\paragraph{Positive $124$.}
By \eqref{A7_Hand:strip}, $c<a$ and $d<f$. Comparison $12/56$ is impossible. The first clique can use only $3$ against $1$, and the second only $4$ against $6$.

\paragraph{Positive $125$.}
The strip at $5$ gives $e<c$ and $5/3$ gives $c<a$. The strips at $4,6$ give $d,f<\max(a,b)$. In $12/34$ the reverse margin is positive, so $f>\min(a,b)$. Likewise $12/6$ forces $d>\min(a,b)$ since $c<a$. If $b>a$, then $2/4$ is impossible by $b>f$ and $d>a$. If $a>b$, then $1/6$ is impossible by $a>\max(c,d)$ and $f>b$. Equality $a=b$ is already excluded.

\paragraph{Positive $126$.}
Put $R=\max(a,b)$. The strips at $5,2,6$ give
\[
                     e<R,\qquad b<\max(d,e),\qquad f<\max(c,d).
\]
Comparison $6/34$ forces $c<a$ or $d<R$. If $c\ge R$, then $d<R$, hence $b<R=a$ and $f<c$. Now $1/3$ is impossible, since $a>\max(d,e)$. Thus $c<R$. If $d\ge R$, then $c<a$ by the same comparison and $f<d$. This contradicts $12/45$, whose only possible competitions are $1$ with $3$ and $4$ with $6$. Therefore $d<R$ and $R=a$. Now $1/3$ forces $f>c$ and $12/45$ forces $f>d$, impossible.

\paragraph{Positive $135$.}
Comparison $5/2$ has no available competitor on either side.

\paragraph{Positive $145$.}
Take $a\ge f$ by reversing the path and the signs together. In $1/3$ the first margin $a-f$ is nonnegative, forcing $e\ge c$. The strips at $5$ and $2$ give $b>e$ and then $d>b$. Thus $4/6$ forces $a>f$ and $1/3$ now forces $e>c$. Comparison $45/2$ forces $f>d$, since $5$ cannot be compensated by $3$. But now $1/6$ is impossible by $a>c$ and $f>d$.

\paragraph{Positive $146$.}
The strip at $5$ gives $e<a$. Thus $1/3$ forces $f>c$. Comparison $4/2$ gives $f>b$, contrary to $f<\max(b,c)$ from the last strip.

\paragraph{Positive $123$.}
The strips at $3,4$ give
\[
                  c<\max(e,f),\qquad d<\max(a,b).
\]
By reversal and a simultaneous sign switch assume $\max(a,b)$ is a largest magnitude. Comparison $12/4$ gives $\max(e,f)>\min(a,b)$ since $4$ has no available competitor there.

If $b\ge a$, then $d<b$ and $2/4$ gives $a\ge d$ because $b\ge\max(e,f)$. Also $23/56$ gives $a>\min(e,f)$ since $b>d$. Thus $a$ lies strictly between $e$ and $f$. If $f>e$, comparison $12/6$ is impossible since $f>c$ and $\max(d,e)\le a$. If $e>f$, then $12/45$ is impossible since $e>c$ and $a>f$.

Hence $a>b$ and $\max(e,f)>b$. Comparison $1/4$ gives $b\ge d$. If $c\ge e$, then $f>c$ and $f>b$. But $1/6$ would have both margins positive since $a>\max(d,e)$ and $f>\max(b,c)$. Therefore $e>c$. Now $12/45$ forces $f>b$. By $1/6$ we have $c\ge f$ because $a\ge\max(d,e)$. We conclude
\[
                           a\ge e>c\ge f>b\ge d .
\]
If $a=e$, the comparison $3/5$ forces $c=f$. If $a>e$, comparisons $1/4$ and $1/6$ give $b>d$ and $c>f$. It remains to exclude the simultaneous equality $a=e,\ c=f$.

Take a width-one support maximizing at $1$ and minimizing at $6$. Of the independent subsets meeting $1$ and avoiding $6$, all have positive sum except $15$, with sum zero. Of those meeting $6$ and avoiding $1$, all have negative sum except $36$, with sum zero. The support therefore uses only $+{\bf1}_{15}$ and $-{\bf1}_{36}$, so $5$ also maximizes. Transfer supplies the site $t_5+t_6-t_1$, where $t_i$ denotes the actual step at position $i$. Its midpoint with $t_1$ is the diagonal midpoint of the genuine square on $5,6$. That square excludes $t_1$, a contradiction.

Finally, with $n=n_1$, the two genuine squares on $4,5$ and $5,6$ give
\[
        a\le d n(t_4)+e n(t_5)+f n(t_6)
                       <(d+f)(1-n(t_5))+e n(t_5).
\]
Since $a>e$ we obtain $a<d+f$. This proves \eqref{A7_Hand:order}. 

\subsection{Seven positions}\label{A7_Hand:ss6}
Suppose that seven distinct outgoing steps form a simple path of genuine squares. The first and last six steps each admit a relation since $\dim V=5$. Each is unique up to scale by \eqref{A7_Hand:order}, since two independent relations could eliminate one coordinate. Choose signs giving a positive first nonzero entry. The first type of relation will mean $(a,b,c,-d,-e,-f)$ with the inequalities in \eqref{A7_Hand:order}. The second type is its negated reversal $(f,e,d,-c,-b,-a)$.
 
Let $x$ be the first relation padded with a final zero and $y$ the second padded with an initial zero. Use capitals $A,B,C,D,E,F$ for the latter's positive magnitudes. In the next comparisons the positions refer to singleton labels, and $0$ denotes the empty label. For $r$ in the span of $x,y$ the supporting functional for any ordered pair must annihilate $r$. The path decomposition used above works for seven positions, so this is impossible if all eligible signed indicators have strictly positive dot product with $r$.
\begin{enumerate}
\item If both are of the first type take $r=x-(b/A)y$, so $r_2=0$, and use the pair $1,4$. Every independent set containing $1$ and avoiding $4$ has sum at least $a-e>0$, since the only possible negative entries are adjacent at $5,6$. Every independent set containing $4$ and avoiding $1$ has sum at most $-d-b(C-F)/A<0$. Reversing the path treats two relations of the second type.
\item For the first type followed by the second, we have $y=(0,F,E,D,-C,-B,-A)$. Take $r=x+(d/D)y$ and the pair $3,5$. An independent set containing $3$ and avoiding $5$ has sum at least
\[
                 \min\{c-f+d(E-B)/D,\ c-d(A-E)/D\}>0 .
\]
Only one of $6,7$ can occur and $A-E<D$. An independent set containing $5$ and avoiding $3$ has sum at most
\[
                  \max\{a-e-dC/D,\ b-e+d(F-C)/D\}<0
\]
since only one of $1,2$ can occur, $a-e<d$, and $C>D$.
\item For the second type followed by the first take $r=x-(e/A)y$ and the pair $0,4$. Any independent set containing $4$ has sum at most $f-c+e(F-C)/A<0$, since $r_2=0$ and $r_6<0$.
\end{enumerate}
These exhaust the possibilities. This proves the seven-position exclusion directly. The six-position rank orders also determine the order of the path up to reversal. Any other Hamilton path on the same six vertices has the same relation up to sign and scale, hence the same absolute ranks and consequently the same order up to reversal. This excludes a six-cycle and any extra neighbor of a five-cycle.

\subsection{Product structure of mixed square families}\label{sec:Mixed_Products}\label{Mixed_Products:ss1}
\noindent Use the two selection hypotheses of \S\ref{Pentagonal_Patch:ss1}. In particular they hold for the mixed part of a binary even prism family. By Corollary~\ref{Triangular_Patch:num2} all selected link edges lie on simple four-cycles and every selected simple cycle has length four.

\begin{thm}\label{Mixed_Products:num1}\label{Mixed_Products:prod}
Take a connected component of the selected squares under adjacency through an entire edge. After a translation, its site and edge sets are a Cartesian graph product $X\times Y$, with sites the actual sums $x+y$. Its squares are precisely all products of an edge of $X$ with an edge of $Y$. The graphs are connected and have minimum degree two. One is a triangle or the four-edge boundary of a parallelogram. The other has at most eight vertices.

In particular, if the selection comes from the mixed part of a binary even prism family, each graph has all degrees even.
\end{thm}
Here we make no assertion that a cycle bounds an actual dual face.

\subsubsection{The link graph}
At each site consider one connected component with edges of the graph on outgoing edges given by selected squares. It is $K_{2,m}$ for some $m\ge2$. To see this, start with a four-cycle. Two four-cycles cannot meet only at one vertex, since they would give a simple seven-vertex path contrary to Theorem~\ref{Square_Links:num1}. Nor can they meet at two adjacent vertices only, since that would give a six-cycle. Two common vertices opposite in one and adjacent in the other would give a selected triangle. If the two common vertices are opposite in both, there is a $K_{2,4}$. With three common vertices and distinct cycles, the common three form the same path to avoid triangles, yielding $K_{2,3}$. Four common vertices force the same cycle.

To continue from a $K_{2,m}$ for $m>2$, take a four-cycle using both old and new vertices, if there are any new vertices. Such a cycle exists by connectedness and the cycle condition on edges. Call the two vertices on the small side hubs. If this new cycle contains a hub, it contains at most two vertices of the large side, all adjacent to that hub. Choose an old cycle using at most one of those vertices, possible since $m>2$. The new cycle must then contain the other hub, since otherwise the two cycles would meet in one vertex or in just two adjacent vertices. If neither hub belongs to the new cycle, it again contains at most two vertices on the large side because these are pairwise nonadjacent in the selected graph. Some old cycle would meet it in only one vertex. Thus both hubs occur and are opposite in the new cycle. This enlarges the complete bipartite graph. Any additional edge on its vertices would give a triangle.

\subsubsection{Propagation}
Translate one initial site to zero and choose a link component and an ordering of its two parts, called horizontal and vertical. A state at any site means such a component with its ordering. Moving along one of its edges $t$ to the neighboring site gives a unique new state. Use the component containing $-t$ and give $-t$ the old color of $t$. All steps of the opposite color are unchanged as a set of actual vectors. Indeed the selected squares through $t$ are exactly the same at its two endpoints, and they join $t$ to every step of the opposite color. Translation of their sides preserves displacements. Two successive steps of different colors therefore commute, including the final state, since at the opposite corner the two reversed steps lie in a common square with their colors specified.

Let $X$ be the sites and edges reached from the initial state by horizontal paths alone, $Y$ by vertical paths alone. Each is connected of minimum degree two. Commuting a horizontal path past a vertical path gives the whole rectangular array of sums and all the indicated squares, by induction on the path lengths. Conversely, in any path of states all horizontal steps can be placed first and all vertical steps last. Moving a final horizontal or vertical step together with the others of its color shows every reached edge belongs to one of the indicated products. Applying this to both orders of the last two steps gives the same for squares. State propagation reaches precisely the given family, since each square is transported across any of its sides and all squares in a chosen link component are connected by such steps.

\subsubsection{Projections}
Use the transverse five-space $V=\R^d/\lin(J-J)$, with bars for projections. Write $L_X,L_Y$ for the spans in $V$ of the corresponding sites. Recall from \S\ref{Square_Links:ss2} that for any pair of sites a linear functional on $V$ attains its maximum on one and minimum on the other with distinct extremal values. In particular distinct sites have distinct projections.

More strongly, the sites of $X$ project to a set of distinct antipodal points in $V/L_Y$, and vice versa. Indeed take the extremal functional on two sites $x,x'$ of $X$. For each $y\in Y$ both $x+y$ and $x'+y$ are present, forcing the functional to vanish on $\bar y$. Thus different sums $x+y$ are distinct even after projection to $V$, since equality first gives $x=x'$ and then $y=y'$. This also rules out a step having both colors. The product described above is an actual graph product.

Each factor has at least three sites, hence the dimension of its image modulo the other is at least two. Both $L_X,L_Y$ therefore have dimension two or three. If one has dimension three the other projects to dimension two modulo it. Otherwise both have dimension two. Interchange the factors so that $X$ projects modulo $L_Y$ to dimension two.

A set of antipodal points in dimension $k$ has size at most $2^k$ by packing half-sized homothets of its convex hull toward its vertices, separated in pairs by the extremal functionals. Every point is extreme, since otherwise a functional maximizing there and minimizing on a term of a convex combination contradicts equality. In dimension two four such points form a parallelogram. For example write them cyclically as $0,a,sa+tb,b$ with $s,t>0$ and $s+t>1$. The extremal conditions at $0,a$ and $0,b$ give $s,t\le1$. An affine functional taking its minimum zero at $a$ and maximum one at $sa+tb$ has value at most $t$ there by $1-s-t<0$, giving $t=1$, and likewise $s=1$.

Thus $Y$ has at most eight sites, and $X$ projects to a triangle or a parallelogram. The triangle gives all three edges by minimum degree. In the parallelogram case some opposite pair of sides are present by minimum degree. For two such edges oriented with equal projected displacements modulo $L_Y$, the actual displacements agree. Indeed the first facet normal annihilates $L_Y$ by translation across the product squares and connectedness of $Y$. Its value on the two steps agrees. Strictness at the relative interior of the second facet midpoint forces equality of the steps. Hence the actual four sites form a parallelogram. Neither diagonal can be a facet step since their two midpoints coincide, proving the asserted edge list.

Finally for a binary family the even degrees in the selected links are the degrees in the two factors. This completes the proof. \hfill$\square$

\subsection{Consequences for a product component}\label{Square_Links:ss4}
Consider now the product graph $X\times Y$ of a connected family of selected squares in Theorem~\ref{Mixed_Products:num1}. The selection hypotheses there are that at every site the link of each selected square belongs to a selected cycle, and at each selected square there is an incident triangular prism of each of its two axes. In particular all products of an edge of $X$ and an edge of $Y$ are genuine selected squares. One factor, say $X$, is a triangle or a parallelogram boundary. For a binary family both factors have all degrees even. Assume that $D$ contains no genuine cube. We use the layers $L_{uv}$ of \S\ref{Square_Links:ss3}, defined by the two lower strip equalities.

Take two steps $u,v$ from zero in $X$ and two $t,s$ in $Y$. All sites of $Y$ belong to $L_{uv}$ and those of $X$ belong to $L_{ts}$ by the translated steps. Both layers have dimension at most three. In particular if $X$ is a triangle, it is an actual dual triangle, as every three-clique in the graph of an actual dual cell of dimension at most three is a triangle face.

\begin{cor}\label{Square_Links:num3}\label{Square_Links:components}
For a binary family with $X$ a triangle, the following are the only possibilities.
\begin{enumerate}
\item $D$ itself is a product of a triangle and an octahedron.
\item $Y$ is a genuine square boundary, and the selected family is a binary sum of boundaries of formal cubes, all of whose square facets are genuine.
\item $L_{uv}$ is a triangle or tetrahedron. The graph $Y$ is a triangle or a four-cycle in that layer.
\end{enumerate}
\end{cor}
\begin{proof}
The layer $L_{uv}$ has dimension at least two. In dimension three we proved that the presence of a square face is impossible and an octahedron gives the full product. In a triangle or tetrahedron the even degree condition gives a single cycle.

If $L_{uv}$ is a square, its entire boundary is required by minimum degree. For each side of $X$ use the formal cube consisting of the two copies of that square at the ends of the side. The copies are genuine by translation, and its lateral squares are precisely the selected squares on that side. The binary sum over the three sides cancels each copy of the square twice. This proves the assertion.
\end{proof}

The same conclusion holds with the roles reversed whenever $Y$ is a triangle. If $X$ is a parallelogram boundary and the parallelogram is itself a genuine square, the formal-cube sum argument applies to every even $Y$, by summing over all of its edges. If $X$ is not a genuine square, then $L_{ts}$ is necessarily an octahedron with that parallelogram as an equator. Indeed the contact dual of its opposite sites contains the four vertices and is centrally symmetric. Among the three-cells only an octahedron or a cube can serve if the square itself is not the contact dual. A cube is excluded. In this case $L_{uv}$ cannot have a square face. A genuine square there with its translates by $u,v,u+v$ would give a formal four-cube. A formal four-cube in a dual five-cell always has a genuine cube facet, by the rank-one observation in \S\ref{Cubical_Cycles:ss2}. The translates are present because all four positions of $X$ are obtained by successive pairings at the two lower levels.

In fact this last case gives a product as well. Write $H=L_{ts}$ for the octahedron. Every translate $X+y$ with $y\in Y$ brings the entire translate $H+y$ by its opposite-pair contact, since the contact is translated and all its sites contain $J$ in their tiles. Consequently the normals of the edges of $H$ annihilate every displacement between positions in $Y$. The latter project into a plane and form a triangle or parallelogram, by antipodality and minimum degree, as in \S\ref{sec:Mixed_Products}. The triangle case has already been considered. In the parallelogram case repeat the proof for an octahedron in the preceding argument using the four positions as $A$. The four positions remain antipodal in the presence of any extra projected position, since their side normals are strip covectors and opposite pairs use the sums of two signed side normals. Five planar antipodal positions are impossible. Hence all sites have one of these four positions. Every site then has all four copies by pairing and its copy at zero lies in $H$. A diagonal change cannot be an edge since it attains two different facet widths. The same splitting of the fan gives $H$ times a square, which contains genuine cubes, a contradiction.

\section{Square cycles in the presence of a cube}\label{sec:Five_Cube_Cycles}
\noindent In arbitrary ambient dimension we classify the required generators for square cycles of a dual five-cell containing a genuine dual three-cube. The argument also recognizes certain genuine products of triangles using only a small part of their incidences.

\subsection{Statement}\label{Five_Cube_Cycles:ss1}
Work in the canonical lattice tiling with $P=-P$. Write $D=\D(J)$ for a dual cell of dimension five, $V=\R^d/\lin(J-J)$ for the transverse five-space and $\Delta$ for a triangle. A square is a genuine dual parallelogram. Use the normalized covectors $n_t(t)=1$ for facet steps, with their axes understood up to sign. A box is a formal three-cube of sites, the subset sums of three mutually annihilating facet steps out of one site, such that its six faces are genuine squares. This leaves open whether the box itself is a genuine three-cell. For an actual triangle product $T\times T'$ its torus cycle means $\partial T\times\partial T'$, the oriented sum of the nine squares.

\begin{thm}\label{Five_Cube_Cycles:num1}\label{Five_Cube_Cycles:main}
If $D$ contains a genuine three-cube, then every cycle of genuine squares of $D$ is a sum of box boundaries and torus cycles of actual products of two triangles in $D$. The assertion holds with integral or real coefficients.
\end{thm}

We use elementary facts from \S\ref{Cubical_Cycles:ss2}. All site differences are taken as the actual vectors. We suppress bars when projecting to $V$. Distinct sites have distinct projections. Each pair realizes the two different extremal levels of a linear functional on $V$ among all sites. For a facet step $t$ occurring in $D$, the $n_t$ levels have width one. All extreme sites are paired by the step, and $|n_t(s)|<1$ for every other facet label $s$. For steps $s,t$ at a site, $n_t(s)\ge0$ and vanishing is reciprocal by the fourth site obtained by pairing. For a genuine cube $A$ of any dimension and external facet label $v$,
\begin{equation}\label{Five_Cube_Cycles:width}
                    \sum_{t\in A}|n_v(t)|<1
\end{equation}
with one step per axis, since the midpoint of every diagonal joining opposite corners is in the relative interior of its primal contact.

\subsection{Recognizing an actual product}\label{Five_Cube_Cycles:ss2}
Suppose nine sites are the sums of two triples $\{0,a,d\}$ and $\{0,c,e\}$ of sites after translation. Suppose the three pairs in each triple are facet pairs. Every row and column is then a genuine dual triangle in $D$. Indeed consider the simultaneous lower levels $L_{ce}$ of $n_c,n_e$. They form a dual face of dimension at most three by Section~\ref{sec:Square_Links}. To recall the argument, the common sites are exactly those whose tiles contain $J,J-c,J-e$, so one takes the carrier of those three primal faces in the tile at zero. Every step of this lower layer has translated copies by $c,e$, so its covector annihilates both vectors. Pointedness of the transverse tile cones bounds the dimension by three. The three-clique $0,a,d$ is a triangle in this layer by the three-cell classification. The argument for the other factor is identical, and common tile intersections translate.

Each factor's side normals span a plane of covectors annihilating the other factor's steps. They evaluate nonsingularly on their own two-plane since their matrix at zero has diagonal one and off-diagonal entries in $(0,1)$ by the strict facet bounds on the three steps. Thus the four-space of the grid is complementary in $V$ to the common line annihilated by the side normals.

\begin{lem}\label{Five_Cube_Cycles:num2}\label{Five_Cube_Cycles:positive}
Suppose every further site has strictly positive height for one affine functional vanishing on the grid. Then the grid is an actual dual four-face $\Delta\times\Delta$.
\end{lem}
\begin{proof}
Use coordinates given by the two factor planes and the common line of the normals, measuring height along the latter. In either triangular block every site projects to a point whose three barycentric coordinates are at most one, with equality only at the corresponding vertex. Indeed in the basis of two outgoing sides at a vertex the other two coordinates $s,t$ satisfy $s+\alpha t\ge0$ and $\beta s+t\ge0$, where $0<\alpha,\beta<1$. Taking positive weights $1-\beta,1-\alpha$ yields $s+t\ge0$, strict away from that vertex.

For a further site $z$ choose in each block a vertex with positive barycentric coordinate for its projection, defining a grid vertex $q$. Every nonzero linear functional on the block minimized at that vertex over the triangle is strictly below its maximum there when evaluated on this projection. Indeed, normalize the vertex values to range from zero to one. The sum of positive coordinates at the other two vertices is less than one, by the bound just proved if only one is positive, or by the choice of vertex if both are positive.

Take a support separating the tiles at $q,z$, minimized at $q$ and maximized at $z$ among all sites. The two block parts together cannot attain their grid maximum at $z$ unless both vanish. The height coefficient is therefore positive, also in the zero-block case by strict separation. Thus a short displacement from a relative interior point of $J$ along the common line in decreasing height lies outside the tile at $z$. Apply this to every further site. By local finiteness the displaced point lies in a grid tile. It then lies in all grid tiles by their pairings along facets containing this direction. The resulting dual subface has exactly the nine sites. Its dimension is four by the four independent normals and properness. The diagonal pairs of the grid squares cannot be facet pairs since they have repeated midpoints. Thus the defining inequalities of each tile cone in this transverse fan are precisely the separate triangle inequalities. This proves the product.
\end{proof}

\begin{lem}\label{Five_Cube_Cycles:num3}\label{Five_Cube_Cycles:boxgrid}
Suppose the grid above has the square on $d,e$ at zero genuine. Suppose the steps $a,b,c$ give a box at zero, and the projections of $a,b,c,d,e$ are linearly independent in $V$. Then the grid is an actual dual four-face $\Delta\times\Delta$.
\end{lem}
\begin{proof}
There are thirteen known sites, namely the box and the grid, with four common sites. Each box site outside the grid has positive $b$ coordinate. For any further site $y$, write $\sum_i x_i i=0$ on the six projected letters $a,b,c,d,e,y$ with $x_y=-1$. We claim that $x_b>0$.

Write $y=Aa-Bb+Cc+Dd+Ee$ in the transverse space. Then $x_b=-B$. The comparison for a grid and a box in Section~\ref{sec:A7_Hand} gives $B<0$. Its hypotheses hold since all thirteen old sites and $y$ are distinct, the six sides of the box and the square on $d,e$ are actual squares, and all pairs in each triangular factor are facet pairs. Thus every site outside the grid has strictly positive $b$ coordinate. Apply Lemma~\ref{Five_Cube_Cycles:positive}.
\end{proof}

\subsection{Two complementary sets of steps}\label{Five_Cube_Cycles:ss3}
Fix a genuine three-cube $A$ and a cycle $z$ of genuine squares. We first eliminate the terms whose axes are disjoint from those of $A$. Say $B$ is such a square. Its projected plane and the projected span of $A$ are complementary by \eqref{Five_Cube_Cycles:width}. Indeed if $\sum_i x_i a_i=\sum_j y_j b_j$ in $V$ using the respective steps, apply each $n_{a_i}$ to obtain $\max|x_i|<\max|y_j|$ unless all $y_j=0$, and then reverse the roles.

The two cubes meet in exactly one site $p$. Here is the tangent cone argument of Lemma~\ref{Six_Cell_Cycles:num2}, which works for these unequal dimensions. In the fan at $J$ the union of the tile cones of $A$ contains the sum of its projected linear span with the cone of the primal face of $A$. Each tile cone contains that primal cone and the coordinate orthant generated by the vectors from the other corners to its own corner, by translating the tile containments at $J$. The primal cone has dimension two in the common kernel of the three step normals, complementary to the span of $A$. The tile cones of $B$ cover its own projected linear span by the same orthant argument. This span projects onto the common kernel along the span of $A$, so meets the interior of the region just obtained for $A$. A small perturbation into the interior of one of the cones of $B$ avoiding all walls gives a common tile. Independence gives uniqueness.

Orient the three steps $a_i$ of $A$ and the two steps $b_j$ of $B$ from $p$. Put
\[
                 S_i=\{j:n_{a_i}(b_j)>0\},\qquad
                 Z=\{i:S_i=\varnothing\}.
\]
All evaluations here are nonnegative, with the same zeros after reversal. Write $F_j$ for the edge of $B$ at coordinate one of $b_j$, opposite $p$. Another genuine square containing $F_j$ has one of the following forms.
\begin{enumerate}
\item It extrudes $F_j$ along $a_i$ for some $i\in Z$. Indeed if this axis occurs, the levels on $F_j$ measured from $p$ must be extreme for $n_{a_i}$, and are in $[0,1)$ by \eqref{Five_Cube_Cycles:width}. Thus the whole row is zero.
\item Its axes are disjoint from $A$. It meets $A$ at $q=p+\sum_{i\in I}a_i$. For $k\ne j$, the levels $n_{b_k}(q-p)$ are in $[0,1)$ by the same strict bound, and are extreme because $b_k$ is a step of the new square. Thus they vanish. It follows that $S_i\subseteq\{j\}$ for $i\in I$. The new square has an edge from $q$ to $p+b_j$, the unique site of $F_j$ at those zero levels. No $i\in I$ can lie in $Z$, since this edge would reach width one on $n_{a_i}$ and would itself have to use that axis. Also $I$ is nonempty, since $q=p$ would give the old square. Thus each $i\in I$ has $S_i=\{j\}$.
\end{enumerate}

Suppose some column $j$ has no singleton row $\{j\}$. Use all translates of $B$ by subset sums of the steps indexed by $Z$. They are genuine squares by facet pairing and translation of the opposite-pair contact. The zero rows and all $S_i$ are unchanged, since only the zero row steps change sign in the descriptions at the translated corners. Sum the boundary equations of $z$ over the corresponding translates of $F_j$, using a fixed orientation on these translates. The only contributions beyond the translates of $B$ are extrusions along zero rows, canceling in pairs on opposite sides of those extrusions. The coefficients of the translates of $B$ therefore sum to zero in one common orientation. Their combination is a sum of differences of adjacent translates. Each such difference is removable by the boundary of the formal three-cube between them. Its remaining squares, possibly formal, all use an axis of $A$.

These translation sets partition the squares of this kind. We will subtract the indicated formal boundaries only after dealing with the remaining cases, so every appeal to a boundary equation is on the original genuine cycle.

\subsection{The case with two singleton rows}\label{Five_Cube_Cycles:ss4}
Now each column has a singleton row. First suppose the third row is either zero or uses both columns. Call the steps on the two singleton rows $a,c$ and the third step $b$. Use $d,e$ for the two steps of $B$, with singleton rows $a,c$ respectively. Take $p$ as origin. In case of a zero row the same notation applies to every translate across that zero axis.

The first possibility above, extrusion along a zero row, need not be absent when $n_b(d)=n_b(e)=0$. We handle this possibility by taking sums. Use the original cycle equations on the outer edge for each of the two columns, summed over the two translates when there is a zero row. In these sums all extrusions cancel. Write $C$ for the total coefficient of $B$ in this group, with a single term when there is no zero row. If $C\ne0$, cancellation requires for each column the second possibility above. The singleton row for each column is unique. Hence the two steps
\[
                                  d-a,\qquad e-c
\]
are facet steps. The grid $\{0,a,d\}+\{0,c,e\}$ occurs, by the box and square sites together with $a+e,c+d$ from pairing. The projected steps are independent by the complementary argument. Lemma~\ref{Five_Cube_Cycles:boxgrid} now gives an actual triangle product with the required torus cycle.

That torus has just four squares disjoint in axes from $A$, obtained by choosing $d$ or $d-a$ and $e$ or $e-c$. In the zero row case the whole torus has its translate by $b$ by pairing, and the translated squares are genuine. All four choices have the same row pattern at their respective common corners of $A$, by the zero cross evaluations and the strict inequalities on different facet steps. More explicitly, at a changed corner the singleton evaluation changes from $n_a(d)$ to $1-n_a(d)$ or from $n_c(e)$ to $1-n_c(e)$. The third row is unchanged.

The four totals are forced up to a common multiplier by the outer-edge equations. Indeed changing just one of the two choices gives the only other disjoint square across the corresponding outer edge, by uniqueness of the singleton row. These adjacencies connect the four choices. The actual torus cycle gives a solution with coefficients of absolute value one in these totals. Thus we may subtract a multiple of that torus to leave all four totals zero. This does not disturb another group, since the four choices and their zero-row translates are recovered starting from any one of the four. For a group with total zero, remove the difference of the two translates if needed by a formal cube boundary as above. When initially $C=0$ the same difference removal suffices. In particular no facet step was inferred from a vanishing total.

\subsection{Three singleton rows}\label{Five_Cube_Cycles:ss5}
It remains to treat a pattern with two rows on one column and one row on the other. Take $p=0$. Write $a,b$ for the two steps on the first column $d$, and $c$ for the step on the other column $e$. Consider a square with nonzero coefficient. There is no zero row, so the outer edge opposite $e$ forces the facet step $e-c$. The triple $T=\{0,c,e\}$ is an actual triangle, for instance in the layer $L_{ab}$ of dimension at most three.

The layer $H=L_{ce}$ contains the genuine square $Q$ on $a,b$ as well as $d$. It has dimension three and is a pyramid with apex $d$ on $Q$. Indeed the coordinates $n_a(d),n_b(d)$ are both strictly intermediate. Among three-cells with the square $Q$, a prism has every further site on an extreme of one of these strips, and a cube has every further site on extremes of both. We have all the copies $H+T$ by pairing, with the two factor spans complementary in $V$. Independence follows already from the five steps of $A,B$. The edge normals of $H$ annihilate the triangle directions by translated copies, and conversely.

We claim that each triangular side of $H$ gives an actual product with $T$ in $D$. Use the coordinates $(\delta_1,\delta_2,h,w)$ with $\delta_1=n_a$, $\delta_2=n_b$, $h$ zero on $Q$ and one on $d$ in the three-space of $H$, and $w$ the position in the plane of $T$. Thus $Q$ has strip coordinates the four unit box vertices. Write $\alpha$ for the strip pair at $d$. Every further site $g$ outside $H+T$ has $h(g)<0$. To see this, first $w(g)\notin T$ since otherwise pairing puts its copy over zero in $L_{ce}$. Choose a vertex $v$ of $T$ as in the proof of Lemma~\ref{Five_Cube_Cycles:positive} for the position $w(g)$.

Suppose $h(g)>0$. Separate $g$ from $(\alpha,1,v)$ by a functional
\[
                          M(\delta)+kh+N(w)
\]
maximized at $g$ and minimized at that old site. Comparison at the minimum with $Q+v$ gives $k\le0$, and $N$ is minimized at $v$ over $T$. Comparison at the maximum with $Q+T$ gives
\[
                  N(w(g))-\max_T N\ \ge\
             \max_{[0,1]^2}M-M(\delta(g))-k h(g)\ge0 .
\]
Thus $N=0$ by the choice of $v$. Then $k=0$ and $\alpha$ minimizes $M$ on the box. Since $\alpha$ is strictly interior, $M=0$, impossible. For $h(g)=0$ separate against a corner of $Q$ over $v$, choosing the same endpoint as $\delta_i(g)$ if that is an endpoint in each coordinate. The identical maximum comparison forces $N=0$, and $M$ cannot strictly separate the strip pair and the chosen corner as opposite extrema of the box. This proves the claim on $h$.

Now a triangular side over $\delta_i=0$ on $Q$ has product grid cut out by $\delta_i-\alpha_i h=0$. The other sites have strictly positive value, by $h<0$ for the further sites. For the side over $\delta_i=1$ use $1-\delta_i-(1-\alpha_i)h$. Lemma~\ref{Five_Cube_Cycles:positive} proves the four product assertions.

To finish the cancellation, the disjoint squares in these products are precisely the products of $d-q$ for $q$ a corner of $Q$, with either $e$ or $e-c$. Here a step denotes the edge with the indicated endpoints. Every one has the same pattern of three singleton rows. Their coefficients are a circulation on the four spokes at $d$ in the following sense. Orient the spokes toward $d$ and the two other edges toward $e$. At each spoke over $e$, the two squares have opposite coefficients, by the unique singleton step on that column. At the edge from $d$ to $d+e$ the sum over the four spokes is zero, since the only replacements allowed are a nonempty subset of $a,b$ in the corner description. The products of the four side triangles with $T$ realize precisely the differences between adjacent spokes, with the corresponding opposite coefficients on the other choice of edge. These differences generate all zero-sum vectors over the integers or the reals, by connectedness of the boundary of $Q$.

This gives a subtraction canceling all eight disjoint coefficients. All other terms of those products have an axis of $A$. The eight positions form a group recovered from any one of them by taking the same four-corner face of $A$ and the same two apex positions. More explicitly, the four-step factor uses all edges from the four possible $a,b$ corners to the common site $d$ at their $c$ level. At the other $c$ level both this site and the four corners translate by $c$. The two choices in the other factor have common apex $e$ at the initial $a,b$ corner, translating with each change of that corner. Thus different groups do not interfere.

\subsection{Passing back to genuine squares}\label{Five_Cube_Cycles:ss6}
After the torus subtractions we have a genuine square cycle $z'$ which becomes a formal square cycle with every term using an axis of $A$ after subtraction of formal cube boundaries. The marked-step argument of \S\ref{Six_Cell_Cycles:ss5} fills every such formal cycle. It only uses that the marked axes are mutually annihilating. At each highest vertex order the descending steps by putting the unmarked ones first. For a maximal unmarked set in a link term, the coefficients on its remaining marked vertices form a reduced cycle in their compatible simplex, filled by coning. Restoring the unmarked set gives filling simplices with at least two marked vertices. Therefore the opposite facets introduced at lower heights still have a marked step. Descending through the sites fills the chain. Hence $z'$ itself bounds a formal three-chain.

If the filling has only genuine square facets we are done. Otherwise the cancellation and product arguments of \S\S\ref{Cubical_Cycles:ss4}--\ref{Cubical_Cycles:ss5} apply with $r=2$ unchanged. Indeed, at a nongenuine square the graph of the translates in the filling supports a circulation, hence a cycle in the complementary space of dimension at most two. Its contact dual must have dimension three and thus is an octahedron. The resulting entire dual cell is the product of that octahedron with a triangle or a parallelogram. In the triangle case the cubical faces have dimension at most two, impossible with $A$. In the parallelogram case the cubical subcomplex is the graph of the octahedron times a filled square. It retracts to a graph, so every square cycle bounds a chain of genuine cubes. This proves Theorem~\ref{Five_Cube_Cycles:main}. \hfill$\square$

\division{III. Products of triangles}
\noindent
Continue with a five-cell $D$ and the conventions of Section~\ref{setup}.
Division~II gives arrays of sites, whereas a change of scale requires
a face with the product incidences. In the absence of a cube,
Theorem~\ref{Angular_Grid:main} recognizes the mixed complete grids
and Theorem~\ref{Tetrahedron_Complement:main} treats the circulations
in a tetrahedron layer. Theorem~\ref{OrderFiveMain} then removes the
discrepancies on the boundary of $D$ and proves Theorem~\ref{fiveintro}.

\section{Paired sites and recognition of triangle products}\label{sec:Paired_Signs}
\noindent We derive a sign restriction in a dual five-cell with a mixed product of two triangular boundaries. No scaling on the five-cell or affine model of it is used.

\subsection{The sign rule}\label{Paired_Signs:ss1}
Use the canonical face-to-face tiling, with the tile centered at zero. Let $D=\D(J)$ be a dual five-cell, and suppose that
\[
                 G=A+B,\qquad
         A=\{a_0,a_1,a_2\},\quad B=\{b_0,b_1,b_2\}
\]
consists of nine sites in $D$ with all six rows and columns genuine dual triangles and all nine products of two sides genuine dual squares. Take $a_0=b_0=0$ by translation. Call a site exterior if it lies outside $G$. Say that it is paired in a block if it has a partner in $D$ differing from it by a side displacement of that block.

Work in the transverse five-space $V=\R^d/\lin(J-J)$. We suppress projection bars. The span of the grid has dimension four. Indeed the three facet covectors of each triangle span a two-space, by the genuine triangle in its transverse plane. They annihilate the steps in the other block by translation. On the two steps at a vertex, the two corresponding outward covectors normalized to have value one on their respective steps have off-diagonal entries strictly between zero and one (Section~\ref{sec:Square_Links}). This gives nonsingular evaluation. Thus we may use coordinates in the two block planes and an additional coordinate $z$ along the common kernel of the four independent covectors, with $z=0$ on $G$.

\begin{thm}\label{Paired_Signs:num1}\label{Paired_Signs:sign}
Every exterior site has $z\ne0$. All exterior sites paired in at least one block have the same sign of $z$. If some exterior site is paired in both blocks then all exterior sites have that sign, and $G$ is an actual dual four-face, a product of two triangles.
\end{thm}

\subsubsection{Strictness from the contact}
Use the following supporting property as in \S\ref{Square_Links:ss2}. For any exterior $x$ and grid point $g$ choose an affine functional $f$ on $V$ with range $[0,1]$ on the site set, $f(x)=1,f(g)=0$, and such that any other maximizing site $r$ gives a site $g+r-x$. To see this, take the contact of the tiles at $x,g$, choose an exposing functional of this contact in the tile at $g$ and orient it toward $x$. Its direction annihilates $\lin(J-J)$, and the opposite exposed face of the centered tile is the contact translated by $-x$. Testing at each point of $J$ gives the asserted transfer. Then
\begin{equation}\label{Paired_Signs:strict}
                       \max_G f<1 .
\end{equation}
Indeed if $r\in G$ had value one, $x$ and $g+r-x$ would have the midpoint of $g,r$. This midpoint is a relative interior point of the contact at $g,r$, which is centrally symmetric about it. That contact has only grid sites, being either a facet or the contact of a genuine square diagonal. This excludes $x$.

For any site, write its barycentric coordinates in the $A$ block relative to the triangle there, and likewise in the $B$ block. Each coordinate is at most one with equality only at the corresponding vertex. For instance if the coordinates are $(1-p-q,p,q)$, the two facet inequalities based at the first vertex give $p+cq,q+dp\ge0$ with $0<c,d<1$. Taking their positive combination with weights $1-d,1-c$ shows $p+q\ge0$ with equality only when $p=q=0$. At any position select a positive barycentric coordinate. The sum of the positive parts of the two remaining coordinates is less than one. In each block choose such a vertex for $x$, and use their sum as $g$ in \eqref{Paired_Signs:strict}. Then the horizontal part of $f$, normalized to vanish at $g$, evaluates on the horizontal projection of $x$ to at most $\max_G f$. Thus the $z$ term has strictly positive value at $x$. In particular $z_x\ne0$.

\subsubsection{Pairs in different blocks}
Suppose two exterior sites of opposite signs are paired in different blocks. After exchanging them and naming the blocks and vertices, we have sites
\[
         x'=x+b_1,\qquad y'=y+a_1,\qquad
         \lambda z_x+(1-\lambda) z_y=0,\qquad
                          \tfrac12\le\lambda<1 .
\]
Write $\mu=1-\lambda$. Let the horizontal position of $m=\lambda x+\mu y$ have barycentric coordinates $\alpha_i$ in $A$ and $\beta_j$ in $B$. They have sum one in each block, all are at most one, and $\alpha_1\le\lambda$ by the presence of $y'$.

Choose either $X=x$ or $X=x'$ and $g=a_i+b_j$ as specified below. Apply \eqref{Paired_Signs:strict} to $X,g$, and write $f=U+W+c z$ with $U,W$ affine on the respective blocks, both zero at the corresponding vertex of $g$. Their vertex values $U_k,W_l$ are nonnegative. Put $R=\max U_k$, $S=\max W_l$, so $R+S<1$. Since $y,y'$ both have nonnegative value,
\[
                f(y)\ge \max(0,U_0-U_1).
\]
We have $W_1\le W_0$ if $X=x$, and $W_0\le W_1$ if $X=x'$. Evaluating $f$ at $m$ now gives
\begin{equation}\label{Paired_Signs:bound}
 \lambda\le
 \underbrace{\sum_k\alpha_kU_k-\mu\max(0,U_0-U_1)}_{E_A}
   +\underbrace{\sum_l\beta_lW_l+
       {\bf1}_{X=x'}\lambda(W_1-W_0)}_{E_B}.
\end{equation}

We can force $E_A\le\lambda R$ by choosing $i$ alone. If $\alpha_2\ge\mu$ choose $i=2$. The coefficient bound after dividing by $R$ for $R>0$ is
\[
                 \max(0,\alpha_0-\mu,\alpha_1,1-\alpha_2)
                     \le\lambda .
\]
Indeed the function on the unit square is linear on each side of the diagonal. If $\alpha_2<\mu$ and $\alpha_1\le0$, take $i=0$. Otherwise when $\alpha_2<\mu$ and $\alpha_1>0$, take $i=1$. In the latter case the bound is
\[
                  \max(0,\alpha_0-\mu)+\max(0,\alpha_2)
                         \le\lambda .
\]
This follows since $\alpha_0\le1,\alpha_2<\mu\le\lambda$ and $(\alpha_0-\mu)+\alpha_2=\lambda-\alpha_1$.

Independently we can force $E_B\le\lambda S$. For $\beta_2\le\lambda$, take $j=0,X=x$, so $W_0=W_1=0$. For $\beta_2>\lambda$, take $j=2$. If $\beta_0\le\lambda$ take $X=x$, which gives the bound $\max(0,\beta_0,1-\beta_2)$ after dividing by $S>0$. Otherwise $\beta_1=1-\beta_2-\beta_0<0$ and we take $X=x'$, giving the bound $\max(0,\beta_1+\lambda,1-\beta_2)$. Blocks with zero range contribute zero throughout. The two bounds contradict \eqref{Paired_Signs:bound} because $\lambda(R+S)<\lambda$.

The same proof shows that if $x$ is paired in both blocks, no exterior site $y$ can have opposite sign. In fact the estimates above are independent in the two blocks. If the heavier site has both pairs, apply the $E_B$ estimate twice. Both lifts chosen in this way can be made simultaneously by facet pairing, since each side covector annihilates the other block. If the lighter site has both pairs, apply the $E_A$ estimate twice. The lower bound on the lighter site's value is now the sum of the two subtracted terms before multiplication by $\mu$, since this site also has both partners and their combination.

\subsection{Pairs in one block}\label{Paired_Signs:ss2}
Suppose $x,y$ are exterior, of opposite signs, both paired in $B$. The two sides used have a common vertex, so after relabeling we may suppose the partners are
\[
                      x'=x+b_1,\qquad y'=y+b_k,\qquad k=1\text{ or }2.
\]
Here $b_0=0$ as before.

Let $o$ be the common projection of $J$ into $V$. Its block positions are denoted $h_A,h_B$. Two facts about $o$ will be used.
\begin{enumerate}
\item Every affine functional $f$ in the supporting argument has $f(o)=1/2$ by the midpoint of the contact of the defining pair.
\item In either triangle all three barycentric coordinates of its $h$ are strictly between zero and $1/2$. Indeed for steps $u,v$ at the first vertex with normalized covectors $n_u,n_v$, the coordinates $p,q$ at the two other vertices satisfy
\[
                    p+cq=q+dp=\tfrac12,\qquad
                 c=n_u(v),\quad d=n_v(u),\quad 0<c,d<1.
\]
Solving gives $p,q$ strictly between zero and $1/2$. Use any vertex as first vertex.
\end{enumerate}

Choose $\lambda,\mu\ge0$ summing to one and $s\in\R$ such that
\begin{equation}\label{Paired_Signs:path}
 \lambda z_x+\mu z_y=s z_o,\qquad
          t=\lambda-s/2\ge0,\quad r=\mu-s/2\ge0 .
\end{equation}
Now $\alpha_i,\beta_j$ denote the barycentric arrays of $\lambda x+\mu y-s o$ in the sense of taking the same linear combination of the three respective barycentric arrays. In each block the array sums to $t+r$.

\begin{lem}\label{Paired_Signs:num2}\label{Paired_Signs:estimate}
Suppose $t\ge r$. There are $j$, $X\in\{x,x'\}$ and $Y\in\{y,y'\}$, independent of $i$, such that for the functional of \eqref{Paired_Signs:strict} on $X$ and $g=a_i+b_j$ we have
\begin{equation}\label{Paired_Signs:choice}
       t+\mu f(Y)
         =\lambda f(X)+\mu f(Y)-s f(o)
         \ \le\ \sum_l\alpha_l U_l+t S .
\end{equation}
Here $U,W,R,S$ have the same conventions as at the beginning of the proof. In particular $U_i=W_j=0$.
\end{lem}
\begin{proof}
If $\beta_2\le t$, take $j=0,X=x,Y=y$. Then $W_1\le W_0=0$, giving the bound. If $\beta_2>t$, take $j=2$ and choose between the following two options.
\begin{itemize}
\item For $X=x$ take $Y=y'$. Then $W_0\ge W_1$, and the $B$ contribution to the middle expression of \eqref{Paired_Signs:choice} is
\[
          (\beta_0-\mu)W_0+(\beta_1+\mu{\bf1}_{k=1})W_1 .
\]
The coefficient sum is at most $t+r-\beta_2\le t$. Thus this option works if $\beta_0-\mu\le t$.
\item For $X=x'$ take $Y=y$ if $k=1$, and $Y=y'$ if $k=2$. Then $W_1\ge W_0$, and the contribution is
\[
          (\beta_0-\lambda-\mu{\bf1}_{k=2})W_0+
                    (\beta_1+\lambda)W_1 .
\]
The same sum bound holds. This option works if $\beta_1+\lambda\le t$.
\end{itemize}
At least one option works since the two tested coefficients sum to $2t-\beta_2$. This proves the lemma.
\end{proof}

Let $M=\max(t,r)>0$, $m=\min(t,r)$. For all three indices $i$ we must have
\begin{equation}\label{Paired_Signs:min}
                      \sum_{l\ne i}\max(\alpha_l,0)>M .
\end{equation}
For $t\ge r$ this follows from \eqref{Paired_Signs:choice} and $R+S<1$. For $t<r$, exchange $x,y$ and if necessary the labels $1,2$ of $B$. Since $\sum\alpha_i=M+m$, there are just two possibilities.
\begin{enumerate}
\item All $\alpha_i$ are positive and each is strictly less than $m$.
\item One $\alpha_i$ is negative and each of the other two exceeds $M$.
\end{enumerate}
Indeed if a coordinate is nonpositive then each of the other two must exceed $M$ by \eqref{Paired_Signs:min}, making the first strictly negative.

Follow a continuous path in \eqref{Paired_Signs:path}. For $z_o\ne0$ start at the endpoint of the weight interval giving weight one to the site of sign opposite $z_o$. Then $s<0$. Move linearly toward the other endpoint with $s$ determined by the equation, stopping when first $m=0$. Such a point is reached because the other endpoint would have $s>0$ and one weight zero. For $z_o=0$, fix the unique weights canceling the transverse coordinate and increase $s$ from a sufficiently negative number until $m=0$.

Initially each $\alpha_i<M$. For $z_o\ne0$ this follows from the site bound of one and the strict upper bound of $1/2$ at $h_A$. For $z_o=0$ the latter strict bound suffices for sufficiently negative $s$. Thus the first alternative holds. Since a zero coordinate is impossible while $M>0$, that alternative persists until the end. This forces $M=m=0$ at the end, as otherwise the first alternative is impossible and continuity precludes the second one. Consequently all $\alpha_i$ tend to zero. At this endpoint
\[
                 s=1,\qquad \lambda=\mu=\tfrac12,\qquad
                  x_A+y_A=2h_A .
\]
Apply Lemma~\ref{Paired_Signs:estimate} at the endpoint. It supplies fixed $X,Y,j$ such that for each $i$ the supporting functional for $X$ against $a_i+b_j$ has $f(Y)=0$. By transfer at this minimum,
\[
                      X+Y-a_i-b_j\ \in D \qquad (i=0,1,2).
\]
These three sites are exterior since the $A$ position $2h_A-a_i$ has negative barycentric coordinate at $i$. They are paired in $A$. Since $t=r=0$ and $s=1$, their common transverse coordinate is $z_x+z_y=2z_o$ by \eqref{Paired_Signs:path}. If $z_o=0$, this contradicts the strictness proved for exterior sites. Otherwise their sign is opposite to that of one of $x,y$, contradicting the argument for pairs in different blocks.

\subsection{The four-face}\label{Paired_Signs:ss3}
Finally suppose all exterior sites have the same sign. There is at least one such site because the four grid covectors alone cannot give pointed full-dimensional tile cones in the transverse five-space. Choose a short displacement from a relative interior point of $J$ along the common kernel of the grid covectors, with opposite sign. No exterior tile covers this displacement. Indeed for each exterior site use the functional in the last paragraph of the proof of strictness above, whose transverse term has strictly positive value at that exterior site. Its tile is on the side of the contact hyperplane in the direction of increasing functional.

Thus some grid tile must cover the displaced point, and every one does, since each tight grid facet remains tight along the displacement and the grid is connected by these facets. The face with this point in its relative interior gives a proper dual face with exactly these nine sites. Its dimension is four by the four independent normals. The only edges are the row and column edges, since all other pairs have genuine square contacts. At each grid site the four facet inequalities separate into the two triangle factors, so its transverse fan is the product fan. This proves the four-face assertion and completes Theorem~\ref{Paired_Signs:sign}. \hfill$\square$

\subsection{Recognizing the product of two triangles}\label{sec:Replacement_Prisms}
\noindent Consider nine sites $A+B$ of a dual five-cell $D$, with $A$ and $B$ the vertex sets of triangles. Assume that every row and column is an actual triangle and all nine products of sides are actual squares. For each side of $A$ the sum of its endpoints with $B$ gives six sites, and similarly with $A,B$ interchanged. A candidate prism is the corresponding product of an edge and a triangle on these six sites.

\begin{lem}\label{Replacement_Prisms:num1}\label{Replacement_Prisms:closure}
If all six candidate prisms are genuine then the grid is a genuine product of two triangles in $D$.
\end{lem}
\begin{proof}
These six prisms and their subfaces form a subcomplex $K$ of the boundary four-sphere of the dual cell, with exactly the incidences of $\partial(A\times B)$. Indeed each is a prism with the indicated vertex set and facet steps, and the common faces are determined by the common sites. Every old pair of vertices has contact dual either a vertex, an edge or a square in this complex. In particular a pair differing in both coordinates cannot be an edge. We use here the common-face property of actual dual cells, obtained by taking primal carriers in the face-to-face tiling.

Thus $K$ is an embedded three-sphere and its complement in the four-sphere has two components by Alexander duality. A site outside $K$ in one component and a site outside it in the other have contact dual equal to all of $D$. Indeed if a proper dual face contained both, its interior would be disjoint from $K$ and they could be joined through that interior. Such two sites must therefore be opposite under the central symmetry of $D$, since their primal contact equals $J$. If both components contain sites, there is exactly one on each side, by uniqueness of the opposite site. The central symmetry then preserves the nine old sites as a set. This is impossible because their projection to either block has convex hull a triangle.

One component therefore contains no sites. It contains an interior point of some four-face since the lower-dimensional faces have empty interior in the boundary sphere. Every vertex of that four-face belongs to $K$, since any other vertex could be reached from the interior without meeting $K$. At each vertex of the four-face, the transverse pointed four-dimensional cone requires at least four walls. Only the four steps in the two rows of coordinate directions are possible among grid sites. Thus all are present at each such vertex, giving the entire grid by connectivity. Their wall covectors separate into the two independent pairs of coordinate systems, so the transverse fan is the product fan, proving the assertion.
\end{proof}

\section{Angular restrictions on a grid}\label{sec:Angular_Grid}
\noindent We compare the supports from paired layers of a complete grid of nine sites and use a tile covering a specified ray. There is no bound on the number of other sites.

\subsection{Statement}\label{Angular_Grid:ss1}
Let $D=\D(J)$ be a dual five-cell. A complete grid is a set $G=A+B$ of nine distinct sites with both $A,B$ triangles, all six rows and columns actual dual triangles, and all nine products of sides actual dual squares. Call a side $ij$ of $A$ genuine if $\{i,j\}+B$ is the indicated triangular-prism dual three-face, and use the analogous definition in $B$. The grid is mixed if every one of its nine squares belongs to a triangular prism of each of its two axes. The grid itself is genuine if it is the indicated product of triangles as an actual dual four-face.

\begin{thm}\label{Angular_Grid:num1}\label{Angular_Grid:main}
In a dual five-cell without a cubical three-face, every mixed complete grid is genuine.
\end{thm}

We use the following preliminary facts. All six genuine sides suffice by the boundary lemma of \S\ref{sec:Replacement_Prisms}. If a side of $A$ is missing, the mixed condition supplies a pair of exterior sites differing by this side displacement. Indeed a prism of this axis over a grid square has a third pair of sites, and the only possibility for this pair inside the grid gives the candidate prism itself. A site outside $G$ is called exterior. A prism supplying such a pair is called a replacement prism.

\subsection{Coordinates and a fixed negative site}\label{Angular_Grid:ss2}
Suppose the grid fails to be genuine. Work in the transverse five-space $V=\R^d/\lin(J-J)$, and let $o$ be the image of $J$. We use actual sites for incidence statements and omit projection bars in calculations. Each triangle gives its step plane a scalar product under which the three facet normals restrict to positive multiples of the corresponding steps. Indeed normalize the directed normals to sum to zero cyclically. Their midpoint equations give symmetry, and the two mixed evaluations at a vertex are positive and strictly below the two diagonal evaluations, giving positive definiteness. The translated facet copies show that the covectors annihilate steps of the other block. Thus the two planes together with the common kernel line of these four independent normals give a direct sum. Write $z$ for the last coordinate, zero on the grid. The block positions of $o$ are the circumcenters $h_A,h_B$ of the two triangles.

By Theorem~\ref{Paired_Signs:num1} all exterior heights are nonzero and, after orienting $z$, all exterior sites paired on any grid step have positive height. Both signs occur. Write $K_s$ for the closed cone of displacements at a relative interior point of $J$ in the tile at $s$, projected to $V$. These cones form a complete fan.

For two distinct sites $a,s$ use a covector $g$ exposing their common contact in the tile at $a$, directed toward $s$. It vanishes on the direction space of $J$, is nonpositive on $K_a$, nonnegative on $K_s$, and satisfies
\[
 g(s+a-2o)=0,\qquad
                  g(a)\le g(t)\le g(s)\quad(t\in D).
\]
Indeed the midpoint is the center of the contact, and the opposing support planes attain the width of the centered tile on the difference $s-a$. Both cone inequalities are strict outside $K_a\cap K_s$ in the respective cones. A further minimizing site $t$ supplies the site $s+t-a$ by translation of the contact, as in \S\ref{Paired_Signs:ss1}. For a grid anchor $a$ and exterior $s$, the maximum strictly exceeds all grid values. Otherwise the same transfer at a maximizing grid site would make $s$ belong to the contact dual of two grid sites, which consists only of grid sites.

Neither vertical ray belongs to an old cone $K_a$, $a\in G$. If one did, it would preserve the tight old edge equalities and propagate to all old cones. For any exterior $s$ there is a grid anchor whose exposing covector toward $s$ has last coefficient strictly of the sign of $z_s$. Indeed choose a vertex with positive barycentric coordinate for the projection of $s$ in each block. Every coordinate there is at most one, with equality only at the corresponding vertex, by the strip bounds \S\ref{Paired_Signs:ss1}. Thus in each block the sum of the positive parts of the other two coordinates is less than one. A horizontal functional minimized at this anchor cannot evaluate on $s$ above its grid maximum. The strict maximum just proved forces the claimed sign. Since both signs occur, this excludes each vertical ray from at least one old cone.

Fix a tile $y$ covering the negative vertical ray. It is exterior, and the preceding sign test shows $z_y<0$. In particular it is unpaired in either block. \emph{Every} exposing support toward $y$ from an old anchor has strictly negative last coefficient, by the strict cone inequality on this ray. This choice of $y$ is unchanged by renaming the vertices of $A$ or translating the grid origin to a different grid vertex.

\subsection{A paired layer}\label{Angular_Grid:ss3}
Take a side with an exterior pair and write
\[
             A=\{0,e,d\},\qquad B=\{0,b_1,b_2\},\qquad x,x+e\in D\setminus G.
\]
Here $d$ also denotes a step of $A$ when used as a vector. Normalize $z_x=1$. Write
\[
\begin{gathered}
 E=|e|^2,\quad \alpha=e\cdot d/E\in(0,1),\quad
 v=d-\alpha e,\quad |v|=1,\\
 2h_A=e+H v,\quad H=1-\alpha(1-\alpha)E\in(0,1),\\
 x=(p v,X,1),\qquad y=(\sigma e+u v,Y,z_y).
\end{gathered}
\]
The length of $v$ fixes the scale in $A$. The formulas for $h_A$ and $H$ follow from the circumcenter equations, with positivity by acuteness. The $e$ strip puts $x$ on its lower wall and $0<\sigma<1$ by absence of partners for $y$. The $d$ strip at $x,x+e$ gives $0\le p\le H$. To see $u>H-1$, take the sum of the strict lower bounds $d\cdot y_A>0$ and $(d-e)\cdot(y_A-e)>0$ with weights $1-\alpha$ and $\alpha$.

\begin{lem}\label{Angular_Grid:num2}\label{Angular_Grid:support}
For each $b\in B$ there is a covector $f_b$ nonpositive on $K_b$, minimized on the site set at $b$, maximized at $x$ with larger value, satisfying
\[
       f_b(x+b-2o)=0,\qquad f_b(e)=0,\qquad f_b(v)\ge0,\qquad f_{b,z}>0 .
\]
It also has these properties from $e+b$ to $x+e$ in place of $b$ to $x$.
\end{lem}
\begin{proof}
The lower layer for the step $e$ is a proper dual face containing $B$ and $x$. Its sites are the tiles containing $J$ and $J-e$, by the facet pairing, so one can take the smallest primal face containing both. This also gives the upper layer by translation. On the lower layer use a local scaling, available since its order is at most four. In order four use \cite[Section~5]{I}, \cite[Section~6]{I} and \S\ref{sec:Five_Cell_Charts} according to its three-faces. Integrating the scaled normals gives covectors $F(s)$ normalized by $F(0)=0$. Take $f_b=F(x)-F(b)$. By the convex representation in \cite[Lemma~7.2]{I} this is a nonnegative combination of incident edge covectors from $b$ within the face, and its negative has the corresponding property at $x$. Hence it gives the two cone inequalities, and supporting hyperplanes through $J$ on opposite tiles. This yields the strict difference of the extrema and the midpoint identity. All the covectors annihilate $e$ since the primal face contains $J,J-e$. The same cone inequalities at the translates follow by translating the incident edges. Testing $d+b$ at the minimum gives $f_b(v)\ge0$.

The differences $f_b-f_{b'}$ involve only $B$ normals, so the last coefficient is common. Choose $b$ with positive barycentric coordinate for $X$. The $A$ coordinate of $x$ at zero is $1-(1-\alpha)p>0$. By the positive-coordinate argument above the horizontal part, if nonzero, takes a value at $x$ strictly less than its grid maximum. If zero, use the strict difference between $x$ and $b$. This proves positivity of the last coefficient.

There is also a useful precise normalization. Write $f_b$ after division by its last coefficient as
\begin{equation}\label{Angular_Grid:norm}
                     (C_x v,(X-b)/Z_x,1),\qquad C_x\ge0,\quad Z_x>0.
\end{equation}
Indeed normalize the lower scaling on $B$ so $F(b)=(0,b,0)$ on that triangle. Scaling symmetry \cite[Lemma~7.2]{I} gives $F(x)(b)=F(b)(x)=X\cdot b$. The identity holds in the five-space because the scaling covectors annihilate the primal direction space for the lower layer. Set $Z_x$ equal to the last coefficient of $F(x)$. If $x$ and $b$ are true facet neighbors the support is their actual directed facet normal up to positive scale.
\end{proof}

\subsection{The angular comparison}\label{Angular_Grid:ss4}
For the rest of this subsection assume all sides of $B$ are genuine.
Set
\[
         w=x+y-2o,\quad W=X+Y-2h_B,\quad r=p+u-H,
              \qquad w_A=(\sigma-1)e+r v .
\]
Choose $b$ maximizing $b\cdot W$ on $B$. Then $W$ is a nonnegative combination of the two outward normal rays to its sides at $b$. Each such ray is realized up to scale as the $B$ component of a displacement to the relative interior of the primal face for the corresponding genuine prism over $A$. Indeed all $A$ equalities are preserved, the side equality is preserved, and the wall toward the third vertex is strictly released. Therefore
\[
                   (0,W,z_B)\in\bigcap_{a\in A} K_{a+b}
\]
for some $z_B$, by adding displacements with nonnegative weights.

For $a\in A$ let $g_a$ expose the contact toward $y$ in the tile at $a+b$. Put $t_a=-g_{a,z}/f_{b,z}>0$ and $L_a=t_a f_b+g_a$. The last coefficient of $L_a$ vanishes, and
\begin{equation}\label{Angular_Grid:test}
          L_a(w)=t_a f_b(y-b)+g_a(x-a-b)\ge0
\end{equation}
by the two midpoint equations and the extremal inequalities. Equation \eqref{Angular_Grid:test} also holds replacing $x$ by $x+e$ and hence $w$ by $w+e$, since $f_b(e)=0$.

\begin{lem}\label{Angular_Grid:num3}\label{Angular_Grid:positive}
Every exterior pair $x,x+e$ satisfies $r>0$ for the fixed site $y$.
\end{lem}
\begin{proof}
Suppose $m=-r\ge0$. Since $u>H-1$ and $p\ge0$, we have $m<1$. We may choose the endpoint zero so that $1-\sigma>\alpha m$. Indeed exchanging endpoints replaces $\alpha,\sigma$ by $1-\alpha,1-\sigma$ and leaves $p,u,H$ unchanged.

Write $\xi=g_0(e)>0$. Equality would give the site $y+e$ by transfer from the second minimum $b+e$, contradicting absence of pairs at $y$. Since $g_0(d)\ge0$, we have $g_0(v)\ge-\alpha\xi$. Both $f_b$ and $g_0$ are nonpositive on $(0,W,z_B)$. Subtracting this displacement and using \eqref{Angular_Grid:test} gives
\[
        0\le L_0(w)\le -(1-\sigma)\xi-m L_0(v)
                 \le -(1-\sigma-\alpha m)\xi<0.
\]
This proves the claim.
\end{proof}

\begin{lem}\label{Angular_Grid:num4}\label{Angular_Grid:same}
If all sides of $B$ are genuine, then at most one side of $A$ is missing.
\end{lem}
\begin{proof}
First there is no exterior row $x+A$. Indeed the $A$ position of $x$ would be zero by the two independent strip equalities. Apply Lemma~\ref{Angular_Grid:positive} using each of the three sides of $A$, translating the origin to an endpoint as needed. Each time $p=0$, so $u>H$. The numbers $u$ and $H/2$ are, respectively, the barycentric coordinates of $y_A$ and $h_A$ at the vertex opposite the chosen side. Thus the three coordinates of $y_A$ sum to more than two, a contradiction.

Suppose two sides $0e,0d$ are missing. Fix any side $bc$ of $B$. Over the corresponding old squares take replacement prisms with axes $e,d$ respectively. Take displacements $S_e,S_d$ to the relative interiors of their primal faces. Both preserve the $bc$ equality and strictly release the wall toward the third vertex of $B$. Consequently they can be positively scaled to have the same $B$ component $R$. They have the form
\[
                  S_e=(-t_e v_e,R,z_e),\qquad S_d=(-t_d v_d,R,z_d),
                    \qquad t_e,t_d>0.
\]
Here $v_e,v_d$ are unit normals in the $A$ plane pointing into the triangle from the two sides, in one fixed scale of that plane. Their inner product is strictly negative by acuteness. The signs follow because each displacement preserves its axis equality and strictly releases the old wall to the third vertex.

For the first prism let $x,x+e$ be its exterior sites, $x$ adjacent to $b$. The normal from $b$ to $x$ has the form $(C v_e,T,1)$ with $C\ge0$ by Lemma~\ref{Angular_Grid:support}, allowing any common positive scale of the height coordinate. It vanishes on $S_e$ and is strictly negative on $S_d$. Indeed the second prism cannot contain $x$. If it did, $x$ must be its exterior site adjacent to $b$, since the other is a square diagonal from $b$. This gives the forbidden row $x+A$. Thus
\[
                   z_e=C t_e-T(R),\qquad
                  z_d<C t_d\,v_e\cdot v_d-T(R)\le -T(R).
\]
This implies $z_e>z_d$, and reversing the roles gives the opposite inequality.
\end{proof}

\begin{lem}\label{Angular_Grid:num5}\label{Angular_Grid:one}
If $0d$ is a genuine side, then
\[
                    n_d(y)> n_d(e),\qquad n_d(t)=d\cdot t_A/|d|^2 .
\]
In addition $g_d(e)>0$ for every exposing support chosen above.
\end{lem}
\begin{proof}
Since $r>0$, the displacement toward the relative interior of the primal face for the prism on $0d$ can be chosen with $A$ component $-r e/(\alpha E)+r v$. This is perpendicular to $d$ and points strictly away from $e$. Its $B$ component vanishes. Add it to $(0,W,z_B)$ to obtain
\[
          R=\left(-\frac{r}{\alpha E} e+r v,W,z_R\right)
                \in K_b\cap K_{d+b}.
\]
We have $f_b(R)\le0$ and $g_0(R),g_d(R)<0$, since the relative interior of the prism's primal face is outside the tile at $y$. Thus for $a=0,d$ we have
\[
           0<L_a(w-R)=
                        \left(\sigma-1+\frac{r}{\alpha E}\right)g_a(e).
\]
The factor in parentheses is positive by $g_0(e)>0$, and hence $g_d(e)>0$. Equivalently $p+u+\alpha E\sigma>H+\alpha E=|d|^2$. This says $n_d(x)+n_d(y)>1$. The strip at $x+e$ gives $n_d(x)+n_d(e)\le1$, proving the claimed inequality.
\end{proof}

\begin{proof}[The case of missing sides in just one block]
By Lemma~\ref{Angular_Grid:same} at most one side is missing. 
If just $0e$ is missing, both $0d$ and $ed$ are genuine. Lemma~\ref{Angular_Grid:one} gives $g_d(e)>0$. Apply the same lemma exchanging the endpoints of $0e$. The maximizing vertex $b$ is unchanged, and we may use the very same exposing support from $d+b$ to $y$. We obtain $g_d(-e)>0$, a contradiction.

The case of no missing side follows from the boundary lemma of \S\ref{sec:Replacement_Prisms}.
\end{proof}

\subsection{Missing sides in both blocks}\label{Angular_Grid:ss5}
This case does not assume any of the remaining sides genuine. Write $A=\{0,e,d\}$ and $B=\{0,f,b\}$ with missing sides $0e,0f$. A replacement of axis $e$ through the square of these sides gives a pair $x,x+e$, with $x$ adjacent to zero. Similarly we obtain a pair $x',x'+f$ from a replacement of axis $f$.

\begin{lem}\label{Angular_Grid:num6}\label{Angular_Grid:height}
For any exterior pairs $x,x+e$ and $a,a+f$ whose lower sites $x,a$ form genuine squares with $0,e$ and $0,f$ respectively, their heights are distinct. If $z_x<z_a$, then the $B$ position of $x$ has negative barycentric coordinate at $b$. If $z_x>z_a$, then the $A$ position of $a$ has negative coordinate at $d$.
\end{lem}
\begin{proof}
The six outgoing steps
\[
                       x,\ e,\ b,\ d,\ f,\ a
\]
are distinct since no exterior site is paired in both blocks by Theorem~\ref{Paired_Signs:num1}. They give consecutive genuine squares. By the six-position comparison of Section~\ref{sec:A7_Hand} there is a relation
\[
                 \lambda x+\kappa e+\gamma b
                   =\delta d+\epsilon f+\phi a
\]
in the transverse space with positive coefficients, in one of the orders
\[
   \lambda>\epsilon>\gamma>\phi>\kappa>\delta,\qquad
   \phi>\kappa>\delta>\lambda>\epsilon>\gamma .
\]
The last coordinate gives $\lambda z_x=\phi z_a$. In the first case the $b$ coordinate of $x$ is at most $(\phi-\gamma)/\lambda<0$, using the upper bound one on the $b$ coordinate of $a$. In the other case the $d$ coordinate of $a$ is at most $(\lambda-\delta)/\phi<0$.
\end{proof}

Exchange blocks if needed so $z_x<z_{x'}$. Thus the $B$ position of $x$ is outside $B$ across $0f$. Now take a replacement prism of axis $f$ on the square with the \emph{other} side $0d$ of $A$. Write $a,a+f$ for its exterior sites, with $a$ adjacent to zero. Both $a$ and $x'$ form the squares required in Lemma~\ref{Angular_Grid:height}. Here $a$ is unrelated to the earlier negative tile $y$.

Use the previous coordinates on $A$ and corresponding ones on $B$,
\[
\begin{gathered} F=|f|^2,\qquad \beta=f\cdot b/F,\qquad w=b-\beta f,\qquad |w|=1,\\
      2h_B=f+Lw,\quad L=1-\beta(1-\beta)F . \end{gathered}
\]
Write
\[
\begin{gathered}
                 x=(p v,X,z_x),\quad X=\sigma f+u w,\qquad
                 a=(Y,q w,z_a),\quad Y=s e+t v,\\
              0\le p\le H,\quad 0\le q\le L,\quad
              0<\sigma,s<1,\qquad u<0.
\end{gathered}
\]
The bounds on $p,q$ are from the paired strips as before. The strict inequalities on $\sigma,s$ follow since equality would supply a pair in both blocks. The last inequality is precisely the negative $b$ coordinate just obtained.

Apply \eqref{Angular_Grid:norm} in the two paired layers to the actual edges from zero to $x$ and $a$. Their actual facet normals normalized on the same vertical direction are
\[
              N_x=(C_x v,X/Z_x,1),\qquad
              N_a=(Y/Z_a,C_a w,1),
        \qquad C_x,C_a\ge0,\quad Z_x,Z_a>0 .
\]
The height coordinate may have any one fixed positive scale here, since dividing both normals by their respective last coefficients accounts for this choice.

Take a displacement to the relative interior of the primal face for the second replacement prism, with sites $0,d,f,d+f,a,a+f$. Its form after positive rescaling is
\[
                    S=\left(v-\frac{e}{\alpha E},-k w,\zeta\right),
                              \qquad k>0.
\]
Indeed the $0d,0f$ walls are preserved and the $e,b$ walls strictly released. We have $N_a(S)=0$ and $N_x(S)<0$. The latter holds since $x$ cannot be one of the two exterior sites of this prism, by the prohibition on pairs in both blocks. Subtraction yields
\begin{equation}\label{Angular_Grid:key}
        C_x<\frac{t-s/\alpha}{Z_a}-k\left(C_a-\frac{u}{Z_x}\right)
                           <\frac{t}{Z_a}.
\end{equation}
In particular $t>0$, so Lemma~\ref{Angular_Grid:height} applied to $x,a$ forces $z_a>z_x$.

The true square on $0,f,a,a+f$ gives $N_x(a+f)<N_x(x)$. Indeed equality would force $x$ to belong to this square contact by transfer. Expanding gives
\begin{equation}\label{Angular_Grid:strip}
       0<N_x(x-a-f)= C_x(p-t)+z_x-z_a
              -\frac{\sigma(1-\sigma)F+u(q-u)}{Z_x}.
\end{equation}
The numerator in the fraction is nonnegative. The two lower strip bounds on $X$ for the steps $b$ and $b-f$ give
\[
     -u\le F\min\{\beta\sigma,(1-\beta)(1-\sigma)\}
        \le F\sigma(1-\sigma).
\]
For the second inequality use the first entry if $\sigma\le 1-\beta$ and the second otherwise. The same choice gives
\[
 -u\le F\min\{\beta\sigma,(1-\beta)(1-\sigma)\}
       \le F\beta(1-\beta)=1-L.
\]
Thus $0<q-u\le L+(1-L)=1$, and $(-u)(q-u)\le -u\le F\sigma(1-\sigma)$ as required. Since $z_a>z_x$, equation \eqref{Angular_Grid:strip} implies $t<p\le H$.

Finally the two midpoint equations at zero read
\[
\begin{split}
 z_x-2z_o&=C_x(H-p)+\frac{\sigma(1-\sigma)F+u(L-u)}{Z_x},\\
 z_a-2z_o&=C_a(L-q)+\frac{s(1-s)E+t(H-t)}{Z_a}.
\end{split}
\]
Substituting their difference in \eqref{Angular_Grid:strip} gives
\[
 0< \left(C_x-\frac{t}{Z_a}\right)(H-t)
            +\left(\frac{u}{Z_x}-C_a\right)(L-q)
                -\frac{s(1-s)E}{Z_a}.
\]
This is impossible by \eqref{Angular_Grid:key}, $t<H$, $u<0$, and $q\le L$. There cannot be missing sides in both blocks. Together with the case treated in \S\ref{Angular_Grid:ss4}, this proves Theorem~\ref{Angular_Grid:main}. \hfill$\square$

\section{The tetrahedron layer in a dual five-cell}\label{sec:Tetrahedron_Complement}
\noindent We consider the case in which one triangle is repeated at the four vertices of a tetrahedron. No bound on the number of other sites is required. First, the interpolation from Section~\ref{sec:Paired_Signs} forbids all exterior pairs parallel to steps of the triangular factor. Second, connectedness of a complement forces every missing triangle product to have the same coefficient in a filling of the tetrahedron circulation.

\subsection{Statement}\label{Tetrahedron_Complement:ss1}
Let $D=\D(J)$ be a dual five-cell in the canonical face-to-face lattice tiling of a parallelohedron, with $A=\{0,e,f\}$ a genuine dual triangle and $T=L_{ef}=\{p_1,p_2,p_3,p_4\}$ the joint lower layer of its two indicated steps. Suppose $T$ is a genuine tetrahedron. Thus all twelve old sites $A+T$ occur. Call all other sites exterior. Write $T_i=T\setminus\{p_i\}$.

\begin{thm}\label{Tetrahedron_Complement:num1}\label{Tetrahedron_Complement:main}
Let $C$ be an oriented real circulation on the tetrahedron graph. Suppose that for each edge of nonzero coefficient the three products with sides of $A$ are actual squares in $D$, each belonging to a triangular prism of each of its two axes. Then the product cycle $\partial A\times C$ is a linear combination of the product cycles $\partial A\times\partial T_i$ for which $A+T_i$ is a genuine product four-face of $D$.
\end{thm}
Neither genuine squares on unused edges nor any restriction on the affine dimension of the actual sites is assumed.

\subsection{Excluding both kinds of pairs}\label{Tetrahedron_Complement:ss2}
Work in $V=\R^d/\lin(J-J)$ and suppress projection bars. The projected triangle and tetrahedron steps span complementary spaces, since each factor's edge normals annihilate the other steps by translation. On their own steps the evaluations have ranks two and three respectively. Indeed the four sites of the tetrahedron remain affinely independent in their own transverse quotient. Otherwise they would be four planar antipodal points, hence a parallelogram by Section~\ref{sec:Square_Links}, in contradiction with strict intermediacy of both other vertices on the strip of any edge. The incident edge normals span the dual of this quotient by pointedness, so their evaluations on the three steps have rank three. The same reasoning applies to the three sites and two steps of the triangle. Each exterior site has a triangle projection different from all three vertices, since at such a position the strip equalities would pair it over all three and give an additional site in $L_{ef}$. In a triangle block every barycentric coordinate is at most one, with equality only at the corresponding vertex, by the two-strip test detailed below.

Let $\xi$ be the tetrahedron barycentric array of an exterior site. Then
\[
                     \sum_{j\ne i}\max(\xi_j,0)>1
                            \qquad\text{for every } i .
\]
Indeed choose a triangle vertex $a$ of positive coordinate for the site. Take an exposing support for the contact, minimized at $a+p_i$ and maximized at the site. Its triangle part is nonconstant, since otherwise all three triangle copies over $p_i$ would be minima. Transfer would give all three copies of the exterior site, forcing its triangle position to be $a$. A nonconstant linear form minimized at $a$ has value at the exterior projection strictly below the triangle maximum, since the other positive coordinates total less than one. Thus the tetrahedron part exceeds its tetrahedron maximum. Normalize its values at the four vertices to range from zero to one, with zero at $p_i$, to get the claim.

Consequently there is a negative coordinate. Either there are three positive entries or two. With three, the positive entries are all below one by the strips starting at the negative vertex. The index of the negative entry is common to all sites of this type. Indeed if $k$ is that index and $i$ is any other, writing $r,s\in(0,1)$ for the strip evaluations at the remaining $j,l$ from $p_k$ toward $p_i$ gives $\xi_i+r\xi_j+s\xi_l\le1$. Both $\xi_j,\xi_l$ exceed $1-\xi_i$, so $r+s<1$. Reversing the strip would make the same inequality impossible.

With two positives $a,b$ at indices $i,j$, both exceed one. The others must both be negative, since a zero would violate a strip from the remaining negative vertex to a positive one. Denote their magnitudes by $c,d$ at $k,l$. Then $a+rb-sd\le1$ with the same strip notation. Since $d=a+b-1-c$, this gives $(r-s)b\le -(1-s)(a-1)-sc<0$. Thus the partition $ij\mid kl$ is common to all such sites, since a different partition would reverse the strict comparison on an edge crossing both partitions. Also $d>a-1$ and likewise for all four comparisons, so
\[
                        \max(a,b)-1<c,d<\min(a,b).
\]
A tetrahedron step raises one coordinate by one and lowers another by one. It cannot preserve the first type or send the first to the second, by the bounds and the fixed negative index. Between two sites of the second type their signs must agree by the common partition and the two unchanged entries. Raising a positive entry violates the lower bound on an unchanged negative magnitude, and increasing a negative magnitude violates the upper bound from an unchanged positive. These arguments rule out a tetrahedron step between exterior sites. Pairing with an old site is impossible because the triangle positions differ.

Thus every exterior site is strictly intermediate on every tetrahedron strip by facet pairing. In particular two sites of which one is exterior cannot have tetrahedron projections differing by an edge of $T$, since that difference attains the full strip width. The cell $D$ cannot be centrally symmetric, because inversion would preserve the old sites, characterized by the tetrahedron pairs, and their triangle projection is not centrally symmetric.

\begin{lem}\label{Tetrahedron_Complement:num2}\label{Tetrahedron_Complement:noA}
No exterior site has a partner at a side step of $A$.
\end{lem}
\begin{proof}
Suppose otherwise. By translating the triangle origin and relabeling, take exterior partners $x,x+e$. The tetrahedron projection is unchanged by this relabeling. Choose an index $k$ with $\xi_k(x)<0$, writing $\xi_k$ for the affine tetrahedron barycentric coordinate at $p_k$. Set $B=T_k$, $y=p_k$. We work with the nine sites $A+B$ and the two pairs
\[
                  x,x+e,\qquad y,y+e,\qquad
                  z=\xi_k,\qquad z_x<0<z_y=1 .
\]
For this argument we do not need the diagonal contacts of the nine-site array to be squares.

Use the two triangle planes of $A,B$ and the common kernel line of their normals as the three summands of our affine coordinates, with an origin at a grid site. This is a direct sum as in \S\ref{Paired_Signs:ss1}, since on two incident steps in each plane their own normalized normals have diagonal evaluations one and off-diagonal evaluations strictly between zero and one. Thus $z$ is the final coordinate after scaling the line. For every site each barycentric coordinate within either triangle block is at most one. Indeed the strip bounds for two steps at a vertex give $u+a v\ge0$ and $b u+v\ge0$ for the two other coordinates with $0<a,b<1$. Taking positive weights $1-b,1-a$ gives $u+v\ge0$, with equality forcing both $u,v$ to vanish. For the image $o$ of $J$ every triangle coordinate in either block is strictly between zero and one half, by the two midpoint equations $u+a v=b u+v=1/2$ using any vertex as origin.

Let $X,Y$ be chosen respectively from the two pairs, in either order. For any anchor $g=a_j+b_i$ in the nine-site array, take an affine support $\ell$ with minimum $0$ at $g$ and maximum $1$ at $X$, exposing the contact in tile $g$. Then $\ell(o)=1/2$ by the midpoint identity. We have the important strict inequality
\begin{equation}\label{Tetrahedron_Complement:strict}
                              \ell(Y)>0 .
\end{equation}
Indeed another minimum at $Y$ would give $X+Y-g$ as a site by contact transfer, as in \S\ref{Paired_Signs:ss1}. Its tetrahedron position differs from that of the exterior member of $X,Y$ by $p_k-b_i$, impossible by the tetrahedron strip. This argument works for both orders, without needing strictness of the support maximum relative to all nine sites.

For completeness we give the interpolation. Choose parameters
\[
 \lambda,\mu>0,\quad\lambda+\mu=1,\quad
        \lambda z_x+\mu z_y=s z_o,\qquad
                 t=\lambda-s/2\ge0,\quad r=\mu-s/2\ge0 .
\]
Take the linear combination with coefficients $\lambda,\mu,-s$ of the barycentric arrays of $x,y,o$, respectively. Write $\alpha_i$ for the resulting entries in $B$ and $\beta_j$ for those in $A$, using the order $0,e,f$ indexed by $0,1,2$. Each array sums to $t+r$. We claim
\begin{equation}\label{Tetrahedron_Complement:omit}
                 \sum_{l\ne i}\max(\alpha_l,0)>\max(t,r)
                       \qquad\text{for every }i .
\end{equation}
By exchanging the roles of the two pairs and their weights we may assume $t\ge r$, so $X$ comes from $x,x+e$ and $Y$ from $y,y+e$ in the relabeled notation. Fix $i$. Write $\ell$ on the grid as $U_l+W_m$ at $b_l+a_m$, with $U_i=W_j=0$. All entries are nonnegative and $R+S\le1$ for their respective maxima $R,S$. Choose $j,X,Y$ so that
\[
                 t+\mu\ell(Y)
                =\lambda\ell(X)+\mu\ell(Y)-s\ell(o)
                       \le\sum_l\alpha_l U_l+t S .
\]
Indeed the vertical part cancels. If $\beta_2\le t$ use $j=0,X=x,Y=y$. Since the maximum at $x$ implies $W_1\le W_0=0$, the $A$ contribution is at most $tS$. Otherwise take $j=2$. With $X=x,Y=y+e$ the contribution is
\[
                     (\beta_0-\mu)W_0+(\beta_1+\mu)W_1 ,
\]
where $W_0\ge W_1$. With $X=x+e,Y=y$ it is
\[
                     (\beta_0-\lambda)W_0+(\beta_1+\lambda)W_1 ,
\]
where $W_1\ge W_0$. Each coefficient sum is $t+r-\beta_2\le t$. The respective coefficients on the larger entry, $\beta_0-\mu$ and $\beta_1+\lambda$, sum to $2t-\beta_2$, so at least one is at most $t$. Use that choice. This proves the displayed inequality. By \eqref{Tetrahedron_Complement:strict} its left side is strictly greater than $t$, giving \eqref{Tetrahedron_Complement:omit} since $R+S\le1$.

Write $M=\max(t,r)$ and $m=\min(t,r)$. If $M>0$, condition \eqref{Tetrahedron_Complement:omit} forces either all $\alpha_i$ positive and strictly below $m$, or one negative and both others strictly above $M$. Indeed a nonpositive coordinate forces each other coordinate to exceed $M$, hence the first is strictly negative. If $M=0$, the $\alpha_i$ cannot all be zero, by \eqref{Tetrahedron_Complement:omit}.

For $z_o\ne0$ start near the endpoint giving unit weight to the site of sign opposite $z_o$, with both weights positive. At that endpoint $s<0$ and all $\alpha_i<M$ by the strict bound of one half at $o$ and the site bound of one. These inequalities persist nearby. Move the weights continuously toward the opposite endpoint with $s$ fixed by their equation, stopping when $m$ first reaches zero. It does so before the opposite endpoint since there $s>0$ and one weight vanishes. For $z_o=0$ keep the unique positive weights canceling the vertical component, and increase $s$ from a sufficiently negative value until $m=0$. The same initial strict inequalities hold by the one-half bound. In either case the all-positive alternative persists until $m=0$, since a zero coordinate is impossible at $M>0$. Hence all $\alpha_i$ tend to zero. This contradicts \eqref{Tetrahedron_Complement:omit} at the endpoint, where both weights are still positive.
\end{proof}

\subsection{The complement of the old faces}\label{Tetrahedron_Complement:ss3}
Let $\mathcal O$ consist of the proper faces of $D$ all of whose sites are old. Regard it as a subcomplex of the boundary four-sphere. Every such face is a product of simplex faces of $A,T$. Indeed if it contains vertices in distinct rows and columns, it contains the opposite corners of the corresponding rectangle by equality of contact midpoints. Closure under these completions gives a full subarray. Its only possible edges are the factor edges, since diagonals have repeated midpoints. All factor edges occur because their original facets translate. At each vertex the transverse cone is therefore cut out by precisely the two independent systems of factor inequalities. These are the corresponding simplex fans on the two factors, since the row and column simplex faces are genuine translates. Thus the fan and the incidences are the product, with dimension the sum of the factor dimensions. This also identifies $\mathcal O$ with a subcomplex of
\[
                     K=\partial(\Delta^2\times\Delta^3)
\]
using the old labels. The entire twelve-site array has dimension five by its factor normals and cannot be a proper face.

The complement of $\mathcal O$ in $\partial D$ is connected or empty. Each point outside $\mathcal O$ can be joined to an exterior vertex of its carrier through the carrier's relative interior. Every two exterior sites lie in a common proper face, since otherwise their contact dual is $D$ and makes $D$ centrally symmetric. Thus they too can be joined through the relative interior of such a face. By Alexander duality in the four-sphere \cite{H} and the universal coefficient theorem over $\R$,
\[
                          \widetilde H_3(\mathcal O;\R)=0 .
\]
Applying the same duality to the copy in $K$ shows that $K\setminus\mathcal O$ is connected or empty.

It follows that the missing facets of $K$ are connected by adjacencies across missing three-faces, when there are any missing facets. To see this, join interior points of two missing facets by a path in the open complement. A small piecewise linear perturbation there avoids the two-skeleton and crosses the three-faces transversely. Facets are of two kinds
\[
               F_i=A+T_i,\qquad H_q=q+T,
\]
where $q$ ranges over the three sides of $A$. We use these expressions for formal product faces in $K$. A missing facet is one absent from $\mathcal O$.

\begin{proof}[Proof of Theorem~\ref{Tetrahedron_Complement:main}]
Orient each $T_i$ by the boundary orientation of a tetrahedron. Choose real numbers $c_i$ with
\[
                              C=\sum_i c_i\,\partial T_i .
\]
Such a filling exists by the vanishing of first homology of the triangulated two-sphere. The coefficient of the edge $kl$ complementary to $i,j$ is $\pm(c_i-c_j)$.

Consider any two missing facets $F_i,F_j$ and join them by a missing-facet path as above. No two $H$ facets can be consecutive because they meet in a translated tetrahedron, always genuine. For a step directly between $F_i,F_j$, their common prism $A+\{p_k,p_l\}$ is absent. Thus $kl$ has coefficient zero. Otherwise a prism of axis $p_l-p_k$ through one of its mixed squares must use precisely the three old pairs at this step, by the exclusion of exterior pairs at a tetrahedron step proved above, giving the missing prism.

For a two-step passage $F_i,H_q,F_j$ both prisms $q+T_i$ and $q+T_j$ are absent. Again $kl$ must have coefficient zero. Otherwise the square $q+\{p_k,p_l\}$ lies in a prism with axis $q$. By Lemma~\ref{Tetrahedron_Complement:noA} its third pair must be old. Its remaining tetrahedron index is therefore $i$ or $j$, giving one of the two absent prisms. We conclude $c_i=c_j$ along every passage between consecutive $F$ facets on the path.

Thus all missing $F_i$ have a common coefficient. Subtract it from all four coefficients, which leaves $C$ unchanged because the four oriented boundaries sum to zero. If no $F_i$ is missing, leave the coefficients unchanged. Taking the oriented product with $\partial A$ expresses the given square cycle solely in genuine product cycles.
\end{proof}

\section{Local scalings on dual five-cells}\label{sec:Five_Cell_Obstruction}
\begin{thm}\label{Five_Cell_Obstruction:num1}\label{OrderFiveMain}
Let $J$ be a face of codimension five in the canonical face-to-face
lattice tiling by a parallelohedron in $\mathbb R^d$, where $d\geq5$.
The dual cell $D=\mathcal D(J)$ admits a positive local scaling.
\end{thm}

The assertion concerns a single cell. It prescribes neither the values on
its boundary nor the ratios on a face shared with another cell.
The dimension of the affine span of the tile centers is unrestricted.

The difficulty already occurs on a product of two triangles. Multiplying
the edge weights in one factor by any positive number preserves all
the equations on the product. Its two factors may therefore have
different relative weights in different local scalings. We shall measure
the discrepancy by a real $2$-cycle on the boundary of $D$. Changing
one factor adds a multiple of the product of the two triangle boundaries
to this cycle. The main point is to show that these changes leave only
boundaries of boxes, and then to show that those boundaries pose no
further obstruction.

\begin{proof}
Work with the logarithms of the weights on the unit normals. Within a
cell, put the three edges of each triangle in one equivalence class and
identify opposite edges of each parallelogram. Take the equivalence
relation generated by these identifications. Two solutions differ by
a constant on each class, and these constants may be chosen independently.
An active class is one containing the edges of a triangle. As usual,
a square means a parallelogram face, and an axis of a square is one of
its two unoriented edge directions.

\paragraph{A chain on the boundary sphere.}
For each facet $F$ of $D$ choose a logarithmic scaling $s_F$.
The four-dimensional results apply in every ambient dimension. For
a facet containing a triangular prism use \cite[Section~5]{I},
for one containing a cube use \S\ref{sec:Five_Cell_Charts}, and in the
remaining case use \cite[Section~6]{I}.

Orient the facets coherently on $\partial D\simeq S^4$, orient all
lower-dimensional cells arbitrarily, and write $[F:R]$ for an incidence
number. Every noncubical three-face $R$ has exactly one active class,
by the list of dual three-cells. Choose an edge $e_R$ in this class.
Define cellular chains with real coefficients by
\[
  b=\sum_{\substack{\dim R=3\\R\text{ not a cube}}}
     \left(\sum_{F\supset R}[F:R]s_F(e_R)\right) R,
  \qquad z=\partial b .
\]
The two incidence numbers at $R$ have opposite signs, so the coefficient
of $R$ is independent of the edge chosen there. For a triangle $T$,
evaluate every term at a single edge of $T$. The coefficient of $T$ in
$z$ vanishes since $\sum_{R\supset T}[F:R][R:T]=0$ for each $F$.
Thus $z$ is a cycle of squares.

Suppose first that $D$ contains no three-dimensional cube. If a square
$S$ occurs in $z$ with nonzero coefficient, each axis of $S$ is the
axis of a triangular prism containing $S$. Indeed, if the direction
of an edge $e$ of $S$ is absent as a prism axis there, $e$ is active
in every three-face through $S$. Evaluating at $e$ gives the preceding
cancellation again. This proves the assertion for either choice of axis.

\paragraph{Decomposing the cycle.}
A box here is a formal three-dimensional cube of sites all six of whose
sides are actual square faces. The box itself need not be a face. We
claim that $z$ lies in the real span of
\[
    \partial K\quad (K\text{ a box}),\qquad
    \partial A\times\partial B\quad
    (A\times B\text{ a four-face of }D,\ A,B\text{ triangles}).
\]
If $D$ contains a three-dimensional cube, this holds for every cycle
of squares by Section~\ref{sec:Five_Cube_Cycles}. In the rest of the
decomposition argument suppose there is no such cube.

Select the squares with nonzero coefficient. At a vertex $x$ make a
graph on the outgoing edges of $D$, joining two for each selected
square through them. The coefficients of the squares give a circulation
on this graph. Indeed, direct the graph edge of an oriented square
from its incoming to its outgoing side at $x$. The equation at each
graph vertex is the boundary equation at the corresponding edge of $D$.
In particular each selected graph edge lies on a simple cycle, since
a bridge in a circulation has coefficient zero. Together with the
two prism directions proved above, these are the selection hypotheses
of \S\ref{sec:Pentagonal_Patch} and \S\ref{sec:Triangular_Patch}.
The short path restrictions of Section~\ref{sec:Square_Links} and the
exclusions in those two subsections show that all selected simple cycles in
these graphs have length four. The finite comparisons used here and
in the cube case have direct proofs in Section~\ref{sec:A7_Hand}.

Take one component of the selected squares under adjacency along an
edge. It carries a cycle by itself. By \S\ref{sec:Mixed_Products} it is
a product of two connected graphs $X,Y$ of minimum degree at least two,
with sites $x+y$ and all edge products present. One factor, say $X$,
is a triangle circuit or the boundary of a parallelogram. Orient this
circuit and each edge of $Y$. For fixed $f\in E(Y)$ the coefficients of
$e\times f$ in the product orientations are equal for all $e\in E(X)$,
by the boundary equations along the copies of $f$. The equations at
the copies of the edges of $X$ then say that the resulting coefficients
on $Y$ form a real circulation $C$. Thus the component contributes
$X\times C$, writing $X$ also for its oriented circuit.

If $X=\partial S$ for an actual square $S$, form the boxes
$S\times f$ over the edges of $C$. The two copies of $S$ are actual
squares by translation of the diagonal contact. The other sides are
selected squares, so the boxes have the required incidences.
The terms $S\times\partial C$ cancel, leaving $X\times C$.
If the parallelogram is not a face, the argument in \S\ref{Square_Links:ss4} gives an octahedron times a triangle, the
alternative containing a forbidden cube. This argument uses minimum
degree and the incidences of the product, independently of the
coefficients. The parallelogram is an equator of the octahedron.
Its circuit is the sum of the oriented boundaries of the triangles
on one side, as required.

We may therefore take $X$ to be a triangle circuit. It bounds an
actual triangle $A$. Indeed, take two outgoing steps of $Y$ at a
vertex. Their common lower levels form a dual face of order at most
three containing $X$, by \S\ref{Square_Links:ss4}, and every three-clique
in such a face bounds a triangle. Translate the origin so that
$A=\{0,u,v\}$ and $0\in Y$. Then $Y$ lies in the dual face $L_{uv}$
of sites at the lower levels of both step covectors. Equivalently,
these sites have copies at displacements $u,v$. The same section
shows that $L_{uv}$ is a square, a triangle, a tetrahedron or an
octahedron. For a square interchange the factors and use the box
calculation. For an octahedron the full product with $A$ is present,
and every circulation on its graph is a sum of triangle boundaries
since its boundary is a two-sphere.

If $L_{uv}$ is a triangle, $C$ is a multiple of its boundary. All
nine product squares occur and have both required prism directions.
The rows and columns are triangles by translation of the two original
triangles. The result of Section~\ref{sec:Angular_Grid} therefore gives the
actual product four-face. If $L_{uv}$ is a tetrahedron, extend $C$
by zero to the unused edges of its graph. For every edge with nonzero
coefficient, the three products with the sides of $A$ are selected
squares and hence lie in prisms of both axes. These are precisely the
hypotheses of Section~\ref{sec:Tetrahedron_Complement}, which expresses
$\partial A\times C$ in the required span. In particular a diagonal
added to triangulate a four-cycle need not carry any prescribed
squares. This proves the claim.

\paragraph{Changing the relative weights.}
On a facet $F=A\times B$, add $h$ to the logarithmic scales of all
copies of edges of $A$. This changes $b$ by $h$ times the three
prisms $A\times f$, for $f$ a side of $B$, with the boundary
orientations induced by $F$. Their boundary is
$\pm\partial A\times\partial B$ by the product boundary formula.
The sign depends only on the chosen orientations. Since the choices
on distinct facets are independent, we can arrange that $z$ is a
sum of box boundaries. If the tiling inversion about the center of a
contact preserves $D$ and interchanges opposite sites, average the
new logarithmic scalings with their images under this inversion.
This preserves all local equations and preserves the span of box
boundaries, since inversion permutes the boxes and changes the sphere
orientation by at most a common sign.

\paragraph{Which boxes remain?}
For a box $K$ let $H_K$ be the dual of the contact of opposite
sites. All four opposite pairs have the same midpoint. By
Section~\ref{sec:Cubical_Cycles}, either $K$ is an actual cube, or $H_K=D$,
or $H_K$ is a four-face which is a bipyramid over $K$. In the last
case its two apices are strictly between the extreme levels of
every box axis.

Two boxes have an axis in common whenever one has a bipyramid
as its contact dual. Here is the dimension-five argument. Suppose
the axes $a_1,a_2,a_3$ of the first box and $b_1,b_2,b_3$ of the
second are disjoint, with the first contact dual a bipyramid.
Their three-dimensional spans in $\mathbb R^d/\operatorname{span}(J-J)$
meet in a nonzero vector
\[
          \sum_i x_i\bar a_i=\sum_j y_j\bar b_j .
\]
Use facet covectors normalized by $n_t(t)=1$. The width of the
first box in $n_{b_j}$ gives $\sum_i|n_{b_j}(a_i)|\le1$.
Any sum of two terms is strictly smaller than one, by the diagonal
midpoint of an actual square. The same statements hold with the
boxes exchanged. Applying the covectors gives
$\max_i|x_i|=\max_j|y_j|$. For an index achieving the maximum,
equality forces all three entries in its row to be nonzero and
all three opposite coefficients to attain the maximum in modulus.
Repeating in the other direction and choosing the signs of the axes
gives $x_i=y_j=1$ after rescaling. For the first box take the initial
and final corners $p,q$ in these directions. Then
$n_{b_j}(q-p)=1$ for every $j$. Facet pairing supplies $p+b_j,q-b_j$,
which belong to $H_K$ by equality of midpoints. None of the three
distinct sites $p+b_j$ is a corner, since a diagonal with a second
midpoint pair cannot be a facet step. This contradicts the presence
of only two apices. Also, an actual cube shares an axis with every
box, since for the actual cube the entire three-term width bound
is strict for every outside step, contradicting equality of the maxima.

If $H_K=D$, every site extreme on an axis of $K$ is a corner of
$K$. Indeed inversion through the box center sends a bottom site
to a top site. Translating the latter down along the axis gives
an opposite pair at the midpoint of the bottom square, whose
contact contains exactly its four sites. This proves the assertion
on both levels. A box sharing an axis with $K$ would therefore
be $K$ itself. Thus in this case there are no actual cubes or
bipyramids of the indicated kind. On a side $S$ of any remaining
box take an edge of direction $t$. Each proper strict coface of
$S$ contains a site intermediate for $t$, since otherwise all
its sites would be box corners and one off $S$ would have an
opposite on $S$, forcing the entire contact dual. The interval
factor assertion of \cite[Section~7]{I} makes that edge
active in every incident three-face. The cancellation used at
triangles now gives $z(S)=0$. This proves $z=0$ in this case.

\paragraph{From the chain to the scales.}
Otherwise each remaining box boundary is the boundary of an actual
cube or of the union of the six pyramids on one apex side of a
four-dimensional bipyramid $Q$. Use the induced orientations from
$Q$ for the latter chain $U_Q$. A given $Q$ determines its box
uniquely, since a second box shares an axis and neither apex is
extreme on that axis. Subtract the corresponding three-chains from
$b$. What remains is a cycle on $S^4$, hence a boundary. Thus
\[
 b= b_0+\sum_Q\lambda_Q U_Q+
            \partial\!\left(\sum_F p_F F\right),
\]
where $b_0$ is supported on actual cubes. This formula also holds
when $z=0$, with $b_0=0$ and no pyramid terms. In the inversion
case choose the apex sides in corresponding pairs, since a proper
contact cannot have the center of $J$. Average the equality with
its image, correcting for the common orientation sign. Thus
the $p_F$ and the coefficients on corresponding sides are invariant.

Subtract $p_F$ from $s_F$. On each $Q$ subtract a further
$\lambda_Q$ on the chosen side when reading its triangular
weights. Every triangle of $Q$ belongs to just one apex side.
After this correction the values agree on the active edges of
each noncubical three-face, by the displayed chain equality.
Hence the value on each edge of any given triangle is unambiguous
by connectivity around the triangle. Within each three-face the
triangle values still come from a single local scaling, because
any affected three-face lies wholly on one apex side.

We give the details of the last application of Section~\ref{sec:Cubical_Periods},
since its extension theorem in higher orders starts with order six.
Only the argument comparing sites in a hyperplane section is used.
For a step $t$ set its bottom level to zero and its top level to one.
Section the tiling at level $1/2$ near a relative interior point of
$J$ and take the link transverse to $J$. The link is $S^3$.
Its regions arise from paired facets and from intermediate tiles.
Across a wall from an intermediate tile into a paired facet use
the corrected logarithmic weight of $t$ on the corresponding triangle
as increment. Use zero between regions of the same kind and reverse
the sign on reversal. The increments integrate to a potential.
Indeed entries and exits cancel around each codimension-two face
by the single scaling on the corresponding three-face, and
$H^1(S^3;\mathbb R)=0$. Inversion, when present, preserves the
potential, since applying it twice doubles any additive shift.

The intermediate-site argument of Section~\ref{sec:Cubical_Periods} now
implies that two intermediate sites with different potentials are
the apices of one $Q$ with $\lambda_Q\ne0$ and with $t$ a box axis.
To check the dimension conditions, contacts of codimension at most
three have unchanged comparisons. At codimension four the only
possible exception is a bipyramid with eight corners and two apices.
For a step other than a box axis at most four sites there can be
paired, since each such edge uses an apex. This leaves more than
two intermediate sites, whereas a pair of unequal potentials of
least contact codimension leaves no third intermediate site at
that contact. At codimension five inversion identifies the two
potentials.

For completeness, if $\lambda_Q\ne0$, its two apices have different
potentials for each axis of its box, by comparing their triangles
on one edge of that axis. Every intermediate site for that axis
must then be an apex of a bipyramid with nonzero coefficient.
No such apex can be a corner of any of the other boxes involved,
by their common axis. Thus all their corners are extreme on every
axis of the first box. A second such bipyramid sharing an apex
must have all the same axes. Indeed, for a missing axis the height
change on every one of its edges in the box is strictly less than
one, hence zero. Its entire box and therefore both apices would
be at one extreme. With equal axes the boxes are translates by
some lattice vector $u$, so the opposite apices differ by $2u$.
Distinct sites cannot have equal lattice parity, whence $u=0$.

It follows that the two apices are the only intermediate sites
on each of the three axes. A site outside $Q$ is extreme on all
three and gives a translated box by successive pairings. Pair
each original corner with the opposite translated corner. Their
common midpoint has contact dual strictly containing $Q$, hence
equal to $D$. The resulting inversion preserves the pair of
intermediate sites and so has the same center as $Q$, impossible
for a nonzero translation. All $\lambda_Q$ therefore vanish.

For each step $t$ the intermediate potentials now agree. The
paired potentials agree too. For bottom sites $x,y$ use the
contact of $x$ and $y+t$, which lies in both paired facets. If
it properly contains $J$, the local comparison at a point of
its link gives equality, as in Section~\ref{sec:Cubical_Periods}. Otherwise
inversion interchanges the pairs. Hence all occurrences of $t$
on triangles have a common logarithmic weight, the difference of
the two potential values. Assign it to every occurrence of that
step. For a step absent from triangles choose any positive weight.
The triangle equations hold by construction and the two opposite
edges of every square have equal weights. This proves the theorem.
\end{proof}

\division{IV. Auxiliary arguments for higher dimensions}
\noindent
We use the tiling of Section~\ref{setup}, with the dimension specified
in each argument. On a section of the transverse fan we construct a
potential (Lemma~\ref{Triangular_Sections:potential}) and compare two
such potentials in Theorem~\ref{GlobalExt_TwoSides:two}. For products
of small factors Theorem~\ref{GlobalExt_HeightProducts:main} gives a
saturated lattice and primitive images of additional sites. Theorems
\ref{GlobalExt_RankSeven:rank} and~\ref{GlobalExt_Determinants:main}
assume scalings at all vertices and will be applied in Division~VII.
Their elementary strip and rounding calculations are also used separately.

\section{Comparisons on a hemisphere}\label{sec:Triangular_Sections}
\noindent 
Here are two applications of a comparison on a hemisphere. The underlying argument is local. Later we shall use the same argument when the required boundary identities can be proved by other means.

\subsection{Statements}\label{Triangular_Sections:ss1}
Use the canonical face-to-face tiling by a centered parallelohedron and its lattice, as in \cite[\S2]{G}. A dual $j$-cell $D=\D(J)$ has the tile centers at a codimension-$j$ face $J$ as its sites. Its face poset reverses inclusion among faces containing $J$. We use the topological dual, with no hypothesis on affine dimension. We record a scaling by logarithms of its edge weights. Scaling the directed unit facet normals by the exponentials gives zero cyclic sum on each two-face. Thus differences are prescribed inside a triangle and values are equal on opposite sides of a square, meaning a dual parallelogram. The equivalence classes generated by these two rules are called scale classes. A class containing a triangle is active. For the product description of these classes see \cite[Section~7]{I}.

Call a triangular factor $A$ \emph{separate} in a specified list of products if every triangular factor on the list sharing any side displacement with $A$ up to sign is a translate of $A$ or of $-A$. In particular reflected copies are allowed here. A tetrahedron factor is not inspected for this definition. In a product we identify vertices with actual sums of sites, choosing origins as necessary. This follows from the parallelogram rule for the rectangles of the product.

\begin{thm}\label{Triangular_Sections:num1}\label{Triangular_Sections:six}
Suppose $D$ is a dual six-cell with scalings on its facets and no cubical three-face. List its four-faces of type $\TT$. If each listed product has at least one separate triangle factor, then $D$ has a scaling.
\end{thm}
\begin{thm}\label{Triangular_Sections:num2}\label{Triangular_Sections:seven}
Let $D$ be a dual seven-cell. Suppose every six-facet has a scaling and at most fourteen sites. If each triangle factor is separate in the list of five-faces of type $\TA$, then every choice of these scalings gives the same relative scale from the two sides of each such five-face.
\end{thm}
In the second assertion the common relative scale can depend on the choice of the scalings. The conclusion concerns the two restrictions for a fixed choice.

\subsection{The three side comparisons}\label{Triangular_Sections:ss2}
Write $j=6$ or $7$. Choose scalings independently on the $(j-1)$-facets of $D$. In each case the only $(j-2)$-faces with more than one active class are the listed products. Indeed two active classes require a product of triangles by \cite[Section~7]{I}. In order five the factors split, and a proper face of a six-facet with at most fourteen sites has at most thirteen sites. Hence only a triangle times a tetrahedron is possible. For an interval product $q+U$ of order $j-2$ we use two facts.
\begin{enumerate}
\item The factor $U$ has just one active class.
\item Each facet $R$ of $U$ has an edge on a triangle.
\end{enumerate}
For $j=6$, the three-cell $U$ cannot have a square, as this gives a cube when multiplied by $q$. The three-cell list \cite[Theorem 2.7]{G} leaves a tetrahedron or an octahedron. For $j=7$, $U$ has at most six sites, excluding both cubes of order three and products of two triangles. A scaled cell having no triangles is cubical by \cite[Section~7]{I}.

Fix a separate factor $A=\{a_0,a_1,a_2\}$ of some listed product. The individual factors of a product are intrinsic up to swapping factors of the same type, by the triangle and opposite-side relations.

Translate a chosen row of $A$ to have $a_0=0$ by a lattice translation of the entire configuration. For each oriented side $q=[a_i,a_l]$ of $\dd A$ use the layers
\[
 L=\{b:A+b\subseteq D\},\qquad
 L_q=\{b:a_i+b,a_l+b\in D\}.
\]
Each is a translated dual face, with $L$ a face of $L_q$. In fact their tiles are the common tiles incident to all the faces $J-a_i$ indicated by their definitions. Within a common tile take the smallest face containing these indicated faces. It is the intersection of all the common tiles, by face-to-face incidence. The translated copies in $D$ preserve the cell structure.

Orient the boundary sphere of $D$, its facets by this orientation, and its ridges independently. On a ridge $G$, let $s(G)$ be the sum of incident scalings on the facets restricted to $G$, signed by $[F:G]$. The two signs are opposite, so $s(G)$ is constant on each class of $G$. For products with $A$ or $q$ first use product orientations. In the layers form the two chains
\begin{align*}
 Z&=\sum_{A+B}\big(s(A+B)_B-s(A+B)_A\big)[B],\\
 W_q&=\sum_{q+U}\big(s(q+U)_U-s(q+U)_q\big)[U].
\end{align*}
Here $A+B$ ranges over listed products with factor $A$ up to translation. The orientation and actual placement of $A$ fix $B$ in $L$. The second sum is over the actual interval products with interval $q$, with $U$ placed in $L_q$ and its subscript referring to the active class. The dimensions of the chains are $j-4$ and $j-3$ respectively.

\begin{lem}\label{Triangular_Sections:num3}\label{Triangular_Sections:boundary}
For each side, $\dd W_q=Z+Z_q^-$ in $L_q$, where $Z_q^-$ comes from reflected copies of $A$. The two terms use disjoint site sets. In particular $\dd Z=0$ in $L$.
\end{lem}
\begin{proof}
Consider a face $q+R$ obtained from a summand in either formula, where $R$ is either $B$ or a facet of $U$. Compare a $q$-edge with an edge on a triangle in $R$. The signed changes of this difference around $q+R$ sum to zero by $\dd^2=0$ on the oriented facets. For a nonzero change, either the $q$-class is inactive in the ridge, giving an interval product with $q$, or there are two active classes. In the latter case the ridge is a listed product and the $q$-class must come from a triangle factor. Indeed the facets of a product of two triangles are triangular prisms. The facets of a triangle times a tetrahedron are products of two triangles or of an interval with a tetrahedron. The direction of the displayed interval is intrinsic in an interval times a simplex. Separation therefore fixes the factor to $A$ or its reflection $A^-_q=a_i+a_l-A$. The position of $q$ fixes the whole product $A+R$ or $A^-_q+R$. For clarity, the three-dimensional facets of a four-cell $U$ here have at most five sites, so cannot themselves be triangular prisms.

Orient $A^-_q$ also with side $q$ in its oriented boundary. The incidence of $q+R$ in either triangle product is $+1$, and its incidence in $q+U$ is $-[U:R]$. This gives precisely the first identity including all zero coefficients, with $Z_q^-$ the analogous sum for $A^-_q$ using that orientation and the same positions of $q$. A fixed pair cannot extend to both types of row. In fact the projections calculated below have the two distinct perpendicular offsets $0$ and $2h_k$ for such pairs. Thus $\dd^2 W_q=0$ separates into two equations on disjoint sets of sites. The inclusion on chains of $L$ into $L_q$ is injective, giving $\dd Z=0$.
\end{proof}

\subsection{A potential on each closed half of a section}\label{Triangular_Sections:ss3}
Let $o\in\relint J$. The transverse space is $V=\R^d/\lin(J-J)$, with coordinates given by displacements from $o$. The incident tiles define a complete pointed fan in $V$. Its spherical link has vertices corresponding to facets $F$ of $D$ and edges corresponding to ridges. A directed link edge from $F$ to $F'$ has a natural change of scaling, terminal minus initial. On edges of $A+B$ take the change of the $B$ log scale minus that of the $A$ log scale. On edges of $q+U$ take the change of the active log scale of $U$ minus that of $q$. Call these numbers $b$ with the indicated orientations. The boundary sum of such changes in the link uses exactly the incidence signs in Lemma~\ref{Triangular_Sections:boundary}, up to an overall sign. Indeed for each facet along the polygon the two incidences to the common codimension-three face through its two ridges are opposite by $\dd^2=0$.

Use the two-dimensional space $E$ of differences in $A$ and the common kernel $W$ of the facet covectors for its side steps. There is a direct sum $\R^d=E\oplus W$. The scaled side covectors on $E$ are the inner products with the side steps for one positive definite form, making $A$ acute. Here is a verification. Write $u=a_1$, $v=a_2$ and choose the positive triangle scaling, so $N_{v-u}=N_v-N_u$. The three bisector equations at $o$ give $N_u(v)=N_v(u)$ on subtraction. Using that $u/2$ and $v/2$ are relative interior points of their facets gives the two upper bounds below. In the tile at $u$, the midpoint $(u+v)/2$ is strictly inside the strip inequality for $-u$, giving the lower bound. Thus
\[
                0<N_u(v)<\min(N_u(u),N_v(v)).
\]
These also give positive definiteness and acuteness. Thus $o_E=h$ is the circumcenter of $A$. The subspace $\lin(J-J)$ lies in $W$, and we use the same components in the quotient. Write $\xi_k$ for barycentric coordinates on $E$, $h_k=\xi_k(h)$, and $d\xi_k$ for the linear part of $\xi_k$.

Fix a side $q=[a_i,a_l]$ opposite $a_k$. Write $w=a_l-a_i$. Cut the transverse fan by the linear hyperplane $H_q$ perpendicular to $w$ in the $E$ component. Use on it the linear function
\[
                       t(z)=-d\xi_k(z_E).
\]
Positive $t$ favors the two sites of the pair over the third site at a row of type $A$. The spherical section is a cellulation $\Sigma_q$ of $S^{j-2}$. Its maximal cells come from pairs of tiles meeting across a $w$-facet and from individual intermediate sites. Indeed the two extremal strip levels give paired sites, since a point of one extreme facet also belongs to the other tile across it. An intermediate site has its tile cut through the interior by the affine section. Inside any paired cell all the faces of the section are actual faces in the original link, since the whole common facet is in the section. 

Let $K_q$ consist of the closed faces whose vertices all have $t\ge0$. This is a contractible subcomplex. To see this, take a pulling triangulation of the spherical cells, using a common vertex order with all negative vertices first. On any face with a negative vertex the triangulation cones from a negative vertex over faces missing that vertex. By induction, each simplex with all vertices nonnegative is in an original face all of whose vertices are nonnegative. In each spherical simplex use positive linear combinations of unit rays and radial normalization. On the closed hemisphere discard the negative vertices in these combinations and renormalize. There is always a nonzero coefficient left and the linear homotopy, radially normalized, stays in the hemisphere. This gives a retraction fixing $K_q$. It applies on each closed face as well, so each face meeting the hemisphere has a nonempty connected subcomplex in $K_q$.

\begin{lem}\label{Triangular_Sections:num4}\label{Triangular_Sections:potential}
On the vertices of $K_q$ there is a potential $f_q$ whose directed differences on the indicated edges are $b$ and on all other edges are zero. In particular the differences on all the edges of $A+B$ are the same for all three choices of side.
\end{lem}
\begin{proof}
All the indicated edges are in paired cells. The edges of $A+B$ lie on the equator $t=0$. We check the boundary sum on each two-face in $K_q$ meeting the support in an edge.

At an edge of $q+U$ the transverse fan is the product of an interval fan and the fan of $U$. Cutting by $H_q$ removes the interval direction. Thus the incident two-faces come from $q+R$ for facets $R$ of $U$. At an edge of $A+B$ the fan is likewise a product. To justify this fact for an actual product, the facet covectors of each factor repeat along the other by the parallelogram rule. The spans have dimensions the orders of the two factors, since the local fan at the respective primal face is complete and pointed after quotient by its linear directions. Together the covectors span a space of dimension the sum of these orders. In the dual splitting of the transverse space the chambers are therefore products, by their defining facet inequalities.

For $A+B$ the cut in the first fan is a line. The positive ray gives $q+B$. The other ray goes strictly into $t<0$ and hence cannot give a two-face in $K_q$. The remaining two-faces come from $A+R$ for facets $R$ of $B$. They lie on the equator. In using this list one only needs the local fan at an interior point of the edge. Each local ray specifies exactly one incident two-face, and an original face lying in a paired cell is retained whole.

On a polygon of $q+R$ in $K_q$ the sum vanishes by the first identity of Lemma~\ref{Triangular_Sections:boundary}. Indeed no term of $Z_q^-$ can enter. At a reflected product the local ray to $q+R$ goes strictly into $t<0$, because reflection reverses the direction favoring the pair over the third site. The entire polygon cannot then be in $K_q$. All other contributing edges are present since the polygon is in $K_q$. On one of $A+R$ no interval product with interval $q$ can contribute, since the $q$-edges are active in $A$. The counted edges are precisely the terms of $\dd Z$ at $R$, since the incidence in the product has sign $(-1)^2[R':R]$ for the other factor $R'$ of a contributing ridge. This argument still applies if $A+R$ has another triangle factor. We count only extensions retaining $A$ as the specified factor. Hence the cochain is closed. Contractibility gives the potential.
\end{proof}

\subsection{A common side for two groups}\label{Triangular_Sections:ss4}
The projection of $P$ to $E$ is the hexagon with corners $\pm(h-a_i)$. Indeed the three pairs of strip inequalities for the sides cut out this hexagon, as one checks by intersecting the adjacent bisectors in the acute triangle metric. Each corner occurs since the common primal face of the three tiles projects to $h$, and $P$ is centrally symmetric. Each corner fiber in $P$ has dimension $d-2$, by the dimension of that primal face. Convexity then gives this dimension for every fiber. Any facet of $P$ parallel to $W$ therefore projects to a side of the hexagon and is one of the six strip facets. For later use, writing $h$ in barycentric coordinates gives $0<h_i<1/2$ for every $i$. Positivity follows by acuteness. For the upper bound use the perpendicular bisector through the midpoint of the opposite side. Its point at barycentric height $1/2$ has squared distance to the third vertex strictly smaller than to either endpoint, since the foot of the altitude lies strictly between the endpoints.

For each site $x$ abbreviate $\xi_i(x_E)$ to $\xi_i(x)$. Since $h-x_E$ lies in the hexagon, 
\[
                   2h_i-1\ \le\ \xi_i(x)\ \le\ 1.
\]
The upper equality requires $x_E=a_i$. Partition the sites of $D$ into groups connected by the three unsigned side steps. At a tight strip one automatically has the corresponding neighboring site, by the original facet pairing. The groups are as follows.
\begin{enumerate}
\item \emph{Aligned rows} have projected positions $a_i$.
\item \emph{Reflected rows} have projected positions $2h-a_i$.
\item A \emph{pair} on side $il$ has positions $a_i+p v,a_l+p v$, where $v$ is perpendicular to that side with $d\xi_k(v)=1$, and $0<p<2h_k$.
\item The remaining groups are singletons with positions interior to the projected hexagon of centers.
\end{enumerate}
Indeed, the projections of centers lie in the translate by $h$ of the hexagon. At a corner two tight strips generate exactly the three corners of one row, in the relative interior of a side one tight strip pairs to the opposite side, and in the interior none is tight. In the pair formula, if the foot from $a_k$ has parameter $\alpha$ from $a_i$ to $a_l$, the changes of the two other coordinates along $v$ are $-(1-\alpha)$ and $-\alpha$, both strictly negative.

Let the graph $\mathcal G_A$ consist of the link edges of $A+B$ and their endpoints. Its vertices are on the common equator in $W/\lin(J-J)$. Each corresponding facet contains entire groups whenever it contains one of their members, because the strip equations and thus all tight pairings persist along such a ray. Call a vertex \emph{pure} if all these groups are aligned rows, and \emph{mixed} otherwise.

For a group $X$ which is not aligned, say $k$ is available if $\xi_k$ has a unique minimizing site in $X$. A singleton and a reflected row have all three indices available. A pair on $il$ has just $i,l$ available. In either nonsingleton case each available minimum is strictly negative. The minimizer is intermediate for the side opposite $k$, as a partner on that side would give equality of coordinates.

\begin{lem}\label{Triangular_Sections:num5}\label{Triangular_Sections:choice}
Given any two nonaligned groups $X,Y$, choose a common available index $k$ and its minimizers $x,y$. The choice can be made with
\[
                      \xi_k(x)+\xi_k(y)<2h_k,
\]
unless both are singletons with $x_E+y_E=2h$.
\end{lem}
\begin{proof}
Two nonsingletons have a common available index. For a singleton against a reflected row use $\xi_k(x)<1$ and the minimum $2h_k-1$. Against a pair on $il$ the singleton satisfies
$\xi_i(x)+\xi_l(x)\le 2-2h_k=2h_i+2h_l$, so one of its two coordinates is at most the corresponding doubled coordinate of $h$. The other group has strictly negative minimum there. For two singletons sum over the three indices.
\end{proof}

\subsection{Comparing mixed vertices}\label{Triangular_Sections:ss5}
For the side $q$ an intermediate site in a nonaligned group has a constant potential on the part of its section cell in $K_q$, when nonempty. In fact that subcomplex is connected, and no indicated edge belongs to it. All the sites of a $q+U$ are paired, and all those of an $A+B$ are aligned. An intermediate site in an aligned row does not meet the open positive hemisphere, since it is the third site of its row. On the open positive hemisphere the constants consequently agree on overlaps of intermediate cells. A common face there has a vertex of positive $t$, which lies in the subcomplex of both. This gives a locally constant value on the union of the closed intermediate cells restricted to $t>0$.

\begin{lem}\label{Triangular_Sections:num6}\label{Triangular_Sections:compare}
The sum of $b$ along any path of $\mathcal G_A$ with mixed endpoints is zero.
\end{lem}
\begin{proof}
Let the two vertices correspond to facets $F,F'$. Choose nonaligned groups $X,Y$ in them. If the groups coincide, use any available side. The same intermediate cell contains the two vertices and Lemma~\ref{Triangular_Sections:potential} gives the result. Otherwise apply Lemma~\ref{Triangular_Sections:choice}.

In the exceptional singleton case consider the common point $(x+y)/2$ of the two tiles. Indeed reflection in this midpoint interchanges the tiles and preserves their contact, which contains $J$. The midpoint projects to $h$. If $D$ is not central, its displacement from $o$ is nonzero in the transverse quotient. Otherwise the midpoint in $\operatorname{aff}J$ would be in $J$ and in the relative interior of the contact. Here $J$ is a face of the contact, which meets $\operatorname{aff}J$ exactly in $J$. This would make the contact equal to $J$, forcing central symmetry of $D$. Thus the intermediate cells meet on the equator, by following the segment from $o$. Their common face has a nonnegative vertex. This identifies the potentials at $F,F'$ for any side.

In the exceptional singleton case with central $D$, invert the original row in the center of $J$. This supplies a reflected row because $J$ projects to $h$. For any fixed $k$ its minimizing site $z$ satisfies $\xi_k(z)=2h_k-1$. Both pairs $x,z$ and $y,z$ satisfy the strict inequality at this same $k$, since a singleton has all coordinates strictly below one. The argument that follows identifies both endpoint values with the constant on the positive part of the section cell of $z$. This intermediate cell need not itself contain either endpoint.

In the strict case use the side opposite $k$. The contact midpoint has
\[
                  t\big((x+y)/2-o\big)>0 .
\]
We explain carefully why it identifies the two constants, even if its displacement is outside $H_q$. Project to the affine section along $w$. Near $o$ an interior point of an intermediate tile cannot project to a paired facet. Indeed if $C$ is such a facet the two tiles contain $C+[-1,1]w$ in their union, by convexity applied separately on the two sides. This excludes an interior point of a third tile, including on the boundary of the union. Projection preserves $t$. Hence the nearby interior of the tile of $x$ restricted to $t>0$ maps, after taking the transverse quotient and normalizing, to the positive part of the intermediate union. This domain, intersected with a sufficiently small ball, is convex.

The domain contains points of the section itself. To check this, first move from $o$ arbitrarily little into the relative interior of the fiber of $P+x$ over $h$ in the $E$ projection. Any tight facet inequality there is parallel to $W$ by full dimension in the fiber. Only strip inequalities can remain. Their neighbors are precisely the group partners across tight strips. A small movement inside the section in direction $-v$, perpendicular to side $il$ and toward positive $t$, makes all these inequalities strict. Indeed for each such neighbor $r$ the covector directed from $x$ to $r$ on $E$ is a positive multiple of inner product with $r_E-x_E$. The latter has positive inner product with $v$ by strict minimality of $\xi_k(x)$. The same reasoning applies to $y$.

Thus the locally constant value on the projected interior is the constant of the site's own cell. For $x$ this is the value at $F$, for $y$ that at $F'$, and for an auxiliary $z$ it is defined by its nonempty positive part. The segment from $o$ to the midpoint supplies nearby common points with $t>0$. Approximate any one of them by interior points in each tile. The projected common direction belongs to both closures inside $t>0$. Finiteness and closedness of the section cells there give the same value on both. Finally the entire path lies in $K_q$ and its changes are $b$ by Lemma~\ref{Triangular_Sections:potential}.
\end{proof}

\subsection{Changing the scales on triangular factors}\label{Triangular_Sections:ss6}
The changes on $\mathcal G_A$ have a potential $f$, by taking any one $f_q$. On each connected component subtract the common value at its mixed vertices, which exists by Lemma~\ref{Triangular_Sections:compare}. On components with no mixed vertex choose an arbitrary additive constant. Thus $f$ is supported on pure vertices.

A pure facet has the form $A+C$ as a true product. We include the justification. Its sites are precisely all three entries in each of its rows. No edge changing both coordinates is possible, since the exchanged corners have the same midpoint. For an adjacent pair the midpoint is in the relative interior of a facet, hence belongs to just two tiles. An edge joining different rows in one column repeats in all columns. Its facet covector annihilates $E$, since the corresponding facets all contain the same primal face and their offsets differ by the two row steps. Edges within each row give exactly the three triangle steps. Thus each chamber in the transverse fan of this facet is the product of its triangle sector with a chamber in the complementary space, by its inequalities. The complementary chambers coincide from column to column and form a complete pointed fan. Taking incidences gives the asserted product. In particular $C$ has order $j-3$.

For $j=6$, increase the logarithmic scales of the $A$-edges of a pure facet by $f(F)$. This preserves the scaling and subtracts the difference of $f$ from $b$. Hence all the indicated changes at $A+B$ vanish. Every product of two triangles in this facet has $A$ as a factor, since $C$ has order three. Process the separate factors successively. Each step annihilates all discrepancies it affects, so earlier zeros remain zeros. Under the hypothesis of Theorem~\ref{Triangular_Sections:six} there are now no active relative discrepancies. Theorem~\ref{Torus_Relations:step} gives a scaling on $D$. This proves Theorem~\ref{Triangular_Sections:six}.

For $j=7$, a pure facet has at least $3\cdot5=15$ sites. Indeed a complete pointed fan of dimension four has at least five full chambers, as is also seen by taking one vertex of the dual four-cell and its at least four distinct neighbors. Hence every vertex of $\mathcal G_A$ is mixed. The potential is identically zero on this graph and the changes on its edges vanish. This proves Theorem~\ref{Triangular_Sections:seven}. \hfill$\square$

\section{Comparisons with two classes or two available sides}\label{sec:GlobalExt_Grid}
\noindent A discrepancy between scalings on two facets of a dual cell is measured in the two classes of their common ridge. If a whole connected set of these comparisons admits a division into two mutually annihilating families of displacements, the comparisons can be resolved simultaneously. The argument enlarges the supporting sites to a rectangular array. The array itself need not be a cell, or even a product with the expected affine dimension.

\subsection{A local criterion}\label{GlobalExt_Grid:ss1}
Let $D=\D(J)$ be a dual cell of order $k\ge5$, and let $n=k-2$. Its boundary is a topological $(n+1)$-sphere. Terms such as facet and ridge in this section refer to this dual cell unless specified otherwise. All sites are tile centers. A logarithmic scaling assigns numbers to edge occurrences that, after exponentiation, makes the oriented unit normals sum to zero around each two-face. As usual the scale classes are generated by triangles and opposite edges of squares. A square denotes a dual parallelogram. On a triangle all differences of log scales are fixed and on a square opposite scales must be equal. Thus the difference between any two scalings is constant on each class. Conversely arbitrary constants may be added independently on the classes.

\begin{thm}\label{GlobalExt_Grid:num1}\label{GlobalExt_Grid:main}
Assume every facet has a scaling and each ridge has at most two classes. Make a graph with a vertex for each ridge having two classes. Join two such ridges whenever some common face of order $n-1$ has two edges that are inequivalent in both ridges. In each connected component require a coloring of the unoriented step labels used by its ridges in red or blue subject to the following conditions.
\begin{enumerate}
\item in each ridge one class is red and one blue,
\item for every red step $e$ and blue step $f$ in this component,
\[
                           n_e(f)=n_f(e)=0 ,
\]
where $n_e$ is the outer covector on $P$ normalized by $n_e(e)=1$ at the facet leading to $P+e$.
\end{enumerate}
Then $D$ has a scaling.
\end{thm}

One may delete from the graph ridges where the initial scalings already agree up to a constant, provided the initial data are invariant under inversion when $D$ is centrally symmetric. The proof below includes this version. The two color requirements are a finite system of parity equations. A pair for which either evaluation is nonzero must have equal colors. Pairs may be tested without regard to sign or occurrence.

\begin{cor}\label{GlobalExt_Grid:num2}\label{GlobalExt_Grid:six}
In order six with scalings on the facets and no three-cube, the graph vertices are precisely products of two triangles and products of an interval with a tetrahedron or an octahedron. Adjacency in the test means sharing a triangular prism. In particular all comparisons in a component are resolvable if its products occur in a single rectangular array of sites with factors tetrahedra or octahedra and with the indicated coordinate classes, even if the array is not a genuine product.
\end{cor}
\begin{proof}
The classification of the products follows from \cite[Theorem 7.1]{I} and the three-cell list \cite[Theorem 2.7]{G}. A facet of one of these ridges retaining both classes is precisely a prism. In the array, displacements in either coordinate repeat across the other. Their facet planes through $J$ force the displayed annihilations. A label cannot belong to both coordinates, since it does not annihilate its own displacement.
\end{proof}

In any order without three-cubes the hypothesis of at most two classes on a ridge follows from the existence of its scaling. In the projected product of \cite[\S7.3]{I}, edges of three distinct factors would lift jointly to an actual three-cube, since their three independent projected directions and the additive formula on vertices give three independent increments in the integrated normal polytope. Thus Theorem~\ref{GlobalExt_Grid:main} does not require a bound on the order in the cube-free case.

\subsection{Building an array in the sites}\label{GlobalExt_Grid:ss2}
For a signed step $e$ of an edge $a,a+e$ of $D$ one has
\[
                       0\le n_e(c-a)\le1
\]
for every site $c$ of $D$. At the lower extreme $c+e$ too is a site, and $c,c+e$ an actual edge. Indeed the common primal face $J$ then lies in the corresponding facet of $P+c$. Two sites whose difference is a facet step always give an actual edge of $D$, since the intersection of the two tiles is precisely that facet and contains $J$.

\begin{lem}\label{GlobalExt_Grid:num3}\label{GlobalExt_Grid:array}
Fix a connected component of the graph with its coloring. After translating one site to zero, there are two actual faces $U,V$ of $D$ such that all the sites of its ridges belong to
\[
                     \mathcal O=\{u+v:u\in U,\ v\in V\}
                           \ \subseteq\ \operatorname{sites}(D).
\]
The sums are distinct. Every face $F$ of $D$ whose sites belong to $\mathcal O$ has as sites a subarray $U'\times V'$ for faces $U'\subseteq U,\ V'\subseteq V$. Every edge of $F$ changes a single coordinate. On the original component these coordinates respect the colors, red first.
\end{lem}
\begin{proof}
The union of the ridge graphs in the component is connected, since consecutive ones have a common face with edges. Choose a spanning tree on this union and take its root to zero. Use all root paths in the tree, including the empty path, and also all their extensions by a single further edge of the union. Index the resulting walks by $a$ and write their terminal sites as $u_a+v_a$, the separate sums of red and blue increments in order along each walk.

All $u_a+v_b$ are sites. First delete the blue increments from a walk, following the red increments in their original order. When a red step is to be performed the start differs from its original one by a sum of blue steps. Its normal evaluates this displacement to zero, so the width rule gives that step at the new position. This proves that every $u_a$ occurs. Now start at $u_a$ and use just the blue increments on the walk indexed by $b$, applying the same rule.

For any set $S$ of sites containing zero put
\[
                       L(S)=\{t:t+S\subseteq\operatorname{sites}(D)\}.
\]
This is the site set of an actual face. Its tiles are exactly the common tiles containing all the sets $J-s$, $s\in S$. Such a tile exists since zero is in $L(S)$. In it take the smallest face containing all the indicated sets. Every common tile contains this face by face-to-face incidence, and every tile through the face is common. This proves the assertion. Put $U=L(\{v_b\})$ and $V=L(U)$. They contain respectively all the $u_a$ and $v_b$ and they give the stated full array.

Every face in a row repeats in all its translates in the array. In fact the defining intersections of the tiles translate and still contain $J$. Thus every edge covector of $U$ annihilates every site difference of $V$, by the equal facet offsets through $J$. The converse also holds. To see uniqueness of the sums, note that the edge normals of $U$ span the annihilator of the direction space of its primal face. This is the pointed transverse fan property. Distinct sites of $U$ remain distinct after projection modulo that direction space, since a supporting hyperplane between their tiles through their contact separates their centers and its normal annihilates that direction space. Consequently equality of two sums first forces equal first entries and then equal second entries.

Every edge of the original union occurs as a final step, with its prefix walk also in our list. A red step changes only the first entry of the sum and a blue step only the second. If walks end at the same site, uniqueness of entries makes the descriptions agree.

For the subarray assertion choose a transverse direction $z$ at a point in $\relint J$ whose incident tiles have precisely the sites of $F$. Apply this direction also to the fans of the two layers. Concretely, the entries in $U$ satisfying $n_e(z)\le0$ for every outgoing edge $e$ in $U$ form the site set of one face $U'$ of $U$. This follows by taking the direction $z$ in the tangent fan at a relative interior point of the primal face for $U$, with zero projection permitted. Define $V'$ in the same way. All sites of $F$ belong to $U'\times V'$ by the repeated edges. Conversely start at one site of $F$. Along every edge of $U'$ at its first entry, the covector vanishes on $z$, since both directions of that edge give inequalities. This allows movement to the other endpoint while staying in $F$, since the small primal displacement in direction $z$ stays on that facet of the starting tile. Use connectedness of the graphs of $U'$ and $V'$ successively. This proves the subarray assertion.

Finally a pair changing both indices has the same midpoint as the other diagonal pair of the corresponding rectangle. This midpoint lies in all four tiles by central symmetry of the pair contacts. For a facet-neighbor pair the midpoint is in the relative interior of their common facet and lies in exactly two tiles. Thus every edge changes only one index. Its projection to the changing layer is an edge there by translation of its tile intersection. This proves the lemma.
\end{proof}

The proof uses the word array only for a set of sites. It does not assume that every rectangle in this array is a genuine square. In a face all of whose sites are in the array, one may add a constant to the log scales of precisely the edges in the second coordinate. A triangle changes just one coordinate throughout. Opposite sides of a square are parallel translates, and a label of a first-coordinate edge cannot also be a second-coordinate label by the annihilation just proved. Thus the operation preserves the scaling.

\subsection{An ordinary cycle on the boundary sphere}\label{GlobalExt_Grid:ss3}
Orient $\partial D$, give facets the induced orientations, and orient the ridges independently. Choose scalings on the facets $\ell_F$, equivariantly under inversion when $D$ is centrally symmetric. This is possible by averaging. Set
\[
                          s_G=\sum_{F\supset G}[F:G]\ell_F|_G
\]
for each ridge $G$, using incidence signs. This has one value on each class of $G$. For a fixed component let $Z$ be the ordinary $n$-chain whose coefficient on each of its ridges is
\[
                    z_G=(s_G)_{\rm blue}-(s_G)_{\rm red},
\]
zero elsewhere. We can take the component graph with all zero-discrepancy ridges suppressed. Indeed each component of this smaller graph inherits any coloring of the original one.

\begin{lem}\label{GlobalExt_Grid:num4}\label{GlobalExt_Grid:cap}
There is an $n$-cycle $Y$ in $\partial D$ supported on faces whose sites are in $\mathcal O$, obtained from $Z$ by adding chains in single-coordinate layers.
\end{lem}
\begin{proof}
Consider a face $H$ of order $n-1$ in the boundary of one of the indicated ridges. If it uses edges in both coordinates, choose one of each. Across all ridges through $H$, the signed changes of their log-scale difference telescope by $\partial^2=0$ on the top cells. Any contributing ridge distinguishes these two edges, hence is in the same graph component and uses the same color order on them. Every ridge counted by $Z$ through $H$ also distinguishes these edges. This gives $(\partial Z)_H=0$.

Every remaining term of $\partial Z$ lies in one of the genuine layers $U+v$ or $u+V$ by Lemma~\ref{GlobalExt_Grid:array}. Two distinct layers of the same direction have disjoint sites. Two of opposite directions meet in at most one site. As $n-2\ge1$, the identity $\partial^2 Z=0$ thus says that the chain on each layer separately is a cycle. All layers are proper faces of $D$, since they have full nonzero translating partners in the other direction, and the sums are distinct. Fill each of the cycles in its own layer, a dual ball. Subtracting the fillings gives the asserted $Y$.
\end{proof}

\begin{lem}\label{GlobalExt_Grid:num5}\label{GlobalExt_Grid:outside}
Unless the sites outside $\mathcal O$ consist of a single opposite pair in a centrally symmetric $D$, there is a top chain $X$ supported entirely on facets with sites in $\mathcal O$ and satisfying $\partial X=Y$.
\end{lem}
\begin{proof}
First fill $Y$ by any top chain, using $H_n(S^{n+1})=0$. At a site outside $\mathcal O$ the coefficient of this chain is the same on all incident facets. Their adjacency through ridges containing the site is connected and none of those ridges supports $Y$. For two outside sites these values agree if the two sites are in a common facet.

Indeed any two sites $x,y$ have a common facet of $D$ unless the contact of their tiles is exactly $J$. The contact contains $J$ and if larger gives a proper dual face containing the pair. If equal to $J$, inversion about $(x+y)/2$ preserves $J$ and $D$ and exchanges the sites. For fixed $x$ there is at most one such $y$, by uniqueness of the center of $J$. Thus three or more outside sites all give one coefficient, as do two nonopposite sites. Subtract this common coefficient times the fundamental cycle. With no outside sites no subtraction is needed.
\end{proof}

\subsection{Using the filling as a change of scalings}\label{GlobalExt_Grid:ss4}
Take $X$ from Lemma~\ref{GlobalExt_Grid:outside}. On each facet of its support subtract its coefficient from the log scales of all second-coordinate edges. This is legitimate by Lemma~\ref{GlobalExt_Grid:array} and the observation after it. At each ridge of the given component it subtracts precisely $z_G$ from the discrepancy. The single-coordinate caps in $Y$ do not occur there. At a ridge outside the component affected by the change, either all edges are in one coordinate and the relative changes are zero, or both coordinates are present. In the latter case the coefficient of $\partial X$ is zero there, so the effects cancel on every edge. This proves that just the desired discrepancies are removed.

For the exceptional case of Lemma~\ref{GlobalExt_Grid:outside}, write $I$ for inversion in $D$. It preserves $\mathcal O$, the complement of the opposite pair. Every edge with both endpoints in this array belongs to one coordinate, by the repeated midpoint argument, and $I$ preserves that coordinate since it preserves the unoriented label. The image component may be the same component or a different one. Carry out the preceding cycle construction also for its image using the transported coloring. More explicitly, with $\epsilon=(-1)^k$ the orientation sign of inversion on the boundary sphere, the two chains are $Y$ and $\epsilon I_*Y$ by equivariance of the scalings and the incidence signs. A single-coordinate cap remains of that kind, since all its edges have a single coordinate. If the component is the same, take the average of these chains. If different, take their sum.

The resulting cycle has inversion sign $\epsilon$. Choose a filling of the same sign by averaging. Its coefficients in the induced orientations agree on inverse facets. Thus even for the exceptional outside pair the common coefficient can be subtracted, and the preceding change of scalings removes exactly the indicated discrepancy or both sets of discrepancies. This construction can use the original scalings on the facets for each component. In the central case process components by inversion orbits. For a two-component orbit with a nonexceptional correction on one member, transport the correction by inversion for the other. With the exceptional construction just one correction for the orbit suffices.

Adding the corrections makes $s_G$ constant across all edges of every ridge. These constants, read as directed changes of scaling across adjacent facets, give a closed one-cochain on the cellulation dual to $\partial D$. On a polygon take an edge in the common face of order $n-1$ and evaluate the changes there to see their sum vanish. The sphere has zero first cohomology. Subtracting a primitive from the scalings on the facets makes the values agree on all ridges. By connectedness of the incident facets around each edge they give single log scales on $D$, and the two-face equations hold by restriction. This completes the proof of Theorem~\ref{GlobalExt_Grid:main}. \hfill$\square$

\subsection{Scope of the test}\label{GlobalExt_Grid:ss5}
All tests on a component refer only to its own edges. The component can contain many nonparallel triangles sharing side steps and need not have a preferred triangle factor. The construction of the array uses the layer argument for actual common tiles. For example it applies to two compatible families of triangular factors having dimension greater than two on \emph{both} sides, provided the cross evaluations vanish. A single incidence of each sign is not enough, since the requirement includes pairs of labels in nonadjacent ridges of the component.

For a finite computation one can make a graph on the step labels in a component. Give each pair in the same class of a ridge an equality, each pair in opposite classes of a ridge an inequality of colors, and any pair with a nonzero evaluation an equality. An assignment propagates by addition of the corresponding bits in $\mathbb F_2$. It exists exactly when all graph cycles have even sum of bits, by integration along a spanning forest. These signs concern only the proposed sufficient condition, not the actual periods of the log scales.

The use of the boundary sphere in filling the ordinary cycle and subtracting a common outside coefficient is local. The proof does not identify translations in different cells at the end. A periodic analogue would have to address that step separately.

\subsection{Two triangles with a common side}\label{sec:GlobalExt_TwoSides}\label{GlobalExt_TwoSides:ss1}
\noindent We show how to use only two of the three side sections for a triangle in an order-six dual cell. The key step is to synchronize the potentials on their common equator. The third side can then have competing triangle factors.

Let $D=\D(J)$ have order six and no three-cube, with scalings chosen on its five-facets. The comparison on a four-face is the signed incidence sum of their logarithmic scales, constant on each scale class. We use the oriented products and the notation of Section~\ref{sec:Triangular_Sections}. A product of triangles is supported if its two class values differ.

Fix a triangle $A=\{a_0,a_1,a_2\}$, up to translation, and let $e$ be the side $01$. For each side $q$ define
\[
   T=\{z:A+z\subseteq D\},\qquad
   T_q=\{z:q+z\subseteq D\}.
\]
The placements in this formula mean all the indicated sites occur in $D$. The layers are translated dual faces. Let $Z_A$ be the two-chain in $T$ consisting of all triangles $B$ for actual products $A+B$, with coefficient equal to the comparison on $B$ minus that on $A$, using product orientation. Give $A$ a fixed orientation and its sides the boundary orientations.

\begin{thm}\label{GlobalExt_TwoSides:num1}\label{GlobalExt_TwoSides:two}
Assume $T_e$ properly contains $T$. For both other sides $q$, suppose $T_q=T$ and $Z_A$ is the boundary of a three-chain in $T_q$ supported on cells $U$ for which $q+U$ is genuine. Then the comparisons at all $A+B$ can be canceled by adjusting scalings of the five-facets. There is no relative change at any other product of triangles.
\end{thm}

For example the required filling exists on a side $q$ if every supported product containing a prism $q+B$ has $A$ as the triangle on that side. Indeed use the interval comparison chain $W_q$ of Lemma \ref{Triangular_Sections:num3}, with the placements in $T_q$. Each occurrence is in one of these prisms since $T_q=T$. The boundary identity gives exactly $Z_A$. The hypothesis of the theorem permits other sources of fillings. Figure~\ref{fig:hemisphere} shows how the boundary calculation for one side enters the comparison of the two potentials.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,
  point/.style={circle,fill=black,inner sep=0pt,minimum size=3.7pt},
  chosen/.style={draw=blue!55!black,line width=.95pt},
  other/.style={draw=orange!80!black,line width=.95pt}]
  \begin{scope}
    \draw[fill=blue!6] (-2.14,0)--(-.34,0)--(-1.46,1.29)--cycle;
    \draw[fill=orange!9] (.34,0)--(2.14,0)--(1.46,-1.29)--cycle;
    \draw[chosen,->,>=stealth] (-2.14,0)--(-.34,0) node[midway,below] {$q$};
    \draw[chosen,->,>=stealth] (.34,0)--(2.14,0) node[midway,above] {$q$};
    \node at (-1.31,.45) {$A$};
    \node at (1.32,-.46) {$A_q^-$};
    \node at (0,-1.85) {$\partial W_q=Z+Z_q^-$};
  \end{scope}
  \begin{scope}[xshift=5.18cm]
    \fill[blue!6] (1.34,0) arc (0:180:1.34)--cycle;
    \draw[black!55] (0,0) circle[radius=1.34];
    \draw[densely dashed] (-1.68,0)--(1.68,0) node[right] {$t=0$};
    \draw[chosen,line width=1.55pt] (27:1.34) arc (27:151:1.34);
    \foreach \p in {27,72,109,151,202,260,319}{
      \node[point] at (\p:1.34) {};
    }
    \node at (0,.56) {$t>0$};
    \node at (0,-.56) {$t<0$};
    \node at (0,-1.85) {$K_q\subseteq\Sigma_q$};
  \end{scope}
  \begin{scope}[xshift=11cm]
    \draw[fill=blue!6] (-1.36,-.73)--(1.36,-.73)--(-.23,.98)--cycle;
    \draw[other] (-1.36,-.73)--(1.36,-.73) node[midway,below] {$e$};
    \draw[chosen] (-1.36,-.73)--(-.23,.98) node[midway,left=2pt] {$q'$}
      --(1.36,-.73) node[midway,right=2pt] {$q$};
    \node[point,label=left:$a_0$] at (-1.36,-.73) {};
    \node[point,label=right:$a_1$] at (1.36,-.73) {};
    \node[point,label=above:$a_2$] at (-.23,.98) {};
    \node at (0,-1.85) {$T_q=T_{q'}=T\subsetneq T_e$};
  \end{scope}
\end{tikzpicture}
\caption{Aligned and reflected rows contribute to $Z$ and $Z_q^-$,
respectively, at disjoint placements of $q$
(Lemma~\ref{Triangular_Sections:boundary}). The circle illustrates
the hemisphere rule in one dimension. The heavy arc consists of the
faces with all vertices at $t\geq0$. At right the two sides other
than $e$ supply the potentials compared on the common equator in
Theorem~\ref{GlobalExt_TwoSides:two}.}
\label{fig:hemisphere}
\end{figure}

\subsection{Using the two potentials}\label{GlobalExt_TwoSides:ss2}
We recall the needed facts from the half-section construction in \S\S\ref{Triangular_Sections:ss3}--\ref{Triangular_Sections:ss5}. Use displacements from a relative interior point of $J$ in the transverse six-space, and the acute metric of $A$ in its two-dimensional plane. The three side normals act as the corresponding scaled inner products on this plane and vanish on a common complement $W$ of dimension four. Write $h$ for the circumcenter in the plane and $\xi_k$ for the barycentric coordinates there, with $h_k=\xi_k(h)$.

For side $q$ opposite $k$, cut the spherical fan by the hyperplane $H_q$ of its step normal. Use the subcomplex of this section consisting of faces with all vertices on the nonnegative side of $t=-d\xi_k$. This subcomplex is contractible and meets every closed section face meeting that hemisphere in a nonempty connected subcomplex. On it one has the potential $f_q$ of Lemma \ref{Triangular_Sections:num4} with differences the prescribed comparisons on $A+B$, the filling coefficients on $q+U$, and zero on other edges. To check that this version of the lemma applies, at a polygon of type $q+B$ the required boundary sum is the filling equation, and at $A+R$ it is $\partial Z_A=0$. The other local ray of the cut at $A+B$ goes strictly into the opposite hemisphere. These exhaust the polygons meeting the chosen edges by the product fans. Thus the proof of that lemma applies with the artificial filling as well.

Group the sites by the side steps of $A$. As in \S\ref{Triangular_Sections:ss4}, the groups are translates of $A$, reflected translates, pairs or single sites. The first are called aligned. Since $T_q=T$ on both chosen sides, all nonaligned groups are singletons or pairs on $e$, and there is at least one pair on $e$ by the strict inclusion. In particular every nonaligned site is intermediate in the strip of each chosen side. Its closed section cell in $H_q$ has a constant value of $f_q$ on its part in the subcomplex, since no supported edge can be there. In fact the products used for the two potentials have only aligned sites.

Consider now the spherical fan cut by the common four-space $W$. Use its full cellulation of the three-sphere. At each of its vertices $v$ define a value $g_q(v)$ as follows.
\begin{itemize}
\item If there is any nonaligned site at $v$, take its intermediate-cell constant for $q$. This is well defined since the intermediate cells containing $v$ have common intersection meeting the equator and thus containing a vertex of the nonnegative subcomplex.
\item Otherwise $v$ is an original link vertex, and we use $f_q(v)$. Indeed at a direction in $W$ all paired side equalities persist. With only aligned rows present, the face in the full link is already contained in $W$ by the two independent equalities. It is therefore unchanged on cutting.
\end{itemize}
At any original link vertex on this equator these rules give $f_q(v)$.

The two functions $g_q$ have identical differences on all edges of the cut. If a relative interior point of an edge has a nonaligned site, this site persists at both endpoints so both differences are zero. Otherwise the edge is an original link edge whose dual face consists entirely of aligned rows. Such a face is an actual product by the separated-cones argument in \S\ref{Triangular_Sections:ss6}, since the exchanged corners prevent edges changing both coordinates, the row steps repeat and the remaining edge normals annihilate the plane of $A$. In order four the second factor has order two and cannot be a square by the absence of three-cubes. Thus this edge is of type $A+B$ and its difference is the same for both functions.

By connectedness we may add a constant to one potential so that the two functions coincide, say in $g$. Every nonaligned site occurs on this equator. In fact the projection of the tile to the plane of $A$ is the hexagon of the three pairs of strips, and all its fibers have full dimension in the complementary space before quotienting by $\lin(J-J)$, as shown in \S\ref{Triangular_Sections:ss4}. At the projection of the common primal point, the fiber of each incident tile therefore gives nonzero cone directions in $W$ after quotienting. Thus each nonaligned site has the same constant for the two choices, read at a vertex of the cut. Both sites in a nonaligned pair on $e$ give the same constant since they always occur together on $W$.

Fix one pair group on $e$. Every other nonaligned group can be compared to this pair using a chosen side. More precisely the common-side choice of Lemma \ref{Triangular_Sections:num5} yields $k=0$ or $1$ and minimizers $x,y$ in the two groups with $\xi_k(x)+\xi_k(y)<2h_k$. Only those two indices are available to the pair, and the exceptional case of that lemma requires two singletons. The positive-section comparison of Lemma \ref{Triangular_Sections:num6} then identifies the two intermediate constants. To recall why it applies, the contact midpoint has positive $t$ and can be approached by interior points of the two tiles. Projection to the section along its side step preserves $t$ and sends the nearby interiors into the intermediate union. At the selected minimizers the positive interior meets the section itself, as in that proof. The constants therefore agree on the positive part of the section by connectedness along the projected paths. This comparison uses only the one chosen side, and all its supported edges avoid the nonaligned cells. Hence the value of $g$ is the same on all vertices with any nonaligned site.

Subtract that value. At an original link vertex with only aligned sites the corresponding facet is a genuine product of $A$ with a three-cell. Add $g$ there to the logarithmic scales in the $A$ factor. This preserves the scaling. The differences of $g$ on edges of $A+B$ give precisely the cancellations required, and all other triangle products are unaffected since the other factor has order three. This proves Theorem~\ref{GlobalExt_TwoSides:two}. \hfill$\square$

\subsection{A consequence for one common side}\label{GlobalExt_TwoSides:ss3}
\begin{cor}\label{GlobalExt_TwoSides:num2}
Suppose all supported products of triangles have a common side label $e$ up to sign. Suppose the layer of $e$ has order greater than three, and that each other side label of those products has paired layer of order at most three. Then $D$ has a scaling.
\end{cor}
\begin{proof}
Take a factor $A$ containing $e$ in a supported product. For either other side $q$ of $A$, any supported product through a prism $q+B$ must have $e$ in its triangle on $q$. It cannot have $e$ in the other factor by the nonzero cross evaluations of two sides of $A$. The two labels determine the third, up to translation or reflection of $A$, by the oriented sum and strict strip signs. Reflection cannot extend the very same pair, since the two possible third sites would have the same midpoint as the pair. Thus the oriented prism equation on the aligned placements gives a closed $Z_A$, as in Lemma \ref{Triangular_Sections:num3}. Any reflected copies contribute on disjoint placements.

Since $Z_A$ is nonzero, the ball $T$ of order at most three must have order three, with the cycle a multiple of its whole boundary. Hence on both these sides $T_q=T$, and the interval comparison chains give the required fillings. By contrast $T_e$ has larger order. Apply Theorem~\ref{GlobalExt_TwoSides:two} and repeat until the support is empty.

When all the product comparisons vanish, Theorem \ref{Torus_Relations:num4} gives a scaling.
\end{proof}

\section{Lattice heights above a product}\label{sec:GlobalExt_Height}
\noindent
We shall use the lattices generated by the vertices of a triangle and of a three-cell. We first give the calculation for a dual five-cell at a primal edge in dimension six, then isolate the parts which work in other dimensions.

\begin{thm}\label{GlobalExt_Height:num1}\label{GlobalExt_Height:th}
In the canonical lattice tiling of $\R^6$ by $P=-P$, suppose the dual cell at an edge $J$ is a product of a triangle $A$ with a three-cell $V$ containing a triangle. The differences of its sites generate the whole lattice in their five-dimensional real span. In either incident six-cell each further site has absolute lattice height one above the affine span of the product.
\end{thm}

Here and below a lattice height on a primitive hyperplane is an integral functional taking the value one on some lattice vector and vanishing on the hyperplane, after translation through a lattice point. The possible three-cells $V$ are the tetrahedron, the octahedron, the square pyramid and the triangular prism by \cite[Theorem~2.7]{G}.

\subsection{A product at an edge}\label{GlobalExt_Height:ss1}
Fix a dual five-cell of the stated form, dual to a primal edge $J$. Write
\[
                        O=A+V,\qquad
           A=\{a_0,a_1,a_2\},\qquad V\text{ one of the four three-cells}
\]
for its sites. Use zero as one entry of each set, by a compensating shift of the two factors and a lattice translation. Let $E_A,E_V$ be the respective spans of differences and $L_A,L_V$ the lattices generated by those differences. Denote the edge covector for a step $q$ by $n_q$ normalized by $n_q(q)=1$, so the corresponding supporting plane of $P$ has value $1/2$.

First consider a single factor. Every edge covector annihilates the opposite factor by repetition of the step with the same facet offset along $J$. Each factor has as affine dimension its order, and the edge covectors detect its whole space. Indeed projecting modulo the directions of the primal face of a factor gives distinct antipodal sites, by separating the tiles of any pair. A planar antipodal set has at most four vertices, with four forcing a parallelogram. This follows since the adjacent angle sums in the polygon are at most $\pi$ by the opposite support condition. A tetrahedron cannot project to such a parallelogram, since each third vertex in a triangle is strictly intermediate in the strip of the other edge. This strictness follows by testing the two other facet midpoints against the facet inequalities at the endpoints. In an octahedron the three opposite pairs have the same center since each has contact dual the whole octahedron. Thus the sites are $\pm p_i$, $1\le i\le3$, in coordinates about that center, with rank exactly three also in the ambient space. For a pyramid the base is a parallelogram and for a prism the second base is a translate, so the ambient rank in either case is also at most three. Each has at least five sites, giving rank three after projection. The edge covectors of each factor span the dual of its transverse quotient by the pointed fan there. These facts give the asserted ranks and detection.

In particular $H=E_A\oplus E_V$ has dimension five. There is a decomposition of the ambient space
\[
                         E_A\oplus E_V\oplus N
\]
where $N$ is the common kernel of the edge covectors of $O$. It is the line parallel to $J$. Denote the two factor projections by $\pi_A,\pi_V$.

For either factor $U$ let $K_U=\operatorname{conv}(U-U)$. Every point of $E_A$ can be reduced modulo $L_A$ into the interior of $K_A$ relative to its span. In the tetrahedron case every point of $E_V$ can be reduced into $K_V$, and in the octahedron case into its interior. For a simplex use difference coordinates of sum zero on its $p$ vertices. Then the lattice consists of the integral vectors of sum zero and $K_U$ is the ball of $\ell^1$ radius two. Round the $k$ largest fractional parts upwards and the others downwards, where $k$ is the sum of the fractional parts. The positive residual sum is at most $k(p-k)/p$. This gives strict inequalities for $p=3$ and equality at $p=4$ only for four half-integers. For an octahedron use the basis $p_i$. The lattice consists of integral triples with even sum, and $K_V$ is the $\ell^1$ ball of radius two. Round to nearest integers and correct parity if needed at the largest absolute residual. This gives residual norm at most $3/2$.

For a prism one uses the product of the triangle and interval bounds, both strict. For a pyramid with sites $0,b,c,b+c,v$, apex $v$, use the simplex on $0,b,c,v$ for rounding. Its differences generate the same lattice. We may shift the origin to a base corner for this purpose, since the shift preserves all differences.

Consequently
\begin{equation}\label{GlobalExt_Height:sat}
                         \Lambda\cap H=L_A\oplus L_V.
\end{equation}
Indeed $K_A\times K_V\subseteq 2P$ by all old site differences. The relative interior of this product lies in $\inter(2P)$ by strict radial contraction. Even in the equality case the reduced vector is interior to $2P$. The tetrahedral half vector is an average of two directed edge steps between disjoint pairs. For the simplex used in the pyramid choose a matching from its two negative to its two positive entries which avoids the one nonedge $[b,c]$. Thus both steps are actual edges there too. The triangle residual is a convex combination of differences with some weight at zero. The Cartesian combination therefore includes two distinct pure tetrahedral steps with positive weights. They are in the relative interiors of different facets of $2P$, proving the claim. No nonzero lattice vector is interior to $2P$, by disjointness of tile interiors. This proves~\eqref{GlobalExt_Height:sat}. Let $\eta:\Lambda\to\Z$ be either primitive height with this kernel, extended linearly. It exists since $H$ is spanned by lattice vectors.

We also need the following property of the strips of $U$. In its affine lattice the simultaneous strip bounds
\[
             0\le n_q(z-u)\le 1\quad (u,u+q\text{ adjacent in }U)
\]
hold only at the vertices of $U$. In a simplex this follows in integral barycentric coordinates. If there is one positive entry and some negative entries, the strip from a negative to the positive gives a value above one by strictness at all other positions. A single negative and two or more positives gives the same conclusion. For $(a,b,-c,-d)$ with $a\ge b\ge1$, $c,d>0$, the strip from the third vertex to the first gives $a+rb-sd\le1$ with $0<r,s<1$, hence $d\ge a$ and likewise $c\ge a$, impossible. In an octahedron the affine lattice about the center consists of integral triples of odd sum. On a step between signed axes the endpoint levels are $\pm1/2$ and the third axis is strictly intermediate, since otherwise facet pairing inside this octahedron would give another site. Sort the coordinate magnitudes as $a\ge b\ge c$. The step from the negative of the signed second axis to the signed first axis gives evaluation at least $(a+b-c)/2$, strictly greater if $c>0$. Thus $a=1,b=c=0$, as required.

For a prism use the triangle and interval rules separately. To prove the assertion for a pyramid write its site set as $0,b,c,b+c,v$ as above. A scaling on the pyramid induces a symmetric form on its span for which each edge normal is the image of its step up to positive scale. Indeed, by \cite[Lemma 7.2]{I}, integrating the scaling on this face gives values that give a symmetric pairing on the step differences. As its projected sites span all three transverse dimensions, that pairing is induced by an invertible linear map from the span to the covectors of the face. We use the same integration argument in \S\ref{GlobalExt_Height:ss3} below.

Write the form as a dot. We have $b\cdot c=0$ by repetition on the base. Set $r=b\cdot b>0,s=c\cdot c>0$ and decompose $v=\alpha b+\beta c+t$ with $t$ orthogonal to the base. By the triangular strips $0<\alpha,\beta<1$. The base corner $b+c$ is strictly below the upper level of the strip from zero to $v$, since equality would require another site $b+c-v$ in the pyramid by facet pairing there. Thus
\[
              m=t\cdot t>r\alpha(1-\alpha)+s\beta(1-\beta).
\]
A lattice position $z=ib+jc+kv=Xb+Yc+kt$ satisfying the strips has $X=i+k\alpha,Y=j+k\beta$ in $[0,1]$. The upper strip inequalities for steps from $ab+dc$ to $v$, $a,d\in\{0,1\}$, give
\[
                m(k-1)\le r(\alpha-a)(\alpha-X)+s(\beta-d)(\beta-Y).
\]
Choose each of $a,d$ to make its term nonpositive. The lower inequalities give
\[
                -mk\le r(\alpha-a)(X-a)+s(\beta-d)(Y-d).
\]
The smaller of $\alpha X$ and $(1-\alpha)(1-X)$ is at most $\alpha(1-\alpha)$, and likewise for the second term. Hence $-1<k\le1$. Integrality leaves precisely the base vertices or $v$. This proves the integral strip assertion in all cases.

\subsection{Primitive heights}\label{GlobalExt_Height:ss2}
\begin{lem}\label{GlobalExt_Height:num2}\label{GlobalExt_Height:height}
Let $F$ be either six-cell containing $O$. Every site $w$ of $F$ outside $O$ has $|\eta(w)|=1$.
\end{lem}
\begin{proof}
Height zero is impossible by~\eqref{GlobalExt_Height:sat} and the integral strip property. Change the sign of the height if needed and write $h=\eta(w)>0$.

First recall a parity observation. If two site differences are congruent modulo $2\Lambda$, the duals of their respective pair contacts are translates, with the same sites up to translation. Indeed the two pair midpoints are translates by a lattice vector. Each midpoint lies in the relative interior of its contact by central symmetry of that contact. The tiles at the midpoint are exactly those of the contact dual.

If $h$ is even, $w$ has parity in the image of $L_A\oplus L_V$. The differences of two triangle vertices, allowing zero, represent every class of $L_A/2L_A$. The same is true in the octahedron for $L_V$, where representatives in the even-sum lattice are zero, the six unoriented steps $p_i\pm p_j$, and the class of $2p_1$. The same coverage holds for a prism by taking differences in each block, and for a pyramid since the base covers all four base parities and its differences from the apex cover the remaining four. In a tetrahedron just the parity of the full set of four entries is omitted, since differences of two distinct vertices correspond to subsets of size two in the even-subset representation. Thus unless the latter parity occurs we can take $a\in O$ such that $w-a$ has the parity of a difference within $O$ (one may take $a=0$). The contact dual of that difference has all sites in $O$, so the parity observation would force height zero. The zero difference has just the tile center at its midpoint and cannot represent a nonzero contact in this argument. In the exceptional case take $a$ with a nonzero tetrahedral entry, keeping the triangle entry zero. This toggles two bits in that four-element set, so again $w-a$ has represented parity. This excludes all positive even heights.

Suppose $h\ge3$. Choose $t\in\Lambda$ of height one, so $w=ht+w_0$, with $w_0\in L_A\oplus L_V$. We shall find a lattice point
\begin{equation}\label{GlobalExt_Height:lift}
                    x=\frac{w}{h}+\left(1-\frac1h\right)y-z,
                         \qquad y,z\in\operatorname{conv}O.
\end{equation}
Choose the two blocks separately. Treat a prism block as a triangle and interval, and a pyramid by taking the simplex on $0,b,c,v$ with a base corner as origin. In a simplex block with $p$ entries, choose integer coefficients $r_i$ representing $-w_0$ in that block modulo $h$ and with sum $-1$. Here we use the physical entries of the simplex, one being zero, so the coefficient at that zero entry can enforce the sum condition. First take each residue in $\{0,\ldots,h-1\}$, choosing the residue at zero by the sum condition. Their sum is $kh-1$. Subtract $h$ from the $k$ largest residues. The positive sum of the resulting coefficients is at most
\[
                           \frac{(p-k)(kh-1)}{p}.
\]
For $p=2,3$ this is strictly below $h-1$. For $p=4$ it is at most $h-1$ after rounding down. Indeed the unrounded bounds for $k=1,2,3$ are respectively $3(h-1)/4$, $h-1/2$ and $(3h-1)/4$. The first is strictly below $h-1$, and the last is at most $h-1$ since $h\ge3$. Thus $r=(h-1)y-hz$ in barycentric coordinates of two points of this block. Allocate the positive and negative parts to the two terms and distribute any common remainder uniformly. When the bound is strict both barycentric vectors are strictly positive.

In the tetrahedral case if the positive sum equals $h-1$, at least one of the positive and negative parts is supported on at least two entries. For $k=3$ the three subtracted entries all give strictly negative residuals. For $k=2$ the two subtracted entries do as well. Hence the difference $y-z$ in this block is a convex combination involving at least two different directed tetrahedral steps. This conclusion also holds in the strict case by using all pairings of the positive barycentric weights. For the simplex in a pyramid one avoids any difficulty with the single nonedge as follows. In the equality case with $k=3$ there are three negative entries, giving at least three different directed differences. For $k=2$ both remaining residues must be positive if their sum equals $h-1$, since otherwise the three largest residues would sum to at least $3(h-1)>2h-1$. Thus there are at least four different directed differences. In both cases these differences include at least two actual edge steps. In the strict case take all pairings as before.

In an octahedral block the target for $(1-1/h)y-z$, expressed relative to its center, is a translate of an even-sum lattice coset. More explicitly with center $c$ the expression is $-c/h$ plus a vector in the $\ell^1$ ball of radius $2-1/h$. The prescribed congruence modulo $L_V$ can be met in its interior by the bound $3/2$ above, choosing both entries interior to the octahedron.

The resulting $x$ has height one and is integral. But
\[
                 x=\frac1h(w-z)+\left(1-\frac1h\right)(y-z).
\]
Both differences lie in $2P$. The second is interior, since the triangle factor permits positive weight at difference zero, while the other factor permits two distinct directed edge steps with positive weight, using strictly positive weights on every vertex of an octahedral or prism block when present. These two pure steps are in the relative interiors of distinct facets. This contradicts the lattice packing.
\end{proof}

This proves Theorem~\ref{GlobalExt_Height:th}. The rank and strip arguments of the first section concern only the individual factors and the given sites. They remain valid in every ambient dimension. For an interval the same statements follow directly from the single strip inequality.

\subsection{A projection test}\label{GlobalExt_Height:ss3}
\begin{lem}\label{GlobalExt_Height:num3}\label{GlobalExt_Height:split}
In any dimension let $U$ be the site set of a dual interval, triangle, tetrahedron, octahedron, square pyramid or triangular prism. Take one site to be zero. Write $E_U$ for the span of $U$, $L_U$ for the lattice it generates and $\pi_U$ for the projection to $E_U$ along the common kernel of its edge covectors. If $\pi_U\Lambda=L_U$, and $E_U$ is a proper subspace, then $P$ is a direct product of translative tiles in complementary spaces.
\end{lem}
\begin{proof}
Write $E=E_U$, $W=\ker\pi_U$, $\Gamma=\Lambda\cap W$. Then $\Lambda=L_U\oplus\Gamma$. Let $p$ be the projection of a point of the common primal face of the tiles at $U$. At any point $p+w$ with $w\in W$, a tile containing the point has center projecting to a vertex of $U$, since the strip bounds are exactly those of the integral strip property of \S\ref{GlobalExt_Height:ss1}. Further all such sites $u+\gamma$ with fixed $\gamma\in\Gamma$ occur together if one occurs, by equality in the facet inequalities along the edges of the connected factor $U$.

For $z\in E$ put $C_z=\{w:z+w\in P\}$. We just proved $C_{p-u}$ is one common set $C$ for all $u\in U$, and $C+\Gamma$ covers $W$. It is a tiling. Overlap in relative interiors would give a tile contact whose directions include $W$ for two centers differing in $W$, impossible by a separating support. Here $C$ is full-dimensional in $W$ by coverage. Every fiber has volume at most $\operatorname{covol}(\Gamma)$ by the same packing argument. On the open set $p-\inter_E\operatorname{conv}U$ the fibers contain $C$ by convexity and hence equal it. Every fiber is contained in $C$, since mixing a point outside $C$ with a supporting point of $C$ in a fiber in that open set would contradict equality on the open set.

For $w$ interior to $C$, the horizontal section $P^w=\{z:z+w\in P\}$ tiles $E$ by $L_U$, since no other translate of $C$ meets that interior and the same separating support argument gives packing. These sections therefore all have equal volume. For any two sections their Minkowski average lies in the section at the midpoint of the two parameters. The three sections have equal positive volume. Equality in the Brunn--Minkowski inequality therefore forces the first two sections to be homothetic \cite{BM}. Their volumes agree, so they are translates. The supporting levels of the covectors of all the edges of $U$ are fixed on each section, by the points $p-u$ in it and the facet inequalities. Thus these translates coincide since the covectors span $E^*$. Taking closures gives the direct product.
\end{proof}

In particular, if the full lattice is generated by the factor lattices of a product and one additional vector, then a projection of that vector into a factor lattice gives a decomposition whenever the projected factor is proper. Repeated steps guarantee that the projection annihilates all the other factors.

\section{Heights and reflections for products of small factors}\label{sec:GlobalExt_HeightProducts}
\noindent We apply the strip inequalities of Section~\ref{setup} to products whose factors have order at most three. Here a square means a parallelogram.

\begin{thm}\label{GlobalExt_HeightProducts:num1}\label{GlobalExt_HeightProducts:main}
Let $O$ be a dual face which is a product, on incidences and sites, of intervals, triangles and three-cells. The difference lattice of $O$ is saturated in its span. For any additional site $x$ of a dual cell containing $O$, the difference from any vertex of $O$ to $x$ is nonzero and primitive in the quotient by that lattice.
\end{thm}

The first two lemmas below give the proof. We will then consider two such products meeting along a facet. No comparability of the scales chosen on different top cells is assumed.

\subsection{Products and heights}\label{GlobalExt_HeightProducts:ss1}
For the first two lemmas work in any dimension $d$. Choose a site of $O$ as origin. Write $J$ for the primal face dual to $O$ and $N$ for its space of directions.

Refine the factors by splitting prisms and cubes into triangle and interval factors, as appropriate. Each refined factor is now a segment, a triangle, a tetrahedron, an octahedron or a square pyramid, by the three-cell list \cite[\S2]{G}. In each there is exactly one class, and these are precisely the separate classes of the product. Use a site as origin, translating by a lattice vector. Put
\[
                   O=\sum_i U_i,\quad 0\in U_i,\qquad
     E_i=\lin U_i,\quad L_i=\Z U_i,\qquad H=\sum_i E_i,\quad L=\sum_i L_i .
\]
The spaces of the factors and $N$ are complementary by the ranks just established. If $q$ is a directed facet step, let $n_q$ be its covector normalized by $n_q(q)=1$, so $\max_P n_q=1/2$. The covectors of the steps of each factor annihilate all other factors by repetition of a step with the same wall offset. By the elementary rank calculations in \S\ref{GlobalExt_Height:ss1} each block has rank its order and its own covectors detect its entire space. Hence
\[
                        \R^d=\bigoplus_i E_i\oplus N .
\]
Use $\pi_i$ for projection to $E_i$ in this decomposition.

We give the details needed to extend the height estimates of \S\S\ref{GlobalExt_Height:ss1}--\ref{GlobalExt_Height:ss2} to many factors. The following observation handles simultaneous equalities in several of the estimates.

\begin{lem}\label{GlobalExt_HeightProducts:num2}\label{GlobalExt_HeightProducts:support}
Suppose $a,b$ are distinct sites of a product $O$ as above. Every facet of $2P$ through $b-a$ comes from a step of one factor in $O$. Consequently if a point of
\[
              \prod_i K_i\subseteq 2P,\qquad
              K_i=\operatorname{conv}(U_i-U_i),
\]
has each block in $\operatorname{int}_{E_i}K_i$ or expressed as a convex combination of differences with positive weights on two distinct directed edge steps of that factor, it is interior to $2P$.
\end{lem}
\begin{proof}
A facet through $b-a$ gives a facet through $(a+b)/2$ of the tile at $a$. That midpoint is in the relative interior of the tile contact, by its central symmetry. The facet therefore contains the full contact, hence $J$, so gives an edge of $O$ from $a$. Each such edge is from a factor. For the consequence, expand the point as a convex combination of full site differences, using all independent block choices. A supporting facet has to be tight on every contributing difference. It comes from one block and its covector vanishes on all other blocks. It cannot be tight at an interior block position, or at two distinct directed pure edge steps in that block, since each of those steps is in the relative interior of its own facet of $2P$.
\end{proof}

\begin{lem}\label{GlobalExt_HeightProducts:num3}\label{GlobalExt_HeightProducts:primitive}
One has $L=\Lambda\cap H$. If $x$ is any further site of a dual cell containing $O$, then $x\notin H$. On $\Lambda\cap(H+\R x)$ let $\eta$ be a primitive integral height vanishing on $H$. Then $|\eta(x)|=1$.
\end{lem}
\begin{proof}
In each block any position can be reduced modulo $L_i$ into $K_i$. For completeness, in a simplex use barycentric differences of sum zero. The integer lattice is given by integral differences and the body by positive sum at most one. Round up the $k$ largest fractional parts and round the rest down, where $k$ is the sum of the fractional parts. With $p\le4$ entries the positive residual sum is at most $k(p-k)/p\le1$, equality only for four half-integers. Then use an average of two steps from the two negative entries to the two positive entries. In a pyramid $0,b,c,b+c,v$ with apex $v$, use the simplex $0,b,c,v$ and in the equality case match the entries avoiding the single nonedge $[b,c]$. In an octahedron use coordinates about its center with vertices the three signed basis vectors. The lattice of differences has even coordinate sum and $K_i$ is the $\ell^1$ ball of radius two. Nearest integer rounding, with a parity correction at the largest absolute residual if needed, has norm error at most $3/2$. Thus all reduced positions simultaneously satisfy Lemma~\ref{GlobalExt_HeightProducts:support}. No nonzero lattice vector lies in $\operatorname{int}(2P)$ by disjointness of tile interiors. This proves the saturation assertion.

Pair differences congruent modulo $2\Lambda$ have translated contact duals, since their midpoints differ by a lattice translation and are in the relative interiors of the contacts. This includes a zero difference with the convention that its midpoint lies in just one tile. In each block the differences of entries represent all classes modulo $2L_i$ except in a tetrahedron, where just the sum of the four entries is omitted. In a simplex this is the description by even subsets of indices, the differences giving subsets of size zero or two. In a pyramid the square base covers all four base parities and the apex gives the other four. In an octahedron the six unoriented edge steps together with zero and twice a signed axis give the eight parities in the even-sum lattice.

Thus every class in $L/2L$ is a sum of three old site classes. In each exceptional tetrahedral block add one of the three nonzero tetrahedral entries to the missing parity to obtain a represented difference. If $x$ has even height, including zero, choose $a,b,c\in O$ so that $x-a\equiv b-c\bmod 2\Lambda$. The dual of the first contact is then a translate of a subface of $O$. This implies $\eta(x)=0$. To exclude a further site of height zero, apply the integral strip test of \S\ref{GlobalExt_Height:ss1} separately on each block. In detail, $\pi_i x\in L_i$ and $0\le n_q(x-u)\le1$ for each edge $u,u+q$ of that block by the wall inequalities at the common primal vertex. The test states that the only such integral positions are the entries of $U_i$. Its pyramid case uses a scaling on that face, available here by restriction. Thus $x$ belongs to $O$.

Finally suppose $h=\eta(x)\ge3$, changing the sign of the height if needed. Write $x=ht+x_0$ with $\eta(t)=1$ and $x_0\in L$. The rounding in Lemma~\ref{GlobalExt_Height:num2}, primitive-height proof finds $y,z\in\operatorname{conv}O$ with
\[
           x/h+(1-1/h)y-z\in\Lambda
\]
and with $y-z$ meeting Lemma~\ref{GlobalExt_HeightProducts:support} in every block. To record the estimates, in a simplex, including the indicated simplex in a pyramid, take residues for $-x_0$ modulo $h$, using the coefficient at the zero entry for total congruent to $-1$. With representatives in $[0,h-1]$ their total is $kh-1$. Subtract $h$ at the $k$ largest residues. The resulting positive sum is at most
\[
                 \left\lfloor (p-k)(kh-1)/p\right\rfloor\le h-1 .
\]
This gives coefficients of $(h-1)y-hz$, distributing unused common mass uniformly. Equality requires four entries with $k=2$ or $3$. With $k=3$ there are three negative entries, with $k=2$ two negative and two positive entries, since three residues of size at least $h-1$ would exceed $2h-1$. Taking all pairings gives at least two genuine directed steps even in the pyramid. In an octahedron the translated $\ell^1$ ball for $(1-1/h)y-z$ has radius $2-1/h>3/2$, so both positions can be interior. These estimates prove the assertion about $y-z$. The displayed lattice vector has height one, but is the combination of $x-z\in2P$ and $y-z\in\operatorname{int}(2P)$ with respective weights $1/h,1-1/h$, a contradiction.
\end{proof}

This completes the proof of Theorem~\ref{GlobalExt_HeightProducts:main}. We now take $d\ge7$, assume $P$ is indecomposable and specialize to $O$ of order $d-1$. Thus $J$ is an edge and $N$ a line. Suppose that every top cell has a scaling. Choose them arbitrarily. Call a dual $(d-1)$-cell a comparison, and call it supported if the change between the scalings on the two top cells is nonconstant on its active classes. We consider only comparisons $O$ which are products of factors of order at most three. Other comparisons may occur in the tiling.
\begin{lem}\label{GlobalExt_HeightProducts:num4}\label{GlobalExt_HeightProducts:missing}
If $O$ is supported then at least one $U_i$ is a tetrahedron.
\end{lem}
\begin{proof}
We shall use the consequence
\begin{equation}\label{GlobalExt_HeightProducts:shift}
                     \pi_i x\notin L_i\qquad
                (x\in\Lambda,\ |\eta(x)|=1)
\end{equation}
for every factor, including intervals. Otherwise $\pi_i\Lambda=L_i$ by Lemma~\ref{GlobalExt_HeightProducts:primitive}. The splitting argument in \S\ref{GlobalExt_Height:ss3} applies to a single such factor, independently of all remaining factors. It uses its integral strip test, the spanning of its dual by the edge covectors, and the simultaneous occurrence of all its entries at a point of $J$. These hold also for an interval. The conclusion is a direct product decomposition, contrary to assumption.

At either incident top cell $F$, integrate the scaled directed normals supplied by the scaling on its graph, taking value zero at site zero. By \cite[Lemma~7.2]{I} the resulting covectors $f(a)$ span the ambient dual and satisfy $f(a)(b)=f(b)(a)$ on all sites. Here the sites themselves span the ambient space by Lemma~\ref{GlobalExt_HeightProducts:primitive}, since there is a site outside the proper facet $O$. Thus $f(a)=Q_Fa$ for a symmetric invertible linear map into covectors. Indeed define it on a site basis, then use symmetry against the basis. On each $E_i$ its restriction is fixed up to a positive multiplier, since there is one class there. It is nondegenerate on that block since its image annihilates $N$ and all other blocks.

Suppose two incident scalings have a common edge step $q$ of height one, reversing its orientation as needed. Then $Q_Fq$ in the two scalings is a positive multiple of the same covector. The restriction of this covector to each $E_i$ is nonzero by~\eqref{GlobalExt_HeightProducts:shift}, symmetry and nondegeneracy. Thus the multiplier between the scalings on every $E_i$ is the same, by evaluating $Q_F q$ on $E_i$. This excludes support.

If no tetrahedral factor occurs, choose exterior sites $x,y$ in the two top cells, one in each. By the height lemma $x-y$ has horizontal parity, hence that of $a-b$ for some $a,b\in O$ by the block lists. The contacts of $x,a$ and $y,b$ are therefore translates. In the first contact dual a path between the ends must use an edge from $O$ to its exterior, by connectedness. This edge has absolute height one and a translated copy in the second contact dual, giving the forbidden common step.
\end{proof}

\subsection{Two products meeting in a facet}\label{GlobalExt_HeightProducts:ss2}
Consider a supported $O=A+V$, where $V$ is a tetrahedral factor, $A$ the product of the rest. Choose a triangular facet $B$ of $V$. Use an origin in $G=A+B$ and write $V=B\cup\{v\}$. Let $O'$ be a distinct supported comparison containing $G$ as a facet, also a product of factors of orders at most three. We compare their lattices without assuming that $O$ and $O'$ are in a common top cell.

Since $G$ is a facet of a product, it is obtained by lowering one factor by one order. The classes within $G$ give its refined product decomposition uniquely up to shifts and permutation. Indeed the copies of each factor are precisely the components of its own class graph with the other positions fixed. Through a specified origin these layers fix all the factor sites. Thus in passing to $O'$ one either extends $B$, or keeps it and modifies the other factors. All possibilities for the factor or factors being changed in $G$ are
\begin{itemize}
\item one triangle extended to a tetrahedron, an octahedron or a square pyramid on a triangular facet,
\item an interval extended to a triangle,
\item two intervals together extended to a square pyramid on its base,
\item no factor, in which case a new interval is adjoined.
\end{itemize}
Write $L_G$ and $H_G$ for the lattice and real span generated by $G$. Let $w$ be one new site in the extended factor, keeping zero in the unchanged factors. Then the lattices generated by $O,O'$ are $L_G+\Z v,L_G+\Z w$. Indeed every new entry of each listed extension generates the quotient of its difference lattice by that of its facet. For the pyramid on a triangular facet use, for instance, $0,b,c,b+c,v_0$ with the facet $0,b,v_0$. For an octahedron with facet the positive axes, differences within the facet have coordinate sum zero and a new difference has sum $-2$ in the even-sum lattice.

\begin{lem}[Determinant bound]\label{GlobalExt_HeightProducts:num5}\label{GlobalExt_HeightProducts:det}
If the images of $v,w$ in $\R^d/H_G$ are independent, then $|\eta(w)|=1$.
\end{lem}
\begin{proof}
The two images in $\Lambda/L_G$ are primitive by Lemma~\ref{GlobalExt_HeightProducts:primitive} applied to both products and the indicated lattice bases. The quotient is a rank-two lattice since $L_G$ is a direct summand in the saturated lattice of $O$. Suppose the index of the two images is greater than one. Choose a prime $p$ dividing the index. In the quotient modulo $p$ their reductions are dependent and both nonzero. We obtain
\[
               m v+w+g\in p\Lambda,\qquad g\in L_G,\qquad
                      1\le |m|\le p/2.
\]
Use $m=-1$ if $p=2$. Put $\alpha=m/p$, $\beta=1/p$ and $\rho=1-|\alpha|-\beta\ge0$. We will choose $g'\equiv g\bmod pL_G$ such that
\[
                       X=\alpha v+\beta w+g'/p
\]
is a convex combination of differences of sites of $O$ and differences of sites of $O'$. The differences are chosen separately in the two products, so no intersection of their primal edges is needed.

Give weight $|\alpha|$ to differences in $O$ having the new entry $v$ against an old $B$ position, with sign $\operatorname{sgn}\alpha$. Give weight $\beta$ to differences in $O'$ having $w$ against an old position of the extended factor, in this order. The remaining weight $\rho$ uses differences in $G$. All positions allowed to vary in different blocks can be mixed independently, by the actual product incidences. A convex combination with a free endpoint in a block permits that endpoint anywhere in the convex hull of its entries.

On each block unchanged by both extensions use any representative of the residue $g/p$ modulo the block lattice obtained by the first rounding of Lemma~\ref{GlobalExt_HeightProducts:primitive}. Use the same convex mixture of differences there in all three weights. Where an extension changes a block, we have to account for its prescribed endpoint. If it extends a pair of intervals to a pyramid use their two coordinates separately for all old endpoints, which are in the base square. If it adds a new interval, no old coordinate is prescribed by that extra factor.

Here is the rounding for each affected old simplex, of $s=2$ or $3$ entries. Let $a$ and $b$ be the total weights with the positive or negative endpoint, respectively, prescribed as a new position in this block. For instance on $B$ these include $\max(\alpha,0)$ and $\max(-\alpha,0)$ respectively, and $a$ also includes $\beta$ if $O'$ extends $B$. We need the old contribution in this block of the form
\[
                   (1-a)y-(1-b)z,\qquad y,z\in\operatorname{conv}U ,
\]
for $U$ the old simplex. The same $y$ can be used at every free positive endpoint and similarly for $z$. Take representatives of the coefficients of $g$ modulo $p$ in $[0,p-1]$, choosing the coefficient at the origin to give total congruent to $p(b-a)$ modulo $p$. If the sum is $p(k+b-a)$, subtract $p$ at the $k$ largest entries. Here $0\le k\le s$. The positive sum is at most
\[
                   \left\lfloor p(s-k)(k+b-a)/s\right\rfloor .
\]
This is at most $p(1-a)$. For $k=0,s$ the assertion is immediate, and for $s=2,k=1$ use $a+b\le1$. For $s=3,k=1$ the excess before taking the floor is $p(a+2b-1)/3$, and for $k=2$ it is $p(2a+b-1)/3$. Both are less than one, since for odd $p$ we have $a+b\le(p+1)/(2p)$, and for $p=2$ both $a,b\le 1/2$. Allocation of positive and negative parts gives $y,z$ as required, with any common remainder distributed uniformly. This constructs $X\in 2P\cap\Lambda$ as claimed. It is nonzero by independence in the quotient.

We show $X$ is interior. If a facet of $2P$ supports this mixture, its step must be common to $O$ and $O'$ by the two positive weights and Lemma~\ref{GlobalExt_HeightProducts:support}. Hence the step lies in $H_G$ by independence. In $O$ the tetrahedron steps lying in $H_G$ are exactly the steps of $B$. None of their supports is tight on the weight $|\alpha|$, since $v$ is strictly intermediate in every $B$ edge strip. No unchanged block can supply the supporting step either, by its mixture on the $|\alpha|$ weight and the block test in Lemma~\ref{GlobalExt_HeightProducts:support}.

The only remaining possibility is a step in a block of $A$ changed by $O'$. On that old block $a=1/p,b=0$. In the preceding rounding its positive sum is strictly less than $p-1$ for $s=2$, and also for $s=3$ except possibly $p=2,k=2$. In fact for $s=3$ the nontrivial bounds are $2(p-1)/3$ and $(2p-1)/3$. In the strict cases the free $y,z$ have all entries positive, so the mixture in the $|\alpha|$ weight permits zero difference in this block with positive weight. In the exceptional case of equality the three residuals are $1,-1,-1$ up to order, so the same weight uses two distinct directed edge steps of this triangle with positive weights. Neither situation permits the specified support. Thus $X$ is interior, contrary to lattice packing.
\end{proof}

\begin{lem}\label{GlobalExt_HeightProducts:num6}\label{GlobalExt_HeightProducts:parallel}
The products $O,O'$ span the same horizontal space $H$, and $O'$ extends $B$.
\end{lem}
\begin{proof}
If the spans differ, Lemma~\ref{GlobalExt_HeightProducts:det} gives $|\eta(w)|=1$. There is a block of $A$ unchanged by $O'$. Indeed $\dim A=d-4\ge3$, whereas at most two orders of $A$ can participate in an extension. The $w$ chosen above has projection zero to that unchanged block since its covectors annihilate the extension. This contradicts~\eqref{GlobalExt_HeightProducts:shift}.

Thus the spans agree. In the common saturated lattice we have $w=\pm v+g$ for $g\in L_G$, since both generate the quotient over $L_G$. Projection to $E_B$ along the common kernel of the two independent $B$ normals sends $L_G$ to $L_B$. It does not send $v$ to $L_B$, since $v$ is strictly intermediate in all the strips and integral positions in the strips are exactly the triangle vertices. If $B$ were unchanged the projection of $w$ would be zero. This is impossible.
\end{proof}

\subsection{Reflection in a tetrahedral factor}\label{GlobalExt_HeightProducts:ss3}
Keep the two supported products $O,O'$ above and suppose $O'$ has at least as many tetrahedral factors as $O$.

\begin{lem}\label{GlobalExt_HeightProducts:num7}\label{GlobalExt_HeightProducts:reflect}
The product $O'$ is $A+V'$ with
\[
                     V'=B\cup\{b_1+b_2-v\},
               \qquad B=\{b_1,b_2,b_3\}
\]
for some numbering. The factor spaces, factor lattices and the linear maps from those spaces to covectors determined by scalings on the factors are unchanged, the last up to a positive multiplier on each separate factor. In particular $N$ is unchanged.
\end{lem}
\begin{proof}
By Lemma~\ref{GlobalExt_HeightProducts:parallel} the second comparison extends $B$. The extension must be a tetrahedron, since an octahedron or a square pyramid would lower the number of tetrahedra. Write $V'=B\cup\{v'\}$. Then $v'=\pm v+g$, $g\in L_G$. Both extra entries project to zero on $A$, since the corresponding factor covectors annihilate their steps. Thus $g\in L_B$. For any $b,b'\in B$ with $b+b'\equiv g\bmod 2L_B$ the two edge steps $v-b$ and $v'-b'$ have equal parity, so are equal up to sign by translation of contacts. The sign is common to every such equation, by projection modulo $H_G$.

If $g\equiv0$ take the three pairs $b=b'$. They require the plus sign and $v'=v$, giving the original product, which is impossible. Otherwise the two pairs exchange distinct $b_1,b_2$ by the triangle parity list. They require the minus sign and give $v'=b_1+b_2-v$. In particular the spans and lattices agree. To compare the linear maps on this factor, normalize the two scalings to coincide on $B$. The triangles on $b_1,b_2,v$ and $b_1,b_2,v'$ are related by inversion about the midpoint of $b_1,b_2$. The normal relations on them agree up to the corresponding signs, by uniqueness of the triangular dependence with one coefficient fixed. A basis of $E_V$ consists of two steps of $B$ and one such repeated step outside $E_B$. Thus the linear maps to covectors agree on the whole factor. All unchanged factors have their original maps up to a positive multiplier, proving the assertion.
\end{proof}

\section{The rank of a product face in dimension seven}\label{sec:GlobalExt_RankSeven}
\noindent Work in dimension seven. The next theorem is conditional on the existence of local scalings at vertices. We shall use its conclusion only in Division~VII.

\begin{thm}\label{GlobalExt_RankSeven:num1}\label{GlobalExt_RankSeven:rank}
Suppose every dual seven-cell has a scaling, with no compatibility required between scalings. Let $O$ be a dual six-cell with at least two active classes. Then its actual sites have affine rank six, their differences generate the full lattice in their span, and each of the two seven-cells containing $O$ has sites of affine rank seven. In all three cells the convex hull of the actual sites realizes exactly the dual face incidences.
\end{thm}

The main point concerns the case $O=A+V$ with $A$ a triangle and $V$ of order four. By \cite[Theorem~7.1]{I} the other possibilities are products of factors of orders at most three. For them the rank and lattice conclusions follow from \S\ref{GlobalExt_HeightProducts:ss1}, primitive-height lemma. For any top cell with a scaling and full site rank, integrate the scaled normals on the graph to get a covector at each site. With site zero taken as origin let $f(0)=0$. The covectors span the full dual space, their hull has the original incidences, and
\begin{equation}\label{GlobalExt_RankSeven:sym}
                              f(x)(y)=f(y)(x)
\end{equation}
by \cite[Lemma~7.2]{I}. Thus $f(x)=Qx$ on all sites for a symmetric invertible linear map into covectors. Define the map on a site basis and apply~\eqref{GlobalExt_RankSeven:sym} against that basis. This proves the convex hull conclusion for such a cell and all its faces. We also use~\eqref{GlobalExt_RankSeven:sym} when the full rank conclusion has not yet been obtained.

\subsection{An integral basis in the product}\label{GlobalExt_RankSeven:ss1}
Work with $O=A+V$ as above, an actual product in incidences and site sums. We may take a common origin by lattice translation. Edge normals of either factor annihilate all differences of the other by the repeated copies of walls. In particular the triangle plane is independent of the other span, since its own covectors detect the plane. For an edge step $q$, write $n_q(q)=1$ for normalization of the directed wall covector. On any dual cell containing an edge $u,u+q$ the sites satisfy
\[
                          0\le n_q(x-u)\le1
\]
by the two endpoint tile inequalities. Equality at either end pairs the site at that step by facet pairing.

Take a three-facet $B$ of $V$ and choose the origin in $A+B$. The product $A+B$ has affine rank five. We record the version of \S\ref{GlobalExt_HeightProducts:ss1}, primitive-height lemma used here. For a genuine product $G$ of factors of orders at most three its generated difference lattice is saturated in its real span $H_G$. A further site of any containing cell cannot belong to $H_G$. Moreover if $x$ is a further site, it generates
\[
              \big(\Lambda\cap(H_G+\R x)\big)/(\Lambda\cap H_G).
\]
Indeed the proof there applies in this last lattice of one higher rank. The saturation rounding uses differences in $G$, and the second rounding uses just differences within $G$ and from $x$ to $G$. The supporting facets of $2P$ at any old difference come from a single block step, since the midpoint of the two centers is in the relative interior of their contact. Thus the interior contradictions are in the original $2P$ regardless of the rank of the sublattice. The zero-height test uses just the integral strip test on each low-order factor \S\ref{GlobalExt_Height:ss1}. In the even-height test the translated contact is a translate of a face in $G$, which still excludes every nonzero even height. This argument needs no full-dimensional tiling inside that smaller span.

Choose $v\in V\setminus B$. The preceding assertion makes the rank of $O$ at least six. Rank seven would give full rank to a top cell containing it, hence a geometric six-facet by the scaling argument above, a contradiction. Thus
\[
               H=\lin O=E_A\oplus E_V,\qquad
          \Lambda\cap H=L_A\oplus L_V,\qquad L_V=L_B+\Z v ,
\]
where each $E$ denotes the corresponding span of differences and each $L$ the lattice of differences. The second equality follows by the primitive extension assertion. The rank of $E_V$ is four.

We will use parities in $\Lambda/2\Lambda$ and the direct summand of horizontal parities $(\Lambda\cap H)/2(\Lambda\cap H)$. Two incident pairs whose differences have equal parity have translated contacts and identical contact duals up to that translation. Their midpoints differ by a lattice translation and lie in the relative interiors of the contacts by central symmetry. Zero difference may be included by taking the single tile at its center. In particular the sites of one dual cell have distinct parities.

\subsection{What a rank failure would imply}\label{GlobalExt_RankSeven:ss2}
Let $F$ be a top cell through $O$ and call the sites in $F\setminus O$ exterior. No exterior site's parity belongs to $[O]+[O]+[O]$, writing brackets for parities. This is the first endpoint test of \cite[Lemma~10.2]{I}, whose proof works in every dimension. Indeed if $x-a$ has the parity of $b-c$ for $a,b,c\in O$, then the contact with the tile at $a$ has the direction of the primal edge dual to $O$. It contains that edge's endpoint dual to $F$. Every defining facet in the tile at $a$ then contains the whole edge, so the other tile at $x$ does also.

Suppose $F$ does not have full rank. Then all its sites lie in $H$. The triangle $A$ has all four possible parity differences. In $V$ take five entries including zero giving an affine lattice basis. Such a choice follows from $L_V=L_B+\Z v$ and a basis of entries of $B$, immediate in the three-cell list \cite[\S2]{G}. For the octahedron, for example, use three positive axes and one negative axis in centered coordinates, then translate a chosen vertex to zero. For a pyramid use three corners of the base and the apex. The triple sum of this five-element basis set in parity contains all classes except the sum of its four nonzero entries. Any sixth entry adds this omitted class to the triple sum, since its parity uses at least two of the basis directions and its complement uses at most two. The endpoint test therefore requires that $V$ be a four-simplex with precisely the five indicated sites.

All exterior sites have a common $V$ parity, the single omission. Every site in $F$ has its $A$ position in $L_A$ and thus at an entry of $A$, by the triangle strip test. The whole translated triangle occurs by the strip equalities. The exterior sites are consequently exactly one additional translated triangle by parity distinctness. We have
\[
                         F=A+K,\qquad K=V\cup\{u\},\quad u\in E_V .
\]
For every tetrahedral facet of $V$ apply the primitive extension assertion to its product with $A$, using $u$ as the further site. Each barycentric coordinate of $u$ relative to $V$ is therefore $1$ or $-1$, since that entry measures height over the complementary facet in the lattice basis. Label $K=\{u_1,\ldots,u_6\}$ and write the resulting affine relation
\begin{equation}\label{GlobalExt_RankSeven:circuit}
                  \sum_i \epsilon_i u_i=0,\qquad
                 \epsilon_i\in\{1,-1\},\quad \sum_i\epsilon_i=0 .
\end{equation}
All five-element subsets are affine lattice bases. The fifteen pair differences on $K$ have the fifteen distinct nonzero parities in $L_V/2L_V$, since the sole affine relation modulo two involves all six entries.

In each copy of $K$ every pair is an edge. Indeed the dual of the pair contact lies in $F$ and is preserved by inversion about the midpoint. All its sites must be at that same $A$ position by extremality in the triangle, and there is no second pair of that parity in $K$. A singleton fixed by the inversion would be a lattice center in the pair contact, impossible. Thus the contact dual consists of just the given two sites. No edge changes both coordinates, since an exchanged pair would have the same midpoint.

In fact $F$ is a product of a triangle and a five-simplex in its incidences. Integrate a scaling on $F$ with an origin in $K$ and $0\in A$. Write $f_i=f(u_i)$. The $K$-edge normals annihilate $E_A$, and the $A$-edge normals belong to the two-dimensional span of the original triangle covectors. These covector spaces are complementary since the triangle covectors detect $E_A$. Taking a path along either order of coordinates gives
\[
                         f(a+u_i)=f(a)+f_i .
\]
As the full covector span has dimension seven, the six $f_i$ span affinely a five-dimensional space. Their convex hull is a five-simplex. This proves the product assertion by \cite[Lemma~7.2]{I}. In addition
\begin{equation}\label{GlobalExt_RankSeven:tilt}
                  \ell=\sum_i\epsilon_i f_i\ne0,\qquad \ell|_H=0 ,
\end{equation}
by affine independence and~\eqref{GlobalExt_RankSeven:sym} applied to~\eqref{GlobalExt_RankSeven:circuit}.

\subsection{The six neighboring scalings}\label{GlobalExt_RankSeven:ss3}
For each $i$ put $K_i=K\setminus\{u_i\}$, $O_i=A+K_i$ and let $F_i$ be the other top cell through this facet of $F$. Each $F_i$ has full site rank. Otherwise the preceding analysis would give another aligned triangle over the omitted parity. Its new position $u'_i\in E_V$ would satisfy $u'_i-u_k=\pm(u_i-u_k)$ for every $k\ne i$, since those parities are edge parities. This forces $u'_i=u_i$ and gives the same sites as $F$, impossible at distinct primal vertices.

Consequently each $F_i$ is represented by the hull of its sites, and its exterior sites, those outside $O_i$, are outside $H$. All these exterior sites have odd height over $H$ for a primitive integral height. Otherwise their difference from an old site has horizontal parity, represented in $F=A+K$ because $K$ gives all the differences in parity. Translating the corresponding contact shows this difference lies in $H$, impossible. The same argument for two exterior sites shows they have the same actual height. In particular $F_i$ has exactly two layers of sites in this height.

Fix $i\ne j$ and choose any exterior site $x$ of $F_i$ and $y$ of $F_j$. There is a pair of translated contacts from $x$ and $y$ respectively to old sites of their cells. Indeed $x-y$ has horizontal parity, and
\[
                  [K_i]+[K_j]=L_V/2L_V .
\]
Every pair of distinct entries of $K$ can be ordered so that the first avoids $i$ and the second avoids $j$. For zero choose any common entry. Combine with all triangle differences independently.

The matched contact dual in $F_i$ contains an edge from $x$ down to some site $a+u_k$ of $O_i$ with $k\ne i$. In fact it is a convex face in the site representation, reaches both heights, and an edge at $x$ improves the height toward the other layer, by generation of the tangent cone by its edge rays. This edge has a translated occurrence in $F_j$. Write $q=x-a-u_k$ for its step, in either cell using this same orientation. We have $\ell(q)\ne0$ by~\eqref{GlobalExt_RankSeven:tilt}.

Normalize the scalings of $F_i,F_j$ so they agree on the $K_i,K_j$ edges respectively with the scaling of $F$. Each of those simplex factors is a single scale class. Denote their symmetric maps by $Q_i,Q_j$. For $r,s$ outside $i$ we have
\[
                     Q_i(u_r-u_s)=f_r-f_s ,
\]
and likewise for $j$. Since $q$ is a common step, $Q_iq=cQ_jq$ with $c>0$. We must have
\begin{equation}\label{GlobalExt_RankSeven:condition}
 \begin{aligned}
       (f_r-f_s)(q)&=0 && (r,s\notin\{i,j\}),\\
       (f_j-f_s)(q)&\ne0 && (s\notin\{i,j\}).
 \end{aligned}
\end{equation}
Indeed a nonzero value in the first line gives $c=1$ by symmetry. Then the common functional on $E_V$ has values on differences of entries of $K$ equal to the corresponding differences of $f_r(q)$, using the two overlapping five-element sets. This contradicts~\eqref{GlobalExt_RankSeven:circuit} and $\ell(q)\ne0$. If the second line fails, $Q_iq$ vanishes on $E_V$, and so does $Q_jq$, giving the same contradiction.

\subsection{Incompatible projections}\label{GlobalExt_RankSeven:ss4}
Keep $i,x$ fixed and vary $j$ over the five indices other than $i$. For each $j$ the preceding argument gives an index $k_j\ne i$. All differences $f_r-f_s$ vanish on $E_A$, so~\eqref{GlobalExt_RankSeven:condition} holds with $q=x-u_{k_j}$, without the triangle component.

The five indices $k_j$ are distinct. If $k_j=k_l$ for different $j,l$, the first lines of~\eqref{GlobalExt_RankSeven:condition} make all five evaluations $f_r(x-u_{k_j})$ for $r\ne i$ equal, contrary to the second line. For different $j,l$ and the three remaining indices $T$ outside $i,j,l$, subtraction gives
\[
                    (f_r-f_s)(u_{k_j}-u_{k_l})=0
                                      \qquad(r,s\in T).
\]
Neither $k_j$ nor $k_l$ can belong to $T$. In fact one could then use an edge of $T$ out of that index, whose strip takes a strict extremum there among the six entries. Strictness follows from all the pair edges in $K$, by testing the midpoints of the other edges at the two endpoints against the facet inequalities. Thus $\{k_j,k_l\}=\{j,l\}$ for every pair, proving $k_j=j$ for all $j$.

It follows that on the simplex $K_i$ every edge covector annihilates every step disjoint from its endpoints. The normalized strip of a step from $u_r$ to $u_s$ in $K_i$ assigns one common intermediate value $\theta\in(0,1)$ to the other three entries, besides $0,1$ to the endpoints. But the barycentric coefficients of $u_i$ on $K_i$ are three $+1$ and two $-1$ by~\eqref{GlobalExt_RankSeven:circuit}. Choose $r$ with coefficient $-1$ and $s$ with coefficient $+1$. Evaluation of this strip at $u_i$ gives $1+\theta>1$, a contradiction. This excludes the rank failure and proves Theorem~\ref{GlobalExt_RankSeven:rank}. \hfill$\square$

\begin{cor}\label{GlobalExt_RankSeven:num2}
Every order-four factor $V$ in the theorem is a two-level lattice polytope. For each of its facets $B$, all sites of $V$ off $B$ lie in the same next primitive lattice plane parallel to $B$ within $E_V$.
\end{cor}
\begin{proof}
Take an origin on $B$. Apply the primitive extension assertion of \S\ref{GlobalExt_RankSeven:ss1} to $A+B$ and every further entry of $V$. The height has absolute value one, with the same sign on all entries by the convex hull conclusion of the theorem.
\end{proof}

\paragraph{Limitation.}
The rank and incidence conclusions do not by themselves synchronize the relative scaling of the triangle and the four-cell at its two endpoints. In particular, a rank statement supplies neither a positive definite metric nor a common scaling on the entire tiling.

\section{Short congruences and rounding}\label{sec:A7_Rounding}
\noindent We prove the tetrahedral residue tests needed in Section~\ref{sec:GlobalExt_Determinants} and Section~\ref{sec:S7_Layers} for all moduli. The proof uses Minkowski's planar convex body theorem, a doubling argument and the short tables below. It avoids the enumeration and the volume bounds on the determinant in both applications.

\subsection{Residues of two simplices}\label{A7_Rounding:ss1}
Use an integer $n\ge3$ and a unit $m\bmod n$. A block of size $s$ is a list of $s$ residues $u_i$ modulo $n$ with
\[
                       \sum_i u_i\equiv -m-1\pmod n .
\]
Consider integers $a,k$ with $a\equiv mk\bmod n$, $k>0$, and define
\[
       C=k+\max(a,0),\qquad B=\max(-a,0),\qquad t=C+B=|a|+k.
\]
We require $t<n$ and allow either sign of $a$. For the given block let $r_1\le\cdots\le r_s$ be the ordered least nonnegative representatives of $ku_i$. Put
\[
       j=(\sum_i r_i+C-B)/n,\qquad
       T_s(a,k)=C+\sum_{i=1}^{s-j}r_i .
\]
We have $0\le j\le s$ by integrality. Say the block passes if $T_s(a,k)\le n$.

\begin{thm}\label{A7_Rounding:num1}\label{A7_Rounding:both}
Assume one block of four entries and one of three. If $n$ is even, assume that the four-entry block does not have all entries even. Then some pair $(a,k)$ passes both blocks except possibly in the cases listed below.
\[
\begin{array}{c|c|c|c}
 n&m&\text{four entries}&\text{three entries}\\ \hline
 3&1&(1,1,1,1)&\text{arbitrary}\\
 5&1&(2,2,2,2)&(1,1,1).
\end{array}
\]
If only the four-entry block is required to pass, the only possible exception is $n=3$, $m=1$, with all four entries one.
\end{thm}

\paragraph{Interpretation.}
Subtract $n$ from the $j$ largest residues to obtain coefficients of total $B-C$. Their positive sum is $T_s-C$ and their negative magnitudes sum to $T_s-B$. They minimize the positive sum among integer lifts with this total. Indeed, a lift has entries $r_i+n z_i$ with $\sum z_i=-j$. If any $z_i>0$, transferring one unit from it to a negative $z_l$ does not increase the positive sum. Once all $z_i\le0$, transfer a unit from a zero to any entry below $-1$. This again does not increase the positive sum. The choice of the $j$ largest residues to lower is then optimal. Thus one may prove a pass by any lift with total $B-C$ and positive sum at most $n-C$.

If a block passes, its coefficients divided by $n$ realize the indicated residue in
\[
                 (1-C/n)y-(1-B/n)z
\]
on the simplex in barycentric coordinates. Allocate positive and negative parts, distributing the unused common mass uniformly. With a strict pass, $y,z$ are interior. At equality $y-z$ uses at least two distinct directed simplex steps with positive weights. In fact if there were one positive and one negative entry, the canonical sorted choice would have $j=1$, with a positive entry $n-C$ exceeding the largest original residue $B$, impossible since $t<n$.

\subsection{The short relation and its double}\label{A7_Rounding:ss2}
For the triangular block, the estimate by the mean gives
\[
          T_3\le C+(3-j)(jn+B-C)/3 .
\]
Taking integer parts for $j=1,2$ shows that a pass is automatic if
\begin{equation}\label{A7_Rounding:triangle}
                   \max(2C+B,C+2B)\le n+2.
\end{equation}
The cases $j=0,3$ pass directly.

\begin{lem}\label{A7_Rounding:num2}\label{A7_Rounding:double}
Suppose $2t<n$ and $3t\le n+3$. The four-entry block passes at $(a,k)$ or $(2a,2k)$. If in addition $2\max(2C+B,C+2B)\le n+2$, then at least one of these pairs passes both blocks.
\end{lem}
\begin{proof}
A failure in the four-entry block requires $j=2$. In fact $j=0,4$ pass immediately. For $j=1$ the bound by the mean on the three smallest gives the necessary inequality $C+3B\ge n+4$ for failure. For $j=3$ the corresponding inequality is $3C+B\ge n+4$. Both contradict $3t\le n+3$.

At a failure with $j=2$ we have
\begin{equation}\label{A7_Rounding:pairs}
 r_1+r_2\ge n-C+1,\qquad r_3+r_4\le n+B-1.
\end{equation}
Set $v_i=2r_i-n$. These are lifts of the doubled residues of total $2B-2C$. We have
\[
 v_1+v_2\ge -2C+2,\qquad v_3+v_4\le2B-2,
 \qquad v_1\ge-2C-B+3,\quad v_4\le C+2B-3 .
\]
For the last bounds use $v_2\le B-1$ and $v_3\ge1-C$. Write $p=\sum_i\max(v_i,0)$. According as zero, one, two, three or four entries are positive we obtain
\[
   2C+p\ \le\ 2C,\quad 3C+2B-3,\quad
            2C+2B-2,\quad 2C+3B-3,\quad 2B ,
\]
respectively. For three positives use $2C+p=2B-v_1$. Each bound is at most $n$, so the double passes. Condition~\eqref{A7_Rounding:triangle} at both multipliers proves the last assertion.
\end{proof}

The lattice of pairs $a\equiv mk\bmod n$ has determinant $n$. The diamond $|a|+|k|\le\sqrt{2n}$ has area $4n$. By Minkowski's convex body theorem \cite{MinG} it contains a nonzero lattice point. Either coordinate being zero would force the other to be a nonzero multiple of $n$, impossible. Change both signs to arrange $k>0$. Set $R=\lfloor\sqrt{2n}\rfloor$.

For the four-entry block alone, $n\ge9$ gives $2R<n$ and $3R\le n+3$, so Lemma~\ref{A7_Rounding:double} applies. The second bound follows by squaring for $n\ge12$ and directly for $9,10,11$. For both blocks it suffices that $4R\le n+2$ and $n>2$. Indeed this implies all three inequalities of the lemma. The bound holds for $n\ge28$ by squaring, and directly for $22,23,24,26,27$.

\subsection{Small moduli}\label{A7_Rounding:ss3}
Two reductions simplify the remaining checks.
\begin{itemize}
\item For $d\mid n$, $d\ge3$, a pass modulo $d$ gives a pass modulo $n$ by multiplying $a,k$ by $n/d$. The sorted residues, $C,B$ and the test quantities scale by this factor. Hence a failure at $n$ implies failure for the reduced data modulo $d$. If $d$ is even the parity assumption is retained.
\item We may replace $m$ by $m^{-1}$ and multiply all initial entries by $m^{-1}$. A successful pair for the transformed data gives one for the original data by exchanging its two coordinates and, if necessary, changing both signs. To see this, use the lift formulation. Exchanging preserves the total positive and negative weights of the two prescribed positions and the lifted residues of the old positions. Negating both coordinates exchanges the two weights and negates the lifts.
\end{itemize}

We first treat the small primes and $4$. For $n=3,4$ use $k=1$, $a=\pm1$ according to $m$. The triangle passes and a tetrahedral failure requires $j=2$ by the mean bounds in Lemma~\ref{A7_Rounding:double}. In~\eqref{A7_Rounding:pairs} the two pair sums must then agree because $t=2$. Thus all four entries coincide. For $m=1$ their value would be $(n-1)/2$, for $m=-1$ it would be $n/2$. This leaves only the stated case at $3$ and the excluded all-even case at $4$.

For $n=5,m=1$, the same argument at $k=1$ leaves only $(2,2,2,2)$. At $k=a=2$ this four-entry block passes. The triangular residues have total $1,6$ or $11$, and after the prescribed subtractions the positive sum must be at most one. Only the tuple $(2,2,2)$ fails, since at total six this requires its smallest entry to be at least two. Thus the original triangle entries were all one. At $n=5,m=-1$ use Lemma~\ref{A7_Rounding:double} with $k=1,a=-1$.

For $p=7,11,13,17,19$ the following table lists representatives of all units up to inversion. The middle column gives $m$ with $k$ in parentheses when different from one. Take $a$ to be the least absolute residue of $km$. Substitution gives all three inequalities of Lemma~\ref{A7_Rounding:double} for every entry of this column.
\[
\begin{array}{c|l|l}
p&\text{Lemma~\ref{A7_Rounding:double}}&\text{remaining}\\\hline
7&\pm1&2,-2\\
11&\pm1,\pm2&3,-3\\
13&\pm1,\pm2,4(3)&3,5\\
17&\pm1,\pm2,\pm3,4(4),5(3)&-5\\
19&\pm1,\pm2,\pm3,4,7(3),8(2),14(4)&\varnothing
\end{array}
\]

Here are all remaining prime checks, including $5,m=2$. In each row both indicated multipliers satisfy~\eqref{A7_Rounding:triangle} with $a$ chosen as the least absolute residue of the corresponding multiple of $m$. We list the possible sorted four-tuples after the first multiplication $k$, assuming failure there. Each displayed tuple is followed by its test value $T_4$ at the second multiplier $h$, obtained by multiplying the displayed entries by $h/k$ modulo $p$ and sorting again. Digits within a tuple stand for individual entries.
\[
\begin{array}{r|r|r|r|l}
p&m&k&h&\text{first tuple and second test value}\\ \hline
5&2&1&2&1222\ (4),\ 3333\ (5)\\
7&2&1&3&2333\ (7)\\
7&-2&1&3&3444\ (6)\\
11&3&1&3&3555\ (11),\ 4446\ (6),\ 4455\ (9)\\
11&-3&1&4&5667\ (8),\ 6666\ (10)\\
13&3&1&4&4666\ (7),\ 5557\ (13),\ 5566\ (11)\\
13&5&2&1&6669\ (12),\ 6678\ (12),\ 6777\ (9),\ 5778\ (10)\\
17&-5&3&1&6779\ (14),\ 6788\ (11),\ 7778\ (17),\ 5888\ (14)
\end{array}
\]
For completeness, except for $3333$ in the first row, all failures listed have $j=2$. The mean exclusions of Lemma~\ref{A7_Rounding:double} apply to all other rows, and in the first row a failure for $j=3$ requires total twelve with every entry at least three. To reproduce the $j=2$ entries, let $S=2p+B-C$. Use the integers
\[
 p-C+1\le l\le\lfloor S/2\rfloor,\qquad
 \lceil l/2\rceil\le r_2\le r_3\le\lfloor(S-l)/2\rfloor,
 \qquad r_1=l-r_2,\quad r_4=S-l-r_3.
\]
These are exactly the ordered possibilities from~\eqref{A7_Rounding:pairs}, retaining entries between zero and $p-1$. The first range contains at most two integers in every row. All second tests pass.

Finally, among composite moduli below $28$, those with a prime factor at least seven or divisible by four are covered by the reductions above. This leaves the list $6,9,10,15,18,25,27$, including $27$ already covered by the bound $4R\le n+2$. The prime tests require $m\equiv1$ modulo each of $3,5$ that divides $n$. At $6,10,15$ this forces $m=1$ and we use Lemma~\ref{A7_Rounding:double} with $k=a=1$. The case $18$ reduces to $6$, and $27$ also reduces to $9$. At $9$ the representatives up to inversion are $1,4$, with $(k,a)=(1,1),(2,-1)$ respectively. At $25$ the representatives are $1,6,11$, with $(k,a)=(1,1),(4,-1),(2,-3)$ respectively. Each pair satisfies all three inequalities of the lemma. This proves Theorem~\ref{A7_Rounding:both}. \hfill$\square$

\subsection{Application}\label{A7_Rounding:ss4}
In \S\ref{GlobalExt_Determinants:ss2} use the four-entry coefficients of the old tetrahedron, including the coefficient at the origin chosen to give the stated total modulo $n$. The separate even test there disposes of the all-even case. In Lemma~\ref{S7_Layers:num2} use both blocks, with the contact argument there in the all-even case. The relation $mx+y+g\equiv0\bmod n$ becomes $ax+ky+kg\equiv0\bmod n$. The rounding and packing contradictions in those notes use only $k>0$, $a\ne0$ and $|a|+k<n$ for the positive mixture weights. Thus the double is usable even if one of its coordinates exceeds half the modulus. At equality the distinct pure simplex steps follow from the lift argument of \S\ref{A7_Rounding:ss1}. In the local two-block application the exceptional residue at $5$ gives precisely the additional congruence stated there. The separate octahedral, prism and pyramid arguments are unaffected.

\section{The index of two products sharing a facet}\label{sec:GlobalExt_Determinants}
\noindent In dimension seven we now compare two genuine products along a common facet.

\begin{thm}\label{GlobalExt_Determinants:num1}\label{GlobalExt_Determinants:main}
Assume every dual seven-cell has a scaling and $P$ has no free direction. Suppose two dual six-cells $A+V,A+V'$ have common facet $A+B$, with $A$ a triangle and $V,V'$ four-cells. Suppose the three-cell $B$ has only triangular two-faces. If the spans of differences of $V,V'$ differ, then all the following hold.
\begin{enumerate}
\item $B$ is a tetrahedron and $V=B\cup\{v\},\ V'=B\cup\{w\}$ are four-simplices.
\item The lattice generated by the differences in the two products has index three in $\Lambda$.
\item With $A=\{0,a,b\}$, project onto $\lin A$ along the common kernel of its wall normals. The image of $\Lambda$ modulo $L_A=\Z a+\Z b$ is generated by $(a+b)/3$.
\item With a common origin in $B$, one has
\[
                        v+w+\sum_{u\in B}u\in 3\Lambda+L_A .
\]
\end{enumerate}
\end{thm}

Only the two-faces of the common factor $B$ are restricted. Elsewhere in the tiling cubes may occur.

\subsection{Lattices of the two products}\label{GlobalExt_Determinants:ss1}
Let $E=\lin A$ and $W$ be the common kernel of the triangle covectors, so $\R^7=E\oplus W$. Take a common origin in $A+B$ by lattice translation and put $0\in A,B$. Write $\Gamma$ for the projection of $\Lambda$ to $W$ along $E$. This is a rank-five lattice since $E$ is rational. Also $\Lambda\cap E=L_A$ by saturation in Theorem~\ref{GlobalExt_RankSeven:num1}. Step covectors in each block annihilate the opposite one by repetition of the same wall through the common primal edge. In particular $V,V'\subset W$.

By hypothesis the three-cell $B$ is a tetrahedron or octahedron by \cite[\S2]{G}. Write $L_B$ for the lattice generated by $B$. By Theorem~\ref{GlobalExt_RankSeven:num1} and Corollary~\ref{GlobalExt_RankSeven:num2}, the four-cells have affine rank four, and over $B$ every new site generates the quotient of the corresponding factor lattice by $L_B$. The two product lattices are saturated. Consequently for any $v\in V\setminus B$, $w\in V'\setminus B$ their classes in $\Gamma/L_B$ are primitive, independent when the spans differ. From now on suppose the spans differ and put
\[
                        n=[\Gamma:L_B+\Z v+\Z w].
\]
This is also the claimed combined index in $\Lambda$ since $L_A$ is included. The image of $\Lambda$ under projection to $E$ modulo $L_A$ has order dividing $n$, as it vanishes on the combined lattice. If its order is at most two, the width criterion in Lemma~\ref{width} gives a free direction. Thus $n\ge3$.

For finite sets $S$ write $K_S=\operatorname{conv}(S-S)$. The body
\[
                  C=\operatorname{conv}(K_V\cup K_{V'})\subset W
\]
has $K_A+C\subseteq 2P$ by the two products. The interior of $C$ relative to $W$ contains no nonzero point of $\Gamma$. Indeed the $E$-component of a lift can be reduced modulo $L_A$ to the interior of $K_A$. In the two triangle basis coordinates round each into $[-1/2,1/2]$, choosing opposite signs at a double tie so the sum has absolute value less than one. Such a lift of an interior point would contradict lattice packing in the ambient space.

\subsection{A common rounding test}\label{GlobalExt_Determinants:ss2}
The primitive generators modulo $L_B$ yield a unit $m$ modulo $n$ with
\begin{equation}\label{GlobalExt_Determinants:base}
                     m v+w+g\in n\Gamma,\qquad g\in L_B .
\end{equation}
Indeed extend $v$ to a basis in the quotient and read off the coefficient of $w$ along the new basis vector, of magnitude $n$. Choose integers $a,k$ with $a\equiv km\pmod n$, $k>0$ and $|a|+k<n$. In particular $a\ne0$. Set
\[
           \alpha=a/n,\quad \beta=k/n,\quad
    A_+=\max(\alpha,0)+\beta,\qquad A_-=\max(-\alpha,0).
\]
As in Section~\ref{sec:GlobalExt_HeightProducts} (determinant bound), consider a point
\begin{equation}\label{GlobalExt_Determinants:point}
       X=\alpha v+\beta w+(1-A_+)y-(1-A_-)z,\qquad
                             y,z\in\operatorname{conv}B .
\end{equation}
If the last two terms are congruent to $kg/n$ modulo $L_B$, the point is a nonzero member of $\Gamma$. It lies in $C$, since with weights $|\alpha|,\beta$ we can take the differences of the two new entries against old positions, using the sign of $\alpha$ on the first, and with remaining weight $1-|\alpha|-\beta>0$ use $y-z$. At every free positive endpoint use $y$, and at every free negative endpoint use $z$. If $y-z$ is in the interior of the ambient $2P$, we obtain a contradiction by lifting $X$ with the $E$ coordinate reduced as above, using that same reduced coordinate in every term of the mixture. For clarity, in the $y-z$ term the reduced coordinate is a convex combination of differences of $A$ with positive weight on zero. All sums with $y-z$ lie in $2P$ and the zero choice gives interior. The other terms lie in $2P$ by the respective products. Thus this nonzero lattice lift is interior to $2P$.

\subsubsection*{An octahedron}
In coordinates about its center with $B$ the six signed unit vectors, $L_B$ is the even-sum lattice. The permitted old contribution is a translate of the $\ell^1$ ball of radius $2-|\alpha|-\beta$, since $\operatorname{conv}B$ is a translated unit ball. Rounding to this lattice gives error at most $3/2$ in $\ell^1$ norm if we correct a parity error at a coordinate of largest absolute residual $c$, giving bound $1+c$, and otherwise use $3c$. The center is integral in coordinates relative to a vertex. Since $kg/n\in\frac1n\Z^3$ and $A_--A_+\in\frac1n\Z$, subtracting $(A_--A_+)$ times the center from $kg/n$ leaves a target in $\frac1n\Z^3$. For odd $n$ this gives $c\le(n-1)/(2n)$ and hence the stronger bound $1+(n-1)/(2n)$.

In this case take $a$ to be the least absolute residue of $km$ and $0<k<n/2$. For $n>8$ some such $k$ gives $|a|+k<n/2$. Indeed the lattice of pairs $(a,k)$ with $a\equiv km\bmod n$ has determinant $n$, and its shortest nonzero $\ell^1$ length is at most $\sqrt{2n}$ by Minkowski's convex body theorem on the diamond. Take the sign making $k>0$. For $3\le n\le8$ use $k=1$ except at $n=7,m=\pm3\bmod 7$, where $k=2$ gives length three. In particular the lengths for $n=3,4,5,6,7,8$ are at most $2,2,3,2,3,4$ respectively. Thus the indicated ball always accommodates the rounding error.

Strict inclusion gives $y,z$ interior to the octahedron. At equality the residual must use all three coordinates with nonzero magnitudes by equality in $3c$ or $1+c$ at the stated maximal residual, with $c=1/2$ in the even case and $c=(n-1)/(2n)$ in the odd case. Choose $y,z$ on opposite rays from the center in this residual direction. Their difference is a convex combination involving at least two distinct genuine directed steps with positive weights, by taking all pairings between the corresponding three positive barycentric positions on each side. These pure steps lie in relative interiors of different facets of $2P$. Thus $y-z$ is interior in all cases and the octahedron case is excluded.

\subsubsection*{A tetrahedron}
Represent $g$ in barycentric differences modulo $n$ on the four entries of $B$, with the coefficient at the origin chosen to make their sum congruent to $-m-1$ modulo $n$. Write $r_1\le r_2\le r_3\le r_4$ for the representatives in $[0,n-1]$ after multiplication by $k$ and sorting. Put
\[
                  j=\frac{\sum_i r_i+a+k}{n}.
\]
This is an integer between zero and four. Subtract $n$ from the $j$ largest entries. The resulting coefficients divided by $n$ realize the required old term of~\eqref{GlobalExt_Determinants:point} whenever
\begin{equation}\label{GlobalExt_Determinants:check}
                    \sum_{i=1}^{4-j}r_i+k+\max(a,0)\le n .
\end{equation}
Indeed the total is $A_--A_+$ and the positive sum is at most $1-A_+$. Use the positive and negative parts and distribute any remaining common mass uniformly. In the strict case this gives interior. In case of equality at least two distinct directed steps occur in $y-z$. Otherwise a single positive and a single negative entry would require $j=1$ and the single positive residue would be $n(1-A_+)$, while the subtracted largest residue was only $nA_-$. This contradicts $A_++A_-<1$. Thus~\eqref{GlobalExt_Determinants:check} again gives a contradiction.

There is one additional sufficient test for even $n$. If all four initial residues before multiplication are even, take $k=n/2$, $\alpha=-1/2$, $\beta=1/2$, and $y=z$ equal to the barycenter of $B$. This gives a nonzero point of $\Gamma$. There is no remaining weight on $y-z$, but the lift still belongs to the interior of $2P$. Indeed a supporting facet would have to be tight on all the differences $b-v$ for the four entries $b$ of $B$, and likewise on all $w-b$, using the zero choice in the triangle coordinate. Its normal would annihilate the differences of $B$. Its step belongs to both product spans, hence to the span of $A+B$, by the contact support observation Lemma~\ref{GlobalExt_HeightProducts:num2}. It cannot come from $A$, by the zero choice in the triangle coordinate. In $V$ a step in the span of $B$ has nonzero evaluation on its own normal, contradicting annihilation of this span. Here $\lin V\cap\lin(A+B)=\lin B$ by the product splitting.

It remains to apply the four-entry assertion of Theorem~\ref{A7_Rounding:both}. Its condition is exactly~\eqref{GlobalExt_Determinants:check} because its $C$ is $nA_+$ and its $B$ is $nA_-$. The preceding paragraph covers the excluded even tuple. All possibilities are therefore eliminated except
\[
                         n=3,\qquad m=1,\qquad (1,1,1,1).
\]
This gives the last condition of Theorem~\ref{GlobalExt_Determinants:main} by~\eqref{GlobalExt_Determinants:base}.

\subsection{Consequences of the one residue class}\label{GlobalExt_Determinants:ss3}
The argument applied to every choice of $v,w$. If there were two choices $v_1,v_2$, their difference would belong to $3\Lambda+L_A$. Since both have the same primitive height over $B$ by Corollary~\ref{GlobalExt_RankSeven:num2}, their difference belongs to $L_B$. The product lattice $L_A+L_B$ is saturated by \S\ref{GlobalExt_HeightProducts:ss1}, so the difference belongs to $3L_B$. This is impossible for two sites of one dual cell, since one third of their nonzero difference would be an interior lattice point of $2P$. The same holds for two choices of $w$. Thus both four-cells are simplices.

Finally the shift group on the triangle has order three. Its generator modulo $L_A$ is a third of a nonzero direction in the coordinate basis $a,b$ reduced modulo three. The three lines represented by $a,b,a-b$ are excluded since one of the triangle coordinate functionals $x,y,x+y$ would be integral on all lattice lifts. These functionals have width strictly less than two by the width calculation in Lemma~\ref{width}, contrary to absence of a free direction. The remaining line is generated by $a+b$. This proves Theorem~\ref{GlobalExt_Determinants:main}. \hfill$\square$

\addtocontents{toc}{\protect\newpage\protect\noindent\protect\textbf{Contents (continued)}\protect\par}
\division{V. Six-cells at the edges of the tiling}
\noindent
Let $D$ have order six. Its facets admit scalings by
Theorem~\ref{fiveintro}, which we compare as in \S\ref{compare}.
Theorems~\ref{L7_RankSix:main} and~\ref{L7_ParitySix:main} treat
bounds on the real rank and the parity rank, respectively, in arbitrary
ambient dimension. In dimension seven the endpoint tests force a
triangle layer that Theorem~\ref{L7_TetraLayer:main} excludes.
These results give both assertions of Theorem~\ref{sixintro} in
\S\ref{proof:edge}.

\section{Local scalings when the sites span a six-space}\label{sec:L7_RankSix}
\noindent The site rank is the affine dimension over $\R$ of the actual centers, before projection.

\begin{thm}\label{L7_RankSix:num1}\label{L7_RankSix:main}
Let $D$ have order six and site rank at most six. If all five-facets of $D$ have scalings then $D$ has a scaling.
\end{thm}

The theorem allows cubical faces. There is no bound on the number of sites beyond those forced by the tiling. In dimension seven the remaining order-six problem is confined to cells of site rank seven. The proof does not assume the convex hull of the sites realizes the dual cell.

\subsection{Comparisons and arrays}\label{L7_RankSix:ss1}
Use the standard two- and three-cell list \cite[Theorem 2.7]{G}. We call a dual parallelogram a square. A side in a sum of sets means its two endpoints. We call a product genuine if the sum array of sites and the product incidences both occur as a dual face. We use three earlier results.
\begin{enumerate}
\item On any cell with a scaling the integrated normal increments give a convex polytope of the specified face type \cite[Lemma 7.2]{I}. If $p(t)$ denotes the integrated value, with origin site zero and $p(0)=0$, then
\begin{equation}\label{L7_RankSix:sym}
                          p(t)(w)=p(w)(t).
\end{equation}
In fact the pair contact of the tiles at $t,w$ contains both their midpoint and the original primal face. Integration inside the dual of the contact gives $(p(t)-p(w))(t+w-2o)=0$ for $o$ on that primal face. Subtraction of the corresponding equations at zero gives \eqref{L7_RankSix:sym}.
\item Choose scalings independently on the five-facets. Compare their logarithms on the ridges. The differences are constant on the classes generated by triangles and opposite sides of squares. Call a genuine product $G=A+B$ of triangles \emph{supported} if these two constants on its two factors differ. If no product is supported, a scaling on $D$ exists by Theorem \ref{Torus_Relations:num4} and the class theorem of \cite[Section~7]{I}.
\item On a supported product every square must be in another supported product or in a three-cube. Every prism $q+B$, $q$ a side of $A$, must be in another supported product or in a genuine face $q+R$ for a three-cell $R$ with triangle $B$. For the square assertion take the coefficient of that square in the boundary identity of Lemma \ref{Torus_Relations:num3}. A nonzero term must be canceled by another product or by the boundary of a three-cube. The prism assertion follows by telescoping the changes of the log scale on the $q$ class minus that on the triangle class about this prism. In particular, if the only two possible contributing ridges are $A+B$ and $q+R$, the latter must exist and must have nonzero change in this difference.
\end{enumerate}

We record a sign convention in the last test. Suppose a formal product $A+V$ on sites, for a triangle $A$ and a three-cell $V$, has genuine $q+V$ for some side $q$. Give its genuine ridges the orientations from the boundary of the abstract product. On each take the second log scale change minus the first, forming each change by summing the coface scalings with incidence signs from the oriented $\partial D$. On $q+V$ the second value is taken on the class containing a triangle in $V$. All the triangles in a single three-cell lie in the same class. If at $q+B$, with $B$ a triangular facet of $V$, the only possible contributors are $q+V$ and $A+B$, the two numbers are equal, using zero for a missing $A+B$. Indeed their boundary incidences at $q+B$ are opposite. If $A+V$ itself is genuine and these equalities hold for all triangular facets of $V$, one can cancel all its supported products by changing the scaling on its $A$ factor by one constant in logarithms. The only triangle products in this facet are the $A+B$ in question.

Here and below a placement of prescribed sites $C$ means a translation taking them into the sites of $D$. The set
\[
                   L_C=\{z:C+z\subseteq D\}
\]
if nonempty is a translated dual face. In fact its tiles are precisely those containing all the translated primal faces $J-c$, $c\in C$. In one common tile take the smallest face containing them all. Every common tile contains that face by face-to-face incidence. All translates of an actual face on sites in $D$ are again actual, by translating its defining intersection.

A pair of sites has a centrally symmetric tile contact with its midpoint in the relative interior. Every tile containing this midpoint contains the contact. Pair differences congruent modulo $2\Lambda$ give translated contacts and translated contact duals, since their midpoints differ by a lattice translation. In particular sites in $D$ have distinct parities. A step $e$ from one site to a facet neighbor gives the normalized outward covector $n_e$ with $n_e(e)=1$. Every pair at displacement $e$ is an edge. From any start $a$ of such a step,
\begin{equation}\label{L7_RankSix:strip}
                         0\le n_e(w-a)\le1
\end{equation}
on the sites. The two extremes force the corresponding step at $w$ by facet pairing. In particular a repeated step has covector annihilating the translation between its occurrences.

We use two facts about a sum array $U+V$ contained in $D$ with actual factors, as in Lemma \ref{GlobalExt_Grid:num3}. The edges in either factor repeat in all layers. The sums are distinct, since coincidences would put a site midway between two others, impossible by antipodality of the sites. Each pair of sites is antipodal in their hull by separating their two tiles and using that every site difference lies in $2P$. A pair changing both entries is never an edge by the other diagonal pair with the same midpoint. If an actual face $F$ meets the array on sites, its intersection there consists of a subarray $U'+V'$ for faces of the two factors. Indeed take a transverse direction retaining just the sites of $F$ at a small displacement from $\relint J$. In each factor the outgoing edge inequalities for this direction determine a face by its local fan. They are necessary by the repeated edges. Once one site is retained, the edge equalities on both factor faces propagate retention throughout their subarray. If an actual face has precisely the sites of a full array and order the sum of the factor orders, it is the genuine product. The two systems of edge normals span independent spaces by dimension, so the transverse cones given by the inequalities are products. If the array fills all of $D$, a scaling is given directly by adding the integrated values on the two factors.

\subsection{Groups relative to two triangles}\label{L7_RankSix:ss2}
Fix a genuine $G=A+B$, taking $0$ in both factors. Write $E_A,E_B$ for the spans of the two triangles. Their normal spans annihilate the opposite site spans. Projection to $E_A$ along the common kernel of the $A$-step covectors is well defined. In fact on this plane the scaled covectors of the triangle give a Euclidean inner product making the triangle acute. For $A=\{0,e,u\}$ symmetry is \eqref{L7_RankSix:sym}, and the positive off-diagonal entry is strictly below each diagonal entry, by the strict strip intermediacy of the third site. This intermediacy follows by testing the relative interior facet midpoints of the other two edges against the strip at the two endpoints. The same assertions hold for $B$. Use subscripts $A,B$ for these projections.

Write $h_A$ for the circumcenter of $A$. The projected sites lie in the hexagon with vertices $A$ and $2h_A-A$, by the three pairs of strip inequalities \eqref{L7_RankSix:strip}. Indeed these are six feasible intersections of adjacent bounding lines. Relative to the center $h_A$ the inequalities have the form $|\langle w,e\rangle|\le\|e\|^2/2$ on the side steps. Two points of the hexagon differing by an integral combination of triangle steps either coincide or are opposite strip partners. To see this, the six signed side steps in circular order give adjacent pairs forming lattice bases and making acute angles. Each lattice vector is a nonnegative integral combination of such a pair. This gives the same centered inequality strictly for any nonzero lattice vector other than a side step, which excludes that difference. For a side step equality forces pairing. In barycentric coordinates all corner coordinates are at most one, with equality only at the corresponding vertex of $A$. In fact the circumcenter has all its barycentric coordinates strictly between zero and $1/2$, by acuteness and the strict triangle inequality for the three radius vectors with the circumcenter weights.

The differences of $G$ cover a binary four-plane $H_2$ in $\Lambda/2\Lambda$. Indeed any nonzero binary combination of the four generators is represented by an actual nonzero difference since a triangle covers its plane in parity. Every such difference has contact dual an edge or a genuine square. Thus two sites in one coset modulo $H_2$ differ by an actual sum of side steps in the two factors, permitting zero steps, and all intermediate rectangle corners occur. Conversely one stays in a coset under either family's steps.

Consequently each occupied coset is a group of sites forming a rectangle $X\times Y$ in the two projections, with fixed complementary component. Indeed, at each corner or side of one projected hexagon, the tight strips give exactly the prescribed partners, independently of the other projection. Its projected group $X$ is of one of four forms,
\begin{enumerate}
\item the aligned triangle $A$,
\item the reflected triangle $2h_A-A$,
\item a pair on a single side label, at relative interior points of two opposite hexagon sides,
\item a singleton in the interior.
\end{enumerate}
Likewise for $Y$ in the other hexagon. The group at zero is $G$ itself.

There are at most three further groups if the site rank is at most six, since the parity span of the sites then has dimension at most six. Use the real quotient by $E_A+E_B$ and call the common image of a group its position. Distinct groups have distinct positions, and different nonzero positions are linearly independent in pairs. Indeed the lattice in $E_A+E_B$ is the direct sum of the two triangle lattices as proved below. Thus a zero position has zero reduced parity. Distinct nonzero reduced parities cannot lie on one real line in the quotient lattice, since the lattice on a line has at most one nonzero parity.

\paragraph{Two exclusions.}
An interval product $q+R$ containing $q+B$ cannot use a pair from a group reflected in the $A$ coordinate. More generally this holds with $B$ replaced by any placement in rows aligned with $A$. The matching pair of an aligned and a reflected row has a midpoint also shared by the two other matching pairs. This would put the third position of $A$ in the interval product, impossible since it is strictly intermediate on $q$. The same exclusion applies to a genuine cube extending a square of $G$ with side $q$. Such a cube in the dual three-cell list is a parallelepiped on sites, and only the two extreme levels on $q$ occur.

\paragraph{Three-cell layers.}
The layer $L_A$ consists of the placements over the groups aligned with $A$. If just one further group is so aligned, write $V=L_A=B\cup Y$, now using actual positions for $Y$ beyond $B$. Then $V$ is a three-cell, respectively a tetrahedron, pyramid, octahedron or prism when $Y$ is a singleton, pair, reflection or aligned translate in the second coordinate. Here is a check of the order. It strictly exceeds two. With four sites it is at most three. With five sites we have a parallelogram and hence a missing edge, excluding a four-simplex. With a translated triangle there are at most three neighbors per vertex. With a reflected triangle there are six sites and the three matched pairs are not edges. Order four would require degree four everywhere by the polytope obtained from the scaling, and hence simplicity. At a vertex the two neighbors belonging to a different matched pair are opposite, so would span a square with the vertex by simplicity and the two-face list. This square is impossible since the third matched pair shares its midpoint. Thus the order is three. The three-cell list now gives the indicated types, including the prism in the translated case by the degree bound. In each case the added entries are connected by steps of $B$. In the first three types each added entry is adjacent to all but at most one entry of $B$.

\subsection{Heights over arrays on sites}\label{L7_RankSix:height}\label{L7_RankSix:ss3}
We need a version of the lattice rounding in Section~\ref{sec:GlobalExt_HeightProducts} in which some rectangles may fail to be genuine. For $O$ one of
\[
                   A+B,\qquad A+V\quad(V\text{ as above}),
\]
use a common origin and put $W=\lin O$, $L=\Z O$. In the prism case split $V$ into a triangle and a segment. Write the factors as $U_i$ and $K_i=\operatorname{conv}(U_i-U_i)$. Their site spans are direct and are detected by the normal covectors in their respective blocks. For the three-cells this follows from the list. A pyramid has rank three since a planar antipodal set has at most four sites, and its square base gives the upper bound. In an octahedron the opposite pairs have a common midpoint giving the same upper bound. These lower bounds apply after projecting by the common kernel of the factor covectors, by tile separation. A tetrahedron cannot project to an antipodal quadrilateral since that would be a parallelogram, contrary to strict intermediacy. The planar assertions follow for instance from \cite[Lemma 7.4]{I}. Repetition annihilates the opposite spans. The product $\prod K_i$ lies in $2P$, by taking convex combinations of site differences.

\begin{lem}\label{L7_RankSix:num2}\label{L7_RankSix:heightlem}
One has $L=\Lambda\cap W$. For a further site $t$ whose parity is outside the parity span of $O$, the image of $t$ in $\Lambda/L$ is primitive.
\end{lem}
\begin{proof}
We first round each block modulo its lattice. In a simplex use barycentric differences of sum zero. The integer lattice in this hyperplane is the difference lattice, and $K_i$ is the ball of positive coordinate sum at most one. Round up on the $k$ largest fractional parts and down elsewhere, with $k$ the total of the fractional parts. For $p$ entries the positive error sum is at most $k(p-k)/p$. For $p\le4$ equality with one requires four half-integers, and then the error is the average of two directed steps, pairing its two negative entries with its two positive entries. For a pyramid use the simplex on its triangle $B$ and one added entry. Its one missing edge can be avoided in choosing the pairing. In an octahedron use the signed unit axes about its center. The difference lattice is the even-sum lattice and $K_i$ is the $\ell^1$ ball of radius two. Nearest-integer rounding, correcting parity at a coordinate of greatest error if necessary, has error norm at most $3/2$.

Thus every block is interior except possibly one three-dimensional block. Any point of the product with all blocks interior is interior to $2P$, by radial expansion within the product. If the exceptional block is a positive mixture involving two distinct directed facet steps, the result is still interior. Indeed the other blocks can include zero with positive mass in their convex representations. The product expansion therefore gives positive weight to both pure steps, which lie in the relative interiors of distinct facets of $2P$. This argument uses no assertion on mixed contacts. A nonzero lattice point cannot be interior to $2P$ by packing. This proves saturation.

Write $t=hu+t_0$ with $u$ a lattice vector projecting to a primitive vector, $t_0\in L$, and $h>0$. The parity assumption excludes every even $h$. For $h\ge3$ we construct $y,z\in\operatorname{conv}O$ with
\[
              t/h+(1-1/h)y-z\in\Lambda,\qquad y-z\in\inter(2P).
\]
This lattice vector is nonzero and is the convex combination of $t-z\in2P$ and $y-z$ with weights $1/h,1-1/h$, impossible.

For the construction in a simplex block use residues for $-t_0$ modulo $h$ on the entries, using the zero entry to give total congruent to $-1$. Take residues in $[0,h-1]$ and let their sum be $kh-1$. Subtract $h$ at the $k$ largest entries. The remaining positive sum is at most
\[
                      \left\lfloor(p-k)(kh-1)/p\right\rfloor\le h-1 .
\]
This writes the adjusted vector as the coefficients of $(h-1)y-hz$, distributing any unused common mass uniformly in both summands. With unused mass, $y-z$ is interior in that block. Equality requires $p=4$ and $k=2$ or $3$. For $k=3$ there are three strictly negative entries, and for $k=2$ two negative and two positive entries. Indeed a single positive of size $h-1$ would require three initial residues at least $h-1$, exceeding $2h-1$ in total. Taking the independent pairings between the positive and negative supports gives weight on at least two directed edge steps, even with the one missing edge of a pyramid. For an octahedron, $(1-1/h)\operatorname{conv}V-\operatorname{conv}V$ is a translated $\ell^1$ ball of radius $2-1/h>3/2$, so lattice rounding allows both chosen positions interior. The preceding interior argument applies and proves the assertion.
\end{proof}

\begin{cor}\label{L7_RankSix:num3}\label{L7_RankSix:twogroups}
If two further groups are aligned with $A$, the cell has a scaling.
\end{cor}
\begin{proof}
$L_A$ then has order four. It cannot have order three by the list at its triangle $B$, and its normals annihilate $E_A$. Choose a three-face $V_0$ there through $B$. It uses just one further group, say with position $c_1$, by that same list. Choose an entry $y_2$ from a second group aligned with $A$, in the placement of $L_A$. Its parity lies outside the span of $A+V_0$. Lemma~\ref{L7_RankSix:heightlem} shows that the lattice generated by $A+V_0$ and $y_2$ is saturated, of rank six. All sites belong to it by the site rank hypothesis. Their $A$ coordinates are therefore integral, since all entries of $L_A$ have zero $A$ coordinate by repetition. Thus every group is aligned with $A$ by the hexagon test. The full array $A+L_A$ gives the scaling.
\end{proof}

\subsection{Forcing a five-facet}\label{L7_RankSix:ss4}
Let $A+V$ be a full array on sites of $D$ as in \S\ref{L7_RankSix:height}, with $V$ a three-cell and $L_A=V$. Call its sites old. Use the transverse six-space $E=\R^d/\lin(J-J)$ with the fan of tangent cones of the incident tiles at $o\in\relint J$. The fan is complete and pointed. Its spherical link is dual to $\partial D$.

\begin{lem}\label{L7_RankSix:num4}\label{L7_RankSix:connected}
If the remaining sites are connected by steps of $A$ and $V$, the array $A+V$ is genuine.
\end{lem}
\begin{proof}
The covectors of these steps have joint rank five by repetition and the factor ranks. Choose a nonzero direction annihilating them. For either sign of this direction, membership in one of the remaining cones propagates to all of them by the tight edge equalities. Pointedness gives one sign missing these cones. It is in some old cone, hence all by the same propagation. This is a proper face strictly containing $G$, necessarily a five-facet with the old sites. The product assertion follows as in \S\ref{L7_RankSix:ss1}.
\end{proof}

\begin{lem}\label{L7_RankSix:num5}\label{L7_RankSix:partial}
Suppose $V$ is a tetrahedron, and all $A+B'$ for triangular facets $B'$ of $V$ are genuine. Suppose also $q+V$ is genuine for all three sides of $A$, or for two sides when the remaining groups outside the array consist only of singletons in the $A$ projection and pairs on the omitted side, with at least one such pair. Then $A+V$ is genuine.
\end{lem}
\begin{proof}
With all three sides, the entire abstract product boundary occurs as an embedded four-sphere in the boundary five-sphere, since each actual face is determined by its vertices and intersections are common faces. All remaining sites are on one side. Indeed any two on different sides cannot be contained in a proper face of $D$, since its relative interior would join them off the four-sphere. Their contact must therefore be $J$ and they are opposite under inversion in its center. Each site has at most one opposite, so there would be exactly two remaining sites and the inversion would preserve the old array. Projection to $E_A$ excludes this, since a triangle is not centrally symmetric. By separation of spheres, take a five-facet on the side free of other sites. Its subarray in the product must be full since every proper subarray on faces is in a genuine proper face. This proves the assertion in the first case.

We include the two-side argument from \S\S\ref{GlobalExt_TwoSides:ss1}--\ref{GlobalExt_TwoSides:ss3} and Section~\ref{sec:Triangular_Sections} to specify exactly which incidences are used. On the spherical fan link assign signed changes along the edges dual to $A+B'$ and $q+V$ using incidences of these ridges in the boundary of the abstract product $A\times V$, with coefficient one in that boundary. Concretely, orient the five-facets by $\partial D$, and the ridges as the abstract boundary. The value along a directed link edge is the incidence sign of the terminal five-facet at its ridge. The changes sum to zero around the polygon for $q+B'$ when both these ridges are included. They also sum to zero at $A+f$ for every edge $f$ of $V$, by the same boundary identity. Indeed the incidence signs of successive ridges at the three-face of a polygon give its cyclic traversal signs up to a common sign, by $\partial^2=0$ on the incident five-facets.

For each of the two chosen sides $q=\{a_i,a_j\}$, opposite $a_k$, cut the spherical fan by $H_q=\ker n_{a_j-a_i}$. Put $t=-d\xi_k$ on this hyperplane, where $\xi_k$ is the $k$th barycentric coordinate of the $A$ projection. Its positive ray in the triangle plane favors the pair over the third position. Let $K_q$ be the subcomplex consisting of the closed faces of the cut all of whose vertices have $t\ge0$. It is contractible, and meets every face meeting the closed hemisphere in a nonempty connected subcomplex. Indeed pull-triangulate with negative vertices first. Any simplex with nonnegative vertices then belongs to a face with all vertices nonnegative, by the recursive coning description of pulling. On the hemisphere discard the negative vertices in each simplex's positive ray combinations and renormalize. Linear interpolation and radial normalization give a retraction, face by face.

All sites with a $q$ partner are old. Such a tile cone meets $H_q$ just in its paired facet cone. All faces there are retained whole. All other sites are intermediate in the strip, and their cones cut $H_q$ in full-dimensional cells. For the latter assertion the section of the tile by the affine hyperplane through $o$ meets the tile interior because its height is strictly between the two extremes.

On $K_q$ take the above changes on the edges of $A+B'$ and of this $q+V$ whenever present, with zero on other edges. They give a potential $f_q$ on vertices. To check closure on two-faces, at an edge of $q+V$ the cut removes the interval direction from the local product fan, leaving only the polygons for $q+B'$. At an edge of $A+B'$ the triangle fan cuts down to a line. Its positive side supplies $q+B'$, and its negative side cannot contribute a polygon in $K_q$. The other polygons come from $A+f$, $f$ an edge of $B'$. These lists follow by taking the transverse fans at interior points of the edges. In each relevant polygon the signed sum vanishes by the boundary checks above. In particular the hypothesis uses only the displayed genuine products. An intermediate site outside the old array has a constant value on the part of its section cell in $K_q$, since no edge with nonzero change is there.

On the common equator $W_A$ given by the kernel of the $A$ projection, use the full spherical cut. At a vertex with any outside site, use that site's intermediate-cell constant. This is well defined since a common face meeting the equator has a vertex in $K_q$. Otherwise the vertex is an original link vertex and we use $f_q$ there. Indeed with only old sites the two independent triangle equalities persist, so the entire original face lies in the equator. For the same reason, along any edge of this cut the difference either vanishes by an outside site retained throughout, or is the prescribed change on a genuine $A+B'$. In the latter case a face consisting of aligned rows is a subarray with the full first factor and has order four, hence is such a product. The two potentials on this equator thus agree after adding a constant, by connectedness.

Every outside site occurs on that equator. The projection of $P$ to $E_A$ is the hexagon of the three strip pairs, since all corners $h_A-a_i$ and their inverses occur. The corner fibers have dimension $d-2$ by the primal face of a triangle, so every fiber has that dimension by convexity. At $o$ each incident tile therefore supplies nonzero tangent directions in $W_A$ even after the quotient. Both members of a pair on the omitted side occur together there.

Fix such a pair. Any outside group can be compared to it using one of the chosen sides. Here groups are taken only under steps of $A$. In detail, let $i,j$ be the two endpoint indices of the omitted side, $l$ the other index and $h_r=\xi_r(h_A)$. For either $k=i,j$ the pair has a unique minimizing site for $\xi_k$ with strictly negative value. Indeed the pair is shifted from the corresponding aligned pair perpendicularly toward $a_l$, and the altitude foot lies strictly between its endpoints. A second pair gives the same conclusion. For a singleton $y$ we have $\xi_i(y)+\xi_j(y)\le 2h_i+2h_j$ by the lower hexagon bound $\xi_l(y)\ge2h_l-1$. We can thus choose $k=i$ or $j$ and the unique minimizers $x,y$ of the two groups with
\[
                           \xi_k(x)+\xi_k(y)<2h_k .
\]
Use the chosen side $q$ opposite $k$. The contact midpoint of $x,y$ has strictly positive $t$ relative to $o$.

For clarity we recall how this midpoint identifies the two constants. On $t>0$ the union of the closed intermediate section cells carries a locally constant function, given by the outside constants. Indeed the third site of an aligned row cannot meet this open half, and any common face there has a positive vertex. Nearby tile interiors of outside sites project along the $q$ step into the intermediate union. They cannot project to any paired facet, since the two tiles there contain the sum of that facet with the segment between the two signed $q$ steps, by convexity and translation. The projection preserves $t$. The nearby interior of each minimizing tile on $t>0$ is convex and meets the affine section itself. For the last point, first move a little from $o$ into the relative interior of its fiber over $h_A$. Only facets parallel to $W_A$ can remain tight. Such facets are the strip facets by the hexagon projection and full fiber dimension. A small further move in the triangle plane, perpendicular to $q$ and toward positive $t$, makes all these inequalities strict by the unique minimum in the group. Thus the projected interiors carry their own constants. The segment from $o$ toward the contact midpoint gives nearby common points with $t>0$ in the closures of these interiors. Their projections identify the constants by closedness of the intermediate union in this open half.

All outside constants therefore agree on the common equator. Every link edge of $A+B'$ lies on this equator and has nonzero prescribed change. At least one endpoint must have no outside site. This gives a five-facet using only the old array, necessarily the full product by the subarray and dimension argument. This finishes the two-side case.
\end{proof}

\subsection{The first alternatives}\label{L7_RankSix:ss5}
Choose scalings on the five-facets minimizing the number of supported products. Suppose there is at least one, $G=A+B$. Call a further group a row extension when it is aligned with $A$, and a column extension when it is aligned with $B$. We may exclude two row extensions or two column extensions by Corollary~\ref{L7_RankSix:twogroups}. We may always stop upon constructing a scaling on $D$, since its restrictions contradict support minimality.

\subsubsection*{Neither kind of extension}

For each side $q$ of $A$ the prism $q+B$ has no other triangle product through it. An interval product $q+R$ extending it needs a further group of pairs on $q$ in the $A$ projection, since a reflected group is excluded by the midpoint test. Thus there are three further groups, with one pair on each of the three labels. The same holds in the other projection. Number the groups $1,2,3$, with projected pairs on the respective sides $q_i,f_i$ of $A,B$, and denote their positions by $c_i$.

For $i\ne j$, the square $q_i+f_j$ cannot extend to a cube. Its opposite square would be wholly outside $G$ and would require a group with both pairs. Indeed the cube and $G$ intersect in exactly that square, by the face list of the cube. Thus there is another supported triangle product through it. It can only meet $G$ in that square, because an intersection in a prism would give a row or column extension. In this second product the new pair at displacement $f_j$ belongs to group $j$, and that at displacement $q_i$ belongs to group $i$. The remaining corner has position $c_i+c_j$, by the rectangle through a shared corner. Its reduced parity is the third nonzero one, so $c_k=c_i+c_j$ for $\{i,j,k\}=\{1,2,3\}$. Two different choices of $k$ force a zero position, impossible.

\subsubsection*{A general observation on two remaining groups}

With exactly one row extension let $V=L_A=B\cup Y$ as above. The old sites $A+V$ are two groups. Any remaining sites are in at most two further groups. Their positions modulo the site span of $A+V$ have heights $1$ or $-1$ in the lattice of the span of $D$ modulo the old lattice. Indeed their parities are outside the old parity span, so this follows from Lemma~\ref{L7_RankSix:heightlem} and the site rank bound.

If two groups have the same height, their $A$ projections differ by integral steps, so their sets of $A$ positions coincide by the hexagon test and pairing. If the heights are opposite, the sums of their $A$ projections are integral. Neither group is aligned. Thus the sum of any two projected positions, one from each group, is
\begin{equation}\label{L7_RankSix:two}
                             a_i+a_j,\qquad i\ne j .
\end{equation}
Indeed their barycentric coordinates add to an integral triple of total two, with every entry strictly below two. At most one of the two groups has more than one $A$ position. Otherwise the sums would contain a parallelogram, possibly collapsed to three collinear points, in the three vertices of a triangle. Consequently among the nonaligned groups at most one side label of $A$ occurs as a two-element projected group. Call the other sides \emph{available}. A reflected triangle, when present, is treated by the midpoint exclusion, not counted as a two-element group.

\subsubsection*{A complete translate of the original product}

Suppose one group is both a row and column extension. Then $V$ is a prism and $A+V$ is $G+\{0,v\}$ for an interval step $v$. The lower layer for $B$ is also a prism, so $A$ is its only triangular facet through any fixed side $q$ of $A$ in the initial placement. Hence the prism test at $q+B$ requires a genuine $q+R$. For every available $q$, one has $R=V$. Indeed the only pairs outside the array on this label would be from reflected groups, which cannot enter this product. Inside the array $R$ is a face of $V$ of its full order.

If there are no further sites the full product on sites suffices. With one further group Lemma~\ref{L7_RankSix:connected} applies. With two further groups of the same height, match their $A$ and $B$ positions by the hexagon test in both factors. The two sites then differ by an integral multiple of $v$, necessarily a single step by its strip. Again Lemma~\ref{L7_RankSix:connected} applies. With opposite heights use \eqref{L7_RankSix:two} in both projections on two sites $x,z$. The integer coefficient of $v$ in $x+z$ is odd by the distinct reduced parities, and is one by the $v$ strip. Thus
\[
                        x+z=a_i+a_j+b_s+b_t+v
\]
with $i\ne j$, $s\ne t$. We can choose the pair $a_i,a_j$ to be an available side. If a two-element group occurs, the sums obtained by varying its position are distinct, and at most one side is unavailable. Otherwise every side is available. Now the genuine product $q+V$ on this available side contains the cube $q+\{b_s,b_t\}+\{0,v\}$. Its opposite pair has the same midpoint as $x,z$, impossible since the contact dual of the opposite pair is exactly this cube.

In the cases giving a genuine $A+V$, the same available $q$ test compares the supported change at $G$ to that at $G+v$. At $q+B+v$ the interval product is still unique by the same exclusions, and the prism layer for $B$ gives only the indicated triangle product, just as at $q+B$. The changes agree in the boundary orientations of \S\ref{L7_RankSix:ss1}. A single adjustment on $A+V$ contradicts minimality.

\subsection{A row extension and a distinct column extension}\label{L7_RankSix:both}\label{L7_RankSix:ss6}
We analyze this case even if the chosen $G$ has zero discrepancy. This refinement will be needed in the last step. We still assume site rank at most six. The full arrays on sites are
\[
                 U+B,\qquad A+V,\qquad
                 U=A\cup X=L_B,\qquad V=B\cup Y=L_A .
\]
Both $U$ and $V$ are tetrahedra, pyramids or octahedra. We use actual site entries for $X,Y$. Their positions $c_X,c_Y$ are independent.

\subsubsection*{No remaining group}

Choose integrated scaling values $p_i$ on $U$ and $s_j$ on $V$, vanishing at zero. They annihilate $E_B$ and $E_A$ respectively. For $x\in X,y\in Y$ the values
\[
                       p_x(y)=\mu,\qquad s_y(x)=\nu
\]
are constant independently of both choices. Indeed two entries of $X$ differ by an $A$ step and the corresponding normal increments vanish on all of $V$, by the full array $A+V$. The other differences work in the same way. Both constants are strictly positive. Choose $a\in A$ adjacent to $x$ in $U$. The lower strip bound for $x-a$ at $a+y$ gives nonnegativity of $(p_x-p_a)(y)=\mu$, and equality would give the missing site $x+y$. Argue symmetrically for $\nu$. Rescale to have $\mu=\nu$.

Assign the value $p_i+s_j$ to every site $i+j$ in the two arrays. This is consistent since their only overlap is $A+B$. Its increments are positive scaled normals except possibly on edges of the form
\[
                             x+b,\quad a+y
                     \quad(x\in X,\ y\in Y,\ a\in A,\ b\in B).
\]
For such an edge $x,a$ must be adjacent in $U$. Otherwise in the pyramid or octahedron they have a second matching pair $x',a'$ with the same sum, making a second pair for the edge midpoint. Similarly $y,b$ are adjacent in $V$.

Some five-facet containing this edge has a site of $A+B$. To see this, any five-facet through the edge avoiding $A+B$ meets each of the arrays in a connected subarray using only tips, by \S\ref{L7_RankSix:ss1}. The edges within them have covectors in the fixed four-dimensional span of the two triangle systems. Joined by the specified edge they give a connected spanning graph. The polytope obtained from the scaling of the five-facet shows that its edge-normal span is generated by this graph, so it is the fixed five-space obtained by adding the edge covector. There are at most two such facets, since their rays in the transverse six-space would lie on one line. The link at the edge needs at least five rays by dimension and completeness.

On a five-facet through the edge meeting $A+B$, the subarrays force $a+b$ as well. Indeed the basal sets of first and second entries within the two subarrays must give precisely their common basal subarray. The scaling on that facet scales the two increments from $a+b$ by positive multiples of $p_x-p_a$ and $s_y-s_b$ respectively. By \eqref{L7_RankSix:sym} with origin $a+b$, these multiples agree because the two cross evaluations are $\mu=\nu>0$. Subtraction gives precisely the required ray, with the right sign, on the remaining edge. Our assigned values give a scaling.

\subsubsection*{The heights of the remaining group}

If a further group is present, take a site $w$ in it. By the two applications of Lemma~\ref{L7_RankSix:heightlem} to $U+B$ and $A+V$, its position is
\[
                       \sigma c_X+\tau c_Y,\qquad
                                \sigma,\tau\in\{1,-1\}.
\]
Indeed each position added to the other old span generates the one-dimensional quotient lattice, and the position of $w$ also generates it. For any $x\in X,y\in Y$, the difference $w-\sigma x-\tau y$ is an integral combination of the steps of $A,B$ by saturation. For both positive signs the two hexagon tests give $w=x'+y'$ with $x'\in X,y'\in Y$. All of $X+Y$ is then present by pairing, giving the full product on sites.

Both signs cannot be negative. Otherwise
\[
                        w+x+y=a_i+a_j+b_s+b_t,
                         \qquad i\ne j,\ s\ne t ,
\]
by the two barycentric arguments of \eqref{L7_RankSix:two}. Choose the notation so that $x-a_i$ is a step. Its covector $n$ gives
\[
                n(w-a_i)=-1+n(a_j-a_i)-n(y)<0 .
\]
Indeed $n$ annihilates $E_B$, $n(y)\ge0$ by testing $a_i+y$, and $n(a_j-a_i)<1$ by the distinct facet midpoints. This contradicts \eqref{L7_RankSix:strip}.

Interchange factors to take the first sign negative and the second positive. The hexagon test in the second coordinate shows that the new group is exactly $Z+Y$, with $Z$ at position $-c_X$ and zero $B$ projection. We have
\begin{equation}\label{L7_RankSix:paired}
       D=(U+B)\ \cup\ ((A\cup Z)+Y)\quad\text{on sites},\qquad
       x+z\in\{a_i+a_j:i\ne j\}\quad(x\in X,z\in Z).
\end{equation}
Here \eqref{L7_RankSix:two} gives the last statement in actual coordinates by saturation. In particular at most one of $X,Z$ can have more than one member.

\subsubsection*{The facet in the case of different signs}

In \eqref{L7_RankSix:paired} the entire $U+B$ is a genuine five-facet. Apply Lemma~\ref{L7_RankSix:connected} with the factors interchanged. The other sites are connected by steps of $U,B$. Indeed $A+Y$ is so connected. For $z+y$, choose $x$ and use $x+z=a_i+a_j$ with $x-a_i$ a step. Then $z+y$ is connected to $a_j+y$ by this step. Conversely $A+V$ cannot be genuine. For any $b\in B$ adjacent to $y$, the rectangle on $a_i,a_j$ and $b,y$ has the additional midpoint pair $x+b,z+y$, impossible for a genuine square.

All triangle product discrepancies on $U+B$ can be canceled together. Choose a side $f$ of $B$ other than the side of $Y$ when $Y$ is a pair. At $T+f$ for a triangular facet $T$ of $U$ the only possible interval product with $f$ as interval is $U+f$. Indeed no outside pair on this label is available, except possibly in a reflected $Y$ where the matching midpoint excludes it. We show that the only triangle product through $T+f$ is $T+B$.

Such a product extends from the two copies of $T$ at $f$ to a translate of $T$ in \eqref{L7_RankSix:paired}. If this translate is in $U+B$, each entry must stay fixed in $U$ since it is adjacent to the two corresponding sites at the two ends of $f$. Hence the product is $T+B$. Otherwise the whole translate is in $(A\cup Z)+Y$, since it has a common height over $U+B$. Its $Y$ entry is the same throughout, by projection to $E_B$. The first entries are thus a translate of $T$ from $U$ to $A\cup Z$.

If $T$ uses both $A$ and $X$, its two positions $0,c_X$ must go respectively to $-c_X,0$. A triangle edge joining the two positions then gives a product square with opposite sites $x+b,z+y$ for $b\in f$. But $x+z=a_i+a_j$ gives two further diagonal pairs, impossible. If $T=A$, it must map to $A$ or to $Z$. The second possibility fails since $Z$ lies in a translate of $-A$ by \eqref{L7_RankSix:paired}. The first gives the forbidden rectangle on $a_i,a_j$ and $b,y$ as before. Finally if $T\subset X$, then $X$ is a reflected triangle and $Z$ a singleton, so neither target is possible.

The sign convention of \S\ref{L7_RankSix:ss1} now compares every triangle product on $U+B$ to the same interval product $U+f$. This proves simultaneous cancellation there. We have shown the following dichotomy for two distinct extensions. Either $D$ has a scaling, or exactly one of $U+B,A+V$ is genuine and every supported product on that five-facet can be canceled simultaneously, with no changes to the other triangle products.

\subsection{One extension only}\label{L7_RankSix:ss7}
Return to a supported $G$ in a minimal choice. The last remaining possibility is $V=L_A=B\cup Y$ a tetrahedron, pyramid or octahedron, with $L_B=A$. Use the old sites $A+V$ and the at least two available sides of $A$ established in \S\ref{L7_RankSix:ss5}. At every available side $q$ the prism test forces the actual product $q+V$ with nonzero change. Indeed another triangle product on $q+B$ would require more positions in $L_B$. Any interval product there uses only old sites, since the only further $q$ pairs possible are reflected and cannot enter it. Its three-cell must therefore be $V$. The same uniqueness of the interval product holds at $q+B'$ for any triangular facet $B'$ of $V$.

\paragraph{If $A+V$ is genuine.}
There is no other triangle product on any of these $q+B'$. Otherwise at the genuine product $A+B'$ both layers extend beyond the two triangles, by $V$ and by the competing product. Apply Corollary~\ref{L7_RankSix:twogroups} relative to this new product. In the remaining case the two extensions are distinct since $V$ is not a prism. \S\ref{L7_RankSix:both} then gives a scaling or simultaneous cancellation on the genuine $A+V$, contradicting minimality since $G$ is supported. This use of \S\ref{L7_RankSix:both} did not require $A+B'$ itself to be supported. With the competitors excluded, the single interval $q+V$ compares all the triangle products on $A+V$ by \S\ref{L7_RankSix:ss1}, giving the same contradiction.

\paragraph{If $A+V$ is not genuine.}
By Lemma~\ref{L7_RankSix:connected} there are two remaining groups, and no path of old steps between them. If there were no remaining sites we would already have a scaling by the full-array argument. Each individual group is connected by old steps.

First suppose $V$ is a pyramid or octahedron. Its differences cover all parities of $\Z V$. In a pyramid the square base covers the four horizontal classes and the apex gives the other four. In an octahedron the six unsigned edge labels, one diameter and zero give the eight classes in the even-sum lattice. If the two remaining groups have equal heights, choose sites $w,w'$ with identical $A$ projection by \S\ref{L7_RankSix:ss5}. Their difference is in $\Z V$ by saturation and the direct splitting. Their pair contact dual is therefore a translate of a face of $V$, by the parity test. This connects the two groups by old steps.

For opposite heights the parity of $w-w'$ still belongs to the span of $A+V$. Its $A$ component may be taken to be zero or the parity of an available side. If both $A$ groups are singletons, every side is available. Otherwise vary the position in a nonsingleton group, which changes this parity component, and at most one side is unavailable. Thus $w-w'$ has the parity of a difference in some genuine $q+V$ for an available $q$. The translated contact dual forces the difference into the old span, contradicting the unequal heights. This disposes of both three-cell types.

Finally suppose $V$ is a tetrahedron. For any triangular facet $B'\ne B$ in $V$ and any available $q$ there cannot be a triangle product $C+B'$ through $q+B'$ with $C\ne A$ in this placement. Indeed the third copy of $B'$ would lie entirely outside the old array. It has constant height there and an old third copy can only be the indicated one, by the two adjacencies to corresponding sites at $q$. As $B'$ uses both a site of $B$ and the added entry of $V$, its translate would meet both remaining groups. This follows also by their distinct reduced parities. Its edges would connect them by old steps. This contradiction proves the assertion.

The nonzero change on $q+V$ therefore forces the genuine $A+B'$ at every triangular facet of $V$, by telescoping about $q+B'$. If all sides are available, Lemma~\ref{L7_RankSix:partial} makes $A+V$ genuine. Otherwise there is a group paired on the one omitted side. No other nonaligned $A$ projection can then be reflected. Indeed at equal heights the projections coincide, and at opposite heights \eqref{L7_RankSix:two} permits just one nonsingleton group. The two-side alternative of Lemma~\ref{L7_RankSix:partial} applies and again gives the genuine $A+V$. This final contradiction proves Theorem~\ref{L7_RankSix:main}. \hfill$\square$

\section{Local scalings when the binary rank is at most six}\label{sec:L7_ParitySix}
\noindent We now use the affine rank of the residues in $\Lambda/2\Lambda$. We call this the parity rank.

\begin{thm}\label{L7_ParitySix:num1}\label{L7_ParitySix:main}
Let $D$ be an order-six dual cell with scalings on its five-facets. If its parity rank is at most six, it has a scaling.
\end{thm}

This uses the site rank theorem of Section~\ref{sec:L7_RankSix}. All references below to triangle product comparisons, groups, projections, and the two incidence tests use the conventions of \S\S\ref{L7_RankSix:ss1}--\ref{L7_RankSix:ss2}. We detail which steps work without a site rank bound.

\subsection{An independent triple of positions}\label{L7_ParitySix:ss1}
Choose scalings on the five-facets minimizing the number of supported products. If this number is zero, the active-class criterion recalled in \S\ref{L7_RankSix:ss1} supplies a scaling. Otherwise let $G=A+B$ be a supported product of two triangles with zero in each. Group the sites by parity modulo the four-plane of differences of $G$. Each group is a full array of its two projected position sets, up to the fixed offset for that group. In each triangle projection the possibilities are the triangle itself, its reflection, a pair on one side label, and a singleton. These assertions use only the actual square and edge contacts of $G$ and the strip rule.

There are at most three further groups since the parity rank is at most six. The site rank is at most four plus their number. By Theorem \ref{L7_RankSix:num1}, only the case of three further groups with linearly independent positions $c_1,c_2,c_3$ remains. Here positions are the images in the real quotient by the spans of $A$ and $B$. The three reduced parities sum to zero.

Choose a linear splitting on the parity span so the parities in each group are given by
\[
                       u_i+X_i+Y_i ,
\]
where $u_i$ is the chosen representative of the reduced parity and $X_i,Y_i$ belong to the two binary planes of $A,B$. Index the old group by zero. The cardinalities of $X_i,Y_i$ are those in the corresponding actual triangle projections, since a change in either coordinate is an actual side step in that factor.

\begin{lem}\label{L7_ParitySix:num2}\label{L7_ParitySix:single}
In at least one coordinate, all three further groups are singletons.
\end{lem}
\begin{proof}
Otherwise $X_0+X_1+X_2+X_3$ is the whole first plane, since $|X_0|=3$ and at least one other set has size at least two. The same holds for the second plane. Thus there is a pair with one site in each of groups $0,3$ having the same difference parity as a pair from groups $1,2$.

The contact dual of the latter pair has sites only in groups $1,2$. Inversion about the pair midpoint permutes the sites of this contact dual. There are no other group positions adding to $c_1+c_2$ by independence. Its translate, the contact dual for the first pair by equality of parities, must therefore have all position differences zero or $\pm(c_1-c_2)$. This contradicts independence of $c_3$.
\end{proof}

Interchange factors to take the $B$ projection singleton on all three further groups. For every side $f$ of $B$ there are no pairs on $f$ outside $G$. Thus the prism $A+f$ requires another supported triangle product $A+B'$ by the prism test. Indeed an interval product with $f$ as interval requires at least four pairs. Hence at least one further group is aligned with $A$. Write $V=L_A$ for the layer of all placements of $A$. Its sites consist of $B$ and one entry per such aligned group. If all are aligned then $D=A+V$ on sites, giving a scaling. One aligned group gives a tetrahedron $V$. Two give an actual four-simplex $V$, since its three-cell alternative is impossible by the three-cell list at $B$, and its normals annihilate the plane of $A$. These layer arguments use no site rank bound.

\subsection{One aligned group}\label{L7_ParitySix:ss2}
Call $A+V$ the old array. The two remaining groups are unaligned. Take a side $q$ of $A$ on which neither remaining group has a two-element projection. At least one such side exists, and a reflected row does not count as a two-element projection. The prism test forces the genuine $q+V$ with nonzero comparison. Indeed no other product of triangles occurs on $q+B$ because the $B$ translates occur only in $G$. A reflected row cannot enter an interval product using a pair in the old array by the matched midpoint test of \S\ref{L7_RankSix:ss2}. Thus the three-cell in the interval product must be $V$.

For every other triangular facet $B'$ of $V$, the same exclusion gives uniqueness of the interval contribution at $q+B'$. Another triangle product $C+B'$ with $C$ extending this $q$ would require a translate of $B'$ outside the old array. More precisely, if any entry of the third copy of $B'$ is in the array, the two adjacencies at the endpoints of $q$ force it to be the remaining entry of $A$ at the same position in $V$. This gives $C=A$. An entirely outside copy is impossible since $B'$ contains a $B$ side. The nonzero comparison on $q+V$ therefore forces every $A+B'$ to be genuine. This works for each such $q$. If $A+V$ is genuine, all its triangle products agree in oriented comparison by telescoping at this one family of prisms, so a scaling adjustment contradicts minimality.

When every side $q$ qualifies, the full product boundary gives this genuine facet by Lemma \ref{L7_RankSix:num5}, first case. We explain the partial-boundary argument as well, since a single available side can suffice. Use the hemisphere potential from the proof of Lemma \ref{L7_RankSix:num5}. In the transverse fan cut by the strip hyperplane of $q$ take the subcomplex with nonnegative vertices for $t=-d\xi_k$, $k$ the index opposite $q$ in $A$. The potential has unit signed changes on the link edges for $A+B'$ and the prescribed changes on $q+V$ that belong to this subcomplex. These are the boundary signs of the abstract product. It vanishes in difference on other edges. The same proof gives this potential here. Every indicated product is genuine and uses only old sites. Extra paired sites from a reflected row change none of the local polygon checks. Its site intermediate on $q$ has a constant on its section cell in the subcomplex, and at every equator point where any member of that row occurs all three occur.

If the two remaining groups are pairs on two distinct sides, use the single $q$ opposite their common endpoint index $k$. Both groups have unique minimizers for $\xi_k$ and strictly negative minima. Their intermediate-cell constants agree by the positive-half midpoint argument of \S\ref{L7_RankSix:ss4}. In detail, the contact midpoint has positive $t$ relative to the primal point. Projection along the $q$ step of the nearby minimizing tile interiors at positive $t$ stays in intermediate cells and identifies the two constants. The projection is excluded from every paired cell by the two tiles on that facet containing its extrusion in both step directions. The intermediate union has a locally constant value there, since no indicated edges belong to outside intermediate cells, and the third position of an aligned row lies on the negative side. At the equator each pair occurs together. Thus any link edge of $A+B'$ with a nonzero change has an endpoint with only old sites, forcing $A+V$.

Otherwise, if there is a pair, the two sides other than its label qualify. Use the two potentials on their common equator just as in \S\ref{L7_RankSix:ss4}. They agree up to a constant since their equator differences agree on every edge. In applying this argument to an outside reflected group take its intermediate site for each $q$. It is a unique minimizer for the corresponding coordinate, with value $2(h_A)_k-1<0$ where $h_A$ is the triangle circumcenter in barycentric coordinates. This site occurs everywhere its group occurs on the equator. The pair and either a second such pair or a reflected group can be compared in either positive half. For a singleton, choose one of the two indices $k$ of the pair with singleton coordinate at most $2(h_A)_k$, possible by the hexagon bound on the third coordinate. The strictly negative pair minimum again puts their contact midpoint in the positive half. This gives the same conclusion. These alternatives exhaust the cases and contradict minimality.

\subsection{Two aligned groups}\label{L7_ParitySix:ss3}
Now $V$ is a four-simplex and all sites outside $A+V$ form a single unaligned group with singleton $B$ projection. Choose one side $q$ of $A$ on which this group is not a pair. Use the placement of $q$ in $A$. Choose orientations of $A$ and $V$ and the boundary orientation on the side $q$. Form the two-chain $Z_A$ in $V$ on triangles $R$ for genuine $A+R$, with coefficient the second minus the first log change, using product orientations as in \S\ref{L7_RankSix:ss1}. Form the three-chain $W_q$ on tetrahedra $T$ in $V$ for genuine $q+T$, with the same convention. All changes are computed from the chosen scalings of the two incident five-facets with incidence signs. Then
\[
                                \partial W_q=Z_A .
\]
Indeed at any prism $q+R$ in these products there are no other contributing interval products. The reflected case is excluded by the midpoint test, so the layer of any contributing interval product is a face of $V$. A further contributing triangle product needs a translate of $R$ outside the array, since any old entry forces the old row as before. If $R=B$ such a translate is impossible since the outside group has singleton $B$ projection. Otherwise $R$ uses two distinct positions modulo the combined triangle spans, so cannot translate into the single outside group. Thus the only contributions are those displayed, with incidence signs $+1$ from $A+R$ and $-[T:R]$ from $q+T$. In particular $\partial Z_A=0$.

Use the hemisphere potential of \S\ref{L7_RankSix:ss4} with changes given by $Z_A,W_q$. The preceding two boundary equations are exactly the polygon checks. They suffice on the full subcomplex in the positive closed half by the argument of \S\ref{L7_RankSix:ss4}, now allowing arbitrary real coefficients. All indicated $A+R$ edges and their endpoints lie on the equator. Endpoints including the outside group have the same value. Indeed at such a direction the entire group is present, by the tight triangle strip equalities. It has at least one intermediate site on $q$, whose section cell avoids all indicated edges. The part of that cell in the nonnegative subcomplex is connected, as in \S\ref{L7_RankSix:ss4}.

Subtract this common value, or any constant if there is no such endpoint. At every remaining endpoint with only old sites the five-facet is a product $A+T$ with a tetrahedral facet $T$ of $V$. Indeed its sites form a subarray with full first factor, and its order and normal span force the other factor to have order three. Add the potential there to the $A$ log scale, using the convention that the directed difference of potentials is the change from initial to terminal in second minus first log scale. This cancels the discrepancies on all $A+R$ and affects no other triangle products. In particular it cancels the one on $G$, again contradicting minimality. This proves Theorem~\ref{L7_ParitySix:main}. \hfill$\square$

In dimension seven it remains to consider a parity span of dimension seven in a dual cell of order six. In that situation up to seven further groups are possible before using constraints from the endpoints of the primal edge. The rank of the site span before projection can also be seven. Neither rank bound is implicit in the order.

\section{Endpoint tests and sites outside a product}\label{sec:EndpointTests}
\subsection{A forced triangle extension at an edge}\label{sec:Endpoint_Groups}\label{Endpoint_Groups:ss1}
\noindent From here to the end of Division~V, $D$ is dual to an edge $e$ in dimension seven. Choose a scaling on each five-facet. For a supported product $G=A+B$ of two triangles, the changes in logarithmic scale on $A$ and $B$ differ. We impose no size bound and allow cubes.

Translate so $0\in A,B$. The parity differences within $G$ fill the binary four-plane $K=K_A\oplus K_B$ in $\Lambda/2\Lambda$. Indeed every nonzero combination of the four generators is a site difference in $G$, since differences on a triangle cover its binary two-plane. Different sites of $D$ have distinct parities, by their midpoint contacts. Thus the four generators are independent.

Write $W=(\Lambda/2\Lambda)/K$, a binary three-space. A group consists of the sites in $D$ in one class $t\in W$. Choose a linear splitting of the quotient. The parity set in a nonempty group has the form
\[
                       t+X_t+Y_t,\qquad
                   X_t\subseteq K_A,\quad Y_t\subseteq K_B .
\]
Here $X_0,Y_0$ are the three entries of $A,B$ respectively. We use the rectangle description of \S\ref{L7_RankSix:ss2}. Briefly, every difference within a group has the parity of a difference in $G$, hence has the same contact dual up to translation. The contact is either a facet or a square contact, since equal-parity pairs have midpoints differing by a lattice vector. Thus differences are sums of one side step per factor with zero allowed, and the other rectangle corners are also present. In either triangle projection the group is a singleton, a pair on a single side label, an aligned translate of the triangle, or a reflected translate. This follows by the three strip inequalities and facet pairing at equality. Call a nonzero group aligned in $A$ if it contains a translate of $A$, and similarly for $B$.

\begin{lem}\label{Endpoint_Groups:num1}\label{Endpoint_Groups:endpoint}
For any extra site $w$ at either endpoint of $e$ write its parity as $m+\alpha+\beta$ with $m\in W$, $\alpha\in K_A$ and $\beta\in K_B$. Then $m$ is unoccupied in $D$. For any three occupied classes $p,q,r$ with $p+q+r=m$, one has
\[
             \alpha\notin X_p+X_q+X_r
            \quad\text{or}\quad
             \beta\notin Y_p+Y_q+Y_r.
\]
In particular, if $p$ and $p+m$ are both occupied, then either both are singletons in their $A$ coordinate or both are singletons in their $B$ coordinate.
\end{lem}
\begin{proof}
The endpoint argument of \cite[Lemma 10.2]{I} gives $[w]\notin[D]+[D]+[D]$. To see this, if $w-x$ has parity $y-z$ for $x,y,z\in D$, its contact is a translate of that of $y,z$ and hence parallel to $e$. All the defining facets of the contact of $w,x$ on the tile at $x$ contain the endpoint and are parallel to $e$, so they contain $e$ and the site $w$ would belong to $D$. A zero parity difference is also impossible. Since $[G]+[G]=K$ this excludes occupation of $m$. The rectangle property now gives the displayed disjunction. For the last assertion take $r=0$, $q=p+m$ and use that a set of size three plus one of size at least two fills a binary two-plane.
\end{proof}

\begin{thm}\label{Endpoint_Groups:num2}\label{Endpoint_Groups:main}
Suppose $G$ is supported and the site parities of $D$ affinely span all seven dimensions. At least one nonzero group is aligned in $A$ or in $B$.
\end{thm}
\begin{proof}
Suppose that neither kind occurs. For each of the three sides $q$ of $A$ the prism $q+B$ requires another supported product through this prism or a genuine product $q+R$ with a three-cell $R$ containing $B$, by the prism test of \S\ref{L7_RankSix:ss2}. This test telescopes the difference of scales at one side of $B$ and at $q$ around the link circle. A distinct triangle product sharing the prism would give another translate of $B$. Thus $q+R$ occurs. The sites beyond $q+B$ in this product give at least one new pair in the direction of $q$. It cannot come from the original group since that would require a fourth position in the $B$ triangle at the prescribed pair. It cannot come from a reflected $A$ either. In fact for a reflected pair and the original pair the opposite-site sums match those of the omitted original and reflected vertices. The pair contact, contained as a dual face in $q+R$, then requires the third original vertex there, impossible since its strip value is strictly intermediate. Consequently we need a group whose $A$ coordinate is exactly a pair with the given label. In the same way the three $B$ labels each require their own pair.

Choose an extra site at one endpoint. Such a site exists since the common face of the old tiles is the whole edge. Use $m$ from Lemma~\ref{Endpoint_Groups:endpoint}. The six classes other than $0,m$ fall into three pairs modulo $\langle m\rangle$. Each of these pairs of classes can supply at most two of the six required side labels. If it has one occupied class, that class can supply at most one label of each factor. If it has two, both groups are singleton in the same coordinate, so can supply only two labels of the other factor together. Thus equality is necessary throughout and every supplied label must be distinct within its factor.

The distribution of labels among the three pairs of classes is therefore either $(1,1)$ three times, or $(2,0),(0,2),(1,1)$. Choose one occupied member of each pair so that the three chosen classes sum to $m$. Their sum is zero modulo $\langle m\rangle$. If any pair has both classes occupied one can choose the lift of the sum. Otherwise the three occupied members are independent by the full parity rank hypothesis and have nonzero sum.

In either distribution the chosen groups include two distinct side directions of $A$ and two of $B$. Two binary pairs in distinct directions sum to the entire plane. Thus these three groups fill both coordinates upon addition, contrary to Lemma~\ref{Endpoint_Groups:endpoint}. This proves the theorem.
\end{proof}

\subsection{A midpoint constraint outside a product}\label{sec:Outside_Positions}\label{Outside_Positions:ss1}
\noindent An edge in dimension seven supplies a missing class at each endpoint. When a triangle product has a pyramid or octahedron extension, this leaves just enough room to control the actual positions of the remaining sites, even if the sites have full affine rank seven.

We apply brackets to sets as well as to individual sites. An extra site at an endpoint of $e$ is a site incident there but outside $D$.

\begin{lem}\label{Outside_Positions:num1}\label{Outside_Positions:proj}
Suppose $O\subset D$ contains zero, spans a real five-space $E$, and
\[
                    [O]+[O]=H,\qquad \dim_{\mathbb F_2}H=5
\]
for a binary subspace $H$. Write $\pi$ for projection modulo $E$. Assume also that $O$ is the full set of sites in $D$ of parity in $H$. Then the following statements hold.
\begin{enumerate}
\item In the binary two-space $W=(\Lambda/2\Lambda)/H$ at most two nonzero classes occur in $D$. Sites of one class have equal or opposite images under $\pi$.
\item If $D$ has full parity rank seven, the two occupied nonzero classes have independent positions up to sign. At each endpoint all extra sites have one common position, and the positions at the two ends are opposite.
\end{enumerate}
\end{lem}
\begin{proof}
An endpoint has an extra site $w$, and its parity is outside $[D]+[D]+[D]$ by Lemma~\ref{Endpoint_Groups:endpoint}. Thus its class is unoccupied. For two sites $x,y$ of the same nonzero class $t$, choose $a,b\in O$ with $[x]+[y]=[a]+[b]$, and set $c=(x+y+a+b)/2\in\Lambda$. The four reflections $c-z$, $z\in\{x,y,a,b\}$, belong to $D$. Indeed the two contacts have midpoints congruent modulo the lattice and are translates. The reflected sites are obtained by taking the sites of each pair to the other contact by translation. The repeated-site case is immediate since parities within $D$ are distinct.

The classes of $c-a,c-x$ differ by $t$. The only occupied pair of classes differing by $t$ is $0,t$, since one of the other two classes is missing. Thus one of
\[
             \pi(c-a)=(\pi x+\pi y)/2,\qquad
             \pi(c-x)=(\pi y-\pi x)/2
\]
is zero, as claimed.

Under full parity rank seven both remaining classes occur and their actual positions are independent, since otherwise all sites lie in a rational subspace of dimension at most six. Two extra sites $w,z$ at different ends necessarily have the same missing class. Choose $a,b\in O$ matching $[w]+[z]=[a]+[b]$. The endpoint transport of \cite[Lemma 10.2]{I} supplies extra sites
\[
               w'=(w-z+a+b)/2,\qquad z'=(z-w+a+b)/2
\]
at their respective endpoints. For clarity the translation taking the contact of $w,a$ to that of $z,b$ takes $a$ to $z'$. If this were old, both the original tile at $a$ and its image at $z'$ would contain $e$. The defining facet covectors of the contact on this tile would be nonpositive on both edge directions and hence zero on the line, making $w$ old. The other transfer is identical.

Let $S$ be the set of projected extra sites at the first end and $T$ the negatives of the corresponding positions at the other end. The midpoint of any $s\in S$ and $t\in T$ lies in $S\cap T$ by transport. Finiteness forces $s=t$, since repeated averaging with $s$ would otherwise give infinitely many distinct points of $T$.
\end{proof}

\begin{cor}\label{Outside_Positions:num2}\label{Outside_Positions:same}
Under the full parity rank hypothesis, if $a,b\in D$ have parity sum equal to that of a pair of extra sites at opposite endpoints, then $\pi a+\pi b=0$. For two sites $x,y$ at an identical projected position in $D$, $x-y$ is an actual difference of two entries of $O$.
\end{cor}
\begin{proof}
Use the same transport with $a,b$ now arbitrary in $D$. The two extra sites obtained have opposite positions, proving the first claim. In the second claim distinct occupied nonzero classes have independent positions. Thus $x,y$ have the same class, and the two sites $c-x,c-y$ from Lemma~\ref{Outside_Positions:proj} have zero position. Their difference suffices.
\end{proof}

\subsection{An available side}\label{Outside_Positions:ss2}
Keep the notation of \S\ref{sec:Endpoint_Groups} and assume the full rank hypothesis of Lemma~\ref{Outside_Positions:proj}. Fix a supported $G=A+B$. Suppose there is precisely one further group aligned with $A$, and no further group aligned with $B$. The layer of placements of $A$ is the three-cell $V$ of \S\ref{L7_RankSix:ss2}, comprising $B$ and the added entries. Here suppose $V$ is a pyramid or an octahedron. The site array $O=A+V$ need not be a face. Its step spans are complementary within their sum since the two families of covectors detect their own spaces and annihilate the other. Its difference lattice is saturated by Section~\ref{sec:L7_RankSix} (Lemma on heights). Its parity differences cover the whole binary five-plane $H$. Indeed on the pyramid, base differences cover four classes and the apex paired with the base gives the other four. In the octahedron the six step directions, a diameter and zero give all eight. Modulo the basal four-plane these are just the original and added group, so $O$ includes exactly the sites in $H$.

Call a side of $A$ available when no further group outside $O$ has a two-element projection on its label in the $A$ plane. A reflected triangle does not count as such a pair.

\begin{thm}\label{Outside_Positions:num3}\label{Outside_Positions:available}
At least one side of $A$ is available. For every available side $q$, the product $q+V$ is genuine and has nonzero change in the relative log scale between $q$ and the triangular class of $V$.
\end{thm}
\begin{proof}
By Lemma~\ref{Outside_Positions:proj} there are two classes of sites outside $O$, each with positions equal up to sign. Use projection to the $A$ plane along the common kernel of its three step covectors. At the same position the $A$ projections differ by an integral combination of the triangle steps by saturation, hence all groups at that position have identical $A$ projection sets by the hexagon test. Indeed admissible positions of a fixed coset are the nearest choices at the triangle circumcenter in its acute metric. Tied choices are related by facet pairing.

At opposite positions the sum of any two $A$ projections is integral. Each barycentric coordinate of each position is strictly below one for nonaligned groups. This follows in the hexagon with vertices $a_i,2h_A-a_i$, since the circumcenter $h_A$ has barycentric entries strictly between zero and $1/2$ and equality at one would give an aligned row. Therefore the sum of the positions is $a_i+a_j$ with $i\ne j$. Two nonsingleton sets cannot have all pairwise sums in these three points. Two pairs in independent directions have four sums, and parallel ones give at least three collinear sums. Thus each class excludes at most one available side, proving the first assertion.

For any available side $q$, the prism $q+B$ needs another supported product of triangles through it or a genuine interval product $q+R$ with nonzero change. The former is barred by the absence of any additional group aligned with $B$. In the latter, extra pairs outside $O$ could only be reflected and are excluded by the midpoint check in \S\ref{sec:Endpoint_Groups}. So $R$ lies on the sites of $V$, and is an actual face there. Since both have order three they coincide. This proves the assertion.
\end{proof}

\section{A pyramid or octahedron over one triangle}\label{sec:Pyramid_Extension}
\noindent This section excludes two of the one-sided extensions in the order-six scaling problem in dimension seven. The endpoint test is used twice, first to restrict the parity of new sites, then to manufacture two new sites whose parities violate the restriction.

\subsection{A two-endpoint exclusion}\label{Pyramid_Extension:ss1}
Use the setting of \S\ref{sec:Outside_Positions}. In a canonical lattice tiling of dimension seven, $D$ is the order-six dual cell of an edge $e$. Suppose its sites affinely span the full space of parities in $\Lambda/2\Lambda$. Assume all facets of $D$ have scalings. Choose them to minimize the number of supported products of triangles $A+B$ as in \S\ref{L7_RankSix:ss1}. On each such product the change between scalings differs on its two factors. The actual array is oriented with $0\in A,B$. Group the sites by their parity modulo the four-plane generated by this array.

\begin{thm}\label{Pyramid_Extension:num1}\label{Pyramid_Extension:main}
Suppose $G=A+B$ is supported, exactly one further group contains a translate of $A$, and no other group besides $G$ contains a translate of $B$. Then the layer $V=\{v:A+v\subseteq D\}$ must be a tetrahedron.
\end{thm}

By the layer description of \S\ref{L7_RankSix:ss2}, the other possibilities for $V$ are a pyramid on a square and an octahedron. A prism would give a further translate of $B$. Treat these two remaining possibilities. Call $O=A+V$ the old array. No face assumption is made on $O$.

For site parities write brackets. Let $H=H_A\oplus H_V$ be the binary five-plane of this array with the summands generated by the two factors. As verified in \S\ref{sec:Outside_Positions}, $[O]+[O]=H$ and $D$ has exactly two occupied nonzero classes $X,Y$ modulo $H$, where we also use $X,Y$ for their site sets. Every extra site at either endpoint of $e$, meaning one not in $D$, has the third nonzero class. Fix a splitting of the space of parities into $H_A,H_V$ and a complement of $H$. Use subscripts $A,V$ on bracketed expressions for their coordinates. All set sums are binary in the next lemma.

\begin{lem}\label{Pyramid_Extension:num2}\label{Pyramid_Extension:ex}
For any nonempty $X'\subseteq X,Y'\subseteq Y$ with constant $A$ parity on each, one has
\[
                          [X']_V+[Y']_V+[V]\ne H_V .
\]
\end{lem}
\begin{proof}
Otherwise for every extra site $w$ the $V$ coordinate could be matched by such a triple. Since $[w]\notin[D]+[D]+[D]$ by the endpoint test and $[A]$ omits only one element of $H_A$, the $A$ coordinate of $[w]$ would have a single prescribed value. This applies at both endpoints.

Take extra sites $w,z$ at opposite ends. Their parity sum lies in $H_V$, so there are $u,v\in V$ with $[w]+[z]=[u]+[v]$. For every $a\in A$ apply the endpoint transport of Lemma \ref{Outside_Positions:num1} using the two sites $a+u,a+v$. It gives extra sites at the first end
\[
                         (w-z+u+v)/2+a.
\]
They have three different $A$ parities, a contradiction.
\end{proof}

No translate of a triangular facet $B'$ of $V$ can occur outside $O$. Indeed its sites have the same class modulo $H$ and the same $A$ parity. Also $[V]+[B']=H_V$. For an octahedron use $6+3>8$. For a pyramid the complement of $[V]$ lies in a coset of the base plane, while $[B']$ meets both cosets. Apply Lemma~\ref{Pyramid_Extension:ex} with just one site in the other class. The same argument forbids a translate of the square base outside $O$ in the pyramid case.

\subsection{Recovering the faces of the product}\label{Pyramid_Extension:ss2}
A side $q$ of $A$ is available if no group outside $O$ has a two-point $A$ projection on that side label. As in \S\ref{Outside_Positions:ss2}, a reflected triple does not count. There is at least one available side, and every available $q$ gives an actual product $q+V$ with nonzero change on the two classes. The two outside classes each block at most one side.

For each triangular facet $B'$ of $V$, telescope the change about the prism $q+B'$, as in \S\ref{L7_RankSix:ss1}. The only possible contributing interval product is $q+V$. Indeed a new such pair outside $O$ can only be reflected and cannot occur by the midpoint exclusion for the aligned pair on $q$. Within $O$ the three-cell must be the full $V$. A contributing product of triangles uses a third row over $B'$. If any site of this third row is old, its two adjacencies at the other rows force the same $V$ entry, since changing both coordinates gives a repeated midpoint. Thus it is the third $A$ row. An entirely new third row is excluded by Lemma~\ref{Pyramid_Extension:ex}. Consequently all $A+B'$ are genuine and have the same nonzero comparison in the product boundary sign convention \S\ref{L7_RankSix:ss1}, since all are compared with the one $q+V$.

\begin{lem}\label{Pyramid_Extension:num3}\label{Pyramid_Extension:single}
If a class $X$ or $Y$ has a two-point $A$ projection in one of its groups, all its sites have the same position modulo $\lin O$. If all three sides are available, the same assertion holds for both classes.
\end{lem}
\begin{proof}
Within a class, positions are equal or opposite by Lemma \ref{Outside_Positions:num1}. Two sites at opposite positions cannot have $A$ parity difference zero or the label of an available side $q$. Otherwise their full difference parity is represented in $q+V$ because $[V]+[V]=H_V$. The translated pair contact is supported there up to translation, so the actual difference is in $\lin O$. This proves the second claim. For the first, suppose a group is paired on label $f$ in $A$. The two parity differences against one site at the opposite position have $A$ parts differing by $[f]$. Both would have to be blocked labels, of which there are at most two including $[f]$. Two such distinct labels cannot sum to $[f]$.
\end{proof}

\begin{lem}\label{Pyramid_Extension:num4}\label{Pyramid_Extension:base}
For a pyramid $V$ with base $R$ the product $A+R$ is genuine.
\end{lem}
\begin{proof}
Write $f,g$ for the two direction labels of $R$ and $J_0$ for their binary plane. Suppose first that there is a pair on $f$ and a pair on $g$ outside $O$. An edge on either step is either wholly in $O$ or wholly outside it, by its parity. If the pairs occur in different outside classes, Lemma~\ref{Pyramid_Extension:ex} excludes them because their $V$ components sum to a coset of $J_0$ and $[V]$ meets both cosets.

Suppose both are in $X$. If the pairs have intersecting sets of $V$ coordinates in parity, take sites $x,x'$ at the intersection. Either $x=x'$ or their difference has the parity of an $A$ step. In the latter case it is that step up to sign. The $A$ step and the incident $g$ or $f$ step at $x'$ complete the intervening rectangle by the two strip equalities, since the $A$ and $V$ normals annihilate the opposite family of steps. Explicitly translating $x'$ to $x$ preserves its extreme value on the other step, which therefore occurs at $x$ by facet pairing. Now both base steps occur at $x$, and they similarly complete a square of sites since the opposite steps on the base give the required zero evaluations. The four sites in $X$ have constant $A$ parity and their $V$ parities fill a coset of $J_0$. This is impossible by Lemma~\ref{Pyramid_Extension:ex}.

Thus the two binary pairs lie in distinct cosets of $J_0$, since nonparallel lines of one affine binary plane intersect. No $A$ step occurs in $Y$. Otherwise adding that pair, the sites of the two base pairs in $X$, and $O$ would cover the entire missing class. The $A$ component is unrestricted by addition of the $Y$ pair and $[A]$, and both $V$ cosets are covered by adding the two base pairs separately to $[R]$. This contradicts the presence of an extra site at an endpoint.

All sites of $X$ now have one position by Lemma~\ref{Pyramid_Extension:single}, whether it blocks a side or no side. The sets of $A$ projections in all its groups coincide by Theorem \ref{Outside_Positions:num3}, proof. We can therefore realize both base pairs with the same $A$ projection by the rectangular group property. Indeed each pair has fixed $A$ projection, and all lifts in the same triangle coset occur by facet pairing. They then also have the same $A$ parity, because every same-position difference is a difference of old sites by Corollary \ref{Outside_Positions:num2}, and the two factor spans are independent. These pairs together meet both cosets of $J_0$, again contradicting Lemma~\ref{Pyramid_Extension:ex} with any one site in $Y$.

It follows that one base direction, say $f$, has no exterior pair. Telescope around $A+f$ at one of its occurrences. Only one triangular facet of $V$ contains that edge, and its triangle product has nonzero comparison. There is no other triangle product since the full placement layer of $A$ is $V$. Thus an interval product $f+U$ through this prism is required. All its sites are old, so the three-cell $U$ lies on the sites of the prism $A$ times the other base side. That prism is genuine as a face of a triangular product already established. Thus it is $U$, proving the claim.
\end{proof}

\subsection{Forcing the five-facet}\label{Pyramid_Extension:ss3}
For completeness we give the use of the hemisphere argument with the square base included. In the boundary link of $D$ use the signed cochain of the formal product boundary of $A\times V$ with unit coefficients. For a fixed available $q$ take just the terms $q+V$ and $A+R'$ over all facets $R'$ of $V$. All these terms have now been proved genuine. This cochain is auxiliary and does not assign a geometric comparison to a square.

Use the side-normal hyperplane of $q$ in the tangent fan cut and the nonnegative subcomplex $K_q$ favoring this pair over the omitted vertex of $A$ as in \S\ref{L7_RankSix:ss4}. On each two-face meeting an indicated edge the boundary sum vanishes. The only relevant incidences in this half are at $q+R'$ and $A+s$ for an edge $s$ of $V$. In either case the two incident terms have opposite boundary contributions by the product boundary identity. This includes all edges of a square base. Thus the cochain integrates on $K_q$ by its contractibility. On the equator the $A+R'$ differences agree for all available sides with the same orientation convention.

The proof of \S\ref{L7_RankSix:ss4} and its one-side version \S\ref{L7_ParitySix:ss2} now identify the values at endpoints of the $A+R'$ edges containing outside sites. We detail the cases to specify why their hypotheses suffice.
\begin{itemize}
\item When all three sides are available, use the common-side comparison \S\S\ref{Triangular_Sections:ss4}--\ref{Triangular_Sections:ss5}. It treats singleton and reflected groups, including central contacts.
\item When one side is blocked use the two other sides. Their potentials agree on the equator up to an additive constant. The pair on the blocked side supplies a common intermediate group for the comparison with any singleton or reflected group as in \S\ref{L7_ParitySix:ss2}. This works for any number of such groups, comparing each with the fixed pair.
\item When two distinct sides are blocked, they come from different classes, and by Lemma~\ref{Pyramid_Extension:single} every group in each class has the indicated pair projection. The two blocked sides share a vertex opposite the one available side. Their minima of the barycentric coordinate at this vertex are strictly negative. Thus all comparisons of the two pair types take place in the single positive half by the contact midpoint argument of \S\ref{L7_ParitySix:ss2}. The same argument compares different groups of the same pair type.
\end{itemize}
In all cases, if both endpoints of the edge for $G$ contained outside sites, its nonzero unit cochain difference would be zero. An endpoint with only old sites gives a five-facet containing $G$, necessarily all of $A+V$ by subarray closure and dimension \S\ref{L7_RankSix:ss1}. Its triangle products are exactly the $A+B'$ for triangular facets of $V$. They have one common comparison in product boundary orientations. Changing its $A$ scale removes them simultaneously, contradicting minimality. This proves Theorem~\ref{Pyramid_Extension:main}. \hfill$\square$

\section{Tetrahedral arrays and extensions in both directions}\label{sec:TetrahedralArrays}
\subsection{An endpoint reduction for a pair of tetrahedra}\label{sec:L7_TetraPair}\label{L7_TetraPair:ss1}
\noindent Choose the five-facet scalings to minimize the number of supported products of triangles. We use the prism comparison of \S\ref{L7_RankSix:ss1}.

Call a site extra at an endpoint if it occurs there and is outside $D$. Extra sites at a fixed endpoint have distinct parities. There is at least one extra at either end, and none of their parities lies in $[D]+[D]+[D]$, by \cite[Lemma 10.2]{I}. We shall also use the following part of that lemma. For extras $X,Y$ at opposite ends and $r,s\in D$ with $[r]+[s]=[X]+[Y]$, the site
\[
                       (X-Y+r+s)/2
\]
is extra at the end of $X$. This is the translation of the contact at $Y,s$ onto the one at $X,r$. In particular translating both $r,s$ by a common shift within $D$ produces the same shift among extra sites. This includes $r=s$.

\begin{lem}\label{L7_TetraPair:num1}\label{L7_TetraPair:apex}
If one endpoint has exactly one extra site, $D$ has a scaling.
\end{lem}
\begin{proof}
The dual seven-cell at that endpoint has facet $D$ and a single vertex $x$ outside it, hence is a pyramid over $D$. Here the elementary incidence argument of \S\ref{Cubical_Cycles:ss3} works in every order. Each facet of $D$ has a second cofacet with precisely that facet and $x$ as vertices, a pyramid by induction. These pyramids and $D$ already have all ridges paired, since intersections contain the entire common vertex sets. Connectedness of facet adjacency finishes the induction.

Each edge $ab$ of $D$ has a triangle with $x$, prescribing the ratio of the positive scales on $xa,xb$ by its uniquely determined positive dependence. This ratio integrates over the graph of $D$. Indeed the cone on each two-face is a dual three-cell and has a scaling by the three-cell list, so every such boundary has trivial product of ratios. The boundary of $D$ is a five-sphere, hence its two-skeleton is simply connected. The resulting spoke scales determine the scales on all edges of $D$ by the triangles. On each two-face they agree with the scaling of its cone up to one common factor, so give the required scaling. No other six-cell scaling is used.
\end{proof}

\begin{lem}\label{L7_TetraPair:num2}\label{L7_TetraPair:coset}
Suppose $A+V\subseteq D$ on sites with $A$ a triangle and $V$ any four-entry set of parity rank three, both including zero, with independent parity spans $H_A,H_V$. If all extras at both ends have parities in one coset of $H_V$, then $D$ has a scaling.
\end{lem}
\begin{proof}
For extras $X,Y$ at opposite ends, $[X]+[Y]$ cannot be represented by $[v]+[v']$ in $V$. Otherwise $r=a+v$, $s=a+v'$ in the transport above give three different extra parities modulo $H_V$. In a binary three-space the only sum missing from a four-entry affine basis is the sum of all four. Fixing $X$ thus fixes $[Y]$, and Lemma~\ref{L7_TetraPair:apex} applies.
\end{proof}

\subsection{A complete tetrahedral array}\label{L7_TetraPair:ss2}
\begin{thm}\label{L7_TetraPair:num3}\label{L7_TetraPair:array}
Suppose $D$ has full parity rank seven and contains the sixteen sites of an array $U+V$ on two actual dual tetrahedra (up to translation). There can be no supported product $A+B$ on triangles $A\subset U$, $B\subset V$ in the given placement.
\end{thm}
\begin{proof}
Suppose $G=A+B$ is supported and take $0\in A,B$. Call the array sites old. The two tetrahedra have independent parity spans of dimension three each. Here are details verifying this and identifying the old coset. By \S\ref{L7_RankSix:ss2} the groups modulo the binary four-plane of $G$ are rectangles in the two triangle projections. The group at zero is $G$. An additional tetrahedron vertex projects strictly inside its basal triangle hexagon, by the strict steps on that tetrahedron. Indeed each basal side has only its own pair in a tetrahedron, and equality in the strip would give another such edge in the tetrahedron. The added vertex of $U$ plus $B$ therefore gives a whole group with one first position and three second positions. The analogous group from $V$ is distinct. The sum of the two added vertices gives another group with singleton projections in both factors, by repetition of the edges on the array. Thus exactly these four groups make up the old coset, and the two additional parities are independent modulo the four-plane.

Split the parity space as $H_U\oplus H_V\oplus\F_2$, using the two tetrahedron spans. Every exterior site of $D$ and every extra site at either endpoint has last coordinate one, the latter because the old triple sums cover the entire old coset. Write $k_U,k_V$ for the sums of all four parities in the respective factors, the only omitted pair sums in their binary three-spaces.

No step of $V$ occurs between exterior sites. Otherwise take exterior sites $z,z'$ joined by this step. For any extra site $X$ we must have
\[
                           [X]_U=[z]_U+k_U .
\]
Indeed if these $U$ coordinates differed, then $[X]_U+[z]_U$ would be represented by two entries of $U$, while at least one of $[X]_V+[z]_V,[X]_V+[z']_V$ is represented by two entries of $V$. This would put $[X]$ among triple sums. Hence Lemma~\ref{L7_TetraPair:coset} applies and gives a scaling, contrary to minimality. The same holds for steps of $U$. An old step cannot join an old and an exterior site by parity.

Let $\mathcal O$ be the subcomplex of $\partial D$ consisting of faces entirely on old sites. Each is a genuine product on faces of $U,V$ by the array rule of \S\ref{L7_RankSix:ss1}. More explicitly its intersection with the array is a subarray, and only edges within individual factors are possible. Those edges repeat and are true edges. Their two systems of normals span independent spaces of the respective factor orders, by repetition and the rank of the tetrahedra. Thus the order is the sum of the factor orders and the fans split. In particular an old five-facet has the form of one tetrahedron times a triangle of the other.

We have $H_4(\mathcal O;\R)=0$. Indeed any point of the complement of $\mathcal O$ in the five-sphere can be joined to an exterior site through the relative interior of its carrier. Any two exterior sites whose contact dual is proper can likewise be joined. The only other possible pair is opposite in a centrally symmetric $D$, so each site has at most one such partner. If there are just two exterior sites and they are opposite, inversion preserves the old array, impossible by projection to the span of one tetrahedron along the other. Thus the complement is connected and Alexander duality proves the assertion.

Orient the sphere $\partial D$ and the old ridges, and define a real four-chain $Z$ on $\mathcal O$. On each ridge $I+J$ give it the signed change in the second log scale minus that in the first. A signed change sums the incident five-facet prescriptions with their incidences at the ridge. Here $I,J$ are simplex faces of $U,V$ respectively, of dimensions $(1,3),(2,2)$ or $(3,1)$, so each has just one scale class. The coefficient is therefore well defined.

The boundary of $Z$ vanishes at each prism $q+B'$ on an old edge and an old triangle in opposite factors. Indeed the prism comparison telescopes there. Every contributing ridge is entirely old. An interval product using $q$ has all its vertices on $q$ pairs, and another triangle product must supply an additional translated copy of the old triangle $B'$. No such edge or copy lies outside the array by the exterior step exclusion. This argument works also when the order of the two factors is reversed.

The only remaining possible terms of $\partial Z$ are translates of a whole tetrahedron, since faces of each included product ridge are either prisms or tetrahedra. On each such tetrahedron the triangular facets occur in no other such tetrahedron. Thus $\partial^2 Z=0$ forces these terms to vanish too. By the homology assertion $Z=\partial C$ on $\mathcal O$ for a five-chain $C$. On each old five-facet increase the first log scale by its coefficient in $C$, using boundary orientations for the five-facets. This cancels all the product comparisons in $Z$ without affecting any other triangle product. In particular the support at $G$ is removed, contradicting minimality.
\end{proof}

\subsection{Extensions in both triangle directions}\label{sec:L7_Mixed}
\noindent Assume now that the parity rank is seven, retaining the minimizing choice of scalings. The conventions of \S\S\ref{L7_RankSix:ss1}--\ref{L7_RankSix:ss2} are independent of the rank hypothesis there. In particular
\[
                L_A=\{v:A+v\subseteq D\}
\]
on sites is, up to translation, an actual face if nonempty, and a triangle product is supported when the changes between its two cofacet scalings differ on the two scale classes. A genuine product has both the sites and incidences of the indicated product. No freeness assumption is needed.

\begin{thm}\label{L7_Mixed:num1}\label{L7_Mixed:main}
For any supported product $A+B$ of triangles, at least one of $L_A=B$ and $L_B=A$ holds in that placement.
\end{thm}

We also prove a comparison when a central product need not occur. For this statement, suppose $A+B_0$ is supported, $V=L_A$ is a tetrahedron, and $L_{B_0}=A$.
\begin{thm}\label{L7_Mixed:num2}\label{L7_Mixed:other}
If $B\ne B_0$ is another triangular facet of $V$ and $q$ is a side of $A$, no genuine triangle product $C+B$ occurs with $C\supset q$ and $C\ne A$ in this placement.
\end{thm}

\subsection{Endpoint tests}\label{L7_Mixed:ss1}
In parity space $\Lambda/2\Lambda$ write brackets for the image of a point or a set. At either endpoint of the primal edge, an extra site is one occurring there but outside $D$. We use \S\ref{L7_TetraPair:ss1}. Extras occur at each end, their parities avoid $[D]+[D]+[D]$, and for extras $X,Y$ at opposite ends any $r,s\in D$ satisfying $[r]+[s]=[X]+[Y]$ give the extra site
\[
                           (X-Y+r+s)/2
\]
at the end of $X$. We refer to this as transport. A single extra at either end suffices for a scaling on $D$ by the pyramid argument of Lemma \ref{L7_TetraPair:num1}, which would contradict any support in our minimizing choice.

Consider sites arranged as
\begin{equation}\label{L7_Mixed:O}
          O=(U+B)\cup(A+V),\qquad U=A\cup\{x\},\quad V=B\cup\{y\},
\end{equation}
where $A,B$ are triangles containing zero. For now suppose only that the indicated sites occur and the parity spans $H_U,H_V$ have dimension three each and are independent. Write $H=H_U\oplus H_V$ and $k_U,k_V$ for the sums of the four respective parities. A pair in each basis represents every element except that sum. In fact
\begin{equation}\label{L7_Mixed:diff}
            [O]+[O]=(H_U\setminus\{k_U\})\times
                         (H_V\setminus\{k_V\}).
\end{equation}
This holds because in each factor one entry of a representing pair can be taken basal, and we may put the two basal entries at opposite ends. Basal entries are those of $A,B$. Adding $[A+B]$ covers all of $H$.

\begin{lem}\label{L7_Mixed:num3}\label{L7_Mixed:one}
If some product is supported, exactly one site of $D$ has parity outside $H$.
\end{lem}
\begin{proof}
At least one such site occurs by full rank. Choose a splitting of the parity space over $H$. Every extra $w$ has parity outside $H$. For each $z\in D$ of parity outside $H$, \eqref{L7_Mixed:diff} implies
\[
                [w]_U=[z]_U+k_U\quad\text{or}\quad
                [w]_V=[z]_V+k_V .
\]
Two such $z$ with the same $U$ coordinate would force the first equality for every extra, so a scaling follows by Lemma \ref{L7_TetraPair:num2}, applied to $A+V$. The same argument works for a common $V$ coordinate. With both coordinates different, the two disjunctions permit only two extra parities in all. Extras at opposite ends cannot have the same parity, since taking $r=s$ and varying it in $O$ would transport fifteen extra sites. Thus there is only one extra at either end, again giving a scaling.
\end{proof}

\subsection{Exactly the fifteen array sites and one more}\label{L7_Mixed:ss2}
Suppose $U,V$ are actual tetrahedra up to translation, and $D$ consists exactly of \eqref{L7_Mixed:O} and one further site $t$ of parity outside $H$. Figure~\ref{fig:array} shows the sums for $A=\{0,a_1,a_2\}$ and $B=\{0,b_1,b_2\}$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
 \begin{scope}[x=.94cm,y=.73cm]
  \fill[blue!7] (-.5,-.5) rectangle (2.5,3.5);
  \fill[orange!12] (2.5,.5) rectangle (3.5,3.5);
  \foreach \i in {-.5,.5,1.5,2.5,3.5}{
   \draw[black!35,thin] (\i,-.5)--(\i,3.5) (-.5,\i)--(3.5,\i);
  }
  \foreach \i/\a/\b in {0/0/0,1/a_1/b_1,2/a_2/b_2,3/x/y}{
   \node[above] at (\i,3.5) {$\a$};
   \node[left] at (-.5,3-\i) {$\b$};
   \foreach \j in {0,1,2} \fill[blue!55!black] (\j,\i) circle (2pt);
  }
  \foreach \i in {1,2,3} \fill[orange!80!black] (3,\i) circle (2pt);
  \draw[semithick] (2.88,-.15)--(3.12,.15) (2.88,.15)--(3.12,-.15);
  \fill (4.7,1.5) circle (2pt) node[above] {$t$};
  \node at (4.7,.84) {$[t]\notin H$};
 \end{scope}
 \begin{scope}[xshift=9.6cm]
  \coordinate (p) at (0,2.56);
  \coordinate (q) at (-1.78,.55);
  \coordinate (r) at (1.78,.55);
  \coordinate (s) at (-.28,-.22);
  \draw[blue!55!black,dashed] (q)--(r);
  \draw[blue!55!black,semithick] (p)--(q)--(s)--(r)--cycle (p)--(s);
  \foreach \v in {p,q,r,s} \fill[blue!55!black] (\v) circle (2pt);
  \node[above] at (p) {$A+y$};
  \node[left] at (q) {$A+b_1$};
  \node[right] at (r) {$A+b_2$};
  \node[below] at (s) {$A$};
 \end{scope}
\end{tikzpicture}
\caption{The fifteen sites of \eqref{L7_Mixed:O} and the additional site
$t$ in Lemma~\ref{L7_Mixed:fifteen}. The cross marks the missing sum $x+y$.
The first three columns give $A+V$. Each vertex of the tetrahedron
$V\subseteq L_A$ on the right is labeled by the copy of $A$ in the corresponding
row. The array records sites only.}
\label{fig:array}
\end{figure}

The following lemma includes the case where $A+B$ is not genuine.

\begin{lem}\label{L7_Mixed:num4}\label{L7_Mixed:fifteen}
No product of triangles on a triangular face of $U$ and one of $V$ in the displayed array can be supported.
\end{lem}

First note that every pair from $t$ to an array site is a facet edge. Its midpoint has no second representation in $D$ by parity and uniqueness of $t$. The contact dual is centrally symmetric, hence has just these two sites. All steps of $U,V$ occur in the array only in their prescribed places. Indeed by the independent parity coordinates, a pair at a $U$ step must have equal $V$ entries, and the step identifies both $U$ entries by the affine basis. The same holds in the other factor. In particular there is no further translated step involving $t$.

Use the two abstract product boundaries
\[
                     K_1=\partial(U\times B),\qquad
                     K_2=\partial(A\times V),
\]
identifying the common four-face $G=A\times B$. Call their listed four-faces present if they occur genuinely in $D$. Define a four-chain on $K_1\cup K_2$, supported only on present faces, using as coefficient the signed change of second minus first log scale from the incident five-facets, as in \S\ref{L7_TetraPair:ss2}. Arbitrary orientations of the listed faces can be used, with incidences from the oriented boundary of $D$.

The boundary vanishes at all listed prisms. For example on a prism $q+B'$ where $q$ is a side of $U$ and $B'$ a triangle of $V$, all contributing interval products must use the prescribed $q$ pairs. There are at most four, with equality only for $q$ in $A$, in which case the product must be $q+V$. A contributing triangle product requires another translate of $B'$. If $B'=B$ all its copies are in $U+B$ and otherwise they are in $A+V$. Thus only listed faces can contribute, and the prism comparison telescopes. The same holds for the other type of prism. Any remaining boundary would be on the copies of $U$ or $V$ at individual entries, whose triangular faces are all distinct. The boundary-of-boundary equation thus gives a cycle.

Every four-cycle here is a linear combination of the two product boundaries, with orientations chosen for these boundaries. This follows also by propagating the coefficient on each boundary off $G$ through the other adjacent faces. What remains supported on $G$ alone must be zero. If $G$ is present, any nonzero coefficient of a product boundary forces its entire boundary to be present. Then the five-facet itself is genuine by the full-boundary part of Lemma \ref{L7_RankSix:num5}. Each of these boundaries changes by an arbitrary multiple upon adjusting one factor of that facet. Thus all comparisons on the two lists of triangle products can be canceled, with no effect elsewhere. Minimality proves the assertion in this case.

If $G$ is absent and the cycle is nonzero, both coefficients are nonzero, since their contributions at $G$ cancel. Thus every listed face other than $G$ is present. We now rule this out by combining the strip inequalities.

\subsection{The missing center of the fifteen sites}\label{L7_Mixed:ss3}
For a basal entry $a\in A$ write $U_a=U\setminus\{a\}$, and similarly write $V_b$ for $b\in B$. All six products $U_a+B,A+V_b$ are present. Their rectangle squares include every rectangle of either array in \eqref{L7_Mixed:O}. We can assume no five-facet has exactly the sites of $O$, since then $D$ is a pyramid on it with apex $t$ and the spoke argument of Lemma \ref{L7_TetraPair:num1} gives a scaling.

At $U_a+B$ at least one incident five-facet omits $t$, since the two facets meet in that product. Its sites must consist exactly of $O$ with all entries involving $a$ omitted. Indeed if any of $a+B$ occurs, all of $a+B$ occur by the subarray property, giving $U+B$. With no further additions this is a product facet, contradicting absence of $G$. If any point of $A+y$ is added as well, the subarray property on $A+V$ gives all of $O$. Thus $a+B$ is absent. The addition of any $A+y$ site must now give exactly $(A\setminus\{a\})+y$ by that same property, and some addition is required. This determines the facet, so the other incident facet contains $t$. Similarly at $A+V_b$ there is one facet omitting $b$ and $t$, and the other contains $t$. These are six different facets avoiding $t$.

Use the transverse six-space $E$ modulo the edge direction, and write $h$ for the image of the edge. Let $p_u,s_v$ be integrated scaling values for $U,V$, vanishing at zero. The two lists are symmetric on their own entries by \S\ref{L7_RankSix:ss1}. By repeated steps, all cross evaluations are zero except
\[
                        p_x(y)>0,\qquad s_y(x)>0.
\]
The lower strip bounds give nonnegativity and equality would supply $x+y$. In $E^*$ the six nonzero covectors of the two lists form a basis. To check this, each of the six facets avoiding $t$ has a connected spanning graph of ordinary edges, meaning edges along the two tetrahedra. The polytope obtained from the scaling of the facet has dimension five, so the normals of any connected spanning graph span dimension five by integration. Thus the six covectors span at least five dimensions. If their span were five, all six primal rays of these facets would be on its one-dimensional annihilator, impossible.

We can rescale the two lists so that
\[
                             f(u+v)=p_u+s_v
\]
on $O$ extends to a single value $f(t)$ with each $f(t)-f(u+v)$ a positive multiple of the directed facet covector. To see this, use the scalings on the cofacets containing $t$ at the six products above. Any common face containing $t$ and an ordinary edge has one scale class. Indeed a scaling gives a convex polytope, and distinct classes force a product with every vertex on a square by \cite[Section~7]{I}. The site $t$ lies on no square since it is adjacent to all other sites.

Normalize the scalings through $U_a+B$ using the $B$ scale. Each two such products share a $B$ edge and an edge on the $U$ side, so the normalized scalings agree on their common faces containing $t$, and fix a common multiplier on the $U$ list. Every $A+V_b$ shares a square on basal edges with each $U_a+B$. After normalizing by its $A$ scale its chosen cofacet scaling agrees with those first choices on each common face, hence gives the correct $B$ side scale and thereby the full prescribed $V_b$ scale. The ordinary edges in each product integrate to the displayed formula up to translation. These translations fixed, the shared edges from array sites to $t$ give the same $f(t)$ in all choices. Every array site occurs, proving the claim. The midpoint equations on the edges give
\begin{align*}
 f(t)(t-2h)&=0,\qquad p_u(u-2h)=s_v(v-2h)=0,\\
 f(t)(u)&=p_u(t),\qquad f(t)(v)=s_v(t).
\end{align*}
Indeed the second line follows by expanding the midpoint equations on edges from $t$ to the individual entries.

Write in our basis
\[
            f(t)=\sum_{u\in U}\beta_u p_u+\sum_{v\in V}\gamma_v s_v,
                   \qquad \sum_u\beta_u=\sum_v\gamma_v=1 .
\]
All six coefficients at basal entries are positive. For $a\in A$, take the primal ray $z$ of the facet omitting $a$ and $t$, directed from the edge. Evaluation of $f$ on it is constant, say $L$, on the retained sites by the connected ordinary edges. Thus all $s_v(z)=0$ by differences in the retained $V$ columns and all retained $p_u(z)=L$. We have $p_a(z)<L$ and $f(t)(z)<L$ by the two edges from a retained site in column zero to these omitted sites, using the true orientations. Hence $\beta_a(L-p_a(z))=L-f(t)(z)>0$. The other case is symmetric.

Now form
\[
              S=\sum_{u\in U}\beta_u(p_x-p_u)(t-u)
                        +\sum_{v\in V}\gamma_v(s_y-s_v)(t-v) .
\]
Both tip terms vanish. Every other term is strictly positive by the strip bound, since equality requires a partner of $t$ at an ordinary step. By the midpoint equations and linearity of $f(t)$,
\[
 \sum_u\beta_u p_u(u)+\sum_v\gamma_v s_v(v)
   =\sum_u\beta_u p_u(2h)+\sum_v\gamma_v s_v(2h)=f(t)(2h).
\]
Expanding with this identity and the separate symmetries gives
\begin{align*}
    0<S&=(p_x+s_y)(t)-f(t)(t-2h)
                          -\sum_u\beta_u p_x(u)-\sum_v\gamma_v s_y(v)\\
       &=f(t)(x+y)-\sum_u\beta_u p_u(x)-\sum_v\gamma_v s_v(y)\\
       &=\beta_x p_x(y)+\gamma_y s_y(x).
\end{align*}
Choose $z_0\in E$ by the basis equations
\[
            p_x(z_0)=-p_x(y),\qquad s_y(z_0)=-s_y(x),
            \qquad p_a(z_0)=s_b(z_0)=0\quad(a\in A,\ b\in B).
\]
Then $f(t)(z_0)=-S<0$. On the array the maximum evaluation is zero and attained exactly at $A+B$. Every edge out of a site there is ordinary or goes to $t$. Indeed all other pairs within either array are rectangle diagonals. Thus all the edge inequalities at such a site hold in this direction, strictly on edges leaving $A+B$. A small move along it retains exactly those nine sites, by connectivity of the incident tiles across shared facets. This gives the genuine product by the subarray fan argument of \S\ref{L7_RankSix:ss1}, a contradiction. This proves Lemma~\ref{L7_Mixed:fifteen}. \hfill$\square$

\subsection{A competing product through another triangle}\label{L7_Mixed:ss4}
\begin{proof}[Proof of Theorem~\ref{L7_Mixed:other}]
Take zero in $q$ and in $B\cap B_0$. Write $f=B\cap B_0$, $C=q\cup\{x\}$ and $V=B\cup\{y\}$. Work with the groups modulo the binary four-plane of $A+B_0$ from \S\ref{L7_RankSix:ss2}. We recall the rule. Each group is a full rectangle with fixed complementary position, and projected in each of the two triangle planes it has either the original triangle, its reflection through the circumcenter, a pair on one side label, or an interior singleton. All projected partners on the strip boundaries occur by facet pairing. In particular this description in one coordinate is independent of the opposite one. The projection uses the common kernel of the corresponding side covectors.

The two groups of $A+V$ are full, since the fourth vertex of $V$ has strictly intermediate heights on all steps of $B_0$. The $x+B$ row is disjoint from $A+V$. In fact $x$ cannot be in $A+V$, as its edges to both ends of $q$ at column zero would require the third entry of $A$ by the array rule. Thus $[x]$ lies outside the five-plane of $A+V$. Take $H_U,H_V$ as in \eqref{L7_Mixed:O}, obtaining the independent spans required there. Besides the two known groups, $H$ has the group through $x+f$ and the group through $x+(B\setminus f)$.

The first of these two groups has precisely the pair $f$ in the second projection, up to translation. An aligned triangle would give $x+B_0$, contrary to $L_{B_0}=A$. A reflection is impossible. Indeed matching an aligned pair and a reflected pair in this projection gives a common midpoint also shared by the omitted original and reflected entries. This would place the third $B_0$ entry at a basal vertex of $q$ in the square of the genuine $C+B$ on one of its edges to $x$ and the side $f$, impossible. This is the same midpoint test as in \S\ref{L7_RankSix:ss2}. 
For the other group, let $b_*$ be the vertex of $B$ outside $f$. At $x+b_*$ the level for the side $f$ is strictly intermediate, by the triangle $x+B$. For any $b\in f$ the step $y-b$ has strictly positive level at $x+b_*$ when measured from $b$. Indeed the tetrahedron $V$ gives a strictly positive level at $b_*$, and the increment on $x$ is nonnegative by testing $x+b$. If the level were one, strip pairing would give $z=x+b_*+b-y$. But for $a\in q$ the pair $z,a+y$ would share the midpoint of a diagonal of the genuine square $\{a,x\}+\{b,b_*\}$ in $C+B$, impossible. Thus this group has a singleton second projection.

In the first projection the two groups have the same sets since the $A$ covectors annihilate all steps of $V$. Their partners in that projection depend only on the common projected entry of $x+B$.

More precisely, the two groups together have sites $X+B$ where $x\in X$, with identical lists of $A$ steps from $x$ in the three columns. If $|X|\ge2$, then in parity $[A]+[A\cup X]=H_U$, since two distinct elements of the outer coset suffice there. The site pairs from $(A+V)\cup((A\cup X)+B)$ therefore represent all of
\[
                              H_U\times(H_V\setminus\{k_V\}).
\]
Indeed one may use the $A$ entry with either $V$ entry and use the opposite factor's basal $B$ entry with $A\cup X$. An exterior site $t$ of parity outside $H$ exists by full rank. As in Lemma~\ref{L7_Mixed:one}, each extra $w$ must satisfy $[w]_V=[t]_V+k_V$. Any pair of opposite-end extras thus has sum in $H_U$, represented by a pair of $A\cup X$. Translating that pair by all three $B$ entries contradicts the fixed $V$ coordinate by transport. Consequently $X=\{x\}$.

There is exactly one exterior site by Lemma~\ref{L7_Mixed:one}. Thus $L_B=U$ since the only $B$ copies are the displayed ones. To check this, a copy cannot contain the sole exterior site by parity, and on the array a step of $B$ occurs only in its indicated positions by parity independence of the two bases. The four-entry layer containing $A$ is an actual tetrahedron. Lemma~\ref{L7_Mixed:fifteen} now excludes support at $A+B_0$.
\end{proof}

\subsection{Two types of extension}\label{L7_Mixed:ss5}
\begin{proof}[Proof of Theorem~\ref{L7_Mixed:main}]
Suppose $G=A+B$ is supported and both types of extension occur. Translate to have $0\in A,B$. Use the groups modulo the four-plane of this product. A row group is any further group containing a translate of $A$, and likewise a column group contains a translate of $B$.

\paragraph{A large row group.}
Suppose a row group consists of $A+Y$ with $|Y|\ge2$. Define $V=B\cup Y$ here, allowing more than four entries, and $H_A,H_V$ to be the respective parity spans of $A,V$. They are independent of dimensions two and three. Indeed the extra entries have one nonzero reduced parity and their differences are steps of $B$. We have $[B]+[V]=H_V$ since three entries and at least two in a binary plane sum to the plane. Thus pair sums of $A+V$ cover $H'=H_A\oplus H_V$.

Modulo $H'$ the binary quotient has dimension two. An extra site must have an unoccupied class since adding two old sites covers any occupied class in triple sums. So exactly two nonzero classes are occupied by sites of $D$, by full rank. In these two classes it is impossible to have a subset with constant $H_A$ parity in one class whose $H_V$ parities add to $[V]$ to give all of $H_V$. More precisely, use any fixed splitting and suppose such a subset exists. Choose one site in the other class. Triple sums of this site, the subset and $A+V$ then cover every extra parity except those with a single prescribed $H_A$ coordinate, since $[A]$ lacks only one value. Thus extras at opposite ends differ by a parity in $H_V$. It is represented in $V$, so translating the representing pair by $A$ contradicts this prescription by transport.

In particular no further column group occurs outside $A+V$, by the equality $[B]+[V]=H_V$. The two groups inside are exactly $G$ and $A+Y$. Since a column extension is assumed, $Y$ is a translate of $B$ and we have two complete translates of $G$ on sites, say $G$ and $G+w$. Interchanging factors in the preceding argument, no exterior row group is possible either. In fact no $B$ step occurs outside these two groups, because the parities of its pair added to $[V]=[B]+\{0,[w]\}$ cover $H_V$. By symmetry no $A$ step occurs there.

In this case the placement layers of the triangles are both prisms by \S\ref{L7_RankSix:ss2}. For a side $q$ of $A$ there is no competing triangle product through $q+B$, since $A$ is the only triangle through that side in its prism layer. Hence the prism comparison forces $q+V$ with nonzero change. It is the only possible interval contribution, since all pairs on $q$ are old and the three-cell must be a full face of $V$ of its order. Similarly every $A+f+\{0,w\}$ is genuine for a side $f$ of $B$. The translate $G+w$ is genuine by translation of the face. Thus we have the whole product boundary of $A\times V$.

This gives the genuine five-facet $A+V$. To recall the full-boundary proof of Lemma \ref{L7_RankSix:num5}, the four-sphere of the product boundary separates $\partial D$. The other sites are on one side, since two on different sides would have to be opposite in a central $D$ by their contact, allowing only two such sites. In that event inversion would preserve the old array, impossible by projection to the triangle $A$. A facet on the other side thus uses only the array, and no proper subarray on faces is possible there. This reasoning also works with the prism factor now present. At the prism $q+B+w$ the interval comparison is again unique. The same $q+V$ therefore compares both $G$ and $G+w$ in boundary orientations, and one adjustment of the $A$ factor cancels both, as in \S\ref{L7_RankSix:ss1}. This contradicts minimality.

\paragraph{Two single triangles.}
By symmetry the only remaining case has all row and column groups themselves single triangles. Choose one of each, necessarily distinct, and write them as $A+y$ and $x+B$. We have \eqref{L7_Mixed:O} with independent parity spans, since $x,y$ have distinct nonzero reduced parities. By Lemma~\ref{L7_Mixed:one} there is just one site $t$ outside $H$. Inside $H$ there is room for at most one other group, with reduced parity that of $x+y$.

We first locate that group when present. For real positions use the quotient by the site spans of $A,B$ and denote the images by $c$. The positions $c_x,c_y$ are independent, since the six generators are independent even in parity. For $z$ in the remaining group choose $a,a'\in A$, $b,b'\in B$ such that
\[
                 [z]+[a+b]=[x+b']+[a'+y] .
\]
This uses coverage of each binary two-plane by the triangle pair sums. Put $w=(z+a+b+x+b'+a'+y)/2\in\Lambda$. The four sites in this sum all reflect by $s\mapsto w-s$ to sites of $D$. Indeed translating each contact to the other by the difference of their midpoints gives these reflected sites. If $[w]$ were outside $H$, this would require four exterior sites. Hence reflection permutes the four reduced parities in $H$ by adding a fixed reduced parity. It cannot fix them all, since then $c_w$ would equal both $0$ and $2c_x$. The three transpositions of pairs give
\[
                  c_z=c_x+c_y,\qquad
                  c_z=c_y-c_x,\qquad
                  c_z=c_x-c_y
\]
as alternatives.

By saturation for $A+B$ in Lemma \ref{L7_RankSix:num2}, the corresponding position identity holds for the actual sites modulo the sum of the two triangle lattices. In the positive case this forces $z=x+y$. Indeed in each hexagon the corresponding projection of $x$ or $y$ is an interior singleton, so it is the unique representative modulo that triangle lattice. Equality in both projections and in position determines the site.

Otherwise interchange the roles to have $c_z=c_y-c_x$. The second hexagon gives the projection of $y$, and the first projections of $x,z$ sum to an integral triangle-lattice point. In barycentric coordinates their sum has integral entries totaling two, all strictly less than two since the projection of $x$ is interior and every hexagon coordinate is at most one. Thus for some distinct $a_i,a_j\in A$,
\[
                           x+z=y+a_i+a_j .
\]
This is an actual equality by saturation and the projection to the second plane. No such site is in an aligned row, since that would give an integral first projection for $x$, impossible. Its second projection is a singleton.

Consequently the placement layers are $U=L_B$ and $V=L_A$ in all cases. Indeed no further triangle is provided by the sole exterior site or by the remaining group, and every translate of a triangle stays in a single group. Both layers are tetrahedra by the four-entry test of \S\ref{L7_RankSix:ss2}. With no remaining group Lemma~\ref{L7_Mixed:fifteen} applies. For the positive sign the sixteen-site array is complete and Theorem \ref{L7_TetraPair:num3} applies.

\paragraph{The opposite sign.}
It remains to treat sites of the form
\[
        D=(U+B)\ \cup\ ((A\cup Z)+y)\ \cup\ \{t\},\qquad
              x+z'\in\{a_i+a_j:i\ne j\}\quad(z'\in Z),
\]
with $Z$ nonempty. For a side $f$ of $B$ and any triangular facet $T$ of $U$, consider the prism $T+f$ whenever genuine. Its only possible interval contribution is $U+f$ since all $B$ steps are in $U+B$. Its only possible triangle product is $T+B$, by the following midpoint check.

The third translated copy of $T$ in such a product cannot use $t$, by parity. If it has a site in $U+B$, the two adjacencies at the ends of $f$ force that entry in the remaining column of $B$ with the same $U$ position, giving the indicated product. Otherwise $T$ translates into $(A\cup Z)+y$. For $T=A$ the translation must land on $A+y$, by the placement layer. Choose $z'\in Z$ with $x+z'=a_i+a_j$. For any $b\in f$ the square on $a_i,a_j$ and $b,y$ would then have the further midpoint pair $x+b,z'+y$, impossible. For $T$ using $x$, its two real positions $0,c_x$ must be taken to $-c_x,0$ after removal of $y$. A product square using the step from a basal entry to $x$ therefore has the diagonal pair $x+b,z'+y$. Its midpoint is shared by two more pairs from $a_i,a_j$ and $b,y$, again impossible.

Since $A+B$ is supported, every $U+f$ is thus genuine with nonzero comparison. Comparing at all the prisms $T+f$ gives all $T+B$ genuine with the same oriented comparison relative to the boundary of $U\times B$. This supplies the whole product boundary. The full-boundary argument again gives the five-facet $U+B$, and a single adjustment cancels all its supported products. This last contradiction proves Theorem~\ref{L7_Mixed:main}.
\end{proof}

\section{Squares among translations of one triangle}\label{sec:Square_Layer_Seven}
\noindent
Consider a dual six-cell $D$ at an edge of the canonical tiling in dimension seven. Choose scalings on its five-facets. Let $A=\{a_0,a_1,a_2\}$ be a triangle with a chosen orientation and $T=\{t:A+t\subseteq D\}$. Suppose $T$ is of order four. As usual $O=A+T$ denotes a set of sites. A side is available if there is no two-element group on that side outside $O$, in the notation of \S\ref{sec:Outside_Positions}.

\begin{thm}\label{Square_Layer_Seven:num1}\label{Square_Layer_Seven:main}
Suppose at most one side of $A$ is unavailable and no edge step of $T$ occurs at two sites of $D$ outside $O$. Modulo the parity plane of $A$, suppose the entries of $T$ consist of a square $R$ and two further sets in linearly independent cosets modulo the direction plane of $R$. Each further set is either a singleton or a pair parallel to a side of $R$. If both are pairs they are parallel. Then we can cancel the relative changes on the products of $A$ with triangles without creating any further discrepancy on a product of two triangles.
\end{thm}

Only the calculation of the side equations uses this particular description of the sites. We give the final step for arbitrary chains satisfying these equations.

\subsection{Repeated steps}\label{Square_Layer_Seven:ss1}
Write $J_0$ for the direction plane of $R$ in the binary quotient. Translate origins to have $0\in R,A$. If one of the two sets is a pair, denote its direction by $p$. Otherwise choose either side direction of $R$ for $p$.

\begin{lem}\label{Square_Layer_Seven:num2}\label{Square_Layer_Seven:rank}
If two distinct entries of $T$ have difference equal modulo the parity plane of $A$ to a difference of entries of $R$, the two differences already agree modulo $2\Lambda$.
\end{lem}
\begin{proof}
Write $t,t'$ for the first two entries and $i,j$ for the square entries. Choose $a,b\in A$ with $[t+t'+i+j]=[a+b]$, since triangle differences fill their parity plane. Reflect the four sites $t+a,t'+b,i,j$ by subtracting each from half their sum. The results are sites by translation of contacts. Under projection to the triangle plane the first two images are $(b-a)/2$ and $(a-b)/2$. Their midpoint is zero, a vertex of the hexagon containing the projected sites. Thus $a=b$.
\end{proof}

\subsection{The directions of the squares}\label{Square_Layer_Seven:ss2}
\begin{lem}\label{Square_Layer_Seven:num3}\label{Square_Layer_Seven:out}
Every square of $T$ has a side of direction $p$. Its other direction occurs only on that square. In particular there is no nonzero two-cycle supported on squares of $T$.
\end{lem}
\begin{proof}
Within one coset modulo $J_0$ the only edges with a direction different from $p$ are the other two sides of $R$. Indeed a diagonal of $R$ cannot be an edge by the duplicate midpoint and the preceding lemma. Every other direction joins two distinct cosets, determined by its parity. If a step between them occurs twice then in each of these two cosets the endpoints of the two copies differ by $p$. To see this, at least one coset is a pair, so the endpoints there differ by $p$. The difference in the other coset has the same parity and hence is the same step up to sign. Therefore every repeated direction other than $p$ has exactly two copies, separated by $p$. The only square on these copies has those four sites. Thus every square has an edge belonging to no other square, proving the cycle assertion.
\end{proof}

\subsection{The square terms in the side equations}\label{Square_Layer_Seven:ss3}
There is no cube in $T$, since it would supply a two-cycle of squares.

Orient $D$ and its facets as in \S\ref{L7_RankSix:ss1}. Denote by $s(F)$ the signed sum of the two incident facet scalings on an oriented four-face $F$, using the boundary incidences. Subscripts denote the class on which this difference is evaluated. Use product orientations with $A$ or a side of $A$ first. Form a two-chain $Z_A$ in $T$ on each actual $A+C$ in $D$ with $C$ a triangular or square two-face of $T$. The coefficient is
\[
                          s(A+C)_{r}-s(A+C)_A
\]
where $r$ is any edge of the triangle, or the non-$p$ direction of the square. Products missing as faces have zero coefficient.

\begin{lem}\label{Square_Layer_Seven:num4}\label{Square_Layer_Seven:chain}
$\partial Z_A=0$.
\end{lem}
\begin{proof}
For an edge $r$ of $T$ other than a $p$ edge, consider a term incident to it. Telescope the difference of the $r$ and $A$ scales around the actual prism $A+r$. If nonzero, a change between consecutive facets occurs at a triangle product or a product with $r$ as an interval factor by the class theorem \cite[Section~7]{I}. The former must retain $A$ and its other triangle is in $T$ by definition.

In the interval case all occurrences of $r$ are in $O$. Indeed no exterior pair has this step by hypothesis, and a step of $T$ at an old site must have its partner in the same copy of $T$ by the strip equalities. Its only other possible occurrence in $T$ is at a displacement $\pm p$. The product face must also include this second occurrence, since otherwise it has at most the six sites of the given prism. The intersection of a face with $O$ is a subarray of faces, by \S\ref{L7_RankSix:ss1}. It must therefore include the entire second copy over $A$. This gives $A$ times the indicated square. Indeed the face has no other sites, and the second coordinate is a four-site face of $T$ with a repeated midpoint, hence a square. The product on the whole four-face also follows by integrating its scaling on these two factors.

This accounts for exactly the terms of the boundary at $r$, since the incidence of $A+r$ in $A+C$ is $[C:r]$. The only remaining possible edges of $\partial Z_A$ have label $p$. They are a matching, since a site cannot have both opposite neighbors at that step by the strip inequalities. A matching supports no nonzero one-cycle, proving the assertion.
\end{proof}

Fix any available side $q$ of $A$ in the sense of \S\ref{Outside_Positions:ss2}. On each three-face $U$ of $T$ with $q+U$ genuine, take the coefficient $s(q+U)_U-s(q+U)_q$, where the active class in $U$ is used. There is exactly one since $T$ contains no cube. Call the resulting three-chain $W_q$. We have
\[
                             \partial W_q=Z_A .
\]
At a triangle $C$ this follows by telescoping the same difference about $q+C$. No further triangle product can give a contribution. Its new row over $C$ would either be the remaining row in $A$, by the two adjacencies at any old entry and the repeated midpoint rule, or use a step of $T$ outside $O$, excluded by hypothesis.

An interval product contributing at $q+C$ also uses only old sites. A further $q$ pair could only be in a reflected row. Matching its midpoint configuration to an aligned pair forces the third position of the aligned row into the product, by the reflected-pair argument of \S\ref{sec:Endpoint_Groups}. This is impossible with $q$ an interval factor. Thus the other factor is a three-face of $T$, by the subarray rule. The incidences at $q+C$ are $+1$ for $A+C$ and $-[U:C]$ for $q+U$, orienting $q$ as a boundary side. This proves the equality on triangles. The remaining difference is a cycle on squares by Lemma~\ref{Square_Layer_Seven:chain}, hence zero.

\subsection{Removing the changes}\label{Square_Layer_Seven:ss4}
We give the final argument in a form applying to other layers.
\begin{lem}\label{Square_Layer_Seven:num5}\label{Square_Layer_Seven:hemi}
Suppose the layer $T$ of an actual triangle $A$ in $D$ has order four. Assume at most one side is unavailable. Suppose for every available $q$ we have chains $Z_A,W_q$ on $T$ as above, supported only on genuine products, with
$\partial Z_A=0$ and $\partial W_q=Z_A$, and with $Z_A$ equal to the relative change on every actual product of $A$ with a triangle. Then all supported products of $A$ with triangles can be eliminated without creating any other supported product of triangles.
\end{lem}
\begin{proof}
We detail the use of the hemisphere argument in \S\ref{L7_RankSix:ss4}, \S\S\ref{L7_ParitySix:ss2}--\ref{L7_ParitySix:ss3} and \S\S\ref{Triangular_Sections:ss3}--\ref{Triangular_Sections:ss6}. Take the spherical transverse fan at an interior point of the primal edge. For each available $q$, opposite entry $k$ of $A$, cut by the hyperplane of the $q$ facet normal. Use the full subcomplex of the cut on vertices in $t=-d\xi_k\ge0$, where $\xi_k$ is the barycentric coordinate of the triangle projection. This subcomplex is contractible and meets each closed cell meeting the closed hemisphere in a connected nonempty subcomplex. Indeed pull the negative vertices first and discard them by linear retraction and radial normalization on the hemisphere, also within each face.

Assign to each directed link edge of $A+C$ or $q+U$ the indicated coefficient times the incidence of the product in the terminal five-facet. Assign zero to the other edges. This is a cocycle. At $A+C$, the transverse product fan after the cut has polygons from $A+r$ for sides $r$ of $C$ and from $q+C$ on the positive side. The opposite half cannot contribute a polygon here. At $q+U$ the interval is removed by the cut, leaving the polygons of $q+C$ for facets $C$ of $U$. Closure at these polygons is exactly the pair of boundary equations with the incidence convention of \S\ref{L7_RankSix:ss4}. Thus there is a potential on this subcomplex with those directed differences.

The potentials agree up to constants on the common equator where the triangle projection vanishes on directions. More explicitly, on this spherical cut every site occurs by the dimension of the fibers of the hexagon projection. At a face with sites outside the array use a site of such a group which is intermediate in the $q$ strip, possible since a reflected row has its third site and no isolated $q$ pair is allowed. The whole group occurs there by the paired facet equalities. The potential is constant on the part of an outside intermediate cell in the subcomplex, since no indicated edge belongs to it. This defines the equatorial value unambiguously by the connectedness statement above, also on overlaps. With only old sites the original face lies in the equator by the two independent triangle equalities. Its edges are the indicated $A+C$ by the product argument of \S\ref{Triangular_Sections:ss6} and subarray closure. Thus all directed differences on the equator are independent of $q$. Choose the additive constants to agree there.

The common potential is constant on vertices with outside sites. With three available sides this is the minimum-coordinate comparison and midpoint argument of \S\S\ref{Triangular_Sections:ss4}--\ref{Triangular_Sections:ss5}. With two available sides compare to a fixed pair group on the omitted side as in \S\ref{L7_ParitySix:ss2}. To recall the inequality, write $h$ for the barycentric triangle circumcenter and $i,j$ for the indices of the pair. These two indices are available for the minimum-coordinate comparison. Both minima of the pair are strictly negative, and likewise for another such pair or for a reflected row. For a singleton $x$, $\xi_i(x)+\xi_j(x)\le2h_i+2h_j$. Thus at one available index the sum of minima is strictly below twice the corresponding entry of $h$. This puts the contact midpoint in the open positive half. Projection along the side step preserves $t$ and identifies the two intermediate constants by \S\ref{Triangular_Sections:ss5}. The proofs cited here only use that a group at a vertex is retained in full on the equator and indicated edges contain no outside sites, both verified above.

Subtract the common outside value. A remaining vertex with nonzero value incident to an $A+C$ edge comes from a five-facet consisting entirely of full rows. It is $A+U$ as a genuine product with a three-face $U$ of $T$ by the same product argument. Add this value to the $A$ log scale there. Since the directed difference was the change in the second log scale minus the first, this cancels every discrepancy on products of $A$ with triangles. The only products of triangles incident to a modified facet have this form, by product incidence. This proves the lemma.
\end{proof}
Under the hypotheses of Theorem~\ref{Square_Layer_Seven:main}, \S\ref{Square_Layer_Seven:ss3} constructs the chains required in Lemma~\ref{Square_Layer_Seven:hemi}. This proves the theorem. \hfill$\square$

\section{Triangle layers at both ends of an edge}\label{sec:Both_Ends}
\noindent Suppose the parity rank of $D$ is seven. Choose the five-facet scalings to minimize the number of supported products of triangles, as in \S\ref{L7_RankSix:ss1}. Here \emph{old} refers to the indicated array and \emph{extra} to sites at an endpoint outside $D$.
\begin{thm}\label{Both_Ends:num1}\label{Both_Ends:main}
For every supported product of triangles $A+B$, the layer
\[
                          T=\{t:A+t\subseteq D\}
\]
has at most one group beyond $B$ in the quotient by the parity span of the product. The same conclusion holds with the factors exchanged.
\end{thm}
We give a common parity argument, including the square case. It does not require any bound on the rank of the real span of the site differences in $T$.

\subsection{Projections and transfers}\label{Both_Ends:ss1}
Take origins in $A$ and $B$. The layer $T$ is an actual dual face up to translation and the old sites $O=A+T$ form an array, by \S\ref{L7_RankSix:ss1}. The order of $T$ is at most four, since all its step normals annihilate the triangle plane and edge direction, independent by the triangle projection. Suppose at least two further groups occur. Then the order is four by the three-cell list. The affine rank of the parities of $T$ modulo $H_A$, the binary two-space of the triangle, is at least four. Indeed the two additional classes are distinct and nonzero modulo $H_A$ and the binary span of $B$.

Write $\rho$ for projection onto the plane $E_A$ of the triangle along the joint kernel of its three facet covectors. All entries of $T$ have projection zero. The allowed projections of sites, including extras at either endpoint, lie in the hexagon with corners $a_i,2h-a_i$, where $A=\{a_1,a_2,a_3\}$ and $h$ is its circumcenter in the triangle metric. We use \S\ref{L7_RankSix:ss2}, \S\ref{Triangular_Sections:ss4}. In particular the only integral projections in the triangle lattice are the three entries, and an entry forces both the others by tight pairing. In $D$ this means an old site. Two projections in the hexagon differing by a vector of the triangle lattice are equal or paired by a side step. Distinct $t\in T$ have distinct parities modulo $H_A$. Otherwise the difference would be a step of $A$ up to sign by matching a pair in $A$, impossible by projection.

Write brackets for ordinary parities modulo $2\Lambda$. Recall from \S\ref{sec:Endpoint_Groups}, \S\ref{sec:Outside_Positions} and \S\ref{sec:L7_TetraPair} that both endpoints have extras, and neither has only one since a unique extra gives a pyramid scaling on $D$. Their parities avoid $[D]+[D]+[D]$. For extras $w,y$ at opposite endpoints and $x,z\in D$ with $[w+y]=[x+z]$ the two sites
\[
                     \frac{w-y+x+z}{2},\qquad \frac{y-w+x+z}{2}
\]
are extras at the respective ends. Also if four sites of $D$ have zero parity sum, subtracting any one of them from half their sum gives a site of $D$. Both rules follow by translating pair contacts with congruent midpoints.

\subsection{An affine basis in the layer}\label{Both_Ends:ss2}
Choose sites $S\subseteq T$ whose parities form an affine basis modulo $H_A$, and put the origin at one of these sites. In the affine span use odd subsets of $S$ for positions and even subsets for differences, with addition by symmetric difference. Use the actual parities of $S$ for a splitting, so that their $H_A$ components are zero. We call the subset the layer coordinate.

We record two elementary exclusions for a site $x\in D\setminus O$ in the affine span of the old parities. Its layer coordinate cannot be a singleton. Indeed subtracting the corresponding entry gives a parity in $H_A$, so the site would be identical or reached by an $A$ step. If its layer coordinate is a triple $\{i,j,k\}$, its $H_A$ coordinate has to be the omitted parity of $A$. Otherwise subtract a suitable $a+i$ to obtain the parity of $j-k$. Translating the contact dual of $j,k$, contained in $T$, shows that $\rho(x)=a$. In the omitted case half the sum of
\[
                    x,\qquad a_1+i,\qquad a_2+j,\qquad a_3+k
\]
is a lattice vector $c$. Reflect the last three sites by $z\mapsto c-z$. None of the three resulting sites can be old, since then $\rho(c)$ and hence $\rho(x)$ would be integral. Their $H_A$ coordinates are distinct and their layer coordinates are distinct.

If $|S|=6$, all parities are in this span. Every extra has layer coordinate of size five, since the old triple sums cover the coordinates of sizes one and three with all triangle parities. No site of $D$ has a coordinate of size five. In fact it would differ from an extra by a layer coordinate of size zero or two, covered by old pair sums with arbitrary triangle parity. The preceding reflection excludes a nonold site with a triple coordinate as well, since each of the three reflected sites would need the same omitted triangle parity. Thus $D=O$, giving a scaling by \S\ref{L7_RankSix:ss1}. This contradiction leaves $|S|=5$.

Call sites whose parities are in the six-dimensional old span even, and the others odd. Extend the coordinate splitting by one vector, using the same odd subsets as layer coordinates on the odd coset. Odd sites of $D$ exist by full rank. Write $Z$ for their set of layer coordinates and $M$ for the set of layer coordinates of odd extras at either endpoint. Write $\delta=S$ for the five-element subset. Even extras must have coordinate $\delta$. If they occur at both ends, their parity sum is represented by two entries of $A$ with the same arbitrary layer entry $i\in S$. Transfer would give five distinct layer coordinates at both ends simultaneously, with one common parity of height at both ends. If both outputs are even this contradicts the unique possible coordinate $\delta$. If both are odd, their layer coordinates range over a common translate of $S$ at the two ends.

We spell out this last possibility to avoid assuming that the transfer preserves height parity at a fixed endpoint. For every $z\in Z$ and $m\in M$,
\begin{equation}\label{Both_Ends:missing}
                    z+m\in\{\delta+\{i\}:i\in S\},
\end{equation}
since the old pair sums fill layer differences of sizes zero and two at all triangle parities. Therefore two opposite extras (of the same height parity) with equal layer coordinates force $|Z|=1$ if the outputs are odd, as a five-element affine basis is not invariant by a nonzero translation.

In particular $M\ne\varnothing$, since even extras at both ends would produce odd extras. When $|Z|\ge2$ we have $|M|\le2$ by \eqref{Both_Ends:missing}. Indeed a nonzero translate of the five-element set there intersects it in at most two entries, as each nonzero pair difference has a unique unordered representation. In particular if $|Z|\ge3$, then $|M|=1$, by the same argument with the roles reversed.

\begin{lem}\label{Both_Ends:num2}\label{Both_Ends:reverse}
Suppose $|Z|\ge3$. Then $T=S$ and for $M=\{m\}$ there is a common position $p$ in $\R^7/E_A$ with
\[
              \pi(x+i)=p
\]
for every odd $x\in D$ with layer coordinate $m+\delta+\{i\}$. Here $\pi$ is the quotient by the actual triangle plane.
\end{lem}
\begin{proof}
The opposite ends cannot both have odd extras and cannot both have even extras, by the equal-coordinate transfer above. Thus one end has only even extras, the other only odd extras. In particular $T=S$. A sixth entry would have layer coordinate $\delta$ or a triple, so adding two entries of $S$ would attain $\delta$ as a triple sum, with arbitrary triangle parity using the full rows. This would exclude the even extras.

Fix an odd extra $w$. For the displayed $x$ there is an even extra $y$ and $a\in A$ with
$[w+y]=[x+i+a]$.
Indeed the nontriangle coordinates agree already, and the even extras have at least two different triangle coordinates, whereas $[A]$ misses just one. All even extras have the same position under $\pi$, since their differences have the parities of triangle steps. Transfer says $(y-w+x+i+a)/2$ is an extra at the even end, hence has the position of $y$. Thus $\pi(x+i)=\pi(y+w)$ as claimed.
\end{proof}

\subsection{Nonaligned projections}\label{Both_Ends:ss3}
First, an even site $x\in D\setminus O$ with layer coordinate $\delta$ fixes the triangle parity of every odd site $z\in D$, and conversely any given odd $z$ fixes the triangle parity of all such $x$. In fact choose an odd extra $w$. By \eqref{Both_Ends:missing} the layer coordinate of $w+x+z$ is a singleton, so its triangle parity must be the omitted one to avoid representing $[w]$ as a triple sum. In this case $T=S$. Indeed if there were a sixth entry, change the basis by one entry. With respect to the new basis the layer coordinate of $x$ cannot be the sum of all five entries since that sum has changed. It must therefore be a triple, which by the next paragraph forces $T$ to have exactly five entries.

Suppose an even site $x\in D\setminus O$ has triple coordinate $I=\{i,j,k\}$. Reflect the three old sites as in \S\ref{Both_Ends:ss2}. If they reflect to even sites, at most one of these can have coordinate $\delta$ and the other two need the same omitted triangle parity, impossible. Thus all three are odd and $|Z|\ge3$. Lemma~\ref{Both_Ends:reverse} applies. Moreover for every $t\in I$ all three sites
\begin{equation}\label{Both_Ends:reflection}
                          c-a_l-t,\qquad l=1,2,3
\end{equation}
are present, since permuting the three entries of $A$ in the original reflection does not change $c$. These sites form a reflected triangle in projection. In particular their triangle parities differ, excluding any even nonold site at $\delta$. Also the layer coordinate of $c$ equals $m+\delta$ in the convention of adding difference coordinates to positions. Indeed the two translates of the five basis entries obtained from $c$ and $m+\delta$ have at least three members in common. We continue to use $0\in S$ as origin, so the layer coordinate of a difference uses the empty set for zero.

All odd site projections are now in the same reflected triangle. Indeed by Lemma~\ref{Both_Ends:reverse} the difference of any two odd sites after adding their respective entries of $S$ lies in $\Lambda\cap E_A$, which is the triangle lattice by \S\ref{L7_RankSix:ss3}. Their projections are therefore congruent modulo this lattice, and the strip rule gives exactly the reflected set of three possible representatives.

\begin{lem}\label{Both_Ends:num3}\label{Both_Ends:sides}
At most one side of $A$ is unavailable, meaning a two-element group of projections occurs on that label outside $O$. Reflected triangles do not count as two-element groups.
\end{lem}
\begin{proof}
If there is an even nonold site, the preceding discussion excludes all unavailable sides. In the case $\delta$, the triangle parities of the odd sites are fixed, and those of the even nonold sites are fixed. In the triple case all odd sites are reflected and all even nonold sites have omitted triangle parity.

Suppose then that all nonold sites are odd. If there are pairs on different sides, choose an entry $x$ in one pair and $y$ in the other so the triangle component of $[x+y]$ is zero. This is possible since the two directions are independent over the binary field. Their layer coordinates cannot be equal, by parity distinctness. By \eqref{Both_Ends:missing} their sum is $\{i,j\}$ for some $i,j\in S$. Reflect the four sites $x,y,i,j$ by subtracting from $b=(x+y+i+j)/2$. If $b-i$ is even then it is old, and its triangle projection is the average of two nonaligned projections. This cannot be a vertex of the hexagon. Otherwise $b-x$ and $b-y$ are even, so both are old. Their projections are opposites, hence both vanish, since zero is a vertex of the projection hexagon. Thus $\rho(x)=\rho(y)$, impossible for pairs on distinct sides, which occupy relative interiors of different strip edges.
\end{proof}

\subsection{The prism checks}\label{Both_Ends:ss4}
\begin{lem}\label{Both_Ends:num4}\label{Both_Ends:comp}
If $C$ is a triangle of $T$, no genuine product $A'+C$ in $D$ can have $A'\ne A$ sharing a side $q$ in the given placement.
\end{lem}
\begin{proof}
Write the third row of $A'+C$ as $x_t=u+t$, $t\in C$. If one entry is old, its two adjacencies to the corresponding old entries force it to be at the same layer entry, since an edge cannot change both coordinates of an array. This gives $A'=A$. Otherwise all three are nonold, of the same height parity, and have distinct layer coordinates.

For odd entries, Lemma~\ref{Both_Ends:reverse} forces $T=S$ and a matching $t\mapsto i_t\in S$ with $\pi(t+i_t)$ constant. But the actual entries of $S$ are affinely independent, since their parities are affinely independent, and their span meets $E_A$ only at zero by $\rho$. Thus the unordered pair $\{t,i_t\}$ with multiplicities would have to be the same for all three $t$, impossible.

For even entries at least two have triple coordinates, so all three do and $T=S$. Write $I_t$ for the triple of $x_t$ and $c_t$ for its reflection vector as in \eqref{Both_Ends:reflection}. We have
\[
                2c_t=x_t+\sum_l a_l+\sum_{i\in I_t} i .
\]
The position $\pi(c_t)$ is independent of $t$ by Lemma~\ref{Both_Ends:reverse} and \eqref{Both_Ends:reflection}, since $c_t-a_l-i$ is matched to $i$. Thus in the affine basis $S$ the multiset consisting of $t$ and the triple $I_t$ is independent of $t$. It contains all three entries of $C$, so $j\in I_t$ whenever $j\in C$ and $j\ne t$.

Choose $a_l$ on $q$. The two opposite corners $x_t,a_l+j$ of the genuine square $\{u,a_l\}+\{t,j\}$ of the product have sum
\[
                x_t+a_l+j=(c_t-a_b-i)+(c_t-a_d-k),
\]
where $i,k$ are the other entries of $I_t$ and $b,d$ the other indices of $A$. These two odd sites are present by \eqref{Both_Ends:reflection}, while all four square sites are even. This contradicts the contact rule for the midpoint of the diagonals of a genuine square.
\end{proof}

If $T$ has no square, use the oriented chains $Z_A,W_q$ of \S\ref{Square_Layer_Seven:ss3} for every available side $q$. On each triangle $C$ of $T$ use the log change on $C$ less that on $A$ on the genuine product $A+C$, or zero if absent. On each three-face $U$ of $T$ use the log change on the triangular class of $U$ less that on $q$ on $q+U$, again zero if absent. Then $\partial W_q=Z_A$ by the comparison about $q+C$. Indeed Lemma~\ref{Both_Ends:comp} rules out other triangle products, and availability together with the matched midpoint exclusion for reflected pairs \S\ref{L7_RankSix:ss2} leaves only interval products $q+U$ with $U$ in the layer. A three-face here is a tetrahedron or octahedron. The incidences at the prism are $+1$ and $-[U:C]$, using the boundary orientation on $q$. Hence $\partial Z_A=0$ as well. Lemma~\ref{Both_Ends:sides} and the hemisphere lemma in \S\ref{Square_Layer_Seven:ss4} now permit simultaneous cancellation, a contradiction.

\paragraph{Square case, without a real rank calculation.}
Here $T$ has at least six entries, so every even site in $D$ is old, and every extra is odd by the triple sums. Use coordinates in an affine binary four-space modulo $H_A$, taking the origin on a square of $T$. Its four entries give a plane $J$ with side parities $f,g$. Take two more entries $u,v$ independent modulo $J$. Let $T_0$ denote the layer coordinates of $T$. The sum $Z+M$ avoids $T_0+T_0$ by old pair sums. Thus $Z,M$ each lie in one coset of $J$, since $T_0+T_0$ contains $J,u+J,v+J$ and $u+v$. Moreover $|M|\ge2$, since equal layer coordinates at opposite ends would give at least five coordinates by transfer.

No pair in $Z$ differs by $f$. Otherwise $M$ lies in a line of direction $f$, by avoidance of $u+v$. For extras at opposite ends their layer difference is then zero or $f$. Match it with two entries of the square, using triangle entries to match the rest of the parity. Translate both matching entries simultaneously by the other square direction $g$ from its initial side. This supplies extras differing by that direction, impossible. Similarly no pair differs by $g$. A diagonal of a genuine square is not a step parity for an actual difference in that square plane. More explicitly, an edge in $T$ with layer difference $f+g$ would have to join two entries in one coset of $J$. The two tip cosets have at most two entries each, since their sumset in $u+v+J$ omits at least two elements by $|M|\ge2$. If two entries there have diagonal layer difference, their full parity difference has no triangle component relative to the square, as verified below.

Indeed if $t,t'\in T$ have layer difference matched by square entries $i,j$, choose $a,b\in A$ with $[t+t'+i+j]=[a+b]$. Reflect $t+a,t'+b,i,j$. The first two images project to $(b-a)/2,(a-b)/2$, forcing $a=b$ by extremality of zero. A diagonal layer difference would therefore give another full square in the tip coset by the translated contact in $T$, impossible by its size. Thus no step of $T$ occurs outside $O$. In this reasoning there is no fourth occupied coset of $J$ in $T_0$ since adding $J$ would fill the last coset of differences. Pairs in the two tip cosets, if both present, are parallel by the sumset bound. These are precisely the hypotheses used in \S\ref{Square_Layer_Seven:ss3} for the square terms of the side equations. That proof of the chain equations and the same hemisphere lemma give cancellation also here, proving Theorem~\ref{Both_Ends:main}. \hfill$\square$

\section{A tetrahedral family of triangles at an edge}\label{sec:L7_TetraLayer}
\noindent Choose the five-facet scalings to minimize the number of supported products, as in \S\ref{L7_RankSix:ss1}. Write
\[
                      L_A=\{v:A+v\subseteq D\}
\]
for the layer of all placements of a triangle, using sites. A nonempty placement layer of any site configuration is a genuine dual face up to translation \S\ref{L7_RankSix:ss1}.

\begin{thm}\label{L7_TetraLayer:num1}\label{L7_TetraLayer:main}
Suppose the site parities in $D$ have affine rank seven. There is no supported product $A+B$ with $V=L_A$ a tetrahedron and $L_B=A$.
\end{thm}

The argument uses the endpoint tests of \S\ref{L7_TetraPair:ss1} and the competing product exclusion of Theorem \ref{L7_Mixed:num2}. We will pay particular attention to two different side labels of $A$ occurring as pairs outside the array $A+V$. They can leave just one side for the hemisphere argument.

\subsection{Three classes and the side labels}\label{L7_TetraLayer:ss1}
Suppose such a product exists and take $0\in A,B$. Call $O=A+V$ old and call the other sites of $D$ exterior. We use brackets for parity modulo $2\Lambda$. The parity spans $H_A,H_V$ of the two factors are independent of dimensions two and three by the group description for $A+B$ in \S\ref{L7_RankSix:ss2}. Indeed the fourth vertex of $V$ adds a group since its $B$ strip levels are all strictly intermediate. The only sites of $D$ with parity in $H=H_A\oplus H_V$ are those of $O$. These are two full groups modulo the basal binary four-plane, one with the full $A,B$ and one with the full $A$ and a single second projection. Choose a linear splitting into $H_A,H_V$ and the two-space $W=(\Lambda/2\Lambda)/H$.

For a nonzero class $I\in W$ let $S_I$ be the set of $H_V$ coordinates of its sites in $D$. For $\lambda\in S_I$ call the sites with this given pair $(I,\lambda)$ a group. Their first parities, meaning the $H_A$ coordinates, distinguish the sites. The differences within a group are steps of $A$ since their parities are those of such steps. Use the projection $\rho$ to the triangle plane $E_A$ along the common kernel of the three step covectors. This projection vanishes on the span of $V$ by repetition of steps on the array. The following facts are the triangle rule of \S\ref{L7_RankSix:ss2}, also used in \S\ref{Triangular_Sections:ss4}.
\begin{itemize}
\item The projected sites lie in the hexagon of the triangle $A=\{a_1,a_2,a_3\}$ and its reflection $2h-A$ through its circumcenter in the triangle metric. An exterior group is either a singleton in the interior, a pair in the relative interiors of two opposite strip edges, or the reflected triangle. An aligned triangle would be old. The projection of one member determines the projected group by tight strip pairing.
\item For a pair on the label $a_i a_j$ the positions are $a_i+p,a_j+p$ with both $d\xi_i(p),d\xi_j(p)<0$, using the linear parts of the barycentric coordinates. Indeed the pair is displaced perpendicularly to its side toward the opposite vertex and the triangle is acute. For each of the two indicated indices the minimum of that coordinate on the pair is unique and strictly negative. The reflected triangle has this property for all three indices, since $0<\xi_i(h)<1/2$.
\end{itemize}
Call a side label of $A$ blocked if some exterior group is exactly a pair on it. All other labels are available. Reflected triangles do not count as blocking any label.

\paragraph{Extra sites.}
An extra site at an endpoint of $e$ belongs to that endpoint but not to $D$. Extras occur at each end. Their parities avoid $[D]+[D]+[D]$ and the following transport holds \S\ref{L7_TetraPair:ss1}. If $w,w'$ are extra at opposite ends and $r,s\in D$ satisfy $[w+w']=[r+s]$, then
\begin{equation}\label{L7_TetraLayer:transfer}
          (w-w'+r+s)/2,\qquad(w'-w+r+s)/2
\end{equation}
are extras at the respective ends. In particular each end has at least two extras, since a unique extra implies a scaling on $D$ by Lemma \ref{L7_TetraPair:num1}, contrary to the minimizing choice.

Put $k=\sum_{v\in V}[v]\in H_V$. We use
\[
                    [V]+[V]=H_V\setminus\{k\},
                  \qquad H_V=[V]\sqcup(k+[V]).
\]
These identities follow from affine independence in parity of the four entries. Thus the old triple sums cover $H$, and every extra has nonzero $W$ component. An extra of class $I$ occupied in $D$ requires $S_I=\{\lambda\}$ a singleton and its own $H_V$ coordinate must be $\lambda+k$, since the old pair sums have all first parities and lack only $k$ in the second coordinate.

\begin{lem}\label{L7_TetraLayer:num2}\label{L7_TetraLayer:class}
Each class supplies at most one blocked label. When at least two different labels are blocked, no $S_I$ contains two entries differing by $k$.
\end{lem}
\begin{proof}
Suppose two different labels occur in class $I$. Take their two pairs. Their first parities are two nonparallel lines in a binary plane, hence have a common value. Choose one site on each with that value. If their second parities do not differ by $k$, the two sites differ by a step of $V$ by parity, and therefore have equal projections to $E_A$. This is impossible on two different pairs.

In this case the two pair groups have second parities differing by $k$. Hence triple sums of one of their sites, any fixed site of a different occupied exterior class, and old sites cover all parities of the third class. Indeed adding $[V]$ to the two second parities covers $H_V$, and for either pair the first parities added to $[A]$ cover $H_A$. No extra in class $I$ is possible either. There is at least one other occupied exterior class by full rank. If both are occupied there can be no extras. If just one is occupied then all extras have that class and the same second coordinate. For opposite-end extras their difference then lies in $H_A$ and is represented in $A$. Translating the representing pair by all of $V$ in \eqref{L7_TetraLayer:transfer} contradicts the fixed coordinate. This proves the first assertion.

Now suppose at least two labels are blocked and $S_I$ contains two entries differing by $k$. In a different class there is a pair by the first assertion. Add its parities to the two just indicated and to those of $O$. This excludes extras in the remaining class as before. Again $I$ itself cannot contain extras. The fixed-coordinate contradiction finishes the proof.
\end{proof}

\subsection{When three exterior classes occur}\label{L7_TetraLayer:ss2}
In this subsection suppose that all three classes are occupied and at least two labels are blocked. Each class with any extra has just one prescribed second parity for its extras. In particular no class can have extras at both ends. Otherwise their sum lies in $H_A$, and varying a representing pair of $A$ by all entries of $V$ in \eqref{L7_TetraLayer:transfer} gives extras in one class with four different second parities. Thus at least two classes have extras, and at most one class has a nonsingleton $S_I$.

Choose classes $J,K$ with extras at opposite ends, and write $I$ for the remaining class. Arrange the splitting so that $S_J=S_K=\{0\}$. Then
\begin{equation}\label{L7_TetraLayer:lambda}
                                S_I\subseteq[V].
\end{equation}
Indeed at least one of $J,K$ supplies a blocked label. Suppose it is $J$. If $\lambda\in S_I$ satisfies $\lambda+k\in[V]$, take any site there, the pair in $J$, and entries of $A+V$. Their triple parities cover all first coordinates at the second parity $k$ in class $K$, contrary to the extra there. This proves \eqref{L7_TetraLayer:lambda}.

Let $\pi$ be the actual quotient modulo $E_A$. The position of a group means the common image of its members under $\pi$. By Lemma \ref{L7_RankSix:num2} applied to $A+B$, the lattice in $E_A$ is exactly the triangle lattice. For each $\lambda\in S_I$ let $v\in V$ be the entry with $[v]=\lambda$. Consider the four groups
\[
           A+v,\qquad (I,\lambda),\qquad (J,0),\qquad(K,0).
\]
For the next lemma we may take the origin at the old entry $v$ and change the splitting so that all four groups have second parity zero. Concretely, translation by $-v$ changes each original second parity by $\lambda$, and a change of splitting then adds $\lambda$ in classes $J,K$, without changing it in $I$. In particular $J,K$ still have a unique second coordinate.

\begin{lem}\label{L7_TetraLayer:num3}\label{L7_TetraLayer:relation}
With this origin, among the three nonzero group positions one is the sum of the other two. Call its group the target. If $x$ is a target site and $y,z$ are from the two other exterior groups, set $m=y+z-x$. This belongs to the triangle lattice. If $[m]=[a]$ for $a\in A$, then
\[
                      m=2a'-a,\qquad x+(a'-a)
                      \text{ belongs to the target}
\]
for some $a'\in A$. If either of the two groups of $y,z$ is a singleton, then $m=a$.
\end{lem}
\begin{proof}
Choose one site in each of the three exterior groups and one in the old group so that their parities sum to zero. This is possible since at least one of $J,K$ is a pair, and one pair and the old triangle already supply all first parities. Subtracting any of the four sites from half their sum gives a site of $D$, by translating the two paired contacts to each other as in \S\ref{L7_Mixed:ss5}. The reflection permutes the four classes, and its sum vector has second parity zero since the outputs in $J,K$ must have second parity zero. Thus the four output groups are the same four groups.

The positions of the exterior groups are nonzero and independent in pairs. Indeed in the quotient lattice their reductions map to distinct nonzero elements of $W$. The reflection cannot fix all the positions, so on them it swaps two pairs, giving the unique sum relation. The same permutation is required for every matching choice of sites. In particular $m$ has position zero, and hence belongs to the triangle lattice. The reduction of this lattice modulo two is the plane $H_A$. When $[m]=[a]$ put $c=(x+y+z+a)/2$. Then $c-x=a'\in A$ and $c-a=x+a'-a$ is in the target. This gives the formula. The reflection exchanges the groups of $y,z$, so if one of them is a singleton then $c=y+z$, giving $m=a$.
\end{proof}

\begin{cor}\label{L7_TetraLayer:num4}\label{L7_TetraLayer:available}
At least one side label is available.
\end{cor}
\begin{proof}
Otherwise each class has a different pair by Lemma~\ref{L7_TetraLayer:class}. In class $I$ choose a group supplying that pair. Apply Lemma~\ref{L7_TetraLayer:relation}, labeling the target $12$ and the other two groups $13,23$ according to their pair directions in $A$. As $x,y,z$ vary, the eight expressions $y+z-x$ give a common value $c$ twice and the six values
\[
                             c+a_i-a_j\qquad(i\ne j).
\]
Indeed the corresponding formal sum of pairs before translation is $\{a_1,a_3\}+\{a_2,a_3\}-\{a_1,a_2\}$. If the parity is $[a_3]$, the only possible value is $a_3$ by Lemma~\ref{L7_TetraLayer:relation}, since the target has only the label $12$. Each parity other than $[c]$ occurs at two distinct points, so $c=a_3$. But then $2a_3-a_1$ at parity $[a_1]$ requires the step $a_3-a_1$ in the target. This is a contradiction.
\end{proof}

\subsection{The hemisphere and the two rays}\label{L7_TetraLayer:ss3}
Take any available side $q$ of $A$. Then $q+V$ is genuine with nonzero comparison. Indeed at $q+B$ no further triangle product occurs, by $L_B=A$. By the prism comparison of \S\ref{L7_RankSix:ss1}, an interval product with $q$ is required. A reflected pair cannot participate, by the matched midpoint test of \S\ref{L7_RankSix:ss2}. Such a pair and an old pair have opposite-site sums also realized by the third positions, inadmissible in a product using only the two extremal levels of the interval. Hence there are only the four old pairs, giving exactly $q+V$. This uniqueness applies as well at $q+B'$ for all triangular facets $B'$ of $V$. A competing product $C+B'$ with $C\ne A$ is impossible by Theorem \ref{L7_Mixed:num2}. Thus all $A+B'$ are genuine with the same nonzero comparison in boundary orientations, by the incidence convention of \S\ref{L7_RankSix:ss1}.

It suffices to show $A+V$ is genuine. A single change on its $A$ scale would cancel these comparisons, affecting no other products of triangles. We give the needed consequence of the hemisphere argument of Lemma \ref{L7_RankSix:num5}. Suppose throughout the next argument that $A+V$ is not genuine.

Let $E$ be the transverse six-space modulo the direction of the primal edge. At $o\in\relint e$ the incident tiles give a complete pointed fan there. Let $d\ne0$ annihilate the step covectors of $A,V$, which have joint rank five by repetition and the factor ranks. Either direction $d,-d$ retaining any old site retains the whole array by propagation across the tight edges. If such a direction retains only old sites, then $A+V$ itself is genuine by the array rule. We must allow the possibility of exterior sites also being retained.

Write $q$ opposite index $l$ in $A$, and put $t=-d\xi_l$ on the section by the kernel of the $q$ covector, using the projection $\rho$. On the spherical fan in this section take the subcomplex of faces with all vertices at $t\ge0$. As in \S\ref{L7_RankSix:ss4}, there is a potential on the vertices of this subcomplex with the unit signed changes of the formal boundary $\partial(A\times V)$ along the link edges of $q+V,A+B'$ in the subcomplex, and zero elsewhere. We recall its verification. The subcomplex is contractible and meets any closed face meeting the closed hemisphere in a connected nonempty subcomplex. Pull negative vertices first in a common triangulation and retract the hemisphere by discarding negative vertices in the ray combinations of each simplex and renormalizing. Recursive coning in the pulling triangulation puts each simplex with nonnegative vertices in a face with all vertices nonnegative. On the indicated edges the cut keeps the paired facet faces whole. At $q+V$ the transverse interval fan disappears, leaving polygons of $q+B'$. At $A+B'$ the triangle fan cuts to a line with the positive side giving $q+B'$ and the negative side excluded for polygons in the subcomplex. The other polygons are those of $A+f$ for edges $f$ of $B'$. On every such polygon the two incidences cancel by the formal boundary identity. This gives the potential.

At the equator $\ker\rho$ any exterior group present is present in full by strip pairing. It has an intermediate site on $q$, chosen as the unique minimizer of $\xi_l$ in the group. Its section cell has constant potential on the indicated subcomplex since no prescribed edge uses any exterior site. Thus each exterior group occurring on the equator has a constant, and simultaneous occurrence identifies constants by the common-face connectedness just recalled.

For any two such groups with minimizing sites $z,z'$ the positive-half comparison of \S\ref{L7_RankSix:ss4}, \S\ref{Triangular_Sections:ss5} identifies the constants when
\begin{equation}\label{L7_TetraLayer:min}
                          \xi_l(\rho z)+\xi_l(\rho z')<2\xi_l(h).
\end{equation}
Indeed the contact midpoint is on the open positive side. Near $o$ the interiors of the two minimizing tiles there project along the side step into the union of the intermediate section cells. The two tiles of a paired facet contain its extrusion by the side step in both signs, excluding projected interior points of other tiles. On this open half the intermediate union has a locally constant value, since the third site of any aligned row is absent and overlapping cells have a positive vertex. Each projected interior gives its own group's value. To see this, the minimizing tile has nearby interior points already in the positive section. One moves first into the relative interior of the fiber over the old projected primal point $h$ and then a little in the positive direction perpendicular to the side. Only strip facets can still be tight on that fiber, and the unique minimum makes the latter motion strict on each. The full fiber dimension and the strip assertion follow from the projection hexagon as in \S\ref{Triangular_Sections:ss4}. The segment from $o$ toward the contact midpoint gives common limits in the positive half, identifying the values.

With two available sides, these comparisons can be used on the same equator with a common potential. On the cut by $\ker\rho$ assign an outside value at a vertex having any exterior site, and otherwise use the original potential there. Indeed a face containing only old sites at an equatorial point in its relative interior lies in the equator, since the full rows of the triangle are retained. Along an edge of this cut the assigned difference is zero if some exterior site persists, and otherwise is the prescribed change on $A+B'$ since a full-row old face of order four must be such a product. The equator is connected, so potentials differ by constants only. This is the equator argument of \S\ref{L7_RankSix:ss4}.

\begin{lem}\label{L7_TetraLayer:num5}\label{L7_TetraLayer:rays}
At both directions $d,-d$ there must be an exterior group, and their two values are different.
\end{lem}
\begin{proof}
If one direction has only old sites, the entire array is retained there and is genuine, contrary to our assumption. Consider the actual link edge of $A+B$ in the spherical fan. It lies in the equator, in the two-plane annihilating the $A,B$ steps. In this plane it lies in the closed semicircle from $d$ to $-d$ on which the $V$ factor favors $B$ over its fourth entry. This follows from the old step inequalities. At any point of the open semicircle with an old site, exactly the old array $A+B$ among the old sites is retained, by the strict comparison with the fourth entry and the basal equalities.

The relative interior of the link edge therefore lies in this open semicircle and has only old sites. Everywhere else on the closed semicircle there must be an exterior site. Indeed if a point of the open semicircle retains only $A+B$, it lies in the relative interior of the same link edge. At each endpoint of that edge there is an exterior site and the prescribed change along it is nonzero. On each remaining closed arc the exterior constants are equal by a finite cover with the closed occurrence sets of the groups and agreement on overlaps. Consequently the values at the two directions are different.
\end{proof}

If no side is blocked, all three $q+V$ are genuine and the full-boundary argument of Lemma \ref{L7_RankSix:num5} suffices. With one blocked label $ij$ take a fixed pair on it. Its minima for $i,j$ are strictly negative. It can be compared by \eqref{L7_TetraLayer:min} to another such pair or a reflected group. For a singleton with projection $z$ the hexagon inequality
\[
                    \xi_i(z)+\xi_j(z)\le2\xi_i(h)+2\xi_j(h)
\]
makes one comparison possible. Each group indeed occurs on the equator by the full dimension of the fibers of the projected hexagon. In detail, all six corners have fiber dimension five by the primal faces of the triangles and their inverses. Convexity gives this dimension for every fiber, supplying nonzero transverse tangent directions in each incident tile. Thus all constants agree, contradicting Lemma~\ref{L7_TetraLayer:rays}.

\subsection{Two blocked labels}\label{L7_TetraLayer:ss4}
It remains to treat two labels, say $12$ and $13$, with available side $23$. Consider a class supplying one such pair. Every group of that class is a pair on the same side with the same projected positions. To verify this, compare a site in another group with the pair. Their second parities differ by a step parity of $V$, using Lemma~\ref{L7_TetraLayer:class}. If the first parity agrees with one of the pair, this gives the actual $V$ step and the same triangle projection. Otherwise the two first-parity differences are the two other side labels. One is $23$, so this pair of sites has the parity of a diagonal in the genuine $q+V$ with $q=23$. Its translated square contact requires a $23$ partner at a member of the original pair, impossible.

Likewise a reflected group and a singleton cannot occur in one class. Agreement with any first parity of the reflected group gives the same projection, and otherwise one difference from the three is $23$, forcing a partner at the singleton.

If there is no singleton group, all constants agree by \eqref{L7_TetraLayer:min} at $l=1$, since both types of pair and the reflected triangle have strictly negative minima there. By Lemma~\ref{L7_TetraLayer:rays} this is impossible. Consequently there are exactly three occupied classes, two consisting of pairs on their respective labels and one consisting of singletons.

\begin{lem}\label{L7_TetraLayer:num6}\label{L7_TetraLayer:multiple}
In the notation of \S\ref{L7_TetraLayer:ss2}, if a class $I$ has $|S_I|\ge2$ then its chosen group is the target in Lemma~\ref{L7_TetraLayer:relation} for every choice of $\lambda$ there.
\end{lem}
\begin{proof}
Use $S_J=S_K=\{0\}$ and the original origin, and write $p_J,p_K$ for the positions of those two groups. For $[v]=\lambda\in S_I$ write $p_v$ for the position of the group in class $I$. Extras in $I$ are impossible, so classes $J,K$ occur at the two respective ends and only there. Each end has at least two extras with distinct first parities, and all its extras have the same position, because their differences are steps of $A$ by parity and contact translation at that endpoint.

For every $v$ we have
\begin{equation}\label{L7_TetraLayer:fixed}
                                p_v+\pi(v)=C
\end{equation}
where $C$ is the sum of the two extra positions. Indeed opposite extras sum in parity to class $I$ with second coordinate zero, since both have second coordinate $k$. At least two distinct first parities of their sum are possible. At least three are represented by one entry of $A+v$ and a fixed member of the group at $p_v$. For a match, transport \eqref{L7_TetraLayer:transfer} gives the equality on adding the two outputs and applying $\pi$.

Restoring the original origin in Lemma~\ref{L7_TetraLayer:relation}, we obtain one of the three equalities below for each $v$.
\[
              C=p_J+p_K,\quad
              C=p_J-p_K+2\pi(v),\quad
              C=p_K-p_J+2\pi(v).
\]
The first holds for every $v$ if it holds for any, and corresponds to class $I$ as target. The second and third can each hold for at most one $v$, since $V$ has distinct images under $\pi$. Nor can they both occur for different $v,v'$, since then $p_J-p_K=\pi(v'-v)$, contradicting the different classes after reduction modulo two. This proves the lemma.
\end{proof}

Apply Lemma~\ref{L7_TetraLayer:relation} at each choice of groups as in \S\ref{L7_TetraLayer:ss2}. If all classes have just one group there is just one such test. In the following calculations the origin is again at the associated $v$, which leaves the triangle projections unchanged.

\paragraph{A pair as target.}
Suppose the target has label $12$, the other pair has label $13$, and the third member $z$ is a singleton. The case of label $13$ as target follows by interchanging indices. Set $a_1=0$, $a_2=b$, $a_3=c$, translating the configuration in the triangle plane as necessary. Write the pairs as $x_1+\{0,b\}$ and $y_1+\{0,c\}$. The values of $m$ are
\[
                         w+\{0,c,-b,c-b\},\qquad w=y_1+z-x_1 .
\]
The four different parities include those of $0,b,c$, which must be the actual values by the singleton clause of Lemma~\ref{L7_TetraLayer:relation}. Hence $w=b$, since the unique completion of this triangle to a parallelogram with sides $b,c$ has vertices $0,b,c,b+c$. In particular $z=x_1+b-y_1$. Taking the first barycentric coordinate in projection gives
\[
             \xi_1(\rho z)+\xi_1\big(\rho(y_1+c)\big)
                       =\xi_1\big(\rho(x_1+b)\big)<0 .
\]
Thus this singleton compares by \eqref{L7_TetraLayer:min} to a pair. If there is any class with several groups it must be the target class by Lemma~\ref{L7_TetraLayer:multiple}. Hence in this case there is just one singleton site. All other groups are pairs, so all constants agree, a contradiction.

\paragraph{A singleton as target.}
Only this case remains and both pair classes have one group each. Call their members $y_1,y_2$ and $z_1,z_3$ in correspondence with the steps $a_2-a_1$ and $a_3-a_1$ respectively. For every singleton $x$ apply Lemma~\ref{L7_TetraLayer:relation} with $x$ as target. If the singleton class has several groups, the simultaneous choices are justified by Lemma~\ref{L7_TetraLayer:multiple}. The positions of the pair groups in this notation are independent of the choice of $v$ when we return to the original origin.

Still with origin at $v$ and $a_1=0$, the four values $m$ form the parallelogram with vertices
\[
                 w+\{0,b,c,b+c\},\qquad w=y_1+z_1-x .
\]
A singleton target itself implies $a'=a$ in Lemma~\ref{L7_TetraLayer:relation}, so the same three values $0,b,c$ must occur. Thus $w=0$. In the original placement, for the entry $v$ belonging to $x$ we have the actual equality
\begin{equation}\label{L7_TetraLayer:corner}
                         x=y_1+z_1-(a_1+v).
\end{equation}

For the side $12$ of $A$, the layer of placements of that pair has precisely the four old entries of $V$ and the additional placement at $y_1,y_2$. It is a genuine four-simplex, since it strictly contains the tetrahedron and has five sites. The same applies to $13$ and the other pair. In particular
\[
                     y_1-(a_1+v),\qquad z_1-(a_1+v)
\]
are facet steps for every $v\in V$. The covectors of the first set, oriented as displayed, have a common sign on $d$ independently of $v$, allowing all zero. In fact the scaling on the simplex gives positive multiples of these covectors differing by increments along $V$, which vanish on $d$. The same holds for the second set.

Both $d$ and $-d$ must have exterior sites of different constants by Lemma~\ref{L7_TetraLayer:rays}. All paired sites have the same constant by \eqref{L7_TetraLayer:min}, so one sign, say $d$, retains a singleton $x$ and no pair. By \eqref{L7_TetraLayer:corner} the step from $z_1$ to $x$ equals $y_1-(a_1+v)$ and the step from $y_1$ to $x$ equals $z_1-(a_1+v)$. Thus both covectors are strictly positive on $d$. Equality would retain a paired site as well by the tight wall equality. Both families are consequently strictly negative on $-d$. This excludes each pair at $-d$ by its edges from old sites, and excludes every singleton by the same two steps in \eqref{L7_TetraLayer:corner}. This contradicts Lemma~\ref{L7_TetraLayer:rays}, and proves Theorem~\ref{L7_TetraLayer:main}. \hfill$\square$

\division{VI. Seven-cells at the vertices of the tiling}
\noindent
In dimension seven let $D$ be dual to a vertex. Its facets admit
scalings by Theorem~\ref{sixintro}. We compare them using
\S\ref{compare}, first bounding the dimensions of the triangle layers.
For an indecomposable tile without a free direction,
Theorem~\ref{S7_Crossings:main} reduces failure of a scaling to
a discrepancy on a product of a triangle and a three-cell.
The array arguments give simultaneous corrections on these products,
as proved in Lemma~\ref{top}.

\section{The dimension of the translations of a triangle}\label{sec:S7_Layers}
\noindent Assume that $P$ has no free direction. Choose scalings on the six-facets of $D$ so as to minimize the number of supported five-faces.

By \cite[Theorem 7.1]{I}, a supported face is a product $G=A+V$ on sites and incidences, with $A$ a triangle and $V$ a three-cell containing a triangle. This permits a prism $V$, giving two possible choices for $A$. Write
\[
             Y_A=\{y:A+y\subseteq D\},\qquad
             E_A=\lin(A-A),\quad W=\bigcap_{q\in A-A,\ q\ne0}\ker n_q .
\]
Here $n_q(q)=1$ normalizes the directed facet covector. Take $0\in A,V$ and $A+V$ placed as indicated. The layer $Y_A$ is an actual dual face up to translation by the common-tile observation of \S\ref{Triangular_Sections:ss2}. It lies in $K=\Lambda\cap W$ by the equality of wall offsets between repeated edges. Write $\Gamma$ for the projection of $\Lambda$ to $W$ along $E_A$.

\begin{thm}\label{S7_Layers:num1}\label{S7_Layers:main}
If $G=A+V$ is supported, then $Y_A$ has affine rank at most four.
\end{thm}
This is a local reduction in order seven. No scaling on $D$ is assumed. The proof also gives a determinant test for arbitrary pairs of additional sites over $G$.

\subsection{Two additional sites}\label{S7_Layers:ss1}
Write $E_X=\lin(X-X)$ and $L_X=\Z(X-X)$. We use the facts from \S\ref{GlobalExt_RankSeven:ss1} that $L_G$ is saturated of rank five and that any further site of a cell containing $G$ projects to a primitive nonzero vector of $\Lambda/L_G$. Indeed the primitive-height proof there uses just differences within the product and to the further site, and the integral strip test for products of orders at most three. In particular it applies to $D$ with only the subface scaling data.

\begin{lem}\label{S7_Layers:num2}\label{S7_Layers:det}
Let $x,y$ be two sites of $D$ with independent images in $\Lambda/L_G$, of determinant of absolute value $n$. If $n\ge3$, then $V$ is a tetrahedron. Either $n=3$ and
\[
                      x+y+\sum_{v\in V}v\in3\Lambda+L_A .
\]
or $n=5$ and
\[
                    x+y+\sum_{a'\in A}a'+2\sum_{v\in V}v\in5\Lambda.
\]
In particular the latter case is impossible if $x$ or $y$ has any partner by an $A$ or $V$ step. In the former case no partner by a $V$ step is possible.
\end{lem}
\begin{proof}
Primitivity gives $m x+y+g\in n\Lambda$, $g\in L_G$, with $m$ a unit modulo $n$. Choose $a,k\in\Z$ with $a\equiv km\pmod n$, $k>0$ and $|a|+k<n$. Then $a\ne0$. Unless applying the simultaneous residue bound below, use the least absolute residue for $a$. Put
\[
          \alpha=a/n,\quad \beta=k/n,\quad
          c=\max(\alpha,0)+\beta,\quad b=\max(-\alpha,0),\quad
          \rho=1-c-b>0 .
\]
The points tested for lattice membership have form
\[
                X=\alpha x+\beta y+(1-c)z-(1-b)t,\qquad
                          z,t\in\operatorname{conv}G .
\]
Namely choose the last two terms congruent to $kg/n$ modulo $L_G$. Such $X$ is nonzero by independence. It is a mixture of site differences using $x$ with sign $\operatorname{sgn}\alpha$ at weight $|\alpha|$, $y$ with positive sign at weight $\beta$, and $z-t$ at weight $\rho$. At any free endpoint use $z$ on the positive side and $t$ on the negative side. To contradict packing it suffices to realize the old contribution so $z-t$ is interior to $2P$. In each old block it suffices to allow zero or two distinct directed pure steps with positive weights in this difference, by Lemma \ref{GlobalExt_HeightProducts:num2}, since $G$ is a genuine product.

For the triangle block with $k=1$, and for both the triangle and interval of a prism, use the following simplex rounding. In $s\le3$ entries the total residue is $n(j+b-c)$, and subtracting $n$ on the $j$ largest leaves positive sum at most $\lfloor n(s-j)(j+b-c)/s\rfloor\le n(1-c)$ because $b+c\le(n+1)/(2n)$. The interval bound is strict. At equality in the triangle bound at least two pure steps occur, since a single positive and single negative would require a positive residue $n(1-c)$ exceeding the largest subtracted residue $nb$. Thus prisms are excluded.

For a tetrahedron or octahedron use the rounding of \S\ref{GlobalExt_Determinants:ss2}. We specify the additional check on the triangle block, since the new sites need not occur in entire triangle rows. In the octahedral case the indicated $k$ there has $|a|+k\le(n+1)/2$ or $k=1$, so the triangle bound applies. For a tetrahedron we must satisfy the triangle and tetrahedron bounds with the same multiplier. Write $r_1\le r_2\le r_3\le r_4$ for the four residues in $[0,n-1]$ with barycentric total $n(j+b-c)$. The test is
\[
                         \sum_{i=1}^{4-j}r_i\le n(1-c).
\]

If $n$ and the four initial residues are even, then $[x-y]$ belongs to $[L_A]$. This is impossible. A matching triangle difference would give a translated contact dual, since the midpoints differ by a lattice translation and lie in the relative interiors of the contacts. The displacement would therefore belong to the old span, contradicting independence in the quotient.

Apply Theorem~\ref{A7_Rounding:both} to the blocks of four and three entries obtained by writing $g$ in barycentric coordinates in each factor. In each block choose the coefficient at the origin so the initial sum is $-m-1$ modulo $n$. After multiplication by $k$ the sum is $-a-k$ modulo $n$, as needed. In the notation of the residue calculation $C=nc$ and $B=nb$. Its two inequalities are precisely the bounds for the required positive masses. In either block strict inequality allows a positive weight on zero in the old difference. Equality supplies two distinct directed steps, since $|a|+k<n$. Hence a simultaneous solution contradicts packing, by the positive weight $\rho$ of $z-t$.

The two exceptions have $m=1$. For $n=3$ the four original entries are all one. For $n=5$ the four entries are all two and the three entries are all one. Substitution gives the two asserted congruences. Replacing $x$ or $y$ by a partner differing by a step of the stated kind preserves its image in the quotient and the absolute determinant. Subtracting the two congruences contradicts saturation of the product lattice and primitivity of that step in its factor.

For completeness the square pyramid can be excluded directly. Choose $k=1$ and write its vertices as $0,e,f,e+f,h$ with apex $h$. Choose the coefficient $\gamma$ of $h$ in the old residue of $g/n$ of least absolute value. The remaining square masses are
\[
                U=1-c-\gamma_+,\qquad V_0=1-b-\gamma_- .
\]
They are nonnegative and $U+V_0\ge1-1/n$, since $c+b+|\gamma|\le1$ by the odd and even integer bounds. Both square-coordinate residues can be realized independently in $[-V_0,U]$, which includes at least $n$ consecutive multiples of $1/n$. If $\gamma=0$, the interval has length greater than one and one can use strictly interior square positions. If $\gamma\ne0$ and both masses are positive, a support tight on the old contribution $z-t$ would have to be tight in the square-pyramid block, by the triangle test. Comparing two square entries forces this supporting step to be a square side by the midpoint test. Comparing with the apex at positive weight would put it at an extreme level of the same strip, impossible in a square pyramid. Thus the mixture is interior.

The only possible zero mass is $U=0$ with $a>0$ and $\gamma>0$ (at a tie for $\gamma$ use the negative choice instead). Then $b=0$, $V_0=1$ and the pyramid part of $z-t$ is the apex minus a square position. If the latter can use two entries with positive weights we have distinct pure apex steps and are done. Otherwise both residues are integral and every single corner $r$ is available. For each such choice the only possible support is that of the step $h-r$. Hence unless packing is already contradicted, the weight on $x$ requires $n_{h-r}(x-r)=1$ for all four $r$. Facet pairing gives $x'=x-h$ by taking $r=0$. When we repeat the argument with $x'$, the pyramid residue on $h$ becomes $\gamma+\alpha=1-1/n$ modulo one, with least representative $-1/n$. Both masses are positive, giving the preceding contradiction.
\end{proof}

\subsection{The exceptional six positions}\label{S7_Layers:ss2}
Suppose $Y_A$ spans $W$. Choose representatives $x,y\in Y_A$ independent modulo $E_V$. By the projection onto $E_A$ the combined index cannot be one or two, since the triangle shift group would have order at most two, giving a free direction by the width criterion in Lemma~\ref{width}. Lemma~\ref{S7_Layers:det} therefore gives $n=3$, the other alternative excluded by the paired rows. Write
\[
                  U=V\cup\{x,y\},\qquad
                  \tfrac13\sum_{i\in U}i\in\Gamma.
\]
The six positions are affinely independent. Their differences generate $K$, since the triangle shift group has order three and the combined index is three. Use affine coordinates of sum one on the entries of $U$.

\begin{lem}\label{S7_Layers:num3}\label{S7_Layers:rows}
The layer $Y_A$ consists precisely of $U$.
\end{lem}
\begin{proof}
Write $C_A=\operatorname{conv}(A-A)$. An element of $\Gamma$ has a lattice lift with triangle component in $\operatorname{int}_{E_A}C_A$, by the rounding of \S\ref{GlobalExt_Determinants:ss1}. Such a component permits zero with positive weight. For every difference in $Y_A-Y_A$ we can add any component in $C_A$ and remain in $2P$, by the full rows. Thus a nonzero point of $\Gamma$ cannot be a mixture of such differences of total weight less than one.

Let $p\in Y_A$ have integral affine coordinates $(m_i)_{i\in U}$. For each $i$ subtract one at $i$ to obtain difference coordinates of $p-i$. Reduce these six integers modulo three, allowing a common residue shift. The following elementary check shows that for at least two different indices $i$ the resulting list can be zero or a permutation of $(1,-1,0,0,0,0)$. Indeed up to cyclic rotation the counts of the original residues $0,1,2$ must be $(5,1,0)$, $(4,0,2)$ or $(3,2,1)$ since their sum is six and the weighted sum is one modulo three. In the first case subtract at any position, in the second subtract at either entry of residue two, in the third at either entry of residue one.

For every such $i$ there is therefore a correction $c$ equal to zero or a difference in $U-U$ with $(p-i+c)/3\in\Gamma$ by the displayed sum congruence. The weight bound forces $p-i=-c$. Unless $p\in U$ already, these two different representations in an affine basis require
\[
                       p=i+j-l\qquad(i,j,l\in U\ \text{distinct}).
\]

For each ordering $t,r,s$ of the three remaining entries we have
\[
              0\ne X=\tfrac13\sum_{z\in U}z-l-t
                    =\tfrac13\big((p-t)+(r-l)+(s-t)\big)\in\Gamma .
\]
A support of the reduced lattice lift must be tight on $(r-l),(s-t)$ and equally on $(r-t),(s-l)$ by exchanging $r,s$, using zero in the triangle mixture. If at least three of $r,s,l,t$ are in $V$, choose $t$ so both groups $\{r,s\},\{l,t\}$ contain an entry of $V$. Their difference is a genuine directed step and the supporting covector has a strict intermediate level at every third entry of $V$, impossible.

Otherwise $i,j\in V$. If $l\in V$ too, the strip from $l$ to $i$ excludes $p=i+j-l$ by strict intermediacy of $j$. If $l$ is outside $V$, choose $s,t$ to be the two remaining entries of $V$. Swapping $s,t$ in the argument makes both the support of the step $s-t$ and its opposite tight on $r-l$, impossible. This proves the lemma.
\end{proof}

\subsection{The other sites}\label{S7_Layers:ss3}
With $A=\{0,a,b\}$ the shift group of order three is generated by $\delta=(a+b)/3$ modulo $L_A$ by \S\ref{GlobalExt_Determinants:ss3}. Indeed each of the other three lines in the coordinate description modulo three would make one of the narrow triangle coordinates integral. Use barycentric coordinates on the triangle, and denote by $h_i$ those of its metric circumcenter. By the triangle strips the barycentric coordinates of a site projection are in $[2h_i-1,1]$, with equality at one only for the corresponding triangle entry \S\ref{Triangular_Sections:ss4}. Consequently, besides aligned entries, the only possible positions are
\[
                     \delta,\qquad 2\delta-a_i\quad(a_i\in A).
\]
Indeed barycentric residues at the positive shift are all $1/3$, whence each coordinate equals $1/3$. At the negative shift they are all $-1/3$ modulo one, so the three entries are $-1/3,2/3,2/3$ in some order. Call the latter positions negative and the former position positive.

Every pair of distinct entries of $U$ is an actual edge in the layer $Y_A$. The contact dual lies in this layer, and any additional sites in the contact would come in another opposite pair at the same midpoint, impossible by affine independence. A fixed point at the midpoint is excluded since tile centers are interior. Thus $Y_A$ has no square and its three-faces are tetrahedra by the three-cell list. Its order is at most five since every step normal in the layer annihilates $E_A$, and the order is the rank of the normals of its steps.

The parity quotient by $[L_A]$ identifies with $\Gamma/2\Gamma$ and then with $K/2K$ by the odd index. Write reduced site classes as odd subsets of $U$ in the affine coordinates, and difference classes as even subsets. Explicitly take the affine coordinates of the $W$ component, multiply by three, and read the entries modulo two. For a nonaligned site this odd subset cannot have size one. Subtracting that singleton would give a difference of triangle parity, hence via its translated contact a displacement in $L_A$. For a negative site it cannot have size three either. The triangle component of its parity, computed by tripling, is $[a_i]$ at position $2\delta-a_i$. Subtracting $a_i+p$ for one of the three entries $p$ leaves the pure parity of the step between the remaining two entries. Such a step has zero triangle component as an actual vector. Therefore every negative site has a reduced class of size five.

\begin{lem}\label{S7_Layers:num4}\label{S7_Layers:competitor}
Let $T$ be any tetrahedral three-face of $Y_A$. No genuine product $A'+T$ in $D$ can have its triangle $A'$ sharing a placed side of $A$ and differing from $A$.
\end{lem}
\begin{proof}
Write $A'=\{a_i,a_j,z\}$. If $z$ is aligned then $z+T$ gives a translate of $T$ in $U$, since all aligned sites are in $A+U$. The $W$ shift is zero by uniqueness of differences in an affine basis. This gives the original triangle. Suppose therefore that $z$ is nonaligned, and let $r,s$ be the two entries outside $T$ in $U$.

In the affine coordinates of the $W$ component of $z$ use an origin $0\in T$, translating the row positions if needed. Thus the coefficients on $r,s$ are also well defined for the vector displacement $z$ relative to the row at zero. Both coefficients have nonzero fractional part $\pm1/3$, equal modulo one, by the description of $\Gamma$.

Apply Lemma~\ref{S7_Layers:det} with genuine base $A'+T$, and with the two further sites the old third entry $a_k$ of $A$ and $a_i+r$. The determinant in this test equals three times the absolute value of the coefficient of $s$. In fact the combined lattice is generated by $L_A,L_T,z-a_i,r$, and after projection it has the indicated index since the five coordinates from $U$ give a basis of $K$ of index three. A determinant of at least three is impossible since the whole translate $a_k+T$ is present. An even determinant is impossible as well, since in that case the two primitive images over the base agree modulo two. Varying the entry in $a_k+T$ gives a difference parity represented in the base. Indeed triangle parities are all covered and the tetrahedron omits just one difference parity. The contact translation would contradict independence. The coefficient of $s$ thus has absolute value $1/3$, and likewise for $r$.

Write the $W$ component of $z$ in vector coordinates as
\[
              z_W=\epsilon\left(\tfrac13\sum_{p\in U}p
                      -\sum_{i\in T}m_i i\right),\qquad
            \epsilon\in\{1,-1\},\quad m_i\in\Z,\quad \sum_{i\in T}m_i=2.
\]
Here the two coefficients outside $T$ have the same sign by their equal fractional part. If all $m_i$ are even, the integral affine position $\sum m_i i/2$ in $T$ has the same strip levels on the tetrahedral steps as the mean of $U$. Indeed $z$ is annihilated by the $T$ covectors since it translates $T$ relative to $a_i$, and those covectors also annihilate $E_A$. All the levels of the mean are strictly intermediate. This contradicts the integral strip test for a tetrahedron \S\ref{GlobalExt_Height:ss1}.

Otherwise two or four $m_i$ are odd. For each $p\in T$ the reduced class of $z+p$ is obtained by toggling $p$ in the union of $\{r,s\}$ with the subset of $T$ having even coefficients. When all four coefficients are odd we have the triples $\{r,s,p\}$ for all $p$. When just two are odd there are two triples, for $p$ one of the entries with even coefficient. These triples are $\{r,s,j_p\}$, where $j_p$ is the other even entry. For the all-odd case set $j_p=p$.

All sites giving triples are positive by the negative-site test. We give a contact argument including the possibility of tied negative positions. For a positive site $w$ with reduced class $\{r,s,j\}$ and any $t$ in that triple, the pair $w,a_l+t$ has the same parity difference as $a_d+i_1,a_f+i_2$, where $i_1,i_2$ are the other two entries of the triple and $a_d,a_f$ are the two entries of $A$ complementary to $a_l$. Here the full triangle parity of $w$ is $[a+b]$ by tripling. Translate the first contact to the second. The image of $w$ is a site of $D$, with components
\[
                  2\delta-a_l,\qquad
                         \frac{r+s+j+w_W}{2}-t .
\]
Indeed the oriented displacement is unchanged and the new midpoint is prescribed. For fixed $l$ all three such images are negative, and their reduced classes omit exactly one entry each. As $t$ varies, their pairwise differences toggle precisely the two corresponding entries. Thus the image for $t$ must omit $t$ itself, since there are three choices.

Taking $w=z+p$ and $t=r$ now gives for any of the indicated $p$ the same negative position with the same reduced parity. The sites must coincide by parity distinctness. Thus $j_p+p$ is fixed. When all four coefficients are odd this is impossible by $j_p=p$. When exactly two are odd write $e,e'$ for the two even entries of $T$, and put
\[
                         c=\tfrac12(r+s+e+e'+z_W).
\]
The contact construction has supplied sites with $W$ components $c-r,c-s$ at every negative position. Take one at $c-r$ with triangle component $2\delta-a_j$, and one at $c-s$ with component $2\delta-a_k$. Their sum has components $\delta+a_i$ and $z_W+e+e'$. This is exactly the sum of $z+e$ and $a_i+e'$ at opposite corners of a genuine square of $A'+T$. The contact of these corners is contained in all tiles at the constructed midpoint by central symmetry of the contact and relative interior at the midpoint, in the sense that every such tile contains the whole contact. Its dual lies in the square. Neither new site can be a corner, a contradiction.
\end{proof}

\subsection{Canceling the comparisons}\label{S7_Layers:ss4}
We finish Theorem~\ref{S7_Layers:main} by giving the details of the passage to triangle sections. We use the section construction in \S\S\ref{Triangular_Sections:ss3}--\ref{Triangular_Sections:ss6} and the two-side variant \S\ref{GlobalExt_TwoSides:ss2}. Both are local arguments on the transverse fan. We specify the boundary equations and the incidence checks required in place of the restrictions on cells in those notes.

For a side $q$ of $A$ say it is usable if every genuine interval product $q+R$ of order five meeting an aligned $q$-pair has exclusively aligned pairs. Either all three sides are usable or two are usable and all nonaligned nonsingleton groups are pairs on the third side. In fact the possible nonaligned positions computed above permit only pairs among the negative positions. If all three negative positions occur, each occurrence of one forces the other two at the same $W$ coordinate. To see this, the three positions form a reflected triangle and realize the full strip widths, so each required neighbor is forced by facet pairing. A genuine interval product cannot mix an aligned and a reflected pair. The two matched sums between an aligned and a reflected row are equal to a third matched sum, including the third site of the aligned triangle. All of these would be in the product by the contact midpoint argument, whereas the third site has intermediate $q$ level. If only two negative positions occur, just one side can have a nonaligned pair. The assertion follows, and whenever necessary we may choose two usable sides leaving at least one pair on the third.

Fix the boundary orientations on the sides of $A$. Orient the facets of $D$ coherently on its boundary and use arbitrary orientations for factors in $Y_A$. For a ridge $G'$ with product orientation write $s(G')$ for the signed incidence sum of the two logarithmic scalings, constant on each class. Form the three-chain and, for each usable side $q$, the four-chain in $Y_A$
\begin{align*}
 Z&=\sum_{A+T'} (s(A+T')_{T'}-s(A+T')_A)[T'],\\
 W_q&=\sum_{q+R}(s(q+R)_R-s(q+R)_q)[R].
\end{align*}
Include only genuine products with the indicated placements in $Y_A$. Each $R$ has a single class since its two-faces are triangles. Here and below connectivity among edges by two-faces follows from connected vertex figures and connected graph. Every three-face $T'$ of $Y_A$ is a tetrahedron.

We claim $\partial W_q=Z$. At a face $q+T'$ from either sum compare the scaling values on the interval and on a fixed step of $T'$. Their signed changes around that face telescope. A nonzero term with the interval class inactive has the form $q+R$ by the interval splitting in \cite[Section~7]{I}. Its pairs are aligned by usability, so $R$ is indeed a face of $Y_A$ by inclusion of sites in that dual face. In a remaining nonzero term both classes are active. By \cite[Theorem 7.1]{I} this is a product of a triangle with a three-cell. Its facet $q+T'$ with tetrahedral factor forces the three-cell to be $T'$ and the interval to lie in the triangle, by the facet list of the product. Lemma~\ref{S7_Layers:competitor} fixes the triangle as $A$. With product orientations the incidences at $q+T'$ are $-[R:T']$ and $+1$ respectively. These facts give the claim, hence $\partial Z=0$ as well.

For clarity, the fan of $D$ has spherical link of dimension six, and cutting by $\ker n_q$ gives a five-sphere. For $q$ opposite $a_k$ keep the subcomplex whose vertices have $-d\xi_k\ge0$, where $\xi_k$ is the $k$th triangle barycentric coordinate. Assign to link edges of the displayed products the terminal minus initial log change on the second factor less that on the first, and zero elsewhere. The closed half-section argument Lemma \ref{Triangular_Sections:num4} yields a potential $f_q$ with these differences. Indeed its only polygon checks for the indicated edges are exactly $\partial W_q=Z$ at $q+T'$ and $\partial Z=0$ at $A+B$ with $B$ a two-face in $Y_A$. The other local ray of the section at $A+T'$ goes strictly into the opposite hemisphere. Faces in these products have the separated transverse fans used in that lemma, by repetition and independence of the covectors of the two factors. In particular all the directed changes along the graph of $A+T'$ on the common equator are the same for the usable sides.

When all sides are usable, the comparison argument of Lemmas \ref{Triangular_Sections:num5} and \ref{Triangular_Sections:num6} shows that along any path of that graph joining vertices with nonaligned sites the total change is zero. Its hypotheses hold because the indicated edges are all in products of aligned pairs. An intermediate nonaligned tile therefore has constant potential on its closed section cell within the subcomplex. The strict comparison of the two minimizing sites, or the exceptional equatorial midpoint argument of that lemma, applies without change.

When only two sides are used, their potentials agree up to a constant on the common equator by the argument of \S\ref{GlobalExt_TwoSides:ss2}. Here are the details of its use in this dimension. On the four-sphere cut by $W$, assign to a vertex with a nonaligned site the constant of that site's section cell, for each usable side. All such sites are intermediate on these sides. The assignment is independent of the site since the common face in the section meets the equator and retracts there from its nonnegative part into the half-section subcomplex in the sense of \S\ref{Triangular_Sections:ss3}. In particular it has a vertex in that subcomplex. At all other vertices use the original potentials. These are original link vertices since only aligned rows occur, so the full face is already contained in $W$. The two assignments have the same differences on every edge. If a nonaligned site persists along it, both differences vanish. Otherwise the edge is an original link edge dual to a pure aligned product $A+T'$ by the separated-cones argument \S\ref{Triangular_Sections:ss6}. Its three-cell is a tetrahedron in $Y_A$. Connectivity thus synchronizes the potentials. Every nonaligned site occurs on the equator by the full-dimensional fiber property of the projection to the triangle plane \S\ref{Triangular_Sections:ss4}. Take a fixed nonaligned pair on the third side. Its two constants agree there by tight pairing. For every other group of nonaligned sites the common minimizing index with that pair in Lemma \ref{Triangular_Sections:num5} belongs to the two usable sides and gives strict comparison. Hence the positive-section argument of Lemma \ref{Triangular_Sections:num6} identifies all these constants. Again the sum of changes along any such path is zero.

On each component of the graph of $A+T'$ subtract the common value at its vertices having any nonaligned site, choosing the additive constant freely if there are no such vertices. The resulting potential is supported only on pure facets. Such a facet is an actual product $A+C$ by \S\ref{Triangular_Sections:ss6}, with $C$ a four-face of $Y_A$. Add this potential to the log scales on its $A$ factor. This preserves each scaling on a facet and cancels all comparisons on $A+T'$. No other active differences change since the only other ridges of $A+C$ are interval products with $C$, which has just one class. The original supported $A+V$ has been canceled, contrary to minimality. This proves Theorem~\ref{S7_Layers:main}. \hfill$\square$

\section{Two site arrays in a seven-cell}\label{sec:S7_Arrays}
\noindent In an array in $D$ all indicated sums occur as sites. The summands are actual dual cells up to translation, and we require the indicated incidences only within each factor.

\begin{thm}\label{S7_Arrays:num1}\label{S7_Arrays:main}
Suppose $P$ has no free direction and every six-facet of $D$ has a scaling. If $D$ has no scaling then at least one of these two arrays occurs in it.
\begin{enumerate}
\item $U+V$, where $U,V$ are three-cells each containing a triangle,
\item $A+B+I$, where $A,B$ are triangles and $I$ an interval.
\end{enumerate}
\end{thm}

We use the determinant and full-rank layer results of Section~\ref{sec:S7_Layers}. The two array conditions are on sites, so in particular the second one rules out some configurations without any cubical three-face.

\subsection{Forcing a fourth dimension}\label{S7_Arrays:ss1}
Assume neither array occurs. Choose scalings of the six-facets minimizing the number of supported ridges. In detail, the difference of two logarithmic scalings on a common face is constant on each class generated by triangles and opposite sides of squares, meaning dual parallelograms. A class containing a triangle is active. A ridge is supported if these log changes differ on two active classes. If no ridge is supported, Theorem \ref{Torus_Relations:num4} gives a scaling. Otherwise by \cite[Theorem 7.1]{I} we have a supported genuine product
\[
                           G=A+V,\quad 0\in A,V,
\]
with $A$ a triangle and $V$ a three-cell containing a triangle. By the three-cell list and the second array exclusion $V$ is a tetrahedron, octahedron or square pyramid.

For any set of sites $C$ write $E_C=\lin(C-C)$ and $L_C=\Z(C-C)$. A step is the displacement $q$ of an edge. Its facet covector $n_q$ is directed and normalized by $n_q(q)=1$. On the sites of any dual cell with an edge $u,u+q$, one has $0\le n_q(x-u)\le1$ and equality forces the partner at this step by facet pairing. Step covectors thus annihilate the displacements between repeated occurrences. The layers
\[
                 Y_C=\{t:t+C\subseteq D\}
\]
when nonempty are translated dual faces by the common tile argument \S\ref{GlobalExt_Grid:ss2}. A face of $D$ contained in another face on sites is a subface by the defining tile intersections. In particular $Y_A$ contains $V$ as a face. Also $Y_V=A$, since a larger face would contain a three-face through $A$ and give the first excluded array.

We use brackets for reduction modulo $2\Lambda$. Two pairs of meeting tiles whose differences have equal parity have translated contacts and translated contact duals. Indeed their midpoints differ by a lattice vector and lie in the relative interiors of their contacts by central symmetry. A zero difference is allowed, with only one tile at its midpoint. In particular different sites always have distinct parities and a step parity forces that very step up to sign.

\begin{lem}\label{S7_Arrays:num2}\label{S7_Arrays:four}
The layer $Y=Y_A$ has site rank four.
\end{lem}
\begin{proof}
By Theorem \ref{S7_Layers:num1} its rank is at most four. The primitive extension property \S\ref{GlobalExt_RankSeven:ss1} for a product of small factors says that $L_G=L_A\oplus L_V$ is saturated of rank five, and every further site of $D$ has nonzero primitive image modulo this lattice. The proof uses only the product and the further site, as explained there. Since $E_A$ is detected by the covectors of $A$, the layer is in a complementary five-space. Thus rank three would mean $Y=V$.

Take four triangular facets $B_i$ of $V$ such that their difference parities span four distinct two-planes in $[L_V]$. In a tetrahedron take all faces, in a square pyramid take the four side faces. For the pyramid the four planes are generated by one square direction and the difference from one endpoint of that side to the apex, giving distinct planes in the basis of the two square directions and one apex step. In an octahedron use centered signed unit axes, whose difference lattice has even coordinate sum. Take one face from each opposite pair. Changing the sign of a proper nonempty subset of the three chosen axes changes some edge parity by the diameter parity, which is outside the original triangular plane. The chosen two-planes span $[L_V]$ in pairs.

At each $A+B_i$ the change on an edge of $A$ minus that on an edge of $B_i$ telescopes around its link polygon. Thus some other supported product contains it. Under $Y=V$ this must be $T_i+B_i$ with $A$ a facet of a three-cell $T_i$. Indeed those are the two types of product extensions by the product facets and the two intrinsic triangle classes. Use the placements at $A+B_i$. Choose $w_i\in T_i\setminus A$. Every $w_i+b$ for $b\in B_i$ is outside $G$ since the two different ridges intersect exactly in their common facet. The images of $w_i$ modulo $[L_G]$ are therefore nonzero by primitivity. Two, say $i,j$, agree since this binary quotient has dimension two.

Match parities of the two differences
\[
             w_i-a_i+b_i-b'_i,\qquad w_j-a_j+b_j-b'_j
\]
with $a_i,a_j\in A$ and $b_i,b'_i\in B_i,\ b_j,b'_j\in B_j$. This is possible since triangle differences cover their planes and the last two planes span $[L_V]$. The translated contact duals are subfaces of the corresponding products. In the first take a path from the old site to the new one and its first step $q$ leaving $G$. It moves out of the $A$ facet of $T_i$, so its image modulo $E_G$ is nonzero and it is annihilated by the $B_i$ covectors. Its translated occurrence in the second product must belong to $T_j$ as well, by its nonzero image. Thus it is annihilated by both sets of triangle covectors. Together they span the step covectors of $V$, since the planes of differences span $E_V$ and a scaling on the three-cell identifies its step covectors up to positive scales with the images of the steps by an invertible linear map to their span \S\ref{GlobalExt_Height:ss1}.

Write the old start of $q$ as $a+b$. Starting at $a+q+b$, all steps in the $V$ row at $a$ can therefore be followed by facet pairing, since their strip levels are unchanged by $q$. This gives $a+q+V$ in $D$, contradicting $Y_V=A$.
\end{proof}

\subsection{The faces of the layer}\label{S7_Arrays:ss2}
Choose $x\in Y\setminus V$. The primitive extension property shows that
\[
       H=E_A+E_Y,\quad L=\Lambda\cap H=L_A\oplus L_Y,
                    \qquad L_Y=L_V+\Z x .
\]
The rank of $L$ is six. Let $\eta$ be a primitive integral height vanishing on $H$. All sites of $D$ of height zero belong to $A+Y$. Indeed project to $E_A$ along the common kernel of its step covectors. The projected positions are integral on $L$ and hence at the three entries of $A$ by its strips \S\ref{GlobalExt_Height:ss1}. Facet pairing gives the whole triangle. Conversely all aligned sites, meaning members of a translated $A$, lie in $A+Y$.

\begin{lem}\label{S7_Arrays:num3}\label{S7_Arrays:shapes}
The order of $Y$ is four or five. In order five it is a five-simplex on sites of rank four. In either case no three-face of $Y$ is a prism or cube.
\end{lem}
\begin{proof}
The order exceeds three since $V$ is a proper face. All its step covectors annihilate $E_A$, so the order is at most five by the dimension of their span. For each $y\in Y\setminus V$ the coefficient on $x$ modulo $L_V$ is $\pm1$ by primitivity over $G$. Thus any two such sites have difference parity in $[L_V]$. All parities in this space are represented by differences in $V$ except for the single sum of the four entries in a tetrahedron. In a square pyramid the base and the apex differences give all eight parities, and in the octahedron these are zero, six unsigned edge parities and the diameter parity.

When their difference parity is represented, the two sites can be joined in $Y$ by steps of $V$ by translating the contact dual. The graph on $Y\setminus V$ joining any such pair is connected except possibly for two sites with omitted parity difference. Indeed the omitted parity pairs form a matching. If connected, integrate a scaling on $Y$, available by restriction from a six-facet. The integrated covectors have affine rank the order of $Y$ by \cite[Lemma 7.2]{I}. Those on $V$ lie in a translate of the three-dimensional span of the $V$ covectors and all the others in another translate, by the paths just obtained. Thus the order is four. In the exception $Y$ has only six sites, so in order five its polytope obtained from the scaling is a simplex.

Prisms are excluded by the second array in Theorem~\ref{S7_Arrays:main}. For a cube in order four, its eight entries have distinct parities and form an affine binary three-plane in $[L_Y]$ since its actual sites form a parallelepiped. Some further entry is outside that plane since differences generate $L_Y$. Consequently $[Y-Y]$ fills $[L_Y]$. Thus every horizontal parity in $[L]$ is represented by a difference in the array $A+Y$. Any ambient facet step of this parity is that difference up to sign. An edge cannot change both coordinates since the exchanged corners would give two further tiles at its facet midpoint. Hence the covector of any such step lies in the span of the two families of step covectors, of dimension at most six. A common nonzero annihilating direction is free by the free-direction criterion \cite[Lemma 2.14]{G}, since at least one of the three steps of every dual triangle has horizontal parity. This contradiction excludes cubes.
\end{proof}

In particular every three-face of $Y$ has just one class and has a triangle. Every four-face also has a single class. An interval factor in such a face would give a prism or a cube, and two active factors would give a product of triangles and hence a prism, by \cite[Theorem 7.1]{I}.

\subsection{Heights and side pairs}\label{S7_Arrays:ss3}
Put $A=\{a_0,a_1,a_2\}$ and use its barycentric coordinates $\xi_i$ on $E_A$. We recall from \S\ref{Triangular_Sections:ss4} the hexagon description of its projected positions. Write $e_i$ for the three barycentric unit entries, $h$ for the triangle circumcenter in the acute triangle metric, and set
\[
                   s_i=1-2h_i>0,\qquad \sum s_i=1 .
\]
The projected positions belong to the hexagon with vertices $e_i,2h-e_i$. Partition sites into groups connected by the three side steps, so pairs at strip extremes are always completed. Modulo integral triangle differences the projected group is determined by its residue \S\ref{L7_RankSix:ss2}. Besides aligned triangles there are reflected triangles, singletons and two-element groups. A two-element group on the side opposite $i$ has positions
\[
                  e_j+p(e_i-s),\qquad e_k+p(e_i-s),
                  \qquad 0<p<1,\quad\{i,j,k\}=\{0,1,2\}.
\]
These interpolate to the reflected corners. Call the side unavailable if a two-element group occurs on it. Reflected triangles do not count here. In fact no genuine interval product containing an aligned pair can contain a reflected pair. The two matched sums between an aligned and a reflected row are equal to the third matched sum, whose aligned entry has strictly intermediate strip level, impossible by the contact midpoint argument.

All sites of any one nonzero height have the same projected group since differences belong to $L$. For two opposite heights, sums of any two projected positions belong to $\Z^3$ and equal $e_i+e_j$ with $i\ne j$. Indeed each coordinate of either is strictly below one, so their integral sums are at most one and have total two. Thus at most one of the two projected groups is nonsingleton, as otherwise these sums would contain a nontrivial parallelogram, possibly collapsed to three collinear points. In particular at most one unavailable side comes from each absolute height.

\begin{lem}\label{S7_Arrays:num4}\label{S7_Arrays:heights}
Every exterior site, meaning a site outside $A+Y$, has absolute height at most three. If any absolute height exceeds one, $Y=V\cup\{x\}$ is a four-simplex with $V$ a tetrahedron. At least one side is available in all cases.
\end{lem}
\begin{proof}
For an exterior site $y$ the determinant of $x,y$ over $G$ equals $|\eta(y)|$. Lemma~\ref{S7_Layers:num2} allows only $1,2,3$ since $x$ has triangle partners. For two, the primitive images modulo $L_G$ agree in parity, hence $[y-x]\in[L_G]$. This parity cannot be a difference in $G$ by the translated contact test. Thus $V$ is a tetrahedron and the $V$ component is its single omitted parity. Any other choice $x'$ of the entry outside $V$ would have $[x-x']\in[L_A]$, impossible by contact translation since both are in $Y$.

For three, $V$ is again a tetrahedron and the congruence in Lemma \ref{S7_Layers:num2} gives $x-x'\in 3\Lambda+L_A$ for any two choices. A lift of $(x-x')/3$ modulo $E_A$ can be chosen in the lattice with triangle component in $\operatorname{int}_{E_A}\operatorname{conv}(A-A)$ by triangle rounding \S\ref{GlobalExt_Determinants:ss1}. This gives a nonzero interior point of $2P$ if $x\ne x'$ since one can add any component in $\operatorname{conv}(A-A)$ both to $x-x'$ and to zero in $2P$. This contradicts packing. Thus in both exceptions $Y$ has just five sites and has order four by Lemma~\ref{S7_Arrays:shapes}, proving the simplex assertion.

For all three sides to be unavailable there must be two-element groups at each absolute height. Orient the height so one has height $1$, with shift $r=p(e_i-s)$. Let the shift at absolute height two be $t=q(e_j-s)$ for a different index, with $0<p,q<1$. Shifts are compared modulo integral vectors of sum zero. Height $+2$ would give $2r-t$ integral. Its $i$-coordinate is $2p(1-s_i)+q s_i$ in $(0,2)$, its $j$-coordinate is $-2p s_j-q(1-s_j)$ in $(-2,0)$. Thus these are $1,-1$ and the last coordinate is zero, forcing $2p=q$ and then $q=1$, impossible. So the second group has height $-2$.

The shift at absolute height three must now be $r-t$ or $t-r$. Neither can give a pair on side $k$ opposite the remaining index, even allowing reflected rows. Indeed $r-t-u(e_k-s)$ for $0<u\le1$ would be integral. Its $k$-coordinate lies strictly between $-1$ and $1$, hence vanishes. Then $u=(q-p)s_k/(1-s_k)$, and the $j$-coordinate is
\[
             -q-(p-q)s_j/(1-s_k),
\]
strictly between $-1$ and zero. The opposite difference follows by exchange. This proves availability.
\end{proof}

\subsection{Boundary equations and extra fillings}\label{S7_Arrays:ss4}
For a side $q$ of $A$ put $Y_q=\{w:q+w\subseteq D\}$. Use the boundary orientation on $q$ and orient the boundary of $D$ coherently. Write $b(G')$ for the signed incidence sum of the two facet scalings on a ridge $G'$ with specified orientation. In each term below use product orientation, with arbitrary orientations on the cells in the layer. Define the three-chain
\[
          Z=\sum_{A+T}\big(b(A+T)_T-b(A+T)_A\big)[T]
\]
over genuine products with $T$ in $Y$. It is nonzero by $G$. For each available $q$ use the four-chain
\[
          W_q=\sum_{q+R}\big(b(q+R)_R-b(q+R)_q\big)[R]
\]
over genuine products with $R$ in $Y$. We have
\begin{equation}\label{S7_Arrays:filling}
                           \partial W_q=Z .
\end{equation}
Indeed at each $q+T$ from these sums compare the change on the interval with that on a triangle edge in $T$. The signed changes telescope. If the interval class is inactive in a contributing ridge, it splits off by \cite[Theorem 7.1]{I}. By availability and the reflected-pair exclusion all pairs in that product are aligned, so the second factor is in $Y$. Otherwise the two distinct classes are active. By the product facet list and the fact that $T$ is a tetrahedron, pyramid or octahedron, this must be a triangle times $T$ with $q$ in that triangle. The triangle is necessarily $A$ since a larger placement layer $Y_T$ would give the first excluded array. The signed incidences are $-[R:T]$ and $+1$, proving \eqref{S7_Arrays:filling}. Thus $\partial Z=0$ as well.

When there is an absolute height above one, $Y$ is a four-simplex. At any available side \eqref{S7_Arrays:filling} forces $Z$ to be a nonzero multiple of $\partial [Y]$. In particular every $A+T$ for $T$ a facet of $Y$ is genuine. For any unavailable side $q$ having just one two-element group outside $A+Y$ and no reflected triangle, we can now supply an artificial filling \eqref{S7_Arrays:filling} in $Y_q$ supported on genuine products $q+R$. Indeed $Y_q$ consists of $Y$ and one extra entry $v$, so it is a five-simplex by its polytope obtained from the scaling and the proper inclusion of $Y$. If $q+Y$ is genuine use the corresponding multiple of $[Y]$. Otherwise at every $q+T$ the nonzero contribution of $A+T$ must be met by another contributing ridge. The argument for \eqref{S7_Arrays:filling} still excludes any competing triangle times $T$. The only remaining possibility is the genuine $q+(T\cup\{v\})$ by the simplex face list. Coning $Z$ to $v$ gives the desired chain, with orientations chosen to give boundary $Z$.

We record two further properties in the four-simplex situation, now that all products with its tetrahedral facets are known to be genuine.
\begin{lem}\label{S7_Arrays:num5}\label{S7_Arrays:signs}
At absolute height two and at absolute height three there is at most one group of sites for each of these two magnitudes. If heights $1$ and $-3$ both occur there is a contradiction.
\end{lem}
\begin{proof}
Write $Y=\{u_1,\ldots,u_5\}$. Work modulo $L_A$ and choose an integral height-one vector $t$. Each site's image $z$ has unique coordinates
\[
            z=h_z t+\sum_i c_i(z)u_i,\qquad h_z=\eta(z),\quad
                         c_i(z)\in\Z,\quad \sum_i c_i(z)=1
\]
by the affine lattice basis. Use the genuine product over $T_i=Y\setminus\{u_i\}$ as base. At absolute height two the missing-parity test in Lemma~\ref{S7_Arrays:heights} gives one fixed parity modulo $[L_A]$, forcing just one group by the contact translation. At absolute height three the determinant congruence for $u_i,z$ over $A+T_i$ gives $c_i(z)\equiv-1\bmod 3$ for every $i$. In obtaining this coefficient subtract an origin in $T_i$ from each site. All sites at the same signed height three thus differ modulo $L_A$ by a multiple of three of a horizontal vector. If the heights agree their projected triangle positions belong to the same group of positions. Move within the respective groups to positions with identical triangle projection. Their difference is in $L_Y$ and divisible by three there, by the coefficients, so if nonzero would give an interior lattice point of $2P$ after division by three. Thus the group is unique at that signed height.

For exterior sites $z,w$ put $D_i=h_z c_i(w)-h_w c_i(z)$. This is a signed determinant modulo $L_{A+T_i}$. If $|h_z|=3$ the value five is excluded whenever $z$ or $w$ has triangle partners. More generally a value of five requires $h_z+h_w\equiv0\bmod 5$ by Lemma \ref{S7_Layers:num2}. A value of three requires $h_z+h_w\equiv0\bmod 3$. For opposite heights $3,-3$ every $D_i$ is $3$ modulo nine, hence is $3$ by the bound five. The five determinants would sum to $15$, whereas $\sum_iD_i=h_z-h_w=6$.

For heights $-3,1$, take $h_z=-3$. Each $D_i$ is one modulo three. Lemma~\ref{S7_Layers:det} excludes absolute determinant four, and the height sum $-2$ excludes absolute determinants three and five. Thus $D_i\in\{1,-2\}$. Their sum is $-4$, so three of them must be $-2$. For any one of these the two primitive images over $A+T_i$ agree modulo two. Hence the parity of $z-w$ there is in the old span and must have the omitted tetrahedral component, by the nonzero determinant. Thus $c_j(z)-c_j(w)$ is odd for all $j\ne i$. These differences have the parities of $D_j$, contradicting the other two even values.
\end{proof}

\subsection{Using the sections}\label{S7_Arrays:ss5}
We recall exactly the section facts needed from \S\S\ref{Triangular_Sections:ss3}--\ref{Triangular_Sections:ss6}. For each side with a filling \eqref{S7_Arrays:filling}, cut the spherical link of $D$ by the kernel of its step covector. For $q$ opposite $k$ retain the closed faces all of whose vertices satisfy $-d\xi_k\ge0$. There is a potential on this subcomplex with the prescribed differences on the edges of $A+T$, the oriented filling coefficients on the edges of $q+R$, and zero elsewhere. The product orientations correspond to terminal minus initial change of the second log scale less the first on the link edge, with a common convention as in \S\ref{Triangular_Sections:ss3}. The construction applies to an artificial filling as well. Its polygon tests are exactly \eqref{S7_Arrays:filling} at $q+T$ and $\partial Z=0$ at $A+B$ for a two-face $B$ of a three-face contributing to $Z$. The remaining local ray from $A+T$ in this cut goes strictly into the opposite hemisphere. The half-section subcomplex is contractible by the pulling triangulation argument there.

Call a group nonaligned if it is outside $A+Y$. For a side with a filling all edges used for its potential belong either to an aligned product or to a product of pairs on that side. Therefore any nonaligned site intermediate on that side has a constant potential on its section cell in the subcomplex, when nonempty. For a group with a unique minimum of $\xi_k$, the minimizing site is intermediate for side $q$ opposite $k$. Its constant is defined on a nonempty part there by the full fiber and inward perturbation argument Lemma \ref{Triangular_Sections:num6}. For two such groups the constants agree if their minimum values have sum strictly below $2h_k=1-s_k$, by that lemma. This uses the positive projected path from both minimizing tiles toward their contact midpoint. No supported edge is in a nonaligned intermediate cell, including for an artificial filling.

Let $\mathcal G$ consist of the link edges dual to the genuine $A+T$ above and their endpoints. They lie on the common equator cut by the kernel of the triangle covectors. Every potential gives the same edge changes on $\mathcal G$. We claim that the total change on any path of $\mathcal G$ between two mixed vertices, meaning vertices with a nonaligned site, vanishes.

If fillings are available on all sides, the comparison is Lemmas \ref{Triangular_Sections:num5} and \ref{Triangular_Sections:num6}. Indeed all that is required is the potential in each half-section and constancy on nonaligned intermediate cells, as just checked. If just one side is unavailable, one can use the two available sides. Here are details allowing a possible reflected group together with pairs. Synchronize the two potentials on the common four-sphere as in \S\ref{GlobalExt_TwoSides:ss2}. At an equatorial vertex with a nonaligned group, the whole group persists there by the tight equalities. For each chosen side take the constant of any intermediate member, which exists also in a reflected group. These constants for one side are independent of the choice, since the section cells all contain the vertex in their common face, and a face meeting the nonnegative hemisphere has a vertex in the half-section subcomplex. At a vertex with only aligned groups, use the original link value. Such a vertex is in the original link since all rows are aligned and therefore the original face already lies in the equator. On any equatorial edge with a nonaligned group persisting, both changes vanish. On the other edges the changes agree since these are original link edges of pure products $A+T$ by the separated-cones argument \S\ref{Triangular_Sections:ss6}. Thus one additive constant synchronizes the potentials by connectivity. Every group occurs on this equator by the full-dimensional fiber property of the projected hexagon. Comparing all nonaligned groups with a fixed pair on the omitted side now suffices, since the common minimizing index given by Lemma \ref{Triangular_Sections:num5} must be one of the two usable ones and gives strict comparison. This proves the path claim with one unavailable side.

It remains to treat exactly two unavailable sides. In particular an absolute height above one occurs, and all the simplex conclusions apply. Suppose first that no two-element group occurs at absolute height one. Then the two unavailable sides come from distinct pairs at absolute heights two and three. Each is unique by Lemma~\ref{S7_Arrays:signs}. In fact one may ignore reflected pairs when constructing the extra fillings. In the argument just before Lemma~\ref{S7_Arrays:signs}, replace the assertion that $Y_q$ has just one extra entry by the assertion that the \emph{only possible extra entry in a genuine interval product meeting an aligned pair} is $v$. This follows by the reflected-pair exclusion. A four-cell $R$ through $T$ in this argument has its vertices among those of $Y$ and $v$. It cannot have all six since it would then contain $Y$ as a face of the same order. With five it is a simplex and must be $Y$ or $T\cup\{v\}$. Thus the very same cone construction gives fillings for both unavailable sides. This proves the path claim by the all-sides comparison.

Finally suppose a pair occurs at height $1$ after orienting the height, with shift $r=p(e_i-s)$. A pair on a different side has shift $t=q(e_j-s)$ at height $-2$ or $3$ by Lemmas~\ref{S7_Arrays:heights} and \ref{S7_Arrays:signs}. We use just the available side opposite the remaining index $k$. Both pairs have unique minima of $\xi_k$, namely $-p s_k$ and $-q s_k$. More generally all nonaligned nonsingletons have unique negative minimum there, including reflected rows. Put $M=\max(p,q)$. Every nonaligned singleton has
\begin{equation}\label{S7_Arrays:min}
                              \xi_k\le M s_k .
\end{equation}
At height $-1$ this follows from integrality of the opposite sums with each member of the first pair, which gives $\xi_k=p s_k$. At the absolute height of the second pair no further group occurs by Lemma~\ref{S7_Arrays:signs}. The remaining absolute height, if any, has shift $r-t$ or $t-r$, since $3=1-(-2)$ and $-2=1-3$. For $r-t$ write its position as
\[
                    z=m+r-t,\qquad m\in\Z^3,\quad \sum m_l=1.
\]
The $k$-coordinate is $m_k+(q-p)s_k<1$, hence $m_k\le1$. If $m_k=1$, the vector $z-e_k$ lies in the cone of the two hexagon sides at $e_k$, spanned by $e_i-s$ and $e_j-s$. Since $m_i+m_j=0$ its coefficients there are $m_i+p,m_j-q$. Nonnegativity forces $m_i\ge0,m_j\ge1$, impossible. Thus $m_k\le0$, giving \eqref{S7_Arrays:min}. The opposite difference follows by exchange. Comparing every group with the pair of minimum $-M s_k$ yields strict inequality, since $1-s_k>0$. Hence this single potential gives the required path conclusion as well.

On every component of $\mathcal G$ subtract the common value at its mixed vertices, or an arbitrary constant if there is none. The resulting potential is supported on pure vertices. Their facets are actual products $A+C$ with $C$ a four-face of $Y$, by \S\ref{Triangular_Sections:ss6}. Increase the log scales of the $A$ factor by the potential there. This preserves each scaling on a facet and cancels all supported changes on $A+T$. The other ridges of $A+C$ have only one active class since $C$ does. This contradicts minimality and proves Theorem~\ref{S7_Arrays:main}. \hfill$\square$

\section{Prisms in the triangle layers of a seven-cell}\label{sec:S7_Prisms}
\noindent Assume $P$ is indecomposable and has no free direction. Choose scalings on the six-facets of $D$. Every supported ridge is a product of a triangle and a three-cell containing a triangle by \cite[Theorem~7.1]{I}.

For a set $C$ of lattice positions use
\[
          Y_C=\{z:z+C\subseteq D\}
\]
on sites. This is a translated dual face when nonempty \S\ref{GlobalExt_Grid:ss2}. Throughout, a genuine product means the product on sites and face incidences. An array requires only all the site sums, with actual factors up to translation. Every indicated factor placement can be translated as needed, with the opposite adjustment of its layer. Use the word \emph{ordinary} for a three-cell which is a tetrahedron, octahedron or square pyramid. The remaining three-cell with triangles is a triangular prism.

\begin{thm}\label{S7_Prisms:num1}\label{S7_Prisms:main}
Assume that some choice of scalings on the six-dimensional facets satisfies the following condition. Whenever $A+T$ is supported, $A$ a triangle and $T$ ordinary, and $U+T$ is an array in $D$ with $U$ ordinary having $A$ as a facet, the layer $Y_A$ properly contains $T$.
Choose scalings minimizing the number of supported ridges among assignments satisfying this condition. Then there is no supported $A+V$ whose layer $Y_A$ contains a triangular prism. In particular no supported ridge is a product of two triangles and an interval.
\end{thm}

The condition only concerns arrays of two ordinary three-cells. It permits simultaneous extensions of both factors at a supported ridge. We refer to it below as condition $(*)$. The proof uses the rank and determinant results of Section~\ref{sec:S7_Layers}. The rank proof applies with the present restricted minimality because its change of scaling only removes support, thus preserving $(*)$. We include the details of both types of simultaneous extension needed for the prism argument.

\subsection{Two layer calculations}\label{S7_Prisms:ss1}
Write $L_C=\Z(C-C)$, $E_C=\lin(C-C)$ and use brackets for reduction modulo $2\Lambda$. A directed step $q$ has normalized facet covector $n_q(q)=1$. For an edge $a,a+q$ all sites satisfy $0\le n_q(z-a)\le 1$, with a partner by this step forced at either equality. A repeated step has covector annihilating the translation between the two occurrences. Every translate of a face on sites in $D$ is again a face, by translation of its defining tile intersections. Site inclusion for dual faces implies face inclusion. The duals of pair contacts are translates for equal difference parities since the respective midpoints are lattice translates and in the relative interiors of the contacts. In particular the parities of sites in one dual cell are distinct, and matching a step parity gives that actual step up to sign.

Recall \S\ref{GlobalExt_RankSeven:ss1} that a genuine $A+T$ with $A$ a triangle and $T$ any three-cell with a triangle gives a saturated rank-five lattice $L_A\oplus L_T$. Every further site of $D$ has a nonzero primitive image modulo that lattice. Here and in what follows, we translate a site of the base to zero for such statements. These assertions use only the product and the new site, without a scaling on $D$. Each three-cell in use has site rank three and its step covectors detect that span \S\ref{GlobalExt_Height:ss1}. Thus projections to either factor along the common kernel of its covectors are defined. The integral strip test there ensures that a projected point in the factor lattice satisfying its strips must be at an entry of the factor, with origins chosen among its entries.

\begin{lem}\label{S7_Prisms:num2}\label{S7_Prisms:columns}
For a genuine $A+T$ with $T$ ordinary, the layer $Y_T$ is either $A$ or a three-cell $U$. In the latter case the array $U+T$ generates a saturated lattice of rank six. Every site of $D$ outside this array has absolute height one over this lattice.
\end{lem}
\begin{proof}
For $x\in Y_T\setminus A$, the entire translate $x+T$ lies outside $A+T$ by projection to $E_T$ and the primitive extension property. More explicitly, $x$ is annihilated by all the $T$ covectors, so an old site at $x+t$ would have its $T$ entry equal to $t$, giving $x\in A$.

For a further site $y$ independent of $x$ modulo the old span, the determinant of $x,y$ over $A+T$ is one in absolute value. Indeed a value at least three is excluded by Lemma \ref{S7_Layers:num2} since $x$ has a $T$ partner. An even value would make the two primitive images equal modulo two. Varying $t\in T$ in the difference $x+t-y$ then gives an old difference parity, since triangle differences fill their plane and the three-cell omits at most one parity. The translated contact would force the difference into the old span, impossible. This proves the assertion.

If $y$ too belonged to $Y_T$, the whole lattice would project to $L_T$ in $E_T$, since both new generators have zero projection. This gives a direct product decomposition by \S\ref{GlobalExt_Height:ss3}. That argument only uses the integral strip test, detection of the factor span by its covectors, and the common occurrence of the factor entries. Thus $Y_T$ has rank three if larger than $A$. Its extra entries have images $\pm x$ modulo the old lattice by primitivity. As they are annihilated by the $T$ covectors, any two have difference parity in $[L_A]$. They are therefore connected by steps of $A$, by the translated contacts. On integrating a scaling of the layer, the extra entries give covectors in a translate of the two-plane of the triangle covectors. The polytope obtained from the scaling has dimension the order by \cite[Lemma 7.2]{I}, so the order is at most three and hence exactly three.

The array lattice is saturated by primitivity of $x$. Any site in its real span has projections integral on both factors and hence is in the array by the integral strip tests. The determinant assertion now gives the claimed heights.
\end{proof}

\begin{lem}\label{S7_Prisms:num3}\label{S7_Prisms:shapes}
Suppose $A+V$ is supported and $Y=Y_A$ contains a site array $B+I$, with $B$ a triangle and $I$ an interval. Then $Y$ is one of the configurations listed below.
\begin{enumerate}
\item the prism $B+I$ itself,
\item a pyramid over the prism $B+I$ with one additional entry $v$,
\item the product $I+K$ with $K=B\cup\{v\}$ a tetrahedron, using $0\in I$.
\end{enumerate}
In particular $B+I$ is a genuine prism in $Y$. In the last two cases $L_A\oplus L_Y$ is saturated of rank six and every site outside $A+Y$ has absolute height one over this lattice.
\end{lem}
\begin{proof}
The site rank of $Y$ is at most four by Theorem \ref{S7_Layers:num1}. If three then $Y=V$ by primitivity over $A+V$. The six prism entries force a prism by the three-cell list. For example the octahedron with six entries has degree four at each vertex, whereas prism entries have at most three neighbors within their array, by the exchanged midpoints of the rectangles.

In rank four take $x\in Y\setminus V$. Then
\[
          L_A\oplus L_Y=L_A\oplus L_V+\Z x
\]
is saturated by the same primitive extension. The argument of Lemma \ref{S7_Arrays:num3}, first paragraph applies to the order of $Y$. Indeed entries outside $V$ have heights $\pm1$ over $V$ in $Y$. Each pair of them is connected by $V$ steps unless their difference is the omitted tetrahedral parity. Such exceptions form a matching. Thus except for two extra entries with the omitted parity, all extra entries have integrated scaling values in a translate of the three-space of $V$ covectors. In that exception the layer has just six sites. The present layer has at least seven sites since the prism has rank three. Its order is consequently four.

The difference parities of $Y$ cannot fill $[L_Y]$. Otherwise all parities of the horizontal hyperplane $[L_A]+[L_Y]$ would be represented in the array $A+Y$. Every ambient step of any such parity would be a displacement between its sites. An edge cannot change both entries by the exchanged pair with equal midpoint. All such step covectors are therefore in the common span of the $A$ and $Y$ covectors, of dimension at most six. A nonzero annihilating direction would be free by \cite[Lemma 2.14]{G}, since each dual triangle has a step of horizontal parity.

Use the binary three-plane of the prism with a vertex at zero. Its dimensions follow also from the eight distinct difference classes, since the triangle plane has all differences represented and the interval can be added independently. A coincidence of one of these nonzero displacements with parity zero is impossible. No further entry of $Y$ has a parity in this plane. Indeed subtract the interval entry of the specified parity. What remains is zero or a triangle step parity, giving an actual entry of the array by contact translation and facet pairing. The other entries of $Y$ all belong to a single further binary coset. Against any one of them, differences from the prism cover six of its eight parities, omitting two differing by the interval label. Two such extra entries differing by any parity other than the interval would fill all missing parities. Hence there is just one additional entry $v$ or two entries $v+I$.

For clarity, the polytope obtained from the scaling of $Y$ exhibits the prism on $B+I$ even if it was initially given only as an array. In the integrated scaling, increments on triangle edges belong to the two-plane of the triangle covectors, and interval increments are on a line independent of that plane. Taking paths in the two orders shows that the integrated arrays are sums. Thus these six values span a three-dimensional prism. If there is one extra value the polytope obtained from the scaling is a pyramid over it. With two, they differ along the interval line, so both are on the same side of the three-space and the prism is again a facet. In this case all sites are paired on $I$. The polytope obtained from the scaling projects along that line to a tetrahedron, with four parallel segments over its vertices and all bottom-to-top orientations the same. This has the product incidences, since one can prescribe arbitrary affine values on the four projected vertices. The bottom and top choices in the sites are fixed by the common strip levels.

All sites of height zero over $L_A\oplus L_Y$ belong to $A+Y$ by projection to $A$ and pairing. For any exterior site $y$, its absolute height is the determinant of $x,y$ over $A+V$. By Lemma \ref{S7_Layers:num2} values above one can occur only over a tetrahedron and with just one choice of $x$. For two, the parity difference $[x-y]$ must have the omitted tetrahedral component, so two choices would differ by triangle parity. For three, they would differ by $3\Lambda+L_A$, impossible by the triangle rounding and packing argument of Lemma \ref{S7_Arrays:num4}. Five is excluded by the triangle partners of $x$. As the prism layer has at least seven entries, the exceptional tetrahedral case is impossible.
\end{proof}

\subsection{Competing triangles on a side}\label{S7_Prisms:ss2}
Fix a supported $A+V$ with $V$ ordinary and $Y=Y_A$ containing a prism. Thus $Y$ has order four as in Lemma~\ref{S7_Prisms:shapes}. Its nonprism facets are tetrahedra and possibly square pyramids. Denote the height over $A+Y$ by $\eta$. The sites in the triangle projection group into aligned triangles, reflected triangles, pairs on one side and singletons \S\ref{Triangular_Sections:ss4}. At each of the two exterior heights the projected group is fixed, since differences project integrally. At opposite heights at most one projected group can be nonsingleton, since sums of projected barycentric coordinates are integral triples of sum two, each coordinate at most one, so they are sums of distinct triangle entries. Two nonsingletons would give a parallelogram in these three positions, possibly collapsed to three collinear points.

Call a side $q$ of $A$ available if there is no exterior two-element group on $q$. There are at least two available sides. A genuine interval product containing an aligned pair on an available side has only aligned pairs. Indeed a reflected pair would give three matched sums of the same value between its row and the aligned row. A third aligned entry, of strictly intermediate strip level, would have to belong to the product by the contact midpoint argument.

Let $T$ be an ordinary facet of $Y$. At a face $q+T$ with $q$ available consider the possible contributions to the signed changes on the interval edge less a triangle edge of $T$. When the interval is inactive in a contributing ridge, it splits off by \cite[Theorem 7.1]{I}. All pairs are aligned, so this ridge is $q+Y$ since the other factor is a four-face of $Y$. Otherwise the two classes are active. The product facet list forces a triangle times $T$, the triangle containing $q$. In particular any competing term with triangle different from $A$ has the form
\[
                    A'+T\quad\text{supported},\qquad q\subset A'.
\]
The next lemma deals with such a term. Here $A+T$ need not yet be known to be genuine.

\begin{lem}\label{S7_Prisms:num4}\label{S7_Prisms:orbit}
Suppose a competing term occurs. Then $Y$ is the pyramid over a prism, $U=Y_T$ is a tetrahedron and $U+T$ is genuine. For every other ordinary facet $T'$ of $Y$, one has $Y_{T'}=A$. If $B'$ is a triangular facet of $T$ containing the pyramid apex of $Y$, then $Y_{B'}=U$.
\end{lem}
\begin{proof}
By Lemma~\ref{S7_Prisms:columns} applied to $A'+T$, $U=Y_T$ is a three-cell containing the two distinct triangular facets $A,A'$ with common side $q$. Hence $U$ is ordinary. The case $Y=I+K$ is impossible, since $U$ would contain the whole prism extending $A$ by the interval of this product, using a reversed interval for the other tetrahedral facet. Thus $Y$ is the pyramid. Write $X=Y\setminus T$. It is a translated triangle if $T$ is a tetrahedron, and a translated interval if $T$ is a square pyramid. In either case $X-X\subset E_T$ and $X$ is connected by steps of $T$. The base of the pyramid has rank three and its apex is outside its span.

Choose origins with $0\in T$ and write
\[
       q=\{0,e\},\quad A=\{0,e,a\},\quad A'=\{0,e,u\}.
\]
Since $U$ is ordinary, $u$ is nonaligned in the triangle projection of $A$. Otherwise pairing in $U$ would give a second translate of $A$ there, impossible by the three-cell list. Orient $\eta$ so $\eta(u)=1$. By $(*)$ take $x\in Y_{A'}\setminus T$. It has nonzero height over $U+T$. Indeed a translate of $A'$ in that array must be at a position of $T$ since the only translate of $A'$ in $U$ is itself. By Lemma~\ref{S7_Prisms:columns} this height has absolute value one.

We cannot have $\eta(x)=0$. Then $x+q$ is aligned, so $x$ is annihilated by the covectors of $A$, and those of $A'$ annihilate it as well. These two triangle systems span the covectors of $U$ by the invertible scaling map on its three-space and the rank of the two meeting facets. Thus the whole lattice projects integrally to $U$, since it is generated by $L_U,L_T,x$. This contradicts the first projection test of \S\ref{GlobalExt_Height:ss3}. Since $x+u$ is also a site, $\eta(x)=-1$. The pair $x+q$ must be reflected relative to $A$ by availability. At the opposite height the group of $u$ must be a singleton. This forces $U$ to be a tetrahedron. In an octahedron the other three entries form a reflected row. In a square pyramid the remaining two entries are paired along the base side of $A$.

The projected position of $x+u$ is $a$. Index the vertices $0,e,a$ by $0,1,2$ and denote the corresponding barycentric unit vectors by $\varepsilon_i$. The reflected positions are $2h-\varepsilon_i$, where $h$ is the circumcenter in these coordinates. Adding the vector of barycentric coordinates of the projection of $u$ gives three distinct integral triples of sum two with entries at most one. They must be the three sums of two distinct unit vectors. The common vector before subtraction of $\varepsilon_i$ is therefore $(1,1,1)$. Since the projected start of $x+q$ is $2h-\varepsilon_1$, the sum at $x+u$ is $\varepsilon_0+\varepsilon_2$, representing the actual vector $0+a$. Hence
\[
                    x=a+v-u,\qquad v\in X.
\]
Here $x+u=a+v$ is aligned, and $v$ has the same nonzero height over $U+T$ as $x$.

For every $v'\in X$ we now have all the sites
\[
        v'+N,\qquad N=\{0,e,a,\ a-u,\ a+e-u,\ e-u\}.
\]
At $v$ these are the aligned and reflected triples just found. The steps linking the two triples include $u$ from $x$ to $a+v$. They and the row steps are steps of $U$, so the construction repeats at $v'$ by the strip equalities, since $v'-v\in E_T$. In particular $n_u(v)=1-n_u(a)>0$. Let $\lambda$ be the height over $U+T$ oriented by $\lambda(v)=1$. The lattice is generated by $L_A,L_T,u,v$, with $u,v$ mapping to the two coordinate vectors for $(\eta,\lambda)$.

We check that $D$ has exactly the sites of $U+T$ and $N+X$. At $\eta=0$ this follows from the definition of $Y$. At $\eta=1$ a site has the form $u+z$ with $z\in L_Y$, since its triangle projection equals that of $u$. Write $z=k v+t$, $t\in L_T$, where $k=\lambda(z)\in\{0,\pm1\}$. The value $1$ is impossible by the strip of $u$ since $n_u(u+z)=1+n_u(v)$. For $-1$ compare the site with $v'+e-u$ as $v'$ ranges over $X$. Their difference has parity in $[L_{A'}]+[L_T]$, since the $v$ and $u$ coefficients are even and the remaining first-factor term is $-e$. Varying $v'$ gives at least two $T$ components, so one is represented by a difference of $T$. The translated contact from the genuine $A'+T$ would force equal $\lambda$ values, impossible. This leaves $k=0$ and hence the old array.

At $\eta=-1$ take the start of the reflected pair on $q$ in any group. Its projection equals that of $x$, so write it as $a-u+z$ with $z\in L_Y$. For $k=\lambda(z)$ its $u$ strip value is $(k-1)n_u(v)$, forcing $k=1$. Equality gives its partner $a+z$, so $z\in X$. The reflected row has already been counted.

The covectors of the array $U+T$ have rank six, with common kernel a line. In the transverse fan of $D$ membership at a direction on that line propagates along all steps of $U,T$ by the tight equalities. The sites outside the array are connected by these steps by the displayed description of $N+X$. Hence one sign of the line misses all their cones by pointedness. That sign belongs to every old cone by the same propagation. This gives a genuine $U+T$ as a six-facet, since its only edges are within factors by exchanged midpoints, and their repeated inequalities give the product fan, as in \S\ref{L7_RankSix:ss1}.

For another ordinary $T'$ in $Y$, any translate at $\eta=0$ lies in a single aligned column. Its position in $Y$ is unchanged since both the original and translated faces contain the unique apex off the base hyperplane. At $\eta=1$ it would have to be a translate into $T$, excluded by the same argument and equality of orders. At $\eta=-1$ the projected triangle position is fixed and there are only $|X|\le3$ choices there. Thus $Y_{T'}=A$. Finally any translate of $B'$ outside the old array must lie in $N+X$ since its $\lambda$ is constant. It has fixed $U$ projection, so would translate into $X$. This is impossible since $B'$ uses the apex and $X$ lies in the prism base. The only translate within $T$ is $B'$ itself by the same apex argument. Thus $Y_{B'}=U$.
\end{proof}

\subsection{The coefficients at the ordinary facets}\label{S7_Prisms:ss3}
Fix $A,Y$ as in \S\ref{S7_Prisms:ss2}. Orient the boundary of $D$ coherently, orient $A,Y$ and use boundary orientations on their facets. For a ridge $G'$ let $b(G')$ be the signed incidence sum of the two scalings there, using the product orientation indicated by the order of factors below. For an ordinary facet $T$ of $Y$ and an available side $q$ of $A$, put
\[
         d(T)=b(A+T)_T-b(A+T)_A,\qquad
         c(q)=b(q+Y)_{\rm act}-b(q+Y)_q,
\]
using zero for a missing product. In $q+Y$ there is just one active class. For the pyramid case this follows from the edges to its apex and their triangles. For the tetrahedral prism use its tetrahedral class.

\begin{lem}\label{S7_Prisms:num5}\label{S7_Prisms:const}
All $d(T)$ and $c(q)$ are the same nonzero number. Every indicated product is genuine.
\end{lem}
\begin{proof}
If there is no competing term at $q+T$, the two numbers agree by telescoping at that face. Indeed if either is nonzero, the face exists, and the only possible contributions are from the two indicated products by the classification above. Use a triangle edge of $T$ against the interval and note the opposite signs $+1,-1$ for the product incidences. This already proves the assertion if no competition occurs, since the original supported ridge has ordinary second factor.

If a competing term occurs for $T$, Lemma~\ref{S7_Prisms:orbit} excludes competition at all other ordinary facets of $Y$. Their numbers therefore agree with all $c(q)$, and $A+T$ is genuine. Take a triangular facet $B'$ of $T$ through the apex of the pyramid $Y$. The other facet $T'$ of $Y$ through $B'$ is ordinary. At $A+B'$ compare the two triangle scales. A contributing ridge must be supported. The only possibilities retaining $A$ are $A+T,A+T'$, by the facet list through $B'$ in $Y$. A ridge retaining $B'$ can only be $U+B'$ since $Y_{B'}=U$ by Lemma~\ref{S7_Prisms:orbit}. This ridge is unsupported by $(*)$, applied with the ordinary array $T+U$ and triangle $B'$ in $T$. Telescoping with the boundary orientations in $Y$ gives $d(T)=d(T')$. The common value is nonzero as before, proving the claim.
\end{proof}

\subsection{Two prisms with the same interval}\label{S7_Prisms:ss4}
It remains possible at this point that for a prism facet $B+I$ of $Y$, the array $A+B+I$ fails to be genuine. We first give a geometric lemma to handle the case where both triangle layers have ordinary extensions. The hypotheses here include the two tetrahedra at the two ends of the interval in each layer. A set with four entries described as a tetrahedron below is used as a set, with the assertion of genuineness giving its incidences.

\begin{lem}\label{S7_Prisms:num6}\label{S7_Prisms:cross}
Suppose both $Y_A$ and $Y_B$ are four-cells as in Lemma~\ref{S7_Prisms:shapes}, with respective prism facets $B+I$ and $A+I$. Suppose the saturation and unit exterior height assertions of that lemma hold on both sides. Assume the products of $A$ with the two tetrahedra over the triangular ends of $B+I$ in $Y_A$ are genuine, and likewise with the roles exchanged. Also suppose the products of every available side with its corresponding four-cell are genuine. Then $A+Y_A$ and $B+Y_B$ are genuine six-facets.
\end{lem}
\begin{proof}
Take $0\in A,B$, $I=\{0,f\}$, and orient $n_f$ from zero. Write
\[
       Y_A=(B+I)\cup X,\qquad Y_B=(A+I)\cup Z.
\]
Here $X$ is $\{v\}$ or $v+I$ and $Z$ is $\{w\}$ or $w+I$. Write $p=n_f(v)$ and $r=n_f(w)$, strictly between zero and one for a single tip and zero for a pair with its initial point chosen. Each other site has interval coordinate in $[0,1]$. The projection of $v$ onto $B$ is a singleton in its hexagon, since a tight side would pair it in $Y_A$, which is impossible in these two shapes. Similarly $w$ projects to a singleton on $A$. The projections of $v$ on $A$ and $w$ on $B$ vanish by placement.

The positions of $A,B,f,v,w$ give a lattice basis, taking the two nonzero entries of each triangle. Indeed the positions of $A,B,f,v$ generate the saturated rank-six lattice on the first side. The site $w$ is exterior there since its projection on $A$ is a singleton, so its height is one up to sign. Similarly the coefficient on $v$ is the oriented height over $B+Y_B$. All sites with either coefficient zero are accounted for in the two displayed arrays. For a remaining site $z$ both coefficients are $\pm1$.

We claim that both are $+1$. Suppose first $Z=\{w\}$. For $a\in A$, the parity of $z-(v+a)$ has coefficient one on $w$ and zero on $v$. Choose $a$ so the remaining $A$ component is an entry parity in $A$. This is possible since the three entry parities have full pair sum in their binary plane. Choose $t=0$ or $1$ to match the interval component. The genuine product
\[
                       B+\big((A+tf)\cup\{w\}\big)
\]
realizes the required difference parity, using the $B$ differences to match the last component independently. Thus the pair contact at $z,v+a$ translates to a contact in a genuine product where the coefficient on $v$ vanishes. Consequently $z$ has coefficient $+1$ on $v$. Symmetrically this reasoning forces coefficient $+1$ on $w$ if $X$ is a single tip.

Both $X$ and $Z$ cannot be pairs, since $n_f$ would then be integral on our basis, giving width one and a free direction by the width criterion in Lemma~\ref{width}. Suppose then $Z$ is a pair, $X$ a single tip, interchanging the factors if needed. We already know $z$ has coefficient $+1$ on $w$. If its coefficient on $v$ were $-1$, its projection on $A$ would be precisely that of $w$ by the singleton property. Its projection on $B$ would be opposite in residue to that of $v$. Hence
\[
                   z=w-v+b_i+b_j+f,\qquad b_i,b_j\in B,\ i\ne j,
\]
by the opposite-height sums on $B$ and $0<p<1$, $r=0$. We may assume the side $q=\{b_i,b_j\}$ of $B$ is available. Indeed otherwise there is a two-element projected group on the height of $z$, since on the opposite height the position of $v$ is a singleton. Moving to the partner of $z$ changes the sum $b_i+b_j$ to a different sum of two entries, and only one side can be unavailable. Now $z+v$ is the sum of $w+f+b_i$ and $b_j$ in the genuine $q+Y_B$. The contact midpoint would put $z,v$ in this product as well, impossible. This proves the claim.

All remaining sites are therefore of the form
\[
                            z=v+w+jf,\qquad j\in\Z ,
\]
by the two singleton projections. If both tips are single, then $j=0$ or $-1$ by the interval coordinate. In that case $z$ joins $w+b$ by the step $v-(b-jf)$ of $Y_A$ for any $b\in B$. This is an actual step since the tip is adjacent to every base vertex. If one tip is paired, $j=0$ and the step $v-b$ likewise joins the two sites. The sites in $Z+B$ are connected by steps of $B,I$. Thus the complement of $A+Y_A$ in $D$ is connected by old steps. The same holds for $B+Y_B$ by symmetry. The two factor normal spaces at $A+Y_A$ have ranks two and four with independent sum, since the second annihilates $E_A$ and the first detects it. As in Lemma~\ref{S7_Prisms:orbit}, one sign of the common kernel misses every outside cone, forcing the entire array to be a genuine facet. The same applies to the other array.
\end{proof}

\begin{cor}\label{S7_Prisms:num7}\label{S7_Prisms:all}
For $A,Y$ of Lemma~\ref{S7_Prisms:const}, every prism facet $B+I$ of $Y$ gives a genuine product $A+B+I$.
\end{cor}
\begin{proof}
Suppose this product missing. At the triangular end $B$, the prism facet in $Y$ is adjacent to a tetrahedral facet over $B$. Its product with $A$ is genuine and supported by Lemma~\ref{S7_Prisms:const}. Telescope at $A+B$. The two facets of $Y$ through $B$ exhaust the possible terms retaining $A$, so another supported term retains $B$ and extends $A$ to a three-cell in $Y_B$. That layer contains $A+I$ on sites. By Lemma~\ref{S7_Prisms:shapes} it is a prism, a pyramid over the prism or a tetrahedral prism. In all cases the only prism containing $A$ as a triangle face is $A+I$ itself. Thus the new supported term extends $A$ to an ordinary three-cell and $Y_B$ has order four. Lemma~\ref{S7_Prisms:const} applies to $B$ as well, giving every product required in Lemma~\ref{S7_Prisms:cross}. Its conclusion gives $A+Y$, contradicting the absence of its prism ridge.
\end{proof}

\subsection{Elimination of the prism layers}\label{S7_Prisms:ss5}
For $A,Y$ of Lemma~\ref{S7_Prisms:const}, let $\alpha$ be the common nonzero coefficient. On the aligned layer take the artificial signed chains
\[
                       Z=\alpha\partial[Y],\qquad W_q=\alpha[Y]
\]
for every available $q$. Their required supports are genuine by Lemma~\ref{S7_Prisms:const} and Corollary~\ref{S7_Prisms:all}. In particular one does not need the actual changes on prism ridges in order to use these chains.

The section argument \S\ref{S7_Arrays:ss5} now gives a pure facet $A+Y$. We specify the applicability here. On the spherical link cut by the step hyperplane of $q$, use the nonnegative half-section favoring $q$ over the third entry of $A$. The indicated changes on edges of $A+T$ and $q+Y$ define a potential. The polygon identities are $\partial W_q=Z$ on $q+T$ and $\partial Z=0$ on $A+R$, $R$ a two-face of $Y$. These identities hold also when $T$ is a prism or $R$ a square, since the local product fans give exactly these rays in the half-section irrespective of the numbers of classes. The other ray at $A+T$ goes strictly into the opposite half. Contractibility and connectedness within each nonaligned intermediate tile are as in \S\ref{Triangular_Sections:ss3}.

On the equatorial graph of $A+T$ the edge changes agree for all chosen sides. Their sum on any path between vertices with nonaligned sites is zero. For all three sides this is Lemmas \ref{Triangular_Sections:num5} and \ref{Triangular_Sections:num6}. With two sides all nonaligned groups are singletons and pairs on the third side by the opposite-height sums, and \S\ref{GlobalExt_TwoSides:ss2} applies as explained in \S\ref{S7_Arrays:ss5}. In particular every equatorial edge with only aligned sites is an original link edge of a genuine $A+T$ by the separated-cones argument \S\ref{Triangular_Sections:ss6}, and all such edges have their common prescribed change, including the prism cases. Every other equatorial edge has a nonaligned group persisting to its endpoints, so both changes on the equatorial subdivision vanish there. These are precisely the checks needed to synchronize the two potentials. Since the prescribed changes on the original graph are nonzero, some endpoint has only aligned rows. The corresponding pure facet has to be $A+Y$, by the same separated-cones argument and the order of $Y$.

We can now adjust the scaling on $A+Y$ by one constant on its $A$ factor to cancel all $d(T)$ for the ordinary facets. The product boundary orientations in Lemma~\ref{S7_Prisms:const} ensure that the effect is the same at each such facet. Include each contributing triangle layer up to translation once, using the original scaling choices in all preceding arguments. These adjustments may be added simultaneously. The only ordinary two-active ridges affected are those with the indicated triangle factor, determined intrinsically by the two classes of different orders. The side products $q+Y$ have just one active class. Hence all ordinary terms with a prism in the corresponding triangle layer vanish, and no other ordinary terms change.

No prism ridge $A+B+I$ can be supported after these changes. At $A+B$ every contributing ridge must retain $A$ or $B$. Each layer contains the corresponding prism, so all ordinary contributions have been canceled or were already zero. There is also no other supported prism through $A+B$. To justify this last assertion even for layers with no original ordinary support, observe that a prism still supported has either had a scaling adjustment or was originally supported. In the first case one of the two triangle layers is of the type in Lemma~\ref{S7_Prisms:const}. In the second case Lemma~\ref{S7_Prisms:shapes} applies to both layers by the original support. In either case use that layer, say $Y_A$. Any other prism through $A+B$ would also be a product $A+B+J$ for an interval $J$, by the intrinsic two triangle factors of the four-face. It would give a second prism facet of the layer through $B$, or a second prism in a layer of order three, both impossible by Lemma~\ref{S7_Prisms:shapes}. Thus the single remaining contribution vanishes by telescoping.

If any support asserted impossible in Theorem~\ref{S7_Prisms:main} was present originally, the total support has strictly decreased with no new supported ridges, so $(*)$ remains valid. This contradiction proves the theorem. \hfill$\square$

\section{A reduction to two three-cell factors}\label{sec:S7_Crossings}
\noindent Assume $P$ is indecomposable and has no free direction. Suppose every six-facet of $D$ admits a scaling.

For a set $C$ of sites write $Y_C=\{z:z+C\subseteq D\}$, with the inclusion taken on sites. Such a layer when nonempty is a translated dual face. An array requires all indicated sums on sites, with actual factors up to translation. A genuine product requires the product incidences as a face as well. Call a three-cell ordinary if it is a tetrahedron, octahedron or square pyramid.

\begin{thm}\label{S7_Crossings:num1}\label{S7_Crossings:main}
If $D$ has no scaling, then for \emph{every} choice of its scalings on the six-dimensional facets some supported ridge $A+T$, with $A$ a triangle and $T$ ordinary, satisfies
\[
                  Y_A=T,\qquad Y_T=U
\]
where $U$ is an ordinary three-cell containing $A$. In particular $U+T$ is an array, and at least one of $U,T$ is a tetrahedron.
\end{thm}

We use Section~\ref{sec:S7_Arrays} and Section~\ref{sec:S7_Prisms}. The new observation is that even when an ordinary product has a competitor on an available side, the defect in the side equation is isolated in its layer. Its boundary vanishes at a triangular face, forcing the defect to be zero.

\subsection{The layers of a supported ridge}\label{S7_Crossings:ss1}
Suppose some scaling assignment has no such supported ridge. This means that whenever a supported $A+T$ lies in an array $U+T$ of two ordinary three-cells with $A$ a facet of $U$, one must have $Y_A$ strictly larger than $T$. This is condition $(*)$ of Section~\ref{sec:S7_Prisms}. Indeed Lemma~\ref{S7_Prisms:columns} gives $Y_T=U$ in this situation. Choose scalings minimizing the number of supported ridges among the assignments satisfying $(*)$. By Theorem \ref{S7_Prisms:num1} any supported ridge has the form $A+V$ with $V$ ordinary and $Y=Y_A$ containing no prism. If there are no supported ridges, $D$ has a scaling by Theorem \ref{Torus_Relations:num4}. Fix one such supported $A+V$.

Write $E_C=\lin(C-C)$, $L_C=\Z(C-C)$, and use brackets for parities modulo $2\Lambda$. Use $n_e(e)=1$ for a directed edge step $e$. Its strip on any cell with an edge $a,a+e$ is $0\le n_e(z-a)\le1$ with pairing forced at equality. In particular a repeated step has covector annihilating the translation. Pairs with equal difference parity have translated contacts and translated contact duals by the relative interior property of the midpoints. Every step parity thus forces the actual displacement up to sign, and sites in one dual cell have distinct parities.

The conclusions of Lemmas \ref{S7_Arrays:num2}--\ref{S7_Arrays:num4} apply to $Y$. We check exactly why.
\begin{enumerate}
\item Its site rank is at most four by Theorem \ref{S7_Layers:num1}. That result applies with the restricted minimality here, as the correction in its proof only removes supported ridges. Rank three would imply $Y=V$ by the primitive extension over the genuine $A+V$ in \S\ref{GlobalExt_RankSeven:ss1}. In that event $Y_V=A$. Indeed a larger layer would be a three-cell by Lemma \ref{S7_Prisms:num2}, ordinary in contradiction to $(*)$, or a prism on $A$ giving $V+I$ in $Y$ for an interval $I$ transverse to $V$. The four-triangle argument of Lemma \ref{S7_Arrays:num2} now applies. It only uses $Y=V$, $Y_V=A$ and ordinary $V$. Thus rank three is impossible.
\item As in Lemma \ref{S7_Arrays:num3}, the order of $Y$ is four or five, with order five possible only for a simplex with six entries. The argument uses the primitive extension, the scaling on $Y$, and the pair parities of $V$. In order four $[Y-Y]$ cannot fill $[L_Y]$. Otherwise $[A-A]+[Y-Y]$ is a whole binary hyperplane, and ambient steps of its parities belong to one of the two factors by the exchanged midpoint argument. Their normals annihilate a common nonzero direction, free by \cite[Lemma 2.14]{G}. In particular a cube is impossible. Since there is no prism, every three-face is ordinary and every four-face has just one class.
\item The lattice $L_A\oplus L_Y$ is saturated of rank six. Write $\eta$ for a primitive height over it. Its zero sites are precisely $A+Y$ by the triangle strip test. The absolute heights of all further sites are at most three. If any exceeds one, $Y$ is a four-simplex. These are the determinant tests over the original $A+V$ in Lemma \ref{S7_Arrays:num4}. The triangle projection argument in that lemma also shows that at least one side of $A$ is available.
\end{enumerate}

Recall that the triangle step groups are translates of $A$, reflected triangles, pairs on a single side, and singletons, by the triangle hexagon \S\ref{Triangular_Sections:ss4}. An available side has no two-element group on that side outside $A+Y$. Genuine interval products containing an aligned pair cannot contain a reflected pair, by the third matched sum at their contact midpoint, as in \S\ref{S7_Arrays:ss3}.

\subsection{Triangles at an extra three-cell factor}\label{S7_Crossings:ss2}
Let $T$ be any three-face of $Y$. Suppose some product $A'+T$ is genuine, with $A'$ a triangle different from $A$ sharing a placed side $q$ with $A$. In this section even availability is unnecessary. By Lemma \ref{S7_Prisms:num2}, $U=Y_T$ is an ordinary three-cell containing both triangles, since no two triangles of a prism share a side. Also $L_U\oplus L_T$ is saturated of rank six and all sites outside the array $U+T$ have absolute height one over it. Denote a signed choice of this height by $\lambda$. Put $X=Y\setminus T$, which is nonempty. Take $0\in q,T$, translating the configuration as necessary. Every $v\in X$ lies outside $U+T$. Indeed any translate of $A$ inside this array is in an original column, since no ordinary three-cell contains two translates of the same triangular facet. This last fact follows from the three-cell list, including the opposite, reflected facets of an octahedron. Thus $|\lambda(v)|=1$, and $L_T+\Z v=L_Y$ since $L_T$ is saturated and $Y$ has rank four. In particular the entries of $X$ lie in one further binary coset modulo $[L_T]$.

\begin{lem}\label{S7_Crossings:num2}\label{S7_Crossings:triangle}
For every triangular facet $B$ of $T$, no translate of $B$ lies in $X$.
\end{lem}
\begin{proof}
For $|X|\le2$ there is nothing to prove. Otherwise $Y$ has order four and $[Y-Y]$ misses a parity. Use that $[L_T]$ has eight elements. For an octahedron the six entries of $T$ and three of $X$ already give all eight cross differences, and differences in $T$ give all eight horizontal ones. For a square pyramid the five entries of $T$ again give all horizontal differences. Missing a cross difference demands that the three or more entries of $X$ be precisely the complement of a translate of $[T]$. In square and apex coordinates these three entries are in a single coset of the base plane. No triangle of the pyramid has this difference plane since every triangle uses the apex.

Suppose $T$ a tetrahedron and $B$ translates into $X$. The only omitted horizontal difference parity of $T$ is the sum $\kappa$ of its four entries. With $|X|>4$, both $[X-X]$ and $[X-T]$ fill their cosets. With $|X|=4$, $[X-X]$ must omit $\kappa$. Indeed if the cross differences are incomplete, $[X]$ is the complement of a translate of $[T]$. This complement itself is a translate of $[T]$ by the omission $\kappa$ in a binary three-space, and has the same differences. If cross differences are complete then the horizontal omission gives the assertion directly.

Thus with four entries all pair differences of $X$ are actual tetrahedral edge steps, by parity matching. It follows that $X$ is a translate of $T$ in the presence of the specified triangle. To see this in tetrahedral affine coordinates, translate one entry of that triangle to zero. Two entries are $e_1-e_0,e_2-e_0$ in the standard unit coordinates. The last entry is another root $e_i-e_j$ differing by roots from both of these. It must have $j=0$ and $i=3$.

In both remaining cases a prism occurs. In the polytope obtained from the scaling on $Y$ the two translated triangles give positively homothetic triangles in parallel planes by uniqueness of their triangle scalings. If $X$ consists of just that triangle, these six points affinely span a three-space by the full dimension four of the polytope obtained from the scaling, since just one vertex remains. They form a prism facet. If $X$ is the translate of $T$, the two tetrahedra likewise give positively homothetic values in parallel three-spaces since each tetrahedron has one class. The convex hull has prism facets on corresponding triangles, by extending their common exposing functional to give equal levels on the two triangles. This contradicts the absence of prisms and proves the lemma.
\end{proof}

\begin{lem}\label{S7_Crossings:num3}\label{S7_Crossings:isolation}
For every triangular facet $B$ of $T$ one has $Y_B=U$. If $T'\ne T$ is any three-face in $Y$ through $B$, then $Y_{T'}=A$.
\end{lem}
\begin{proof}
Suppose a translate $y+B$ is outside the array $U+T$, using the original positions of $B$ in $T$. Choose $v\in X$. A pair of the form $y+b,v+a$ for $b\in B$, $a\in A$ matches in parity a difference of the genuine $A'+T$. Indeed the initial difference lies modulo two in $[L_U]+[L_T]$ by the two heights of absolute value one. The binary triangle planes of $A$ and $A'$ span $[L_U]$. In a tetrahedron this is immediate. In a pyramid take the apex and three consecutive square entries, and in an octahedron the four entries are two shared signed axes and the opposite choices on the third axis, giving an affine basis of the even-sum lattice. Thus varying $a$ puts the $U$ component in the triangle difference plane of $A'$. Varying $b$ avoids the sole possible omission among $T$ differences.

In the translated contact dual take a path from $v+a$ to $y+b$. It uses only steps of $A'$ and $T$. Starting instead at $v$, perform just the $T$ steps in their order. This is possible since the $T$ covectors annihilate all displacements in $U$, so the strip equalities needed at each step are unchanged. The same steps work starting at $v+a_0$ for every $a_0\in A$. Thus the new endpoint is in $Y$ and still has $\lambda(v)$ as its height. Its strip levels for all $T$ steps coincide with those at $y+b$, so the two other entries of the translated $B$ occur from this endpoint, again simultaneously over all of $A$. This gives a translate of $B$ in $X$, contrary to Lemma~\ref{S7_Crossings:triangle}. A translate of $B$ with $\lambda=0$ is necessarily in the old array, and within $T$ it can only be $B$ itself. This proves $Y_B=U$.

For $T'$ through $B$, its layer is contained in $U$. If some $u\in U\setminus A$ belonged to it, choose $v\in T'\setminus T$. Both $u+v$ and $a+v$ are sites for any $a\in A$. Choose $a$ adjacent to $u$ in $U$, possible by the three-cell list. The edge $u-a$ therefore repeats under translation by $v$. Its covector and the triangle covectors of $A$ annihilate $v$. They span the step covectors of $U$, since the triangle and the step out of its plane span $E_U$ and the three-cell scaling supplies an invertible map to the covector span. Thus the projection onto $U$ along the common kernel of its normals is zero on $v$. The lattice generated by $L_U,L_T,v$ is all of $\Lambda$ since $|\lambda(v)|=1$. The integral projection therefore splits $P$ by \S\ref{GlobalExt_Height:ss3}, contrary to the hypothesis.
\end{proof}

\subsection{The side equations}\label{S7_Crossings:ss3}
Use the oriented chains of \S\ref{S7_Arrays:ss4}. For clarity, orient the boundary of $D$ coherently and orient $A$ and its boundary sides $q$. Give the cells of $Y$ arbitrary orientations. On a ridge $G$ with the indicated product orientation write $b(G)$ for the signed incidence sum of the two scalings. For each available $q$ form
\[
 Z=\sum_{A+T}\big(b(A+T)_T-b(A+T)_A\big)[T],\quad
 W_q=\sum_{q+R}\big(b(q+R)_R-b(q+R)_q\big)[R].
\]
The sums are over genuine products with $T,R$ of orders three and four in $Y$. The chains have dimensions three and four.

\begin{lem}\label{S7_Crossings:num4}\label{S7_Crossings:side}
For each available side, $\partial W_q=Z$.
\end{lem}
\begin{proof}
Write $C=Z-\partial W_q$. At any nonzero term $T$ of $C$, $q+T$ is genuine. Telescope the signed change on a triangle edge of $T$ less the change on $q$. The terms counted in $C$ give their usual incidences $+1$ for $A+T$ and $-[R:T]$ for $q+R$. A contribution in which the interval class is inactive necessarily has the form $q+R$ by interval splitting. All pairs are aligned by availability and the reflected-pair exclusion, so $R$ lies in $Y$. A remaining nonzero contribution has two active classes. By the product facet list applied to the ordinary $T$ it must be a triangle times $T$ through $q+T$. Hence there is a supported $A'+T$ with $A'\ne A$ sharing $q$.

Take a triangular facet $B$ of $T$. By Lemma~\ref{S7_Crossings:isolation}, all three-faces $T'\ne T$ of $Y$ through $B$ have layer $A$. In particular none can have nonzero coefficient in $C$. On the other hand $(\partial Z)_B=0$. This is automatic if no summand meets $B$. Otherwise telescope at the genuine $A+B$, comparing the two triangle classes. Every contributing ridge is a genuine product retaining one of the two triangles. Those retaining $A$ are precisely the terms counted by $\partial Z$ there, since the product incidence has sign $(-1)^2$ on the second factor. The others must have the form $U+B$ by $Y_B=U$. This product cannot be supported by $(*)$ applied to $T+U$ with triangle $B$ and ordinary three-cells $T,U$. Thus $(\partial C)_B=(\partial Z)_B=0$. Since $T$ is the only possible term there, its coefficient vanishes after all.
\end{proof}

\subsection{A height bound on two simultaneous extensions}\label{S7_Crossings:ss4}
We require the following estimate only for the additional fillings with unavailable sides. It allows $Y_A$ to have a large exterior height.

\begin{lem}\label{S7_Crossings:num5}\label{S7_Crossings:bound}
Let $q=\{0,e\}$ be any side of $A=\{0,e,a\}$, and let $A'=\{0,e,u\}$ give a supported $A'+T$ with $T$ a three-face of $Y$ as in \S\ref{S7_Crossings:ss2}. For any $x\in Y_{A'}\setminus T$ one has $|\eta(x)|=1$.
\end{lem}
\begin{proof}
Take $0\in T$ and $v\in Y\setminus T$. Recall $U=Y_T$ and $|\lambda(v)|=1$. Also $|\lambda(x)|=1$ since a translate of $A'$ in the array $U+T$ must be in its original position in $U$. Put $\epsilon=\lambda(x)/\lambda(v)$. Then $x-\epsilon v$ belongs to $L_U\oplus L_T$. The three entries $e,a,u$ give a lattice basis of $L_U$ by the list used in Lemma~\ref{S7_Crossings:isolation}. Together with $L_T$ and $v$ they generate $\Lambda$. Thus $\eta$ up to sign is the coefficient of $u$ in this basis, and we must bound that coefficient in the projection of $x-\epsilon v$ to $E_U$ along the common kernel of its step covectors.

Normalize the symmetric form on $E_U$ from a scaling on $U$ so $e\cdot e=1$. Here each directed step has its normal represented up to positive scale by inner product with the step. This follows from the scaling map on ordinary three-cells \S\ref{GlobalExt_Height:ss1}. The form is nondegenerate and positive definite on the two triangle planes, which is all the positivity required. Put
\[
  a_0=a-(a\cdot e)e,\quad u_0=u-(u\cdot e)e,\qquad
  r=\frac{a_0\cdot u_0}{a_0\cdot a_0},\qquad
  s=\frac{a_0\cdot u_0}{u_0\cdot u_0}.
\]
Thus $r$ is the $a$-coordinate of the triangle projection of $u$ onto $A$, and $s$ is the $u$-coordinate of $a$ on $A'$.

Let $t$ be the $a$-coordinate of $x$ on $A$ and $t'$ the $u$-coordinate of $v$ on $A'$. The translated pairs $x+q$ and $v+q$ show
\[
          0<t\le 2h_a<1,\qquad 0<t'\le2h'_u<1
\]
by the hexagon description, where $h,h'$ are the circumcenters. At zero the projected start of the pair would be zero. For instance $x$ would then be annihilated by the $A$ covectors as well as those of $A'$, hence by all of $U$. Since $|\lambda(x)|=1$, this yields the excluded integral projection on $U$. Likewise for $v$.

The lower strip bound for $u$ on $A$ is $r\ge 2h_a-1$, and $x+u$ has $a$-coordinate $t+r\le1$. Apply the same argument to $a,v+a$ on $A'$. Thus
\[
                             |r|\le1-t,\qquad |s|\le1-t'.
\]
The projections of $x,v$ into $E_U$ are perpendicular to $e$, so write their coordinates on $a_0,u_0$. The two triangle coordinates of $x$ are $t,0$, and those of $v$ are $0,t'$. The linear map to these coordinates has matrix
$\left(\begin{smallmatrix}1&r\\s&1\end{smallmatrix}\right)$.
Consequently the coefficient of $u$ in question is
\[
                \frac{-s t-\epsilon t'}{1-rs}.
\]
Its absolute numerator is at most $|s|t+t'\le1-|s|(1-t)\le1-|rs|$. This proves the bound. It is nonzero, since height zero would align $x+q$ on $A$ and contradict $t>0$.
\end{proof}

\subsection{Finishing the reduction}\label{S7_Crossings:ss5}
The chains of Lemma~\ref{S7_Crossings:side} satisfy the half-section comparison requirements of \S\ref{S7_Arrays:ss5}, including $\partial Z=0$. We verify the remaining issue of the artificial cone fillings there. They are used only when two sides are unavailable and no two-element group occurs at absolute height one. In this event $Y$ is a four-simplex, and Lemmas \ref{S7_Arrays:num4} and \ref{S7_Arrays:num5} apply, since the sign argument there requires all $A+T$ for tetrahedral facets of $Y$ to be genuine, which follows already from Lemma~\ref{S7_Crossings:side} on one available side since $Z\ne0$. There is one two-element group at each absolute height two and three, on different sides.

There is no reflected row in this event. To check it, write $s_i=1-2h_i$ for the three positive entries of sum one in the triangle notation and use barycentric unit entries $e_i$. A reflected row could only be at absolute height one by uniqueness at the other two magnitudes. Orient its height as $1$. Then its projected residue is $-s$ modulo integral coordinates. The pair at absolute height two with side opposite $i$ has residue $p(e_i-s)$, $0<p<1$. At height $2$ this would require $(2-p)s_j$ and $(2-p)s_k$ both positive integers, impossible for the other two indices $j,k$. At height $-2$ it requires $(2+p)s_j,(2+p)s_k$ positive integers. Thus both are one and $s_i=p/(2+p)$. A pair at height $3$ on side opposite $j$ with residue $q(e_j-s)$ would require $(3-q)s_i$ integral, though it is strictly between zero and one. At height $-3$ it would require $(3+q)s_k$ integral, though strictly between one and two. This proves the claim.

For either unavailable side $q$, no supported $A'+T$ can meet $A+T$ at $q+T$ with $A'\ne A$. Otherwise condition $(*)$ and Lemma~\ref{S7_Crossings:bound} would give a pair on $q$ outside the aligned array at absolute height one. This is impossible since there is neither a reflected row nor a two-element group at that height. Thus the artificial filling described in \S\ref{S7_Arrays:ss4} applies. In detail, the layer $Y_q$ has the five positions of $Y$ and a single extra position $w$. It is a five-simplex by its scaling and the proper face $Y$. If $q+Y$ occurs use a multiple of $[Y]$ with boundary $Z$. Otherwise telescoping at each $q+T$ forces the genuine $q+(T\cup\{w\})$, as this is the only other possible interval product besides $q+Y$ and the competing triangle was excluded. Coning $Z$ to $w$ gives the desired filling.

For clarity, the remaining argument from \S\ref{S7_Arrays:ss5} uses no restrictions on other product ridges. The half-section potentials have the prescribed differences on the graph of genuine $A+T$. Their polygon checks are exactly the filling equations and $\partial Z=0$. Nonaligned intermediate cells have constant potential, since the filling uses interval products and every indicated triangle product has aligned rows. With all sides available, or the additional cone fillings, the common-side comparison applies. With one unavailable side one synchronizes the other two on their common equator. With two unavailable sides and a pair at absolute height one the strict comparison on the remaining side is the last inequality of that argument, using the signed heights already established. Hence the sum on a path of the graph between vertices having any nonaligned site vanishes. Subtract the common value at such vertices on each component. Pure vertices are facets $A+C$ with $C$ a four-face of $Y$. The correction to the $A$ log scales there cancels $Z$. Each $C$ has just one class, so the other ridges of these facets have only one active class. No new supported ridge has been introduced. Thus $(*)$ still holds, contrary to restricted minimality. This proves the first assertion of Theorem~\ref{S7_Crossings:main}.

For its last assertion, the array $U+T$ given by failure of $(*)$ generates a saturated rank-six lattice by Lemma \ref{S7_Prisms:num2}. If both ordinary three-cells were nontetrahedral, their differences would fill the whole horizontal parity hyperplane. The same argument as in \S\ref{S7_Crossings:ss1} makes the common kernel of their covectors a free direction, a contradiction. \hfill$\square$

\section{A tetrahedron and a square pyramid}\label{sec:L7_SquarePyramid}
\noindent Let $o$ be the vertex dual to $D$ and assume scalings on its six-facets.

\begin{thm}\label{L7_SquarePyramid:num1}\label{L7_SquarePyramid:main}
Let $U$ be a tetrahedron and $V$ a square pyramid among the dual three-faces, with $0$ in $U$ and in the base of $V$. Suppose the following conditions hold.
\begin{enumerate}
\item All sites of $U+V$ occur in $D$. For every triangular facet $A$ of $U$ and $B$ of $V$, the products $A+V$ and $U+B$ are genuine.
\item At least one $A+V$ is supported. For this $A$ the only translations placing it in $D$ have translation vector in $V$.
\item For every triangular facet $B$ of $V$, the only translations placing it in $D$ have translation vector in $U$.
\item For $E=\lin(U+V)$, every site outside the array has height $1$ or $-1$ under a primitive integral functional vanishing on $E$.
\end{enumerate}
Then $U+V$ is genuine. If the translation condition of part 2 holds for every $A$, the configuration cannot occur for scalings minimizing the number of supported five-faces.
\end{thm}

The height assumption follows also from the determinant test of Lemma \ref{S7_Layers:num2} when its hypotheses hold, as explained below. No assumption concerning the realization of the full dual cell by the convex hull of its sites is made.

\subsection{Exterior components}\label{L7_SquarePyramid:ss1}
Call the sites of $U+V$ old and the others exterior. A direction retains a site $x$ if it belongs to the tangent cone of $P+x$ at $o$. These cones form a complete pointed fan. For a step $e$ to a facet neighbor let $n_e$ be the directed facet covector normalized by $n_e(e)=1$. If the step starts at $a$, every site $w$ satisfies
\begin{equation}\label{L7_SquarePyramid:strip}
                  0\le n_e(w-a)\le1 .
\end{equation}
The extreme levels give the partners $w+e$ and $w-e$ respectively by facet pairing. Repetition annihilates the translation of the step. For a direction annihilating $n_e$, retention of either site of a step implies retention of the other.

Use the array and contact observations of \S\ref{L7_RankSix:ss1}. Every actual face meeting the array meets it on a subarray of faces of the factors. Indeed a direction retaining just that actual face tests the two factor fans by the repeated step inequalities. Starting at any retained old site, all sites of the resulting subarray are retained by propagation across tight edges. If a face consists just of a subarray, its fan is the product fan. No edge can change both entries because of the other pair with the same midpoint, and the edge normals of the two factors span independent spaces, as recalled below.

Write $E_U=\lin U$, $E_V=\lin V$, and let $\rho_U,\rho_V$ project to these spaces along the common kernels of the respective systems of step normals. Each system has rank three and detects its own three-dimensional site span \S\ref{L7_RankSix:ss3}. The sites and normals of either factor annihilate the opposite system by repetition. Thus $E=E_U\oplus E_V$ has dimension six and
\[
             \rho=(\rho_U,\rho_V):\R^7\longrightarrow E_U\oplus E_V
\]
has a one-dimensional kernel. Choose a generator $d$ of this kernel.

Use $[\,\cdot\,]$ for parity reduction modulo $2\Lambda$, and write $L_W=\Z(W-W)$ for a site set $W$. We have
\begin{equation}\label{L7_SquarePyramid:sat}
                \Lambda\cap E=L_U\oplus L_V.
\end{equation}
In fact choose a triangular facet $A_0$ of $U$ through zero and let $u_0$ be the omitted vertex. The lattice $L_{A_0}+L_V$ is saturated by Lemma \ref{L7_RankSix:num2}. Its parity span is covered by differences of $A_0+V$. The triangle supplies its full plane, and in the pyramid the square differences supply the horizontal plane while the four apex steps supply its other coset. Equal difference parities give lattice translates of the two contacts and their duals, since the midpoints are in the relative interiors of the contacts. Thus $[u_0]$ cannot belong to that parity span. The contact of $0,u_0$ would otherwise translate into the genuine product $A_0+V$, impossible in site span. Primitivity of $u_0$ modulo this lattice, by the same lemma, gives \eqref{L7_SquarePyramid:sat}.

Let $H=[L_U]\oplus[L_V]$ and use the corresponding two coordinates on $H$. In the first coordinate every parity except
\[
                         k=\sum_{u\in U}[u]
\]
is a difference within some triangular facet of $U$. Thus any pair of sites with difference parity in $H$ and first coordinate other than $k$ is connected by steps of $U,V$. Indeed its contact dual translates into some genuine $A+V$, whose faces have only these steps, and the contact dual has connected graph. These steps never go from an old to an exterior site. A translated copy of the relevant factor through the old site is a genuine face, and a direction retaining just that copy annihilates the step normal.

It follows also that no exterior site has parity in $H$. Otherwise comparison with a suitable $u\in U$ would connect it to the old sites. Thus exterior heights are odd. For an exterior site $t$ the determinant of $u_0,t$ over $L_{A_0}+L_V$ is the absolute height by \eqref{L7_SquarePyramid:sat}. If using Lemma \ref{S7_Layers:num2}, that test excludes all heights of magnitude at least three since $V$ is a pyramid.

Suppose from now on that $U+V$ is not genuine. Each of $d,-d$ must retain an exterior site. Otherwise it retains just the whole old array by propagation, which would be a genuine product. Connect exterior sites by steps of $U,V$. Retention at each sign propagates throughout each component, so the two signs meet different components by pointedness. Every exterior difference has parity in $H$. Differences across components must have first parity $k$ by the preceding test. There are therefore exactly two components $X,Y$, with constant first parity within each, and no exterior $U$ steps. Label the components so that $d$ retains all of $X$ and $-d$ all of $Y$.

Within either component all pair differences are actual differences in $V-V$, by the contact test in $V$ alone. Thus the height is constant in each component. A square diagonal in the component requires both other corners, by the translated contact.

\begin{lem}\label{L7_SquarePyramid:num2}\label{L7_SquarePyramid:lift}
For $x\in X$, $y\in Y$, put $l=(x+y)/2-o$. If $\rho(l)\ne0$, then $\rho_V(l)$ cannot favor the apex of $V$, allowing ties. Here favoring a site means lying in its closed cone in the factor fan. If $U+R$ is genuine for the base square $R$ of $V$, then $\rho(l)=0$ for every such pair, which is impossible.
\end{lem}
\begin{proof}
The direction $l$ retains both $x$ and $y$ by the midpoint contact. Thus its entire fiber $l+\R d$ is covered by the cones of $x,y$, using $d$ at $x$ and $-d$ at $y$.

Choose a site $u$ favored by $\rho_U(l)$ and $v$ favored by $\rho_V(l)$. Initially choose the apex for $v$. The two vector components are nonnegative combinations of the factor rays for facets through $u$ and $v$, respectively. This is the usual normal fan description from the polytope obtained from the scaling \cite[Lemma 7.2]{I}. Each such ray, with zero in the other coordinate, has a lift retaining exactly the corresponding product $A+V$ or $U+B$, since the relevant facets are triangular. Indeed take a direction retaining just the genuine face. Its projection lies on that ray by the factor inequalities, and is nonzero by propagation in the old array. Positive rescaling now gives the required lift.

When $\rho(l)\ne0$, add these lifted directions with the indicated weights. The sum retains $u+v$ by convexity. It retains no exterior site, since intersection with the cone of an exterior site is a face of the cone of $u+v$ and would require every positive summand to retain that exterior site. This contradicts coverage of the fiber.

If $U+R$ is genuine this proof works for every $v$, so $\rho(l)=0$. As $l$ retains both $x,y$, pointedness forces $l=0$. Thus both components are singletons exchanged by inversion at $o$, an inversion preserving the tiling since $2o=x+y\in\Lambda$. It would preserve the old array too, contradicting its projection to the tetrahedron.
\end{proof}

\subsection{Testing the two base directions}\label{L7_SquarePyramid:ss2}
Write
\[
                V=R\cup\{h\},\qquad R=\{0,f,g,f+g\}.
\]
Call a component reflected if it is a translate of $-V$.

\begin{lem}\label{L7_SquarePyramid:num3}\label{L7_SquarePyramid:usable}
Each of $f,g$ occurs as a step in a component that is not reflected.
\end{lem}
\begin{proof}
Choose $A$ as in hypothesis 2. The four-face $A+R$ is genuine in $A+V$. Around this four-face telescope the changes of log scale on an edge of $A$ minus those on an edge of label $f$. The term from $A+V$ is nonzero because $V$ has one active class. Hence some other five-face $G$ containing $A+R$ also contributes.

If the $f$ class in $G$ is active, there are two distinct active classes. By \cite[Theorem 7.1]{I} the face is a product of a triangle and an active three-factor, or of two triangles and an interval. The class of $A$ must be a triangle factor. Otherwise $A$ is in an active three-factor, and $f$ is in the other, triangular factor. In the facet $A+R$ of $G$ this latter factor can contribute only a side, so the full three-factor would occur and would have to be a triangular prism. That has two classes, a contradiction. To see the prism incidence directly, the facet of the product is the three-factor times a side, with the side in direction $f$. Removing this side from $A+R$ leaves the product of $A$ and a side of direction $g$.

Consequently all sites of $G$ occur in translations of $A$ and hence are old. The only old five-faces through $A+R$ are $A+V$ and $U+R$, by the subarray rule. The second is excluded by Lemma~\ref{L7_SquarePyramid:lift}, and the first differs from $G$.

Thus the $f$ class is an interval factor in $G$ by \cite[Theorem 7.1]{I}. All its sites are paired in direction $f$, and again $G$ cannot consist just of old sites. A reflected component $p-V$ cannot supply such a pair. For any site $p-b$ in that pair, $b\in R$, the old site $a+b$ for $a\in A$ gives sum $p+a$, also realized by $p-h,a+h$. The midpoint contact puts both these latter sites in $G$. But $a+h$ is strictly intermediate on the $f$ strip, impossible in the interval product. Strictness follows since pairing in an extreme level would give an $f$ step at the apex within $V$. This proves the assertion for $f$, and the other direction is identical.
\end{proof}

If both labels occur in one component, this component contains a translate of $R$. Indeed take levels by the coefficient of $h$ in differences in $V-V$. There are at most two levels, consecutive when distinct. On the same level, horizontal integral coordinates each have range at most one. Thus pairs on both labels there force the whole square, by diagonal completion. If the pairs are on different levels, both members of the lower pair differ from any upper site by apex steps, the upper site minus each lower member being $h-b$ for a base corner $b$. This gives a translated triangular facet of $V$ outside the array, excluded by hypothesis 3.

More generally a component containing a square is either that square alone or reflected. The square fills its level, and no upper site is possible by the same triangle test. Any lower site must be the common translated negative apex beneath the four square positions, by the differences $h-b$.

\subsection{Projection to the pyramid}\label{L7_SquarePyramid:ss3}
On $E_V$ let $Q$ be the symmetric form given by a scaling on $V$. In detail, its integrated increments at the sites, starting at zero, give a linear map to the covectors restricted to $E_V$, by \cite[Lemma 7.2]{I} and the full ranks on this factor. The form is symmetric and
\[
                n_e(w)=\frac{Q(e,\rho_V w)}{Q(e,e)}
\]
for each step $e$ of $V$, with $Q(e,e)>0$. Repetition gives $Q(f,g)=0$. Use the quantities
\[
\begin{gathered}
 F=Q(f,f),\qquad G=Q(g,g),\qquad
 \alpha=n_f(h),\quad \beta=n_g(h),\qquad
 z=h-\alpha f-\beta g,\\
 C=Q(z,z),\qquad a=F\alpha(1-\alpha),\qquad b=G\beta(1-\beta).
\end{gathered}
\]
Here $0<\alpha,\beta<1$ by strict intermediacy at the apex. Also $C>a+b>0$, since $n_h(f+g)<1$. Equality in that strip would give the step from $f+g-h$ to $f+g$ within $V$. In particular $Q$ is positive definite.

For a site $w$ write $\rho_V w=r f+s g+\tau z$. The base strips give $0\le r,s\le1$. For $i,j\in\{0,1\}$ the strips of the four apex steps give
\begin{equation}\label{L7_SquarePyramid:four}
  0\le C\tau+F(\alpha-i)(r-i)+G(\beta-j)(s-j)
       \le C+F(\alpha-i)^2+G(\beta-j)^2 .
\end{equation}
In particular $\tau\le1$, since the upper bound for $C\tau$ is the minimum over $i,j$ of
\[
             C+F(\alpha-i)(\alpha-r)+G(\beta-j)(\beta-s).
\]
Equality at $\tau=1$ requires $r=\alpha,s=\beta$ and pairing on all apex steps, giving a translated pyramid. Thus $\tau<1$ on exterior sites. The lower bound gives
\[
         C\tau\ge -F\min\{\alpha r,(1-\alpha)(1-r)\}
                    -G\min\{\beta s,(1-\beta)(1-s)\}\ge -a-b .
\]

The following sharpenings will be used for exterior sites.
\begin{enumerate}
\item With an $f$ partner one has $r\in\{0,1\}$, so
\[
                            -b\le C\tau<C-a.
\]
Indeed equality on the right would require $s=\beta$, with the upper bound in \eqref{L7_SquarePyramid:four} tight for one $i$ and both $j$. The two forced partners give an exterior translated triangular facet of $V$ with $w$ as apex. With a $g$ partner the bounds are $-a\le C\tau<C-b$.
\item With $r,s$ both integral, both partners and the full square occur by \eqref{L7_SquarePyramid:strip}. Then
\[
                             0<C\tau\le C-a-b .
\]
The lower equality would pair this site, at its base corner, to a translated apex by the corresponding lower equality in \eqref{L7_SquarePyramid:four}, again giving a forbidden triangular facet. Upper equality pairs it to a lower vertex by the strip with opposite base corner, so the component is reflected. Conversely a reflected component attains this upper equality at all four square sites. Indeed each of those sites has a partner one level below, where $C\tau\ge-a-b$.
\end{enumerate}

\subsection{The signed heights}\label{L7_SquarePyramid:ss4}
By Lemma~\ref{L7_SquarePyramid:usable} and the shape of a component, we can choose $x\in X$, $y\in Y$, relabeling components if necessary, in one of the following ways.
\begin{enumerate}
\item The component $X$ is a square alone and $x$ is its corner with $r_x=s_x=0$. Take any $y$ in $Y$.
\item The site $x$ has an $f$ partner and $r_x=0$, while $y$ has a $g$ partner and $s_y=0$.
\end{enumerate}
Here the subscripts refer to the coordinates in the pyramid projection.

Suppose first that the heights are opposite. Then $x+y\in L_U\oplus L_V$ by \eqref{L7_SquarePyramid:sat}, so
\[
                           c=\tau_x+\tau_y\in\Z .
\]
The bounds for the two choices give $-1<c<2$, since $a+b<C$. For $c=0$ the sums of the $r$ and $s$ coordinates are integers, forcing both sites to be square corners. Their $\tau$ coordinates are positive, a contradiction. For $c=1$ we have
\[
                     \rho_V(x+y)=h+b_0\qquad(b_0\in R)
\]
because the horizontal sums are in $[0,2]$ and congruent to $\alpha,\beta$ modulo one. For each $b'\in R$ one has $n_{h-b'}(h+b'-2o)=0$ by the corresponding wall. Hence
\[
              2n_{h-b'}(l)=n_{h-b'}(b_0-b')\ge0,
                    \qquad l=(x+y)/2-o .
\]
The sign follows from the horizontal coefficients $\alpha-i,\beta-j$ for $b'=if+jg$, and is strict for $b'\ne b_0$. Thus the projected direction is nonzero and favors the apex, contrary to Lemma~\ref{L7_SquarePyramid:lift}.

Now the heights are equal. Then $x-y\in L_U\oplus L_V$, so $c=\tau_x-\tau_y$ is integral. In the second choice the strict paired bounds give $-1<c<1$. In the first choice the strict positive lower bound for $\tau_x$ and $\tau_y<1$ give $c>-1$. Also $C\tau_x<C-a-b$ since $X$ is not reflected, and $C\tau_y\ge-a-b$, so $c<1$ again. Thus $c=0$ in either case. The horizontal coordinate differences are integral, so both components contain full squares. They are both squares alone, since upper equality at either square would hold at both, making both reflected in contradiction to Lemma~\ref{L7_SquarePyramid:usable}.

It remains to expose $U+R$ for two exterior squares. Use the direction $-z$. It annihilates the $U$ steps and $f,g$, and is strictly negative on every apex step oriented toward $h$. Write either exterior square as $p+R$, choosing its corner $p$ with horizontal coordinates zero. An edge from $u+b_0$ to $p+b_1$ with $b_0,b_1\in R$ requires $b_0=b_1$, by the other diagonal pair if they differ. Its step $e=p-u$ repeats at all four corners, so $n_e(f)=n_e(g)=0$. Testing $u+h$ in \eqref{L7_SquarePyramid:strip} gives $n_e(h)>0$. Equality at zero would force $p+h$ as an additional site in the component of $p$. Therefore $n_e(-z)<0$.

All outgoing inequalities at every site of $U+R$ hold in this direction, strictly on leaving that array. Thus exactly $U+R$ is retained, using connectedness of the retained dual face. It is genuine by the subarray rule. This last contradiction to Lemma~\ref{L7_SquarePyramid:lift} proves genuineness of $U+V$.

\subsection{The log changes}\label{L7_SquarePyramid:ss5}
Assume now the translation condition for all $A$. At any four-face $A+B$ telescope the log changes on the first factor minus those on the second. Any contributing five-face has two different active classes. It is a product as in the proof of Lemma~\ref{L7_SquarePyramid:usable}, with at least one of $A,B$ a full triangle factor. All its sites therefore belong to the old array. By the subarray rule it must be $A+V$ or $U+B$.

Compare the scaling of the genuine six-facet $U+V$ with the scaling on the opposite six-facet at each of these five-faces, always taking the change out of $U+V$. The two differences agree at $A+B$ by telescoping, since the two traversals incident with $U+V$ have opposite signs. As all pairs $A,B$ occur, one common number suffices. Changing one factor scale on $U+V$ now cancels every support there. The remaining five-face $U+R$ has only one active class, so none is created. This proves the final assertion of Theorem~\ref{L7_SquarePyramid:main}. \hfill$\square$

\section{Shifted triangles in a three-cell}\label{sec:L7_Shift}
\noindent Let $U$ be a tetrahedron, a square pyramid or an octahedron among the dual three-cells of a canonical face-to-face lattice tiling. Work in the affine span of its actual sites. Use $A$ for a triangular facet. Write $L_U=\Z(U-U)$ for the difference lattice, and $\mathcal L_U=u_0+L_U$ for the affine lattice, $u_0\in U$ arbitrary.

For an edge $a\to b$ write $e=b-a$ and let $n_e$ be the directed facet covector normalized by $n_e(e)=1$. Call a position $x$ feasible if
\begin{equation}\label{L7_Shift:strip}
                        0\le n_e(x-a)\le1
\end{equation}
for all these edges. In the tiling one can apply this test to sites in any larger dual cell containing $U$, using their projections along the common kernel of the $U$ covectors. These projections exist since the covectors detect the three-dimensional site span \S\ref{GlobalExt_Height:ss1}. Equality at either extreme in \eqref{L7_Shift:strip} forces the step partner at the original site by facet pairing, and projects it to $x+e$ or $x-e$ respectively. Throughout this section a forced step means such an extreme in a strip. For projected sites the component under steps of $U$ includes all the positions reached by successive forced steps.

Let $\pi_A$ denote projection to the affine plane of $A$ along the common kernel of its edge covectors within the three-space of $U$.

\begin{thm}\label{L7_Shift:num1}\label{L7_Shift:main}
Suppose $p\ne0$ is a vector in the direction space of $U$ with all of $A+p$ feasible. For any $u\in U\setminus A$ we have
\begin{equation}\label{L7_Shift:shift}
                    p=t(u-\pi_A u),\qquad 0<t<1 .
\end{equation}
Let $y$ be another feasible position.
\begin{enumerate}
\item If $y+p\in\mathcal L_U$, then $y$ or its forced partners supply every position of $(U\setminus A)-p$. For a tetrahedron or a square pyramid, $y$ itself belongs to this set.
\item If $y-p\in\mathcal L_U$, then $y$ or its forced partners supply every position of $A+p$.
\end{enumerate}
\end{thm}

We use the standard three-cell description on sites \S\ref{GlobalExt_Height:ss1}. The translated triangle and the original one show that the edge covectors of $A$ annihilate $p$, by testing both translated endpoints. Thus in \eqref{L7_Shift:shift} only the bounds on $t$ need proof. A third vertex of any triangle is strictly intermediate in the strip on the other two. A scaling on $U$ induces a nonsingular symmetric form $Q$ on its direction space with
\[
                         n_e(z)=\frac{Q(e,z)}{Q(e,e)},
                     \qquad Q(e,e)>0
\]
for edge steps $e$. Indeed the integrated covectors give this form by symmetry and the full site and covector ranks, as in \cite[Lemma 7.2]{I}. Its restriction to the triangle plane is positive definite and makes the triangle acute by strict intermediacy. For the two congruences write $m=y+p$ or $m=y-p$, respectively. Once a member of $A+p$ is present, the others are forced by the unchanged triangle strips.

\subsection{Tetrahedron}\label{L7_Shift:ss1}
Write $U=A\cup\{u\}$. For $a,b\in A$ set
\[
                R_{ab}=n_{u-a}(b-a),\qquad
                \delta_a=n_{u-a}(p).
\]
Thus $R_{aa}=0$ and $0<R_{ab}<1$ for $b\ne a$. The feasible translated triangle gives
\begin{equation}\label{L7_Shift:delta}
             0<\delta_a\le 1-\max_b R_{ab}.
\end{equation}
Zero is excluded since the two independent triangle covectors and $n_{u-a}$ detect the whole direction space by nonsingularity of $Q$.

\paragraph{Bounding the shift.}
Put $r=\pi_A u$ and $C=Q(u-r,u-r)$. There are two distinct $a,b\in A$ with $Q(r-a,r-b)<0$. Otherwise the four points of $A\cup\{r\}$ have all angles nonobtuse, since $r$ is strictly intermediate on the triangle strips. Such a set must be a rectangle. Indeed no point can be on a segment of two others or inside their triangle, since the directions from it to the others have pairwise nonnegative products. The convex quadrilateral has all four interior angles at most right angles, so all are right angles. This contradicts acuteness of $A$. For the chosen pair,
\[
                 C+Q(r-a,r-b)=Q(u-a,u-b)>0,
\]
by strict intermediacy at $u$. Thus $C>0$. Since $Q(u-a,p)=tC$, inequality \eqref{L7_Shift:delta} gives $0<tC\le C+Q(r-a,r-b)<C$.

\paragraph{Integral positions.}
Use integral barycentric coordinates $m_b$ on $A$ and $k=m_u$ of total sum one. Both choices of $m$ satisfy the unchanged triangle strips. For
\[
                    D_a=k+\sum_{b\in A}R_{ab}m_b
\]
the other strips give
\begin{align}
              0<D_a&\le 2-\max_b R_{ab} &&(m=y+p),\label{L7_Shift:tet}\\
             -1<-\delta_a\ \le D_a&\le1-\delta_a<1 &&(m=y-p).\label{L7_Shift:tetminus}
\end{align}

Suppose $k>0$. If the entries on $A$ are nonpositive, a negative entry $m_a$ would give $D_a\ge1-m_a\ge2$, impossible. Thus in this case $m=u$, allowed only in \eqref{L7_Shift:tet}. If $A$ has a positive entry it also has a negative one. With just one negative entry, the strip from its vertex to a positive entry in $A$ exceeds one because the coefficient $k$ at the strictly intermediate vertex $u$ is positive.

The remaining pattern on $A$ is $l,-c,-e$ with $c\ge e\ge1$ and $l\ge1$. The strip from the vertex with coefficient $-c$ to the vertex with coefficient $l$ has value $l+r'k-s'e\le1$ with $0<r',s'<1$, so $e\ge l$. At the vertex $a$ with coefficient $-c$ we have
\[
                  D_a=k+rl-se\ge1+rl+(1-s)e>2-s,
\]
where $0<r,s<1$ are the other two strip values and $k-e=1+c-l\ge1$. This contradicts either upper bound.

Suppose $k=-h\le0$. The sum on $A$ is $1+h$. If just one entry on $A$ is positive and there is also a negative one, the strip from a negative to the positive exceeds one. Indeed all other coefficients are nonpositive and the expression is at least one minus the negative coefficient at the start. With positive entries $l,j$ and a negative one $-s$, the strip from the negative to $l$ has value $l+rj-r'h\le1$ for $0<r,r'<1$. Thus $h\ge l$, and likewise $h\ge j$. At the vertex $a$ with coefficient $l$, writing $b,c$ for the vertices with coefficients $j,-s$, we obtain
\[
       D_a+\delta_a\le -h+1+R_{ab}(j-1)-R_{ac}s<0,
\]
impossible.

Hence all entries on $A$ are nonnegative. At any positive entry $m_a$ the others sum to at most $h$, so $D_a\le0$ and \eqref{L7_Shift:tet} is excluded. In \eqref{L7_Shift:tetminus}, an entry $m_a\ge2$ would give $D_a\le-1$. Thus all entries are zero or one. With three ones, $h=2$ and $D_a+\delta_a<0$ by \eqref{L7_Shift:delta}. With one unit entry $m\in A$ as desired. With two, $m=a+b-u$ for distinct $a,b\in A$. Now $D_a+\delta_a=-1+R_{ab}+\delta_a\le0$, so the lower strip at $y$ is tight. The step $u-a$ gives $b+p$, as required.

\subsection{Square pyramid}\label{L7_Shift:ss2}
Write $U=\{0,f,g,f+g,h\}$ with apex $h$ and $A=\{0,f,h\}$. Put
\[
\begin{gathered}
 F=Q(f,f),\qquad G=Q(g,g),\qquad
 \alpha=n_f(h),\qquad\beta=n_g(h),\\
 z=h-\alpha f-\beta g,\quad C=Q(z,z),\qquad
 a=F\alpha(1-\alpha),\quad b=G\beta(1-\beta).
\end{gathered}
\]
Repetition gives $Q(f,g)=0$, and $0<\alpha,\beta<1$. We have $C>a+b>0$ by the strict inequality $n_h(f+g)<1$. Equality would force $f+g-h$ as a site in the pyramid.

The triangle covectors give $n_f(p)=0$ and $Q(h,p)=0$. Put $\lambda=n_g(p)$. Since $0+p,h+p$ are feasible,
\[
                            0<\lambda\le1-\beta,
\]
where zero is excluded by $p\ne0$ and the three independent covectors. The orthogonal projection of $g$ onto the triangle plane is $\beta G(\beta g+z)/(C+G\beta^2)$. Thus for either $u=g$ or $u=f+g$ we have
\[
            n_g(u-\pi_A u)=\frac{C}{C+G\beta^2}>1-\beta,
\]
since $C>b$. This proves \eqref{L7_Shift:shift}.

Write $m=y+\epsilon p$ with $\epsilon=\pm1$, and
\[
             m=if+jg+kh=r f+s g+kz,\qquad i,j,k\in\Z.
\]
The base strips give $r=i+k\alpha\in[0,1]$ and $s=j+k\beta\in[\epsilon\lambda,1+\epsilon\lambda]$. The apex steps $h-d f-e g$ for $d,e\in\{0,1\}$ have pairing with $p$ equal to $-eG\lambda$. Thus
\begin{align*}
      C(k-1)&\le F(\alpha-d)(\alpha-r)+G(\beta-e)(\beta-s)-\epsilon eG\lambda,\\
       -Ck&\le F(\alpha-d)(r-d)+G(\beta-e)(s-e)+\epsilon eG\lambda.
\end{align*}
Minimizing over $d$, the first term on the right is nonpositive in the first inequality and at most $a$ in the second.

For $\epsilon=1$, in the first inequality take $e=0$ when $s>\beta$ and otherwise $e=1$. The result is strictly negative, so $k\le0$. In the second inequality the last two terms give
\[
              G\min\{\beta s,(1-\beta)(1-s)+\lambda\}
                     \le G\beta(1-\beta+\lambda)\le2b.
\]
Hence $k>-2$. If $k=-1$, then $s=j-\beta$ forces $j=1$ or $2$. At $j=1$ take $e=0$ and at $j=2$ take $e=1$. In either case the last two terms total at most $b$ since $\lambda\le1-\beta$, contradicting $C>a+b$. Thus $k=0$ and $m=g$ or $f+g$. These positions shifted by $-p$ are paired by $f$ whenever realized, since $n_f(p)=0$.

For $\epsilon=-1$, minimizing over $e$ in the first inequality gives
\[
           C(k-1)\le G\min\{\beta(\beta-s),(\beta-1)(\beta-s)+\lambda\}
                  \le G\beta\lambda\le b.
\]
The second inequality gives $-Ck\le a+b$ by dropping the term $-eG\lambda$ and minimizing the remaining terms. Thus $k=0$ or $1$. For $k=0$ the horizontal coordinates give $m=0$ or $f$. For $k=1$ they give $i=0$ and $j=0$ or $-1$. If $j=0$ then $m=h$. If $j=-1$, the bound on $s=\beta-1$ forces $\lambda=1-\beta$. Hence $n_g(y)=0$ and $y+g=h+p$ is forced.

\subsection{Octahedron}\label{L7_Shift:ss3}
Take the center as origin, $A=\{v_1,v_2,v_3\}$ and $U=\{\pm v_1,\pm v_2,\pm v_3\}$. The $v_i$ are independent and the affine lattice consists of integral triples of odd sum. For either step $v_i\pm v_j$ the strip levels are $-1/2,1/2$ by the central symmetry of the octahedron and repetition at the opposite edge. In detail the two congruent steps have the same starting level, so the two endpoint values on $v_i,\pm v_j$ are both $1/2$. For the remaining axis $v_k$ the level is strictly intermediate since an extreme would require another site by pairing within the octahedron.

Put
\[
               r_{ij}=n_{v_i+v_j}(v_k),\qquad
               \lambda_{ij}=-n_{v_i+v_j}(p)
                    \qquad(\{i,j,k\}=\{1,2,3\}).
\]
Then $0<\lambda_{ij}\le1/2+r_{ij}$ by feasibility of $A+p$, with strict positivity since the triangle covectors together with this sum covector detect the direction space.

\paragraph{Bounding the shift.}
We have $Q(v_i,v_i)=Q(v_j,v_j)$ from the equal endpoint values for the sum step. Write $v_i=c+a_i$ where $c=\pi_A 0$, so the $a_i$ are in the triangle direction plane, orthogonal to $c$ and of equal squared norm. Thus zero is the circumcenter of their acute triangle. The vectors $a_i+a_j$ have pairwise equal mutual product $\sigma$, by expansion and the equal norms. This number is strictly negative. Indeed the circumcenter weights $h_i$ satisfy $0<h_i<1/2$, $\sum h_i=1$ and $\sum h_i a_i=0$. The upper bound follows also from the strict triangle inequality for the radius vectors with these weights. Hence
\[
                   \sum_k (1-2h_k)(a_i+a_j)=0,
                \qquad \{i,j\}=\{1,2,3\}\setminus\{k\}.
\]
Taking the product with any one of the sums proves $\sigma<0$.

Now $u-\pi_A u=-2c$ for each $u\in U\setminus A$. Multiplying the bounds on $\lambda_{ij}$ by $Q(v_i+v_j,v_i+v_j)$ yields
\[
                0<4tQ(c,c)\le Q(v_i+v_j,v_i+v_k)=4Q(c,c)+\sigma.
\]
Thus $Q(c,c)>0$ and \eqref{L7_Shift:shift} follows.

\paragraph{Integral positions.}
Take first $m=y+p$. The difference strips $v_i-v_j$ on $m$ are unchanged, and for the sums
\begin{equation}\label{L7_Shift:oct}
             -1-r_{ij}\le-\tfrac12-\lambda_{ij}
             \le n_{v_i+v_j}(m)\le\tfrac12-\lambda_{ij}<\tfrac12.
\end{equation}

If the entries of $m$ have both signs, use a largest positive $a$ and a negative of largest magnitude $b$. The difference strip between their axes has value at least $(a+b-c')/2$ with $c'\le\max(a,b)$ the third magnitude, strictly greater when $c'>0$. This exceeds $1/2$. For nonnegative entries with magnitudes $a\ge b\ge c'$, the sum strip on the first two has value at least $(a+b-c')/2\ge1/2$, contrary to \eqref{L7_Shift:oct}. Hence the entries are nonpositive.

Order their magnitudes as $a\ge b\ge c'$, with the first two on axes $i,j$. The lower bound in \eqref{L7_Shift:oct} implies
\[
                        a+b\le 2+2r_{ij}(1-c').
\]
For $c'=0$ the right side is strictly below three, leaving only one negative unit entry by odd parity. For $c'>1$ it is strictly below $1+c'$, impossible. Thus the only exception has $a=b=c'=1$. Equality holds in both lower bounds of \eqref{L7_Shift:oct} for every sum step, so at $y$ the three partners $y+v_i+v_j=-v_k-p$ are forced. Any one position $-v_i-p$ gives the other two by the unchanged difference strips.

Finally if $m=y-p$ is integral affine, apply the preceding result to $-y$ and $p$, since $-m=-y+p$ is integral affine. Feasibility and forced steps are preserved by inversion in the octahedral center. This gives all positions of $A+p$ and proves Theorem~\ref{L7_Shift:main}. \hfill$\square$

\section{Facet translations and midpoint directions}\label{sec:L7_Fixed}
\noindent We use the shifted triangle test Theorem \ref{L7_Shift:num1}. The first result concerns just one factor. It gives the triangular facets that can still have translated copies at a prescribed shift or its opposite. The final result uses these restrictions in the common kernel of the step covectors of two factors in dimension seven.

\subsection{The two residues}\label{L7_Fixed:ss1}
Let $U$ be a dual tetrahedron, square pyramid or octahedron. Write $L_U=\Z(U-U)$ and $\mathcal L_U=u_0+L_U$ for its affine lattice. As in Section~\ref{sec:L7_Shift}, test positions in the three-space of $U$ by
\[
                   0\le n_e(x-a)\le1,\qquad e=b-a
\]
for the directed edge steps of $U$, with $n_e(e)=1$. These are called feasible positions. Fix a triangular facet $A$ and a vector $p\ne0$ such that $A+p$ is feasible. Write $P_+,P_-$ for the feasible subsets of $\mathcal L_U+p,\mathcal L_U-p$, respectively. For an actual site in a larger dual cell containing $U$ we mean its projection to this factor along the common kernel of the step covectors. Equality in a strip forces the partner by the step at the site itself, as in Section~\ref{sec:L7_Shift}.

\begin{thm}\label{L7_Fixed:num1}\label{L7_Fixed:list}
The following list gives the possible translations of triangular facets in the two residues.
\begin{enumerate}
\item In a tetrahedron $U=A\cup\{u\}$,
\[
 P_+=p+\big(A\cup\{a+b-u:\{a,b\}\in I\}\big),\qquad
 P_-\subseteq\{u-p\}
\]
for some set $I$ of sides of $A$. Besides $A$, the triangular facet $\{a,b,u\}$ occurs up to translation precisely if $I$ contains both sides through the third vertex $c$ of $A$. There are one, two or four translated facets.
\item In a square pyramid take $U=\{0,f,g,f+g,h\}$ with apex $h$ and $A=\{0,f,h\}$. Then
\[
             A+p\subseteq P_+\subseteq p+\{0,f,h,h-g\},
                 \qquad P_-\subseteq\{g,f+g\}-p .
\]
The only possible additional triangular facet is $\{g,f+g,h\}$, occurring precisely when $p+h-g$ is present. In that case the pair $p+h-g,p+h$ belongs to a reflected copy of each of the two other triangular facet types.
\item In the octahedron use the center as origin, $A=\{v_1,v_2,v_3\}$, $U=\{\pm v_1,\pm v_2,\pm v_3\}$ and $s=v_1+v_2+v_3$. Then $P_-=-P_+$ and
\[
                        P_+=p+A\quad\text{or}\quad
                        P_+=p+(A\cup\{s\}).
\]
In the first case only the opposite pair $A,-A$ occurs. In the second case $P_+$ contains translates of the four sign choices on the three axes with an even number of negative signs, and $P_-$ contains translates of the other four. This description uses $A$ to orient the signs, so either alternating family is possible at the first shift.
\end{enumerate}
If a residue contains any actual projected site, every position listed in that residue is reached from that site by forced steps within its component. In particular each listed triangle in an occupied residue is an actual translated triangle there.
\end{thm}

\begin{proof}
In the tetrahedron the position lists follow from the proof of Theorem \ref{L7_Shift:num1}. In its notation a feasible $p+a+b-u$ has
\[
                     -1+R_{ab}+\delta_a=0,
\]
and likewise at $b$. Thus once the three translated vertices occur, the additional vertex is forced by the negative of step $u-a$ at $b+p$. Conversely the translated vertices are forced from any additional one. In testing a translate of $\{a,b,u\}$ in $P_+$, its $u$ entry must be in $p+A$, since $u-a,u-b$ increase the integral $u$ coefficient by one. The only possible choice is $p+c$, as $2a-u$ and $2b-u$ are absent after removing $p$. This gives the test on $I$. If $|I|\le1$ no second triangle occurs, if $|I|=2$ there is exactly one more, and if $|I|=3$ all four occur.

The pyramid position lists are again those in Section~\ref{sec:L7_Shift}. With $\beta=n_g(h)$ and $\lambda=n_g(p)$, the extra position requires $\lambda=1-\beta$. This gives the $g$ partner $p+h-g$ from $p+h$. There is just one $f$ pair, $p,p+f$, giving the original and possibly the opposite triangular facet over that pair. The only possible $g$ pair is $p+h-g,p+h$. A translated facet based on it would require either $p+2h-g$ or $p+2h-g-f$, both absent. Its two reflected triangles, on the other hand, are
\[
           (p+h)-\{0,g,h\},\qquad (p+h+f)-\{f,f+g,h\}.
\]
Both include the indicated $g$ pair. In $P_-$ any one position forces the other by the $f$ step.

In the octahedron the list follows from Section~\ref{sec:L7_Shift} and inversion. The exceptional $s+p$ requires $n_{v_i+v_j}(s+p)=1/2$ for all distinct $i,j$, by the equality case there applied to $-s-p$. The three partners via these sum steps are the entries of $A+p$, so the exceptional position is forced from any of those entries as well. The other triangles of these four positions are
\[
              p+\{v_i,v_j,s\}
                  =p+v_i+v_j+\{-v_i,-v_j,v_k\},
                     \qquad \{i,j,k\}=\{1,2,3\}.
\]
Their opposites give the negative residue. There are no further choices since the eight facets have distinct sets of steps up to the reflection ambiguity, and a triangle is never its own negative up to translation.

All statements about forced partners use the strip at the actual site. Starting at any one projected site, the actual partners thus obtained have exactly the displayed relative displacements in the factor space, so each asserted translation is on the actual sites. Translations of a genuine face on sites in a dual cell are genuine, by translation of the defining tile intersections.
\end{proof}

For these statements the two residues really are distinct. Coincidence would give equal position sets, excluded by size for the tetrahedron and the pyramid. For the octahedron the positive set would have to be centrally symmetric, impossible for either a nondegenerate triangle or four affinely independent points.

\begin{cor}\label{L7_Fixed:num2}\label{L7_Fixed:edge}
Suppose both residues occur as projections of actual sites, and at least one triangular facet of $U$ has no translated copy among these sites. Call a triangular facet fixed if it has no such copy. There is an edge $a,u$ of $U$ with $a\in A$ and $u\in U\setminus A$ whose two incident facets are fixed triangles, with one possible modification in the pyramid. In the modification the incident facets are a fixed triangle and the base square.
\end{cor}
\begin{proof}
In the tetrahedron if no further triangular facet translates, take any $a\in A$. If one further triangle translates, take the vertex $a$ outside that triangle. Both triangles through $a,u$ are then fixed. The all-four case is excluded. In the octahedron the hypothesis excludes the alternating case, even if the given fixed facet has the opposite orientation from $A$, since both residues occur. Take $a=v_i,u=-v_j$ with $i\ne j$. The two incident facets are neither $A$ nor $-A$. In the pyramid with no second translation take $a=h,u=g$. If the second translation occurs, take $a=0,u=g$. Its triangular facet $\{0,g,h\}$ is fixed.
\end{proof}

\subsection{Application to two ordinary factors}\label{L7_Fixed:ss2}
Work at a vertex $o$ of a seven-dimensional canonical tiling with dual seven-cell $D$. Assume scalings on the six-facets. The edge classes of a proper face are generated by triangles and opposite sides of squares. An active class contains a triangle. A supported five-face is one where the two incident scalings have different changes of log scale on two active classes.

Suppose $U,V$ are ordinary three-cells, meaning any of the three types above. Arrange $0$ in each. Assume $O=U+V$ occurs on sites. We call its sites old, and all other sites in $D$ exterior. Let
\[
                 E=E_U\oplus E_V,\qquad E_C=\lin(C-C)
\]
and let $\rho_U,\rho_V$ be the projections along the common kernels of the corresponding sets of step covectors. The sums are direct by detection and repetition as in \S\ref{L7_RankSix:ss3}. Assume
\begin{equation}\label{L7_Fixed:height}
              \Lambda\cap E=L_U\oplus L_V,\qquad
                 \eta(x)\in\{1,-1\}\quad\text{for exterior } x,
\end{equation}
where $\eta$ is primitive integral with kernel $E$. Thus projected exterior positions of the same height are congruent modulo the respective factor lattices, and opposite heights give opposite residues. Call a triangular facet of either factor fixed if there is no translated copy of it among the exterior sites. A translation of such a facet into $D$ has constant height, hence is either entirely old or entirely exterior. A genuine product is one occurring as an actual dual face with the given sum array and product incidences.

\begin{thm}\label{L7_Fixed:num3}\label{L7_Fixed:opposite}
Suppose $A_0$ is a fixed triangular facet of $U$ with $A_0+V$ genuine and supported. Suppose some triangular facet $A$ of $U$ has an exterior translation projecting to $p+A$ with $p\ne0$. Choose a nonzero $d$ annihilating the steps of both factors, meaning $n_e(d)=0$ for every factor step. Then there cannot be exterior sites $x,y$ of opposite heights such that the cone at $x$ retains $d$ and the cone at $y$ retains $-d$.
\end{thm}

Here retaining a direction means containing it in the tangent cone of the indicated tile at $o$. If a retained site has a partner by any factor step, the partner is retained too, by the tight common wall. The kernel of $\rho=(\rho_U,\rho_V)$ is the line $\R d$, complementary to $E$. Any forced steps of $U$ can be taken without affecting the $V$ projection and conversely, so the choices in Theorem~\ref{L7_Fixed:list} can be made independently within each component. We may orient the height so the translation of $A$ has positive height.

\begin{lem}\label{L7_Fixed:num4}\label{L7_Fixed:match}
If both heights occur, $V$ must be a tetrahedron and every triangular facet of $V$ is fixed.
\end{lem}
\begin{proof}
Theorem~\ref{L7_Fixed:list} supplies an entry $a\in A\cap A_0$ and an entry $u\in A_0\setminus A$. Indeed the only disjoint possibility is the opposite octahedral triangle, and that triangle would also translate at the other height. By changing any positive site $x$ and negative site $y$ by $U$ steps we can therefore arrange
\[
                         \rho_U x=p+a,\qquad \rho_U y=u-p.
\]
In particular $x+y\in L_U\oplus L_V$ by \eqref{L7_Fixed:height}, with $U$ component $a+u$. If $V$ is a pyramid or octahedron, its difference parities fill $[L_V]$, where brackets denote reduction modulo $2\Lambda$. In the pyramid the square differences give the horizontal plane and the four apex steps give its other coset. In the octahedron the six site parities are distinct within an affine binary three-space, and thus meet every translate of themselves there. In either case the parity $[x-y]$ is the parity of a difference within $A_0+V$. The midpoint contacts are then lattice translates since the midpoints lie in their relative interiors. Their duals are translates as well. The old contact dual is a face of the genuine product, so its differences have height zero. This contradicts the opposite heights of $x,y$.

Now suppose a triangle $B$ of the tetrahedron $V$ has an exterior translation at projected displacement $q$. If $q\ne0$, apply Theorem~\ref{L7_Fixed:list} to $V$ and take steps of $V$ independently at $x,y$. This makes the two $V$ projections $b+q,v-q$ in some order, for $b\in B$ and $v\in V\setminus B$. Then
\[
                           x+y=(a+b)+(u+v)
\]
since the sum has height zero. Their midpoint would put both sites into $A_0+V$, impossible. If $q=0$, all $V$ projections are integral affine. The integral strip test of \S\ref{GlobalExt_Height:ss1} places every such projection at a vertex of $V$. Again the $V$ component of $x+y$ is the sum of two entries, giving the same contradiction.
\end{proof}

\begin{lem}\label{L7_Fixed:num5}\label{L7_Fixed:tel}
If $V$ is a tetrahedron and all its triangular facets are fixed, then every $U+B$ for a triangular facet $B$ of $V$, and every $A'+V$ for a fixed triangular facet $A'$ of $U$, is genuine and supported.
\end{lem}
\begin{proof}
At $A_0+B$, genuine in $A_0+V$, telescope changes of log scale on the first triangle minus those on the second. The first product contributes. Each other contribution has two distinct active classes and by \cite[Theorem 7.1]{I} is a product of a triangle with an active three-factor or of two triangles and an interval. In particular one of the two given triangles is a full factor. All sites of that five-face occur in translations of this fixed triangle, so they are old. The subarray rule of \S\ref{L7_RankSix:ss1} leaves only $U+B$ as another possibility. Thus it is genuine and supported. Applying the same argument at $A'+B$ gives the rest.
\end{proof}

\begin{lem}\label{L7_Fixed:num6}\label{L7_Fixed:square}
In the pyramid modification of Corollary~\ref{L7_Fixed:edge}, under Lemma~\ref{L7_Fixed:tel}'s hypotheses, the base square $R=\{0,f,g,f+g\}$ gives a genuine $R+V$.
\end{lem}
\begin{proof}
At $R+B$ in the genuine $U+B$, compare the changes on $g$ and on the triangle $B$. The term from $U+B$ is nonzero. Any other contributing five-face $G$ with the $g$ class active has two active classes. The $B$ class is then a triangle factor by \cite[Theorem 7.1]{I}. Otherwise it lies in an active three-factor, and the $g$ class is the triangle factor reduced to a side at the facet $R+B$. Removing that side from $R+B$ leaves the triangular prism on $B$ and the $f$ direction, which cannot be a single active three-factor. As $B$ is fixed, $G$ consists of old sites, leaving only $R+V$ as another possibility by the subarray rule.

If $g$ is an interval class in $G$, every site is paired along $g$ and all sites lie at its extreme strip levels. A possible exterior pair would project to $p+h-g,p+h$ by Theorem~\ref{L7_Fixed:list}. Write the actual pair as $q+h-g,q+h$. It has the partner $q$ by the reflected triangle in that theorem. For any $b\in B$ the sites $b,q+h$ in $G$ have the same sum as $b+h,q$. The midpoint contact therefore puts $b+h$ in $G$. This is impossible since the apex $h$ is strictly intermediate on $g$. Thus $G$ again consists of old sites, proving the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{L7_Fixed:opposite}]
Suppose $x,y$ as in the statement exist, relabeling them and changing the sign of $d$ if needed. By Lemmas~\ref{L7_Fixed:match} and \ref{L7_Fixed:tel}, $V$ is a tetrahedron and all products $U+B$ are genuine, as are all $A'+V$ with $A'$ fixed. Choose the edge $a,u$ in Corollary~\ref{L7_Fixed:edge}. Both facets of $U$ through this edge give genuine products with $V$, by Lemma~\ref{L7_Fixed:square} in the modified case. Take steps at $x,y$ to make
\[
                     \rho_U x=p+a,\qquad \rho_U y=u-p.
\]
The assigned signs of $d$ remain retained.

Consider the direction $l=(x+y)/2-o$. It is retained by $x,y$ by their contact midpoint. Hence its entire fiber $l+\R d$ is covered by their two cones. In the $U$ factor fan the projection $\rho_U l$ belongs to the cone of the edge $a,u$. Indeed it is the projected midpoint direction $(a+u)/2-\rho_U o$ at this factor. At $a$ every outgoing step to $a'$ has nonpositive evaluation on this direction by the strip for $u$ and the wall midpoint for $a,a'$. The same holds at $u$. At the third vertex of a triangular facet on this edge the relevant comparison is strict by strict intermediacy, so the projected direction is nonzero.

By the normal fan realization of the scaling on $U$ \cite[Lemma 7.2]{I}, this projected direction is a nonnegative combination of the two rays for the incident facets. Take a vertex $v$ of $V$ favored by $\rho_V l$, so that this component is a nonnegative combination of the facet rays through $v$ in its factor fan.

Use the lift argument of Lemma \ref{L7_SquarePyramid:num2}. Each of the factor rays in these combinations, with zero in the opposite coordinate, lifts to a direction retaining exactly the corresponding product with the other factor. Indeed the product is genuine, and the projection of a direction retaining just that face is on the indicated ray by the factor tests. It cannot be zero, since tight edges would propagate retention throughout the old array. After positive rescaling, sum the lifts with the prescribed weights. This gives a direction in $l+\R d$ retained by $a+v$. It cannot be retained by any exterior site. Otherwise the intersection of the two cones is a face of the cone at $a+v$, so every positive summand would belong to it, although each such summand retains just old sites. There is at least one positive summand. This contradicts the coverage of the fiber, proving the theorem.
\end{proof}

\section{Six centers and arrays with fixed triangles}\label{sec:Six_Centers}
\noindent A scaling gives a symmetric pairing on the span of the sites. Positive definiteness requires an argument, even if every pair of sites is an edge. The following case uses only acute-angle inequalities.

\begin{thm}\label{Six_Centers:num1}\label{Six_Centers:positive}
Let $a_1,a_2,a_3,b_1,b_2,b_3$ affinely span a real four-space, with
\[
             a_1+a_2+a_3=b_1+b_2+b_3.
\]
Suppose a symmetric bilinear form $Q$ on the difference space satisfies
\[
                   Q(p-r,q-r)>0
\]
for each triple of distinct sites with $p,q$ in one of these parts and $r$ in the other. Then $Q$ is positive definite.
\end{thm}
\begin{proof}
Use the common centroid as origin. Write $u_i=Q(a_i,a_i)$ and $v_j=Q(b_j,b_j)$, with $H_a=\sum_i u_i$, $H_b=\sum_j v_j$ and $H=\max(H_a,H_b)$. For $i,k,l$ distinct we have
\[
 Q(a_i,a_k)=u_l-H_a/2=H_a/2-u_i-u_k .
\]
Consequently $Q(a_i-b_j,a_k-b_j)>0$ gives
$Q(a_l,b_j)+u_l+v_j-H_a/2>0$. Using the other part as well shows
\[
               m_{ij}=Q(a_i,b_j)+u_i+v_j-H/2>0
\]
for all $i,j$. These entries have row sums $3u_i+H_b-3H/2$ and column sums $3v_j+H_a-3H/2$.

Every vector has a unique expression
$z=\sum s_i a_i+\sum t_j b_j$ with $\sum s_i=\sum t_j=0$ by the rank. On these coefficients the same-part quadratic terms are $\sum_i(3u_i-H_a/2)s_i^2$ and its analogue for $b$. The mixed terms are unchanged on replacing $Q(a_i,b_j)$ by $m_{ij}$. Hence
\[
 \begin{split}
 Q(z,z)={}&\sum_{i,j} m_{ij}(s_i+t_j)^2\\
          &+\tfrac12(3H-H_a-2H_b)\sum s_i^2
           +\tfrac12(3H-H_b-2H_a)\sum t_j^2 .
 \end{split}
\]
The last two coefficients are nonnegative. Vanishing of the first sum forces all $s_i$ equal, all $t_j$ their negatives, and thus all zero by the constraints.
\end{proof}

\begin{lem}\label{Six_Centers:num2}\label{Six_Centers:distance}
In Theorem~\ref{Six_Centers:positive} let $V=\{a_2,a_3,b_2,b_3\}$. Then
\[
  \operatorname{dist}_Q(a_1,\operatorname{aff}V)^2
     \ \ge\ Q(a_1-b_2,a_1-b_3).
\]
There is also the analogous inequality with the two parts exchanged.
\end{lem}
\begin{proof}
Write $z=a_1-v$ for any $v\in\operatorname{aff}V$. Take coefficients $\lambda$ on the six sites of total zero giving this expression, with coefficients $1,0$ at $a_1,b_1$ respectively. Center the coefficients within each part, subtracting the respective means $t,-t$ to obtain the vectors $s_i,t_j$ of the preceding proof. Thus $s_1=1-t$, $t_1=t$ and the first quadratic sum includes $m_{11}$ exactly at $(1,1)$.
The right side in the statement is $m_{11}+(H-H_b)/2$. This proves the claim when $H=H_b$. Otherwise put $\Delta=H_a-H_b>0$. Since each coefficient vector sums to zero, the remaining two diagonal terms give at least
\[
        \frac{3\Delta}{2}(1-t)^2+\frac{3\Delta}{4}t^2
                          \ \ge\ \frac\Delta2 .
\]
Take the minimum over $v$.
\end{proof}

\subsection{A consequence for two extra rows}\label{Six_Centers:ss1}
Work in a seven-dimensional canonical tiling, at a primal vertex with dual cell $D$. Assume scalings on its proper faces. Let $U,V$ be actual three-cells with $V$ a tetrahedron and $A$ a triangular facet of $U$. Suppose the array $U+V$ occurs on sites. Choose zero in $A,V$. Put $E_C=\lin(C-C)$ and $L_C=\Z(C-C)$. The step covectors of the two factors annihilate the other factor and detect their own spans \S\ref{L7_RankSix:ss1}. Thus the common kernel $N$ of these covectors is a line and
\[
                     \R^7=E_U\oplus E_V\oplus N.
\]
Let $\pi_U,\pi_V$ be the corresponding projections and let $\eta$ be primitive lattice height vanishing on $E_U+E_V$. Write $T=\{t:A+t\subseteq D\}$, a genuine dual face up to translation by \S\ref{L7_RankSix:ss1}.

\begin{cor}\label{Six_Centers:num3}\label{Six_Centers:two}
Suppose $T$ is an order-five simplex on $V\cup\{x,y\}$ of site rank four, and the six site parities modulo the triangle span form an affine circuit of size six. Assume also that for $z=x,y$ we have $\pi_U z=\alpha_z(u-r)$ with $0\le\alpha_z<1$, $u\in U\setminus A$ and $r\in E_A$. If $\eta(x)=\eta(y)=1$, the two rays of $N$ cannot be contained respectively in tangent cones of the tiles at $x$ and $y$.
\end{cor}
\begin{proof}
Every five entries of $T$ form an affine lattice basis in their span. For any four the corresponding tetrahedron $T'$ is genuine by the simplex hypothesis. The array $A+T'$ is present on sites. Apply saturation and primitivity \S\ref{L7_RankSix:ss3} to this array and the fifth entry, whose parity is independent of the four modulo the triangle. The six independent differences including two triangle generators span the lattice in their real span. Removing the triangle generators gives the claim by independence, since the triangle covectors annihilate $E_T$. Thus the unique primitive affine relation of the six entries has all coefficients $\pm1$, by taking maximal minors of the augmented coordinate matrix in any of these bases. There are three of each sign.

Integrate the scaling on $T$ to covectors $p(t)$ with $p(0)=0$. Symmetry gives $p(t)(s)=p(s)(t)$ on the sites by \cite[Lemma 7.2]{I}, so restriction to $E_T$ gives a well-defined symmetric form $Q$ there. Indeed a linear relation on sites gives a linear combination of covectors vanishing on all sites. Each directed difference is taken to a positive multiple of its facet covector on this subspace, and all triples are actual triangles. Strict intermediacy at a third vertex gives Theorem~\ref{Six_Centers:positive}'s hypotheses, so $Q$ is positive definite.

For $z=x,y$ put $b_z=\pi_V z$. Since $E_V\subset E_T$ and $p(v)$ for $v\in V$ annihilate $E_U+N$, the nonzero vector $z-b_z$ is $Q$-orthogonal to $E_V$. Therefore
\[
                        p(z)(z-b_z)=Q(z-b_z,z-b_z)>0 .
\]
We bound the part of this evaluation from $E_U$. Write
$\pi_U z=\alpha(u-r)$ with $0\le\alpha<1$, where $u\in U\setminus A$ and $r\in E_A$. The covector $p(z)$ annihilates $E_A$ by repetition of the edge from zero to $z$, so $p(z)(\pi_U z)=\alpha p(z)(u)$.

The entries $x,y$ have opposite signs in the affine relation by their heights. Use the labels of Lemma~\ref{Six_Centers:distance} with $a_1=z$. The upper strip bound for the directed step from $b_2$ to $z$, applied at $u+b_3\in D$, gives
\[
 \begin{split}
 p(z)(u)&=(p(z)-p(b_2))(u)\\
        &\le (p(z)-p(b_2))(z-b_3)\\
        &=Q(z-b_2,z-b_3)\\
        &\le Q(z-b_z,z-b_z).
 \end{split}
\]
Here $p(b_2)$ annihilates $E_U$ and the last inequality uses that $b_z$ is the orthogonal projection. Consequently
\[
             p(z)(z-b_z-\pi_U z)\ge(1-\alpha)Q(z-b_z,z-b_z)>0 .
\]
The vector being evaluated is the same generator of $N$ of height one for $x,y$. Its negative points strictly out of each of the two tile cones, by the wall from zero to that site. This proves the corollary.
\end{proof}

\subsection{Arrays with fixed triangles in both factors}\label{sec:Fixed_Triangles}
\noindent Let $P$ be indecomposable with no free direction. At a vertex $o$ choose scalings on the six-facets of $D=\D(o)$. We use the conventions of Section~\ref{sec:S7_Prisms}.

Suppose $O=U+V$ is an array in $D$, where each factor is a tetrahedron, square pyramid or octahedron. We need full incidence only in each factor separately. An entry of $O$ is old, a site in $D\setminus O$ is exterior. Call a triangular facet $A$ of $U$ fixed if $Y_A=V$, where $Y_A$ is the set of all translation vectors placing $A$ in $D$. Use the corresponding terminology in $V$. A triangular facet of $U$ cannot translate within $U$ except trivially by the three-cell list. Nor can a translate of $A$ mix old and exterior sites, since its edges are steps of $U$ already paired within $U$ wherever they are tight. Thus absence of an exterior translate is equivalent to being fixed.

\begin{thm}\label{Fixed_Triangles:num1}\label{Fixed_Triangles:fixed}
Suppose each factor has at least one fixed triangle. If any fixed triangle times the other factor is genuine and supported, then $O$ is a genuine six-facet. Changing the scaling on that facet alone can cancel the discrepancies on all products there involving a fixed triangle.
\end{thm}

\subsection{The fixed products}\label{Fixed_Triangles:ss1}
Orient the formal product, using its boundary orientations on its facets. Measure the signed relative log change, second factor less first, by incidences from $\partial D$. On a missing product take zero. For a fixed $A$ in $U$ and fixed $B$ in $V$, the changes on $A+V$ and $U+B$ agree. If either exists, telescope on the two triangle classes around the genuine $A+B$. A nonzero term must extend one triangle to a three-cell and keep the other, by the class theorem of \cite[Section~7]{I}. The layers fix these extensions uniquely by dimension. The two boundary incidences on $A+B$ are opposite.

Thus all fixed products are genuine and have one common nonzero coefficient. If $O$ is genuine, change one constant on one of its two classes to cancel this coefficient on every fixed product. It remains to prove genuineness.

Use zero in each factor. By Lemma \ref{S7_Prisms:num2} applied with a fixed product, the lattice of differences $L_U\oplus L_V$ is saturated in $E_U+E_V$, where $L_C=\Z(C-C)$ and $E_C=\lin(C-C)$. All exterior sites have height $\pm1$ for the primitive integral height $\eta$ vanishing on this space. Projection to either block along the common kernel of its step covectors is nonintegral at every exterior site in its block lattice, by the splitting argument of \S\ref{GlobalExt_Height:ss3}. We denote these projections by $\pi_U,\pi_V$. Write $N$ for the line annihilated by all step covectors of the two factors.

At least one of the two factors is tetrahedral. Otherwise factor differences in both three-cells represent all eight binary classes of the respective lattices. This represents a full hyperplane in $\Lambda/2\Lambda$ by differences in $O$. Any facet step of such a parity is a difference in $O$ up to sign by contact translation. It cannot change both entries by the exchanged midpoint. It is therefore a step of one of the two factors and its covector annihilates $N$. Each dual triangle has a step of this parity hyperplane, giving a free direction by \cite[Lemma 2.14]{G}.

Suppose $O$ is not genuine. Each sign of a nonzero $d\in N$ then belongs to at least one exterior tile cone at $o$. Otherwise it retains only old sites and, by propagation along tight steps, all old sites. This gives a proper face with precisely the array, necessarily of order six by the rank of the two normal spans. It is a product by \S\ref{L7_RankSix:ss1}. The same reasoning on the exterior shows that the two signs meet different components of exterior sites connected by steps of $U,V$, by pointedness.

If every triangle in both factors is fixed, the square pyramid case is Theorem \ref{L7_SquarePyramid:num1}. Otherwise in this all-fixed case all products on facets of the array are genuine. The lifting argument of Lemma \ref{L7_SquarePyramid:num2} applies to all quotient directions. In detail, a direction modulo $N$ lies in a product of two factor cones, generated by rays corresponding to factor facets. Each generating ray lifts into the cone of the chosen old site while retaining only old sites, by the respective genuine product. Thus every nonzero quotient direction has such a lift by positive combination, since intersections of cones are faces. For sites $x,y$ retaining $d,-d$, respectively, the direction $(x+y)/2-o$ belongs to both cones. Its entire fiber along $N$ lies in their union. Hence this direction is in $N$ and by pointedness zero. The inversion at $o$ preserves the tiling since $2o=x+y\in\Lambda$. It preserves the horizontal old set as $x,y$ have opposite heights or their common height is $\eta(o)=\pm1$. In the latter case inversion would take old sites to height $\pm2$, impossible. Thus the old array is centrally symmetric, contradicting its projection to a tetrahedron.

\subsection{Exterior rows}\label{Fixed_Triangles:ss2}
After interchanging factors we may therefore choose a nonfixed triangular facet $A$ in $U$ and a fixed one $A_0$ in $U$ whose difference planes in $L_U/2L_U$ are distinct. Indeed the planes are all distinct for a tetrahedron and a pyramid, and distinct except for opposite pairs for an octahedron \S\ref{S7_Arrays:ss1}. If both kinds occur there is a pair of different types of the indicated kind.

Connect exterior sites by steps of the factors as above. Fix a component $X$ containing an exterior translate $x+A$. Any site $y$ outside this component and outside $O$ must differ from the row in the omitted parity of a tetrahedral $V$. To check this, decompose exterior parities relative to a fixed height-one origin into the two binary summands.

 The $U$ component of $[y-x-a]$ for suitable $a\in A$ is represented by a difference of entries of $A_0$, since the two planes are different. If its $V$ component is represented as well, this gives a pair in the genuine product $A_0+V$. The translated contact gives a path of factor steps between the two exterior entries, at constant nonzero height. This is impossible. Only the tetrahedron has an unrepresented parity, the sum $k_V$ of its four entries. There is another component, so $V$ is a tetrahedron.

There are no steps of $V$ outside $O$. In all components other than $X$ the $V$ parity is fixed, equal to that of $x$ plus $k_V$. In $X$, the first step of $V$ on a path from $x+A$ would already be available throughout the original row, since its covector annihilates all steps of $U$. Thus another exterior row would have a different $V$ parity in $X$, contradicting the requirement on the other components.

Every component has constant height and constant $\pi_V$ position. In fact there is exactly one further component $Y$. Two different further components would have cross differences of the same $V$ parity zero, so their $U$ parity difference must be omitted, by matching differences inside $U$ alone. Thus $U$ too would have to be a tetrahedron and both components singletons, since any step within either changes this difference. Neither could have the height of $X$, by the shifted triangle test Theorem \ref{L7_Shift:num1}. Indeed at this height the $U$ projection is in the residue of $p+A$ for $p=\pi_U x$, and every such site supplies the full triangle by steps of $U$. At the other height the same test gives just one possible $U$ projection for the tetrahedron. Thus those two singletons have equal height and equal $U$ projection, contrary to their omitted $U$ difference parity.

Label the sign of $d$ so $X$ retains $d$ and $Y$ retains $-d$. Opposite heights are impossible by Theorem \ref{L7_Fixed:num3}. Its fixed product is $A_0+V$, and its required exterior projection shift is nonzero by splitting. We finish by ruling out equal heights.

\subsection{Two rows at the same height}\label{Fixed_Triangles:ss3}
Orient $\eta$ so the common height is one. The shifted triangle test gives another translate $y+A$ in $Y$ with $\pi_U y=\pi_U x=p$. Thus $x-y\in L_V$, by the saturated direct sum. In fact the layer $T=Y_A$ is exactly
\[
                              V\cup\{x,y\}.
\]
Indeed at each fixed height and $\pi_V$ position the step closure described in Theorem \ref{L7_Fixed:num1} leaves a unique copy of the given triangular facet. Alternatively, two translating positions would differ by an element of $L_U$ annihilated by the triangle covectors. Their projections would be two shifted copies of the triangle in one residue, impossible by the list in that theorem. Each exterior translate belongs to one component, so this suffices.

The rank of $T$ on sites is four, with difference lattice $L_V+\Z x$, and $L_A\oplus L_V\oplus\Z x$ is saturated of rank six. For the last assertion one can complete the triangle generators to a basis of $L_U$ by a tip using the three-cell list and then use height one. In particular the six parities of $T$ modulo the triangle form an affine circuit, since $[x-y]=k_V$. Their pair differences fill the four-dimensional binary space. The order of $T$ exceeds three, and is at most five by the triangle annihilations.

Order four would give a free direction from the full horizontal parity hyperplane represented by $A+T$. As above any ambient step with such a parity is a pure step in this array. The two factors have combined normal rank at most six. In order five the polytope obtained from the scaling of $T$ is a simplex by its six vertices \cite[Lemma 7.2]{I}. Put the origin of $U$ on $A$ if necessary. By Theorem \ref{L7_Shift:num1}, $p=\alpha(u-\pi_Au)$ for any remaining tip $u$ with $0<\alpha<1$ and the usual triangle projection $\pi_A$. Thus Corollary \ref{Six_Centers:num3} applies. It excludes the two cones at $x,y$ retaining opposite signs of $d$. This final contradiction proves Theorem~\ref{Fixed_Triangles:fixed}. \hfill$\square$

\subsection{All eight triangles of an octahedron}\label{sec:Octahedral_Array}
\noindent Keep the hypotheses and choice of scalings of \S\ref{sec:Fixed_Triangles}. Here $U$ is an octahedron and $V$ is a tetrahedron. A triangular facet is fixed if no translate occurs outside the array $U+V$.

\begin{thm}\label{Octahedral_Array:num1}
Suppose no triangular facet of $U$ is fixed. If some fixed triangular facet $B$ of $V$ has $U+B$ genuine and supported, then $U+V$ is genuine and all the discrepancies at fixed products in it can be canceled together.
\end{thm}
\begin{proof}
The argument of \S\ref{Fixed_Triangles:ss1} gives the saturated lattice $L_U\oplus L_V$ in the span of differences, the two projections, the common normal kernel line $N$ and the exterior heights $\pm1$. We use an origin at an old site for lattice statements. We can use the center of $U$ as origin of its projected positions, after an affine change of origin there. A translated triangle has nonintegral projection shift in its factor by the splitting argument. By Theorem \ref{L7_Fixed:num1}, both signs must occur among the exterior sites. At a given sign the $U$ positions consist of a fixed tetrahedral set, and the sets for opposite signs are negatives about the octahedral center. Every exterior site occurs in a set realizing all four positions, with unchanged $V$ projection and height, by the forced steps of $U$.

For parity coordinates on exterior sites choose any common height-one base point and use $L_U/2L_U$ and $L_V/2L_V$. The difference of $V$ parity coordinates between opposite signs must avoid the binary plane $K_B$ of differences in $B$. Indeed all eight $U$ difference parities are represented in the octahedron. A difference with $V$ coordinate in $K_B$ therefore matches a difference within $U+B$, so the translated contact would give equal heights. The two signs thus occupy the two different cosets modulo $K_B$.

Every triangular facet of $V$ is now fixed. Indeed its three positions would have to lie in one of these cosets, and only $B$ has this difference plane. Within a sign, match any two positions at a common $U$ projection by the forced steps. The actual difference lies in $L_V$ and has parity in $K_B$. It must be zero or a step of $B$ by matching inside the genuine triangle. Thus the $V$ positions at each sign are connected by steps of $B$. By the usual triangle strips \S\ref{L7_RankSix:ss2}, they are a singleton, a pair or a reflected triple, since the aligned triple is excluded.

Choose a side $q$ of $B$ that carries no two-element group at either sign. This is possible since there are three choices and each sign blocks at most one. Compare the two scale classes at the actual four-face $U+q$. In a five-face contributing to the telescope with $q$ inactive, the class theorem \cite[Section~7]{I} gives a product with $q$ as interval factor. Such a product cannot take a reflected pair, by the matched midpoint with the old $B$ in \S\ref{L7_RankSix:ss2}. Without exterior pairs it has only the array $U+q$ available, since the step occurs only once in the tetrahedron. The two-active contributions therefore suffice. These are necessarily $U+B$ and $U+B'$ for the other triangular facet $B'$ at $q$. Indeed $Y_U=V$ by Lemma \ref{S7_Prisms:num2}, and extending $q$ in this product is the only way to retain the three-cell $U$ in a product of two active factors. Hence $U+B'$ is genuine and supported.

The two signs now also occupy different cosets modulo $K_{B'}$. Consequently each sign has just one $V$ position. Any two distinct positions within one sign would be paired on $q$, the label in the intersection line, and there cannot be a third position. This would contradict the choice of $q$. Propagating at all the other edges now gives every $U+C$ with $C$ a triangular facet of $V$, with equal coefficients using boundary orientations. The two signs form exactly two exterior components under the old steps.

Suppose the array is not genuine. The opposite signs of a generator $d$ of $N$ are then retained in distinct components of exterior cones, hence by the two entire components, as in \S\ref{Fixed_Triangles:ss1}. Choose sites $x,y$ in the two components with opposite $U$ projections about the octahedral center. Put $l=(x+y)/2-o$. The projection of $l$ to $E_U$ is zero since the projection of $o$ is this center. The latter follows directly from the opposite steps of the octahedron, whose facet bisectors all contain its center in the three-cell metric.

The two cones at $x,y$ retain $l$ and cover $l+\R d$ by the respective signs of $d$. But any nonzero $V$ projection of $l$ has an old-only lift using the rays of the genuine $U+C$ at any favored vertex of $V$, as in Lemma \ref{L7_SquarePyramid:num2}. No product on a triangular facet of $U$ is needed because the $U$ direction vanishes. Thus $l\in N$, and by pointedness $l=0$. This gives inversion in $o$ preserving the tiling and the height-zero array, impossible by its tetrahedral projection. The common coefficient on the genuine array can now be canceled by a change of scaling on one factor.
\end{proof}

\section{Translating all four triangular faces}\label{sec:S7_AllFour}
\noindent Let $P$ be indecomposable with no free direction. Write $D=\D(o)$ for the cell dual to a vertex $o$ and choose scalings on its six-facets.

Write $U=\{u_0,u_1,u_2,u_3\}$ for a dual tetrahedron and $V$ for a tetrahedron, octahedron or square pyramid, both placed so
\[
                                  O=U+V
\]
is an array of sites in $D$. The factors are actual dual cells up to translation. A genuine product also has the specified product incidences as a face. Sites of $O$ are old, all others exterior. A triangular facet in a factor is fixed if it has no translate on exterior sites.

\begin{thm}\label{S7_AllFour:num1}\label{S7_AllFour:main}
Suppose no triangular facet of $U$ is fixed and for a fixed triangular facet $B$ of $V$ the ridge $U+B$ is genuine and supported. Then $O$ is a genuine six-facet. For all fixed triangular facets $B'$ of $V$ the oriented relative changes on $U+B'$ are equal, so one scaling adjustment on $O$ cancels all of them.
\end{thm}

Here we orient the formal product and take boundary orientations on its facets. Relative change is the signed incidence sum from the two scalings on the oriented boundary of $D$, taking the second log scale less the first. The argument involves no order-seven scaling. The main case has six exterior sites at one height and one at the opposite height. There the normals of the actual walls between these sites and the array force agreement of the relative scales.

\subsection{The exterior positions}\label{S7_AllFour:ss1}
Use $0=u_0\in U$, $0\in V$ and put $E_C=\lin(C-C)$, $L_C=\Z(C-C)$. For an edge step $e$, write $n_e$ for its directed facet covector with $n_e(e)=1$. An edge $a,a+e$ gives $0\le n_e(x-a)\le1$ on all sites. Equality forces its partner step at that site. The covector of a repeated step therefore annihilates the translations between its occurrences. A face contained in another on sites is a subface by the defining tile intersections. Two pairs with the same difference parity modulo $2\Lambda$ have translated contacts and translated contact duals since their midpoints are relative interior points and differ by a lattice vector. Use brackets for parities. In particular the sites of $D$ have distinct parities.

By Lemma \ref{S7_Prisms:num2} applied at the genuine $B+U$, we have
\[
       H=E_U+E_V,\qquad \Lambda\cap H=L_U\oplus L_V,
       \qquad \eta(x)\in\{1,-1\}\quad(x\text{ exterior}),
\]
with $\eta$ a primitive integral height over $H$. Indeed the layer for $U$ contains $V$ so equals $V$ by that lemma. Here $\R^7=E_U\oplus E_V\oplus N$ with $N$ the common kernel line of the two families of step covectors \S\ref{GlobalExt_Height:ss1}. Write $\pi_U,\pi_V$ for these projections. At either exterior height both projected residues are fixed modulo their factor lattices, and neither is integral since otherwise the first projection test of \S\ref{GlobalExt_Height:ss3} would split $P$.

Apply the shifted triangle classification Theorem \ref{L7_Fixed:num1}, using Section~\ref{sec:L7_Shift}, to the tetrahedron. Choose the sign of $\eta$ so a translated triangular facet $A=U\setminus\{u_3\}$ occurs at height one with projected shift $p$. At height minus one there is at most the singleton projection $u_3-p$. Hence all four translated facets occur at height one. By that classification, at any fixed $V$ position occurring at height one the actual sites are exactly
\[
                   X_{ij}=z+u_i+u_j,\qquad 0\le i<j\le3 ,
                   \qquad \pi_U z=p-u_3 .
\]
Indeed the six positions listed there are the three in $p+A$ and all three in $p+\{a+b-u_3:a,b\in A,\ a\ne b\}$. They are connected by steps of $U$ and forced together at one height and $V$ projection. We call each such set of six a group. We regard $X_{ij}=X_{ji}$. The parity differences of a group fill $[L_U]$, since pairs with intersecting index sets supply the six steps, and disjoint pairs give the omission $\kappa_U=[\sum u_i]$. The differences from $U$ to a group give, modulo the fixed offset, all odd subsets of the four indices, filling another coset of eight. Figure~\ref{fig:centers} compares the common midpoint of the complementary pairs with the common centroid in Theorem~\ref{Six_Centers:positive}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
 \begin{scope}
  \foreach \i/\x/\y/\pos in {1/-.48/1.5/above,2/-1.65/-.96/below left,3/2.13/-.54/right}{
   \draw[blue!55!black,semithick] (0,0)--(\x,\y);
   \fill[blue!55!black] (\x,\y) circle (2pt) node[\pos] {$a_{\i}$};
  }
  \foreach \i/\x/\y/\pos in {1/.26/-1.46/below,2/1.74/.98/above right,3/-2/.48/left}{
   \draw[orange!80!black,dashed,semithick] (0,0)--(\x,\y);
   \node[\pos,orange!80!black] at (\x,\y) {$b_{\i}$};
   \fill[orange!80!black] (\x,\y) ++(-2pt,-2pt) rectangle ++(4pt,4pt);
  }
  \fill[white] (0,0) circle (3pt);
  \fill (0,0) circle (1.7pt);
  \node at (0,-2.33) {$\displaystyle\frac{a_1+a_2+a_3}{3}
                          =\frac{b_1+b_2+b_3}{3}$};
 \end{scope}
 \begin{scope}[xshift=7cm]
  \foreach \a/\b/\x/\y/\pos/\opp in {01/23/.71/1.45/above/below,02/13/2.1/.28/right/left,03/12/1.3/-1.1/below right/above left}{
   \draw[blue!55!black,semithick] (-\x,-\y)--(\x,\y);
   \fill[blue!55!black] (\x,\y) circle (2pt) node[\pos] {$X_{\a}$};
   \fill[blue!55!black] (-\x,-\y) circle (2pt) node[\opp] {$X_{\b}$};
  }
  \fill[white] (0,0) circle (3pt);
  \fill (0,0) circle (1.7pt);
  \node at (0,-2.33) {$X_{01}+X_{23}=X_{02}+X_{13}=X_{03}+X_{12}$};
 \end{scope}
\end{tikzpicture}
\caption{Two affine relations shown in projection. The two triples in
Theorem~\ref{Six_Centers:positive} have a common centroid (left).
In a group at height one in \S\ref{S7_AllFour:ss1}, complementary
index pairs give three segments with a common midpoint (right).
The drawings encode neither angles nor face incidences.}
\label{fig:centers}
\end{figure}

No triangular facet $B'$ of $V$ has a translate at height one. Otherwise all sums of that triangle with a whole group occur by the forced $U$ steps. This gives an array of $B'$ with ten entries in its layer $Y_{B'}$, namely $U$ and the six positions just described after compensating translations. Its differences represent the whole binary hyperplane generated by the $U$ and $B'$ differences and one extra height-one generator. Indeed we just checked the eight plus eight parities, and $B'$ supplies all its own differences in parity. The planes in question are independent by the saturation above, the triangle lattice basis in the three-cell list, and height one.

Every ambient step of a parity in this hyperplane is the corresponding difference up to sign. It cannot change both coordinates by the exchanged pair with equal midpoint. Steps in the ten-entry layer have normals in a span of dimension at most four. In fact $Y_{B'}$ is a translated proper dual face by \S\ref{GlobalExt_Grid:ss2}. Integrate a scaling on it. The ten integrated values belong to two translates of the three-space of $U$ step covectors, by connectedness within each of the two groups using these steps. Any edge joining the entries has normal parallel to their integrated difference. Adding the $B'$ covectors gives dimension at most six. Thus a common nonzero annihilating direction is free by \cite[Lemma 2.14]{G}, since every dual triangle has a step with parity in the hyperplane. This contradiction proves the assertion.

\subsection{The direction normal to the array in the dual fan}\label{S7_AllFour:ss2}
Write $C_x$ for the closed tangent cone at $o$ of the tile at the site $x$, in displacement coordinates. These cones give the complete pointed fan dual to $D$. We say a direction retains the sites whose cones contain it. For a direction on $N$ retention propagates along steps of $U,V$, by the defining wall equalities. If a nonzero direction there retains only old sites, it retains all of them. This makes $O$ a genuine six-facet. Its only edges are in the individual factors by the exchanged midpoint test. Their repeated inequalities give the product transverse cones because the two systems of normals have independent spans of dimension three, as in \S\ref{L7_RankSix:ss1}. In particular if $O$ is not genuine each sign of $N$ retains at least one exterior site, in different components under steps of $U,V$ by pointedness.

Suppose first that all exterior sites are at height one. If their graph by $U,V$ steps is disconnected, pick one group in each of two components and compare entries with the same $U$ projection. Their difference belongs to $L_V$ by saturation. If its parity is represented by a difference in $V$ then a translated contact in $V$ connects the groups by $V$ steps. The only possible omission is therefore the tetrahedral $\kappa_V=[\sum_{v\in V}v]$. There are precisely two groups, since all groups in a given component must have the same $V$ parity relative to a fixed height-one origin by comparison with a group in the other component. Their entries with equal $U$ projections then coincide by parity distinctness.

The layer $Y_A$ is now exactly $V\cup\{x,y\}$ with $x,y$ the two translation positions at height one. This follows from the six-position list, in which the translate of $A$ is unique. Its site rank is four since $x-y\in L_V$. Its parities modulo $[L_A]$ form an affine circuit of six elements by $[x-y]=\kappa_V$. Its order exceeds three, and is at most five since its step normals annihilate $E_A$. Order four is impossible, since the pair differences of the six sites fill all sixteen classes in their lattice, the tetrahedral omission covered by $x-y$ and the eight remaining classes by differences against $x,y$. Together with the triangle differences this gives a whole parity hyperplane and a free direction as before. Here the combined lattice $L_A+L_V+\Z x$ is saturated since the two triangle generators extend to a tetrahedral lattice basis and $\eta(x)=1$. Thus the polytope obtained from the scaling of $Y_A$ is a five-simplex.

By Corollary \ref{Six_Centers:num3}, the two groups cannot retain opposite signs of $N$. To verify its remaining hypothesis, $\pi_U x=\pi_U y=p=t(u_3-\pi_A u_3)$ with $0<t<1$ by Theorem \ref{L7_Shift:num1}, where the triangle projection is along its own common kernel. Retention at either position propagates along the whole group. This proves that $O$ is genuine in the one-height case.

\subsection{Propagation on the second factor}\label{S7_AllFour:ss3}
We give a side test valid for both height patterns. Suppose $U+B'$ is genuine and supported and $r$ is a side of $B'$. Telescope at $U+r$ the change on $r$ less that on an edge of $U$. A contributing ridge with the $r$ class active has two active classes. By the product list \cite[Theorem 7.1]{I} it can only be $U$ times a triangle through $r$. Such a triangle must be in $V$, since the layer for $U$ equals $V$. If the $r$ class is inactive, it splits off and all sites are paired by $r$. If only old sites occur, the subarray rule \S\ref{L7_RankSix:ss1} gives $U$ times a square of $V$ through $r$. Indeed any face contained on sites in the array consists of a subarray of faces of the factors, by testing the outgoing factor inequalities and following their tight edges. The normal ranks then give the sum of the orders. Thus this also is a genuine product.

An exterior pair on $r$ that lies in a reflected row of a triangular facet of $V$ through $r$ cannot enter such an interval product. In fact in this pair and the old pair the two matched sums are equal to the third matched sum of the rows. Their common midpoint puts the third old site in the interval product as well, impossible by strict intermediacy on $r$. All sites in a genuine interval product are at one of its two extreme strip levels. Hence if there are no exterior pairs on $r$ except such reflected pairs, the other facet of $V$ through $r$ gives a genuine product with $U$. When it is triangular this product has the same nonzero oriented coefficient by the opposite boundary incidences.

\subsubsection*{Only one height}

For this case we have shown that $O$ is genuine and every triangular facet of $V$ fixed. We check propagation among all of them. At one chosen $U$ projection in the six-position list, take the set of exterior entries at that projection. It records all $V$ steps of exterior sites, including translated and reflected triangles, since the six positions are forced together. Differences of entries are in $L_V$, and whenever a parity is represented in $V$ the corresponding contact is a translate of a contact in $V$.

For tetrahedral $V$ call a label obstructed if it occurs in an exterior pair which is in no reflected row through that pair. No two obstructed labels meet in the tetrahedron. In fact take two exterior pairs with incident labels $r,s$. If they meet at a vertex, their other endpoints have the parity of the third side in that triangle. Thus the three positions give a translated or reflected triangle. The first is excluded and the second cannot give the specified obstruction. Here one may use that a triple with all three differences tetrahedral steps is a translate of a triangular facet or its negative, since in tetrahedral affine coordinates two roots with difference a root have a common positive or common negative index. If the two pairs are disjoint, their four cross differences have distinct parities because $[r],[s]$ are independent. At most one can have the omitted parity, so for either pair one endpoint of the other completes a triple of steps, giving the same contradiction. Deleting the corresponding matching in the tetrahedral facet adjacency graph leaves it connected.

For octahedral $V$ any two exterior positions at this projection differ by an edge step, since a diameter parity would supply the entire translated octahedron through the contact, contrary to fixed triangles. Any three such positions would give a translated triangle of $V$. To see this for the signed unit axes, the two outgoing steps have two signed coordinates each. For their difference to be a step they must share exactly one signed coordinate, with the other two on distinct axes. This gives the three signed axes of a translated triangle. Thus there is at most one obstructed step label. It deletes at most two edges of the cube graph of triangular facets, leaving it connected. For instance the two parallel translates of the corresponding original step lie on opposite edges of the octahedron, and each deleted cube edge can be bypassed on a square avoiding the other.

For a square pyramid use its basis of two square directions and the apex $h$ with base corner zero. The exterior entries at the given $U$ projection occur in at most two consecutive levels of the apex coordinate since all the difference parities are represented and the contact translations give actual differences from $V$. For the last assertion, within the square diagonal contact both diagonal directions are allowed. When both levels occur, every cross difference is an apex step, from a lower entry to an upper entry. There is only one lower entry. Indeed at any upper entry, two lower entries yield a translated triangular facet if their corresponding base corners are adjacent. Opposite corners give a translated whole square by diagonal contact, supplying the other two lower entries and again a translated triangle. With just one lower entry, two or more upper entries supply reflected triangles through each corresponding apex step. This is immediate for adjacent corners, and a diagonal again supplies the full square. Thus at most one apex step is obstructed. The cycle of four triangular facets joined across apex steps remains connected. This completes the propagation and hence the theorem for a single exterior height.

\subsubsection*{Both heights}

Use the original fixed $B$. For opposite-height exterior sites their $V$ parity difference, in the direct sum of the horizontal parity spaces, lies outside $[L_B]$. Otherwise vary the positive entry over its six positions at fixed $V$ projection. One can avoid the single omitted $U$ parity, so the difference would match an old pair in the genuine $U+B$. Contact translation would force equal heights. As the binary quotient $[L_V]/[L_B]$ has dimension one, all differences within either sign have $V$ parity in $[L_B]$.

For each sign fix a common $U$ projection, possible by the positive six-position list and the negative singleton. Differences among these sites now have parities represented in $B$ alone, so they form a single group by steps of $B$. The group is a singleton, a pair, or a reflected triangle by \S\ref{Triangular_Sections:ss4}, since $B$ is fixed. Thus each sign can obstruct at most one side of $B$. Take a side $r$ obstructed at neither sign. The side test forces the genuine $U+S$ where $S$ is the other facet of $V$ through $r$, possibly a square. Its differences fill its binary plane for either a triangle or a square. Repeating the parity argument confines within-sign differences also to $[L_S]$. The two planes are distinct by the three-cell list, so their intersection is the line of $r$. A reflected triangle is now impossible, and a two-element group would have to be an unreflected pair along the chosen side. In selecting $r$ we excluded every two-element group of $B$ on this side. Consequently there is just one $V$ position at each sign.

There are exactly six positive entries $X_{ij}$ and one negative entry, denoted $y$. No exterior step of $V$ occurs, so all its triangular facets are fixed. Propagating across the connected graph of triangular facets as before, without any exterior pair, gives all $U+B'$ genuine with the same nonzero coefficient. In the pyramid case the same test gives the genuine $U$ times the base square as well.

\subsection{The scalings on opposite sides}\label{S7_AllFour:ss4}
Suppose for contradiction that $O$ is not genuine. Then a common generator $d$ of $N$ can be oriented so $d$ is retained by the six $X_{ij}$ and $-d$ by $y$. Indeed the first six are connected by $U$ steps, so each sign must occur on one of the two groups and pointedness separates them. One sign could also be retained by the old array. We allow this possibility in the calculations.

For every triangular facet $B'$ of $V$ the two six-facets at $U+B'$ have respectively the extra site $y$ and all six extra sites $X_{ij}$, with no extra sites of the other sign in each. To justify this, take a direction $l$ retaining precisely $U+B'$. Its common cone is two-dimensional, and $l$ is in its relative interior. Its linear span is the plane of the equalities on the two factors of the product and contains $N$. It is not parallel to $d$, by propagation among old sites. Follow $l+t d$ for $t\ge0$ until reaching a boundary ray, or use $d$ itself if the common cone contains it. Only the positive exterior group can join on this side, since adding $-t d$ would retain at $l$ any $y$ that joined at finite $t>0$, and pointedness excludes it at $d$. At a finite endpoint no additional old site can join, since that would retain the whole array by the subarray rule and give a direction in $N$. Hence the positive group joins, and by the $U$ equalities all six join together. The same argument in reverse gives the negative group. These are the two boundary rays of the cone, proving the assertion. In case of an endpoint in $N$ the corresponding six-facet contains the entire old array as well.

Fix integrated scaling covectors $L_i$ for $U$ and $M_b$ for $b\in V$, taking zero at the chosen origins. They give normal fan realizations of the two factors by \cite[Lemma 7.2]{I}. We evaluate them on the whole displacement space, so $L_i$ vanish on $E_V+N$ and $M_b$ on $E_U+N$. Fix a triangular $B'$. On each of the two six-facets normalize the scaling to agree with $L_i$ on the $U$ edges of $U+B'$ and choose its integrated translation so the old entries there are
\[
                     L_i+\beta_{\pm,B'} M_b,\qquad b\in B'.
\]
The scale ratios $\beta_{\pm,B'}$ are positive. The signed comparison on $U+B'$ is, up to sign, their logarithmic difference.

Every $y,u_i+b$ is an edge pair. Indeed the midpoint has height $-1/2$, so a second opposite pair in its contact would have the same negative site $y$, which is impossible. The contact dual of a pair is centrally symmetric and a fixed site at the midpoint is excluded since a center is interior to its tile. A pair with no second opposite pair is therefore an edge. Likewise $X_{ij},u_k+b$ is an edge pair exactly for $k=i$ or $j$. An equal sum would have to use one positive site and an old site at the same $V$ entry. Affine independence of $U$ says that the multiset of three indices is determined. With a repeated index the pair is unique, while with three distinct indices there are exchanged pairs.

Write $W_{B'}$ for the integrated value at $y$ on the negative six-facet. On the positive six-facet the integrated value at $X_{ij}$ has form
\[
                             Z_{B'}+L_i+L_j.
\]
Indeed compare the two occurrences of the step $X_{ij}-(u_i+b)=X_{kj}-(u_k+b)$, where $i,j,k$ are distinct. The difference between its integrated increments is parallel to its facet covector, which annihilates $u_i-u_k$ by repetition. On the other hand the difference is parallel to $L_i-L_k$, since $X_{ij}-X_{kj}=u_i-u_k$ is itself a step. Thus it vanishes. Connectivity of the index pairs gives the asserted formula.

The two scale ratios and the two extra covectors are independent of $B'$. For a fixed $b$, the covector $W_{B'}-\beta_{-,B'} M_b$ is determined by requiring its differences from all $L_i$ to be parallel to the corresponding directed facet normals at the edges from $u_i+b$ to $y$. Indeed two different candidate points would make all the $L_i$ collinear. The same argument determines $Z_{B'}-\beta_{+,B'} M_b$ by adding each $L_j$ instead, using the edges from $u_i+b$ to $X_{ij}$. Across two triangles with common edge we thus have equality at two distinct $b$, so the multipliers agree and so do the covectors. The triangular facet graph is connected. Write the common data as $W,Z,\beta_-,\beta_+$.

\subsection{Comparison across the exterior sites}\label{S7_AllFour:ss5}
For any positive site $X_{ij}$, the projection onto $E_U$ of $y+X_{ij}$ is $u_i+u_j$ by the opposite-height positions. Consider first the case that these two sites are not adjacent for some $i,j$. Their contact dual is proper, since otherwise $D$ is centrally symmetric interchanging the two heights, impossible by their multiplicities. A second opposite pair must be old and has form $u_i+b,u_j+b'$ by the projection. The entries $b,b'$ are different since the parity of $y-X_{ij}$ has $V$ component outside the plane of $B$. Both exchanged corners are also in this contact. Inside it we can therefore take two old rows $u_i+c,u_j+c$ for $c$ on an edge of $V$. Indeed follow a path in the contact dual of $b,b'$ in the $u_i$ row. All its entries are in the given contact dual by face inclusion. They are repeated in the $u_j$ row by the subarray rule.

Integrate a scaling on the proper contact dual and normalize on $u_i-u_j$ in the first row. The increment on that step in the second row is the same, since the two paths around the rectangle use independent normal directions. Translate the integrated values in the first row so the two old values are $L_i,L_j$. These uniquely determine the respective values at $y,X_{ij}$ as
\[
                  W-\beta_-M_c,\qquad
                  Z+L_i+L_j-\beta_+M_c
\]
for the first $V$ entry $c$. Indeed each exterior site is adjacent to both old sites, with two nonparallel incident facet normals. Parallel normals would give identical or opposite steps, impossible by the distinct entries and the heights. Repeating with the second $V$ entry, the change of translation of the old edge must compensate both displayed changes. Thus $\beta_-=\beta_+$, contrary to support.

We now assume all pairs $y,X_{ij}$ are edges. We compare their actual linear walls with the inequalities at old sites. Let
\[
                       w=-W(d),\qquad z_0=Z(d).
\]
These are nonnegative, by applying the incident wall inequalities on $-d$ at $y$ and $d$ at $X_{ij}$. If either vanishes, that sign of the line is retained by the old sites also, by equality in the adjacent wall. Both cannot vanish since old cones are pointed.

Use direction coordinates $P_0+Q+t d$ with $P_0\in E_U$, $Q\in E_V$. Write
\[
                         M(Q)=\max_{b\in V} M_b(Q).
\]
Suppose $i,j$ index the largest and second largest $L$ values on $P_0$, in this order, allowing ties. At an old site the inequalities toward other old sites require a maximizing $U$ entry and a maximizing $V$ entry by the factor fans. The remaining inequalities, exactly those of the edges listed in \S\ref{S7_AllFour:ss4}, then amount to
\begin{align}
 w t&\ \ge\ a_i(P_0,Q):=W(P_0+Q)-L_i(P_0)-\beta_- M(Q),\label{S7_AllFour:lower}\\
 -z_0 t&\ \ge\ b_j(P_0,Q):=Z(P_0+Q)+L_j(P_0)-\beta_+ M(Q).\label{S7_AllFour:upper}
\end{align}
In particular these conditions suffice for retention at an old site since its chamber is defined by its incident facet inequalities. The second line uses that among the positive sites adjacent to $u_i+b$ the largest increment toward one of them is attained at $X_{ij}$. In the tied case the test is unchanged under any consistent choice of the two largest values.

Thus some $t$ retains an old site if and only if $F_{ij}(P_0)\le G(Q)$, where
\begin{align*}
 F_{ij}(P_0)&=z_0(W-L_i)(P_0)+w(Z+L_j)(P_0),\\
 G(Q)&=(z_0\beta_-+w\beta_+)M(Q)-(z_0 W+w Z)(Q).
\end{align*}
This includes the cases $w=0$ or $z_0=0$ directly. We have
\begin{equation}\label{S7_AllFour:positive}
                         G(Q)>0\qquad (Q\ne0).
\end{equation}
Indeed for every facet $S$ of $V$, $U+S$ is genuine. A direction retaining precisely that product projects to zero on $E_U$ and to the corresponding nonzero facet ray in $E_V$, since its two retaining factor faces are $U,S$. Both inequalities are strict there as no exterior site is retained. Their weighted sum gives positivity on the ray. In each cone of the factor fan the function $G$ is linear, and the rays of that cone are its facet rays at the corresponding vertex. This proves \eqref{S7_AllFour:positive}.

Fix $i,j$ and consider the direction
\[
                 l=(y+X_{ij})/2-o=P_*+Q_*+t_*d .
\]
It retains exactly $y$ and $X_{ij}$ by the relative interior property of a facet midpoint. No direction in $l+\R d$ retains an old site. For a positive displacement along $d$ it lies in the cone of $X_{ij}$, and an intersection of this cone with an old one is a face. A sum $l+s d$, $s>0$, in that face would force $l$ into the same face. The negative case uses $y$ instead.

The $U$ projection $P_*=(u_i+u_j)/2-\pi_U o$ gives a tie of $L_i,L_j$ strictly above the other two entries. Indeed $o$ is on the common bisectors for the old $U$ edges at $V$ entry zero, and $u_j$ is strictly intermediate on each strip from $u_i$ to a third vertex. Thus $F_{ij}(P_*)>G(Q_*)\ge0$. There are open sets of $P_0$ on both sides of this tie with the same two leading indices and with $F$ positive for the indicated ordering.

For either ordering, in the region
\[
                           F_{ij}(P_0)>G(Q)
\]
with these two strictly leading indices, the entire line over $P_0,Q$ has no old site. Only $y$ and $X_{ij}$ can occur. In fact any other positive entry has an improving step replacing an index by a missing leading index, since the corresponding wall is the $U$ step wall. The two remaining cones cover the line and meet at their linear wall
\[
                              t=J(P_0,Q).
\]
This is a linear functional, the same for both orders of $i,j$. The wall is transverse to $d$, since otherwise the equality on $d$ would retain $y$ as well as $X_{ij}$, contradicting pointedness since $-d$ is retained by $y$. The cone of $X_{ij}$ covers the upper half of each such line and that of $y$ the lower half by their recession directions.

At the boundary $F_{ij}(P_0)=G(Q)>0$ with $i,j$ still strictly leading, we claim
\begin{equation}\label{S7_AllFour:both}
                  wJ=a_i(P_0,Q),\qquad -z_0 J=b_j(P_0,Q).
\end{equation}
Both exterior cones retain the point on the indicated wall by taking a limit with $Q$ scaled slightly toward zero. At equality there is a $t$ satisfying equality in both old inequalities, even if one of the two weights vanishes. The maximizing old site there is on its actual walls toward both $y$ and $X_{ij}$. Hence those two sites are both retained there by the facet equalities. Transversality gives $t=J$, proving \eqref{S7_AllFour:both}.

In each full-dimensional chamber of $V$ with maximizer $b$, replace $M$ by $M_b$ in the two linear expressions $a_i,b_j$, denoting the results by $a_{i,b}, b_{j,b}$. Use a linear expression
\[
      R_b=
      \begin{cases}
                a_{i,b}/w,&w>0,\\
                -b_{j,b}/z_0,&w=0 .
      \end{cases}
\]
By \eqref{S7_AllFour:both}, $J-R_b$ vanishes on a relatively open subset of the hyperplane $z_0a_{i,b}+w b_{j,b}=0$. Such a subset exists since $F_{ij}>0$ on an open set of the first ordering, and any interior vector of this chamber can be scaled to achieve $G(Q)=F_{ij}(P_0)$ by \eqref{S7_AllFour:positive}. It follows by linearity that
\[
                  J=A a_{i,b}+C b_{j,b},\qquad wA-z_0 C=1.
\]
The constants here are independent of the chamber $b$, since the multiple of $z_0a_{i,b}+w b_{j,b}$ in $J-R_b$ is determined by evaluation on $E_U$, where the expressions are independent of $b$ and $F_{ij}$ is not identically zero. Comparing any two different $V$ entries now gives
\[
                      A\beta_-+C\beta_+=0.
\]
Together with $wA-z_0 C=1$ this determines $A,C$ uniquely. The opposite ordering of $i,j$ therefore gives exactly the same constants. Comparing the two formulas for the same linear $J$ yields $(A+C)(L_i-L_j)=0$. Thus $C=-A$, and $\beta_-=\beta_+$, again contrary to support.

This contradiction proves that $O$ is a genuine six-facet. All the triangular products in the conclusion have one common oriented coefficient by \S\ref{S7_AllFour:ss3}. A single adjustment of the log scales of the second factor on $O$ cancels it at every one of them, using the induced boundary orientations. This proves Theorem~\ref{S7_AllFour:main}. \hfill$\square$

\division{VII. Periodic agreement}
\noindent
We now compare the scalings at the vertices of a seven-dimensional tiling,
using the logarithms of \S\ref{compare}. For an indecomposable tile without a free direction and with vertex
scalings, Theorem~\ref{S7_Square:main} confines the
discrepancies to products of a triangle and a four-cell with triangular
two-faces. Theorem~\ref{S7_Seam:main} treats adjacent terms with different
spans, and the equation along a common side eliminates the remaining
periods. Theorem~\ref{S7_Periodic:main} gives the affine realization
from vertex scalings. Section~\ref{sec:MainProofs} assembles the arguments.

\section{Comparisons containing a tetrahedron}\label{sec:S7_Small}
\noindent Call a dual six-cell a \emph{comparison}. It is supported if the changes between the scalings of its two incident seven-cells differ on two active classes.

By the product decomposition of \cite[Section~7]{I} in the scaled cells, a comparison having at least two active classes is of one of the following types.
\begin{itemize}
\item In a \emph{small} comparison all the factors corresponding to the classes have order at most three.
\item In a \emph{large} comparison the factors are a triangle and a four-cell of one class.
\end{itemize}
Products here use actual site sums and the actual face incidences. No cubes are excluded.

\begin{thm}\label{S7_Small:num1}\label{S7_Small:main}
Assume all dual seven-cells have scalings, $P$ is indecomposable, and $P$ has no free direction. For \emph{any} choice of the scalings, no small comparison is supported.
\end{thm}

We use the calculations in Section~\ref{sec:GlobalExt_HeightProducts} for products of factors of order at most three. The problem is to control their interaction with products containing a four-cell. Nonperiodic choices of scalings are allowed, because the argument stops at a free direction.

\subsection{Preliminary facts}\label{S7_Small:ss1}
For any finite site set $X$ use $E_X=\lin(X-X)$ and let $L_X$ denote its lattice of differences. The following are the inputs from \S\ref{GlobalExt_HeightProducts:ss1} and Theorem \ref{GlobalExt_RankSeven:num1} and Corollary \ref{GlobalExt_RankSeven:num2}.
\begin{enumerate}
\item A comparison with two active classes has site hull realizing its incidences, of dimension six, and $L_X=\Lambda\cap E_X$. The same convex hull description holds in both incident seven-cells. Each four-factor has lattice height one over every facet, measured in its own difference lattice.
\item In a product of small factors the block spaces sum directly, and normals of each block annihilate the other blocks and detect the whole of their own block. Its difference lattice is saturated. For a comparison these spaces and the line $N$ parallel to the primal edge give a direct decomposition of the ambient space.
\item For a small comparison $O$ and primitive integral height $\eta$ over $E_O$, if $|\eta(q)|=1$ then the projection of $q$ to any block along the other blocks and $N$ is outside that block's lattice. This is the projection test of Lemma \ref{GlobalExt_HeightProducts:num4}, proof, using indecomposability. A supported small comparison has a tetrahedral factor.
\end{enumerate}

Fix a supported small comparison written
\[
                 O=A+V,\qquad V\ \text{a tetrahedron}.
\]
Here $A$ has order three and has an active class. It is a tetrahedron, octahedron, square pyramid, or triangular prism, by the three-cell list and Section~\ref{sec:GlobalExt_HeightProducts}. Given a triangular facet $B$ of $V$, write $V=B\cup\{v\}$ and $G=A+B$. Choose origins on the two factors of $G$. We must examine large comparisons having facet $G$ and a change between the two active classes of $G$. In a large comparison the triangle must be retained in this facet. Dropping it to an edge would leave a single active class. The triangle retained is $B$, or the triangular factor of a prism $A$.

\subsection{Extending the three-cell}\label{S7_Small:ss2}
\begin{lem}\label{S7_Small:num2}\label{S7_Small:unit}
Suppose $O'=B+T$ is a comparison with $A$ a facet of the four-cell $T$. The spans of $O,O'$ differ and $|\eta(w)|=1$ for each $w\in T\setminus A$.
\end{lem}
\begin{proof}
The two lattice extensions of $L_G$ in $L_O,L_{O'}$ are generated respectively by $v,w$, by the height-one property. If the spans coincide then $w=\pm v+g$ with $g\in L_G$. Project to the plane of $B$ along the common kernel of its edge covectors. The projection of $w$ is zero by the product $O'$, and that of $g$ belongs to $L_B$. The projection of $v$ does not belong to $L_B$, since it is strictly intermediate in all three triangle strips, whereas the only integral positions satisfying the strips are the triangle vertices \S\ref{GlobalExt_Height:ss1}. This is a contradiction.

Suppose first that $\eta(w)$ is even. In $\Lambda/2\Lambda$ the parity of $w$ then belongs to the direct sum of the parity spaces of $A,V$. In every three-factor all parities are differences of entries, with just one omission for a tetrahedron, the sum of its four entries \S\ref{GlobalExt_HeightProducts:ss1}. Choose $a\in A$ so the $A$ component of $w-a$ is represented by such a difference. Also choose $b,b'\in B$ making the $V$ component of $w-a+b-b'$ represented by a difference in $V$, since the choices vary over a plane. Thus a pair in $O'$ of height difference $\eta(w)$ has the same parity difference as a pair in $O$. The two contacts are translates because their midpoints differ by a lattice translation and belong to the relative interiors of their contacts. Their contact duals are translates as well. All sites in the first contact dual would therefore have equal height, impossible.

Suppose next that an odd prime $p$ divides $\eta(w)$. In the rank-two lattice $\Lambda/L_G$ the two primitive vectors $v,w$ are dependent modulo $p$, hence
\[
              m v+w+g\in p\Lambda,\qquad g\in L_G,\qquad
              1\le |m|\le(p-1)/2 .
\]
Set $\alpha=m/p$, $\beta=1/p$, and $\rho=1-|\alpha|-\beta>0$. We construct a nonzero lattice vector
\[
              X=\alpha v+\beta w+g'/p,\qquad g'\equiv g\bmod pL_G ,
\]
as a mixture of product differences. Use weights $|\alpha|,\beta,\rho$ on differences respectively in $O,O',G$. In the first part fix the $V$ entry $v$ at the endpoint of sign $\operatorname{sgn}\alpha$ and let the opposite $V$ entry range in $B$. In the second part fix $w$ at the positive endpoint of the extended $A$ block and let its opposite entry range in $A$. All free old endpoints in each block may be mixed independently.

On $B$ the old contribution can realize its residue of $g/p$. Indeed, if $a,b$ are the total prescribed positive and negative weights in this block, we require
\[
                       (1-a)y-(1-b)z,\qquad y,z\in\operatorname{conv}B .
\]
Represent the three barycentric coefficients of the residue modulo $p$ in $[0,p-1]$, choosing the coefficient at the origin to make the total $p(k+b-a)$ for an integer $k$. Subtract $p$ from the $k$ largest entries. The positive sum is at most
\[
                   \left\lfloor p(3-k)(k+b-a)/3\right\rfloor
                        \le p(1-a).
\]
Here $a+b=|\alpha|<1/2$, giving the bound at $k=1,2$, and $k=0,3$ are immediate. Use the resulting positive and negative parts divided by $p$ and add common mass if necessary.

On $A$ we need $(1-1/p)y-z$ with $y,z\in\operatorname{conv}A$. The rounding argument in the proof of Lemma~\ref{GlobalExt_HeightProducts:num3} applies here. For clarity, the simplex calculation on a block of $s\le4$ entries, including a basis tetrahedron in a square pyramid, has total $kp-1$. Subtracting $p$ from the $k$ largest residues leaves positive sum at most
\[
                       \left\lfloor(s-k)(kp-1)/s\right\rfloor
                         \le p-1 .
\]
For $s=3$ the unrounded bounds at $k=1,2$ are $2(p-1)/3$ and $(2p-1)/3$, both strictly less than $p-1$ since $p\ge3$. In the strict case use the common remainder on every old vertex. At equality only $s=4$ and $k=2$ or $3$ occur. For $k=3$ the three negative entries give at least two genuine directed steps in $y-z$, even in a square pyramid, where there is just one nonedge among the four entries. For $k=2$ there are two negative and two positive entries, since a single positive would require three residues at least $p-1$, exceeding the total $2p-1$ for $p\ge3$. Again one can use two genuine directed steps with positive weights. In a prism apply the strict lower-dimensional bounds separately to the triangle and the interval. In an octahedron use centered signed unit axes and the even-sum difference lattice. The old contribution is a translate of the $\ell^1$ ball of radius $2-1/p>3/2$. Nearest-integer rounding followed if needed by parity correction at the largest absolute residual gives error at most $3/2$, so $y,z$ can be interior.

Thus $X\in2P$ and independence modulo $E_G$ gives $X\ne0$. A supporting facet at $X$ would have a step common to both products by the positive weights, using the midpoint argument of Lemma \ref{GlobalExt_HeightProducts:num2}. That argument applies to any product, since a facet through a site difference contains the entire contact after halving and translating, hence gives an edge at the corresponding old site. This step lies in $E_G$. In $O$ it must be a step of $A$ or $B$. A $B$ step cannot support the first weight because $v$ is strictly intermediate in its strip. A step of $A$ cannot support the same weight either, since its $A$ portion uses $y-z$ permitting zero or two distinct pure directed steps with positive weights, as just checked. The covector of such a step annihilates the $V$ portion. Thus $X$ is interior, contrary to packing.
\end{proof}

\begin{lem}\label{S7_Small:num3}\label{S7_Small:two}
There are at most two triangular facets $B_i$ of $V$ for which a comparison $B_i+T_i$ extends $A+B_i$ on the $A$ side.
\end{lem}
\begin{proof}
Select $w_i\in T_i\setminus A$ for each such facet. Use common positions on $A,V$, so $w_i$ denotes a position continuing $A$ and the sites are $w_i+b$ for $b\in B_i$. Changing the origin within $B_i$ does not affect the extension difference $w_i-a$ for a fixed $a\in A$. By Lemma~\ref{S7_Small:unit} all $w_i$ have odd height. After fixing a common lattice vector of height one, let $r_i$ denote the $A$ parity component of the difference of $w_i$ from that vector.

If $r_i-r_j$ is the parity of $a_i-a_j$ with $a_i,a_j\in A$, a pair of differences
\[
                  w_i-a_i+b_i-b_i',\qquad w_j-a_j+b_j-b_j',
                  \qquad b_k,b_k'\in B_k
\]
can be chosen to have equal parity. Indeed the difference parities of the two distinct triangular facets are distinct planes spanning the three-dimensional parity space of $V$. The translated contact duals contain a common step of nonzero height, by a graph path between the two sites of the first pair. It has absolute height one by Lemma~\ref{S7_Small:unit} and the common side of the facet $A$ in $T_i$. In each comparison every such step comes from $T_k$, so is annihilated by all step covectors of $B_i$ and $B_j$. Together these covectors span the covectors of $V$, by a scaling on the tetrahedron and the fact that the two faces span $E_V$. Its projection on $V$ is therefore zero, contrary to the projection test.

Thus $r_i-r_j$ must always be an omitted parity. This can happen only for a tetrahedron $A$, with one fixed nonzero omission. Three indices would have two equal $r_i$, impossible.
\end{proof}

\subsection{The additional prism possibility}\label{S7_Small:ss3}
\begin{lem}\label{S7_Small:num4}\label{S7_Small:prism}
Suppose $A=C+I$ for a triangle $C$ and an interval $I$. A large comparison $C+T$ with $I+B$ a facet of $T$ cannot occur at $G$.
\end{lem}
\begin{proof}
If its span differs from that of $O$, place the two comparisons as $C+(I+V)$ and $C+T$ with old common three-cell $I+B$. Choose $w\in T\setminus(I+B)$. The index $n=|\eta(w)|$ is at least three. Indeed the projection of $\Lambda$ to the triangle $C$ along the common kernel of its covectors, modulo $L_C$, has order dividing $n$ since it vanishes on the combined lattice. Order at most two would give a free direction by the width criterion in Lemma~\ref{width}.

In $\Lambda/L_G$ the primitive $v,w$ therefore satisfy
\[
            m v+w+g\in n\Lambda,\qquad g\in L_G,\qquad
            \gcd(m,n)=1,\quad 1\le |m|<n/2.
\]
Use the preceding rounding with $n$ in place of $p$, and $\alpha=m/n,\ \beta=1/n$. The common triangle $C$ is wholly free, so its residue can be reduced into $\operatorname{int}_{E_C}\operatorname{conv}(C-C)$ by rounding the two lattice coefficients into $[-1/2,1/2]$ with opposite signs at a double tie. In each block $I,B$ the prescribed weights satisfy
\[
                 a=\max(\alpha,0)+\beta,\qquad b=\max(-\alpha,0),
                 \qquad a+b\le (n+1)/(2n)<1 .
\]
The simplex bound for $s=2,3$ entries,
\[
           \left\lfloor n(s-k)(k+b-a)/s\right\rfloor\le n(1-a),
\]
still holds. For $s=2,k=1$ it is strict by $a+b<1$. For $s=3,k=1,2$ the excess before rounding down is respectively $n(a+2b-1)/3$ or $n(2a+b-1)/3$, each less than one. At equality the two old positions give at least two directed steps. Indeed if there were only one positive entry and one negative, we would have $k=1$ and the positive residue $n(1-a)$ would exceed the subtracted largest residue $nb$, a contradiction. All other cases permit zero with positive weight or two directed steps in the old difference. Thus the weight $1-|\alpha|-\beta>0$ on differences in $G$ is interior by Lemma \ref{GlobalExt_HeightProducts:num2}. This again contradicts packing.

In the common-span case the lattice of both comparisons equals $L_O$. The interval strip is integral on $L_O$, since in $O$ its step is a separate factor. Thus every site in $T$ is at one of its two extreme levels and has its partner across that step by facet pairing. In the actual convex realization of $T$ the two levels are exact translates. Their hull splits off the interval, contradicting that $T$ has just one class.
\end{proof}

\subsection{Reflection and conclusion}\label{S7_Small:ss4}
Choose a supported small comparison with the least number of tetrahedral factors. By Lemma \ref{GlobalExt_HeightProducts:num4} the number is positive. This minimum is over the supported small comparisons for the given scalings. We make no change of those scalings. For any of its tetrahedral factors $V$ choose a triangular facet $B$ outside the at most two exceptions of Lemma~\ref{S7_Small:two}. The two active classes in $G=A+B$ have different changes of scaling. Their difference of log scales telescopes around the polygon dual to $G$, by evaluating on one fixed edge of each. Thus some second comparison at $G$ is supported with a change between those classes. The classification above and Lemma~\ref{S7_Small:prism} exclude every large possibility.

Both comparisons are now small. The determinant and parallel lemmas of \S\ref{GlobalExt_HeightProducts:ss2} use just these two small comparisons and the projection test. Hence the second one extends $B$ with unchanged span. By minimality, it extends $B$ to a tetrahedron. As in \S\ref{GlobalExt_HeightProducts:ss3}, the extra entry is
\[
                         b_1+b_2-v,\qquad B=\{b_1,b_2,b_3\}.
\]
Indeed its form is $\pm v+g$, $g\in L_B$, and matching the step parities with the old tetrahedron gives this reflection or the original entry. The latter is excluded by distinctness. The reflected tetrahedron represents the previously omitted parity by its new step to $b_3$. Also the scaled linear map on this block is unchanged up to a positive multiplier, since the triangle on $b_1,b_2,v$ is reflected in the midpoint of $b_1,b_2$ and two more independent old steps are available on $B$.

The same argument applies to each subsequent supported small comparison with this minimum count. It suffices to have one available reflecting facet in each chosen block at each stage. Given a parity in $L_O/2L_O$, reflect once in each block where its component is omitted. The represented components in the other blocks persist. Thus every horizontal parity is represented by a pair in a product obtained this way. All these products have the same line $N$, since the block covector maps are preserved up to scale by reflection.

Every facet step of horizontal parity must now have normal vanishing on $N$, by translation of its contact to a pair in one of these products. Since the three parities of a dual triangle add to zero, one lies in this parity hyperplane. The free-direction criterion \cite[Lemma 2.14]{G} makes $N$ free, a contradiction proving Theorem~\ref{S7_Small:main}.

\begin{cor}\label{S7_Small:num5}\label{S7_Small:top}
Under the hypotheses of Theorem~\ref{S7_Small:main}, no top cell can have a small comparison as a facet with two active classes belonging to distinct classes of the top cell.
\end{cor}
\begin{proof}
Vary the multiplier of one of those top classes alone. This changes the relative scale at the comparison from one neighbor only, so one of the choices would support it.
\end{proof}

\section{Comparisons involving a four-cell with a square}\label{sec:S7_Square}
\begin{thm}\label{S7_Square:num1}\label{S7_Square:main}
Suppose $P$ is indecomposable, has no free direction and every dual seven-cell has a scaling. For any choice of these scalings, every supported comparison has the form $A+T$ with $A$ a triangle and $T$ a four-cell having only triangular two-faces.
\end{thm}

Products here are actual in both sites and incidences. We allow cubical dual cells in the tiling. We use the results of Section~\ref{sec:S7_Small} and Section~\ref{sec:GlobalExt_RankSeven}, and the determinant theorem of Section~\ref{sec:GlobalExt_Determinants} only when the common three-face is a tetrahedron.

\subsection{Coordinates and heights}\label{S7_Square:ss1}
By Theorem \ref{S7_Small:num1} every supported comparison is a large comparison $O=A+T$ with $A$ a triangle and $T$ a four-cell of a single class. Assume $T$ contains a square $R$ (a dual parallelogram). Take $0\in A$ and write
\[
            R=\{0,e,f,e+f\},\quad d=e+f,\qquad A=\{0,a,b\}.
\]
For a site set $X$ write $E_X=\lin(X-X)$ and $L_X$ for its difference lattice. By Theorem \ref{GlobalExt_RankSeven:num1} and Corollary \ref{GlobalExt_RankSeven:num2} the convex hull of the sites realizes the incidences of $O$ and of each of its two containing seven-cells. The lattice
\[
          L=L_A\oplus L_T=\Lambda\cap H,\qquad H=E_A\oplus E_T
\]
has rank six. Every facet of $T$ has lattice height one to all remaining vertices. Choose a three-face of $T$ through $R$, an additional site $u$ in this three-face, and a site $v$ outside it. Then
\[
                           e,f,u,v\quad\text{is a basis of } L_T.
\]
Indeed the three-face is a square pyramid, triangular prism or cube, with any such $u$ extending the square basis by one lattice height. The four-cell assertion gives the last basis vector.

Let $\eta$ be a primitive integral height over $H$ and let $N$ be the line parallel to the primal edge dual to $O$. For any facet step $q$ let $n_q$ be its covector normalized by $n_q(q)=1$. We have
\[
         0\le n_q(z-i)\le1
\]
on the sites of any cell having edge $i,i+q$, by the two tile inequalities. Equality at either end pairs $z$ across the step in that cell. Steps in each block of $O$ have covectors annihilating the other block and $N$. The seven-cell scaling maps of Section~\ref{sec:GlobalExt_RankSeven} are symmetric invertible linear maps $Q$ taking each step in that cell to a positive multiple of its directed wall covector. As in \S\ref{GlobalExt_HeightProducts:ss1}, the triangle covectors detect $E_A$, and their common kernel $W$ has $E_T\subset W$. We will use the projection $\pi_A$ to $E_A$ along $W$. Any $q$ of height $\pm1$ satisfies
\begin{equation}\label{S7_Square:nonint}
                         \pi_A(q)\notin L_A .
\end{equation}
Indeed otherwise the whole lattice projects into $L_A$ and the width criterion in Lemma~\ref{width} gives a free direction.

We use brackets for reduction modulo $2\Lambda$. The parities of $A-A$ and $R-R$ fill their respective block parity spaces. Two pairs of meeting tiles with the same difference parity have translated contacts and translated contact duals, since their midpoints differ by a lattice translation and belong to the relative interiors of the contacts by central symmetry. A zero difference can be included using the center of a tile. In particular an edge parity fixes a step up to sign. Also
\begin{equation}\label{S7_Square:triple}
                          [T]+[T]+[T]=[L_T].
\end{equation}
The five basis entries $0,e,f,u,v$ give every class except $[e+f+u+v]$, which is $[d+u+v]$.

\begin{lem}\label{S7_Square:num2}\label{S7_Square:height}
Every exterior site $x$ in either seven-cell through $O$, meaning a site outside $O$, has $|\eta(x)|=1$.
\end{lem}
\begin{proof}
All exterior sites in one such cell have nonzero height of one sign by its convex realization. Even height is impossible by \eqref{S7_Square:triple} and the triangle differences. Indeed $[x]-[p]$ would be represented by a difference of old sites for some $p\in O$, forcing the contact dual of $x,p$ to be a translate of a subface of $O$, of constant height.

Suppose $h=\eta(x)\ge3$ is odd, reversing the height if needed. Write $x=ht+x_0$ with $\eta(t)=1$ and $x_0\in L$. We seek
\[
            X=x/h+(1-1/h)y-z\in\Lambda,\qquad y,z\in\operatorname{conv}O.
\]
This requires realizing $-x_0/h$ modulo $L$ by the last two terms. On the triangle use the primitive rounding of Lemma \ref{GlobalExt_HeightProducts:num3}. The three barycentric residues in $[0,h-1]$ have total $kh-1$. Subtract $h$ from the $k$ largest. The positive sum is at most $\lfloor(3-k)(kh-1)/3\rfloor<h-1$. Divide by $h$ and distribute the remaining common mass uniformly, so the $A$ components of $y,z$ are interior.

On $T$ choose the coefficients $\beta,\gamma$ of $u,v$ of the required residue in $[-(h-1)/(2h),(h-1)/(2h)]$. If both equal the positive maximum, subtract one from $\beta$. Writing $s_+=\max(s,0)$ and $s_-=\max(-s,0)$, put
\[
        U=1-1/h-\beta_+-\gamma_+,\qquad V=1-\beta_--\gamma_- .
\]
Then $U,V>0$ and $U+V\ge1-1/h$. The weights on $u,v$ in the positive part $(1-1/h)y_T$ are $\beta_+,\gamma_+$, and those in $z_T$ are $\beta_-,\gamma_-$. The remaining weights $U,V$ are on the square. Each required square-coordinate residue is a multiple of $1/h$ modulo the integers. Choose its representative in $[-V,U]$, which contains at least $h$ consecutive multiples of $1/h$. Thus each coordinate is the difference of a number in $[0,U]$ and one in $[0,V]$. Both choices are independent on the square. This constructs $X$.

We show $y-z\in\operatorname{int}(2P)$. If $\beta$ or $\gamma$ vanishes then $U+V>1$, so both square-coordinate representatives can be taken strictly inside $[-V,U]$. Both old square portions can then use every square entry with positive weight. Combining the blocks independently gives positive weight on zero in $y-z$, which suffices.

Otherwise a supporting facet at $y-z$ would be tight on all differences with positive weights in the indicated positions, since all old site differences belong to $2P$. Use zero on the triangle and a square entry on each side. A supporting step $q$ at such a difference must belong to the square, by the midpoint argument of Lemma \ref{GlobalExt_HeightProducts:num2} applied to $R$ itself. Thus $q$ is one of $\pm e,\pm f$. Since the two extra positions are $u,v$ with both $\beta,\gamma$ nonzero, each of $u,v$ is also present on one side or the other. It must be at an extreme of the strip of $q$, by the same tightness, using a fixed square entry on the opposite side. Consequently $n_q$ is integral on $e,f,u,v$ and hence on $L_T$. Every site of $T$ then lies at one of the two extremes and is paired by the step $q$. Their convex hull is a prism splitting off that interval, a contradiction to the single class of $T$.

Now $X$ is the convex combination of $x-z\in2P$ and $y-z\in\operatorname{int}(2P)$ with weights $1/h$ and $1-1/h$. It is a lattice point of height one, contradicting packing.
\end{proof}

\subsection{A parity omission is necessary}\label{S7_Square:ss2}
\begin{lem}\label{S7_Square:num3}\label{S7_Square:step}
For any edge step $q$ between old and exterior sites in a seven-cell $F$ through $O$, the covectors of $T$ do not all vanish on $q$.
\end{lem}
\begin{proof}
Suppose all vanish on $q$. Orient $q$ from an old site $a_0+t_0$ to the exterior site $x$. Every step in $T$ can be followed from its translated initial position at $x-t_0$ plus the corresponding $T$ entry. Indeed the strip equalities at these positions are identical to those at the old row because the $T$ covectors annihilate $q$. Starting at $x$ and following the connected graph gives the entire translated row $x-t_0+T$.

Every further exterior site $y$ has the same height as $x$ by Lemma~\ref{S7_Square:height}. By \eqref{S7_Square:triple} one can choose $t\in T$ such that the difference $y-(x-t_0+t)$ has the parity of an old site difference. Its contact dual is a translate of a face in $O$, hence one can walk from $x-t_0+t$ to $y$ by edges from $A$ and $T$ in this contact. Along this walk all sites stay in $x-t_0+L_A+T$. In fact any edge from $A$ changes only the $L_A$ summand. For a step from $T$, a site on that walk must be at the corresponding extreme strip level. This is the same level as that of its indicated $T$ entry in the old comparison, so the partner is another entry of $T$ by facet pairing in $O$. The entire translated $T$ row then occurs through $y$ as well.

It follows that the sites of $F$ are the sum of $T$ and a set in $E_A+\R q$. These are complementary spaces since $\eta(q)\ne0$. The actual convex realization splits as a product of $T$ with a three-cell containing $A$. Take a three-facet of $T$ containing a triangle, which exists because the single class of $T$ is active. Its product with the three-cell is a small comparison, with two active classes in different top classes. This contradicts Corollary \ref{S7_Small:num5}.
\end{proof}

Choose arbitrary exterior sites $x,y$ at the two ends. We claim
\begin{equation}\label{S7_Square:missing}
               [x-y]\notin [A-A]+[T-T] .
\end{equation}
Otherwise there are translated contacts joining these exterior sites to old sites respectively. By a path in one contact dual, the two seven-cells have a common step $q$ between the old and exterior levels. Normalize the two scaling maps to agree on $E_A$, possible by the single triangle class. Then $Q_1q,Q_2q$ are positive multiples of the same covector and agree on $E_A$ by symmetry. This restriction is nonzero by \eqref{S7_Square:nonint} and the fact that the triangle covectors detect $E_A$. Thus $Q_1q=Q_2q$. Evaluating on $E_T$ and using symmetry again, the multiple between the two scaling maps on $E_T$ must be one by Lemma~\ref{S7_Square:step}. This contradicts support and proves \eqref{S7_Square:missing}.

\subsection{Three groups over the square}\label{S7_Square:ss3}
Modulo $[L_A]+[L_R]$ the horizontal parity space has basis $[u],[v]$. The old differences already give every parity in the classes $0,[u],[v]$, using the triangle and square independently. Every omission is in the class $[u+v]$. There can be no site of $T$ in that class, since subtracting the four square entries would fill the class. Thus $T$ consists of three groups, indexed by $0,[u],[v]$ in this quotient.

Within each group all differences belong to $L_R$. Indeed their parity in $[L_T]$ is represented by a square difference and the translated contact dual gives this assertion. Let a group's positions have strip coordinates $n_e,n_f$ in $[0,1]$. Along each coordinate the values therefore either are fixed at one interior value or include both endpoints. In the latter case pairing holds everywhere within that group. Consequently the first group is $R$, and the other two are translates of a vertex, side or the whole square. The whole square would give all parities against an entry in the other group. Two side groups in different directions would do the same. Two side groups in the same direction would split that interval off $T$. Hence at least one group is a singleton, say $\{u\}$. Denote the other group by $V$ and take $v\in V$.

The face $D=R\cup\{u\}$ is a square pyramid. This follows also by projecting the hull of $T$ modulo $E_R$, which gives the triangle with entries $0,\bar u,\bar v$, where bars denote actual vectors modulo $E_R$. The change between the two active classes in $A+D$ is nonzero at $O$ and telescopes around the primal polygon dual to $A+D$. Thus another supported comparison $A+T'$ extends this face. Indeed a small comparison cannot be supported and in any other large comparison the triangle must be retained. The two active factors of $A+D$ identify this triangle uniquely.

\begin{lem}\label{S7_Square:num4}\label{S7_Square:horizontal}
The comparison $A+T'$ spans $H$, and the line of its dual primal edge is $N$.
\end{lem}
\begin{proof}
Work modulo $[L_A]+[L_R]$ as above. In the nonhorizontal parity coset the four classes are represented by pairs from the two incident seven-cells joining an exterior to an old site. Indeed by \eqref{S7_Square:missing} the classes $[x],[y]$ differ by $[u+v]$, and one may also subtract $[u]$ or $[v]$ from $[x]$. All four horizontal classes in this quotient are represented by old pairs, using $0,u,v$ and $u-v$. This says nothing yet about coverage of the individual parities in the last class.

For $w\in T'\setminus D$, the differences between the row $w+A$ and the rows $A+R$ realize every parity in the class of $w$. If that class were nonhorizontal, one would match an exterior-to-old contact above. This is impossible by \eqref{S7_Square:nonint}, since that displacement is not integral on projection to $E_A$, whereas all displacements within the translated contact in $A+T'$ have integral triangle projections. If the class is horizontal, matching to an old contact forces $\eta(w)=0$. Thus the span is $H$.

In the common lattice $L_T$, height over $D$ is the coefficient of $v$ in the basis $e,f,u,v$. It equals $\pm1$ on $w$ by the height-one property. The match to an old contact therefore gives a common step outside $E_{A+D}$, by a path joining the pair. The covectors of $A+D$ and this step have rank six by the invertible scaling map on a seven-cell through $O$. They annihilate the line of each of the two primal edges, proving equality.
\end{proof}

In particular, if the parity of a facet step is horizontal and represented by either product, its normal annihilates $N$. When this holds for every horizontal parity, the free-direction criterion \cite[Lemma 2.14]{G} applies, since a dual triangle has at least one horizontal parity. This contradicts the assumptions.

If an entry $w\in T'\setminus D$ is in the class $[u+v]$, subtracting $R$ covers all remaining parities, which we have just excluded. Hence all such entries are in class $[v]$. Match $w$ to a difference $v-r$ with $r\in R$ by parity. In the contact dual of $v,r$ the positions modulo $E_R$ are just $0,\bar v$. Indeed the contact dual lies in $T$ and is invariant under inversion in $(v+r)/2$. The only pair of projected positions with sum $\bar v$ is $0,\bar v$. Thus $\bar w=\pm\bar v$, the sign being common for all these entries by the side of $D$.

The positive sign would give $T'=T$, since all entries in that group are congruent to $v$ modulo $L_R$ by the basis, and the strip test and pairing on $e,f$ determine the entire group from this congruence. Distinct comparisons cannot have identical site sets. The negative sign gives exactly
\[
                         T'=D\cup(d-V) .
\]
Indeed reflection $t\mapsto d-t$ preserves the two strip intervals and changes the residues to their negatives. If $V$ is a side group then $u-V$ and $u-(d-V)$ represent all four parities in class $[u+v]$ modulo the triangle. The two pairs of square residues differ by $[d]$, outside the direction of that side. This again gives a free direction.

\subsection{The square with two tips}\label{S7_Square:ss4}
We have $T=R\cup\{u,v\}$ with both tips strictly intermediate in both square strips. The two comparisons already account for classes $[u+v]$ and $[u+v+d]$ modulo the triangle only. We show that the two remaining parities in this group are also accounted for.

Use the tetrahedron $B=\{0,e,u,v\}$, a facet of $T$. Indeed $T$ is the join of the square with the segment between the two tips, since $u,v$ are independent modulo $E_R$. As for the square pyramid, there is a distinct supported comparison $A+T''$ through $A+B$.

Its span is $H$. Theorem~\ref{GlobalExt_Determinants:num1} requires that the common three-cell have only triangular two-faces. Here $B$ is already a tetrahedron. In the unequal-span case its two extensions, using any extra entry in each, are primitive in the quotient by $L_{A+B}$ by Section~\ref{sec:GlobalExt_RankSeven}. The projected lattice packing, the bound $n\le48$ on the determinant, and the tetrahedral rounding and residue test of \S\S\ref{GlobalExt_Determinants:ss1}--\ref{GlobalExt_Determinants:ss2} use only that $B$ is a tetrahedron, that the two products are genuine and that there is no free direction. In particular the supplementary even test uses a common supporting step in $E_{A+B}$ and the zero triangle choice, so requires no adjacency from an extra entry to every vertex of $B$. The resulting congruence is
\[
            z+w+\sum_{b'\in B} b'\in 3\Lambda+L_A
\]
for every $z\in T\setminus B$ and $w\in T''\setminus B$. Taking $z=f,d$ would give $e\in3\Lambda+L_A$, contrary to the saturated basis of $H$. This proves the span assertion.

Every extra $z$ of $T''$ has coefficient $\pm1$ on $f$ and all such entries have one sign. Put $s=f$ or $d$ according to the $e$ parity of $z$. There are four possibilities in the lattice of $T$.
\begin{itemize}
\item If $[z]=[s]$, the square contact gives $z\in E_R$. The displacement $z-u$ matches the genuine old step $s-u$ up to sign. Its $u$ coefficient fixes the sign and gives $z=s$. Such a $z$ pairs across $e$ in $T''$ to give both $f,d$.
\item If $[z]=[u+s]$, then $z-u\in E_R$ by the square contact. The old step $u-s$ is genuine in the square pyramid on $u$, so $z=u-s$ by the sign of its $u$ component. The strip of $e$ gives $n_e(z)\ge0$ and $n_e(u)<1$, excluding $s=d$. Thus $z=u-f$, and $z-v$ gives the parity $[u+v+f]$. The step $z$ itself is common to the two comparisons and is outside $E_{A+B}$, so the same rank argument as in Lemma~\ref{S7_Square:horizontal} gives the line $N$.
\item The case $[z]=[v+s]$ is symmetric.
\item If $[z]=[u+v+s]$, the displacement $z-u$ matches the old step $v-s$ up to sign. It is a common step outside $E_{A+B}$, giving the same line $N$ by the rank argument in Lemma~\ref{S7_Square:horizontal}. The differences $z$ and $z-e$ give the two parities $[u+v+f]$ and $[u+v+d]$, as required for the first remaining parity.
\end{itemize}

The first case alone would give exactly $T$, excluded by distinctness. Thus the first remaining parity is accounted for with normal annihilating $N$. Interchanging $e,f$ and using the facet $\{0,f,u,v\}$ gives the other parity $[u+v+e]$. All these representations use products with $A$, so the triangle differences can be chosen independently. This completes the horizontal hyperplane of parities and gives a free direction. The contradiction proves Theorem~\ref{S7_Square:main}. \hfill$\square$

\section{The two distinct spans of index three}\label{sec:S7_Seam}
\noindent
Assume that every dual seven-cell admits a scaling and that $P$ has no free direction. Fix a triangle $A$ up to translation and consider comparisons $A+V$ with $V$ a four-cell whose two-faces are all triangles. In this section every further comparison considered is required to have this form. Translate the sites so that one row is $A$ itself. In the section at $A$ the four-cells are incident along common three-faces when the products share the corresponding facet.

\begin{thm}\label{S7_Seam:num1}\label{S7_Seam:main}
Let a locally finite real four-cycle consist of such four-cells, lifted to the section, with each occurrence taken only once. Use adjacency through common three-faces on terms with nonzero coefficient. If two adjacent terms have distinct direction spaces, their component consists of the six facets of a five-simplex on their combined sites. With orientations induced by the simplex, the six coefficients agree.
\end{thm}

Here the four-cycle condition means that the oriented sum at each three-face vanishes. We will use the theorem for the lift of a finite cycle in a quotient of the section. We do not require the five-simplex itself to be a dual cell.

\subsection{The six positions}\label{S7_Seam:ss1}
By Section~\ref{sec:GlobalExt_RankSeven}, the factor $V$ has a convex realization on its own sites and has lattice height one over each facet. The difference lattice of $A+V$ is saturated. A product means a product of incidences whose site vectors are obtained by addition.

Assume there is no free direction. Let $A=\{0,a,b\}$, $E=\lin A$, $L_A=\Z a+\Z b$. Let $W$ be the common kernel of the normals of the three side steps, and let $\Gamma$ be the projection of $\Lambda$ to $W$ along $E$. In products using this same oriented triangle up to translation the other factor differences lie in $W$, since a side wall of the triangle repeats across the other factor at a common point. We place the triangle at $A$ in one row, so all row indices lie in $K=W\cap\Lambda$. Write $D_V=\lin(V-V)$.

Suppose comparisons $A+V,A+V'$ have common facet $A+B$ with $D_V\ne D_{V'}$. Take $0\in B$. By Theorem \ref{GlobalExt_Determinants:num1},
\[
 V=B\cup\{v\},\qquad V'=B\cup\{w\},\qquad
 U=V\cup\{w\},\qquad \frac13\sum_{u\in U}u\in\Gamma .
\]
Here $B$ is a tetrahedron, $V,V'$ are four-simplices, and $U$ consists of six affinely independent entries. The displayed membership persists after any common translation by $K$.

For every finite set $S$ put $C_S=\operatorname{conv}(S-S)$. For any product $A+T$ as above one has $C_A+C_T\subset 2P$, since any two sites of one cell have meeting tiles and one can vary the two coordinates independently. This containment remains true with the convex hull of any union of the $C_T$ in the second position. Given $X\in\Gamma$ choose a lattice lift $X+e$ with $e\in\operatorname{int}_E C_A$. Indeed reduce the coefficients of $e$ modulo $L_A$ into $[-1/2,1/2]$, taking opposite signs at a double tie. Both magnitudes and the absolute value of their sum are strictly below one. In particular $e$ can use zero with positive weight in a mixture of triangle differences. A lift in $\operatorname{int}(2P)$ is impossible for $X\ne0$ by packing.

\begin{lem}\label{S7_Seam:num2}\label{S7_Seam:forbid}
For any distinct $i,j,k,l\in V$, the vector $i+j-k-l$ cannot be the difference of two row indices in any product $A+T$.
\end{lem}
\begin{proof}
The two entries remaining in $U$ are $w$ and an entry $r\in V$. Exchange $k,l$ if necessary so that $k\in B$. Then
\[
 0\ne X=\tfrac13\sum_{u\in U}u-k-l
       =\tfrac13\big((i+j-k-l)+(w-k)+(r-l)\big)\in\Gamma .
\]
If the stated difference were available, all three terms could be combined with the same triangle component $e$ of a reduced lattice lift. The last two differences are distinct directed facet steps from the two old simplices. Each belongs to the relative interior of its own facet of $2P$ by central symmetry of the facet. Both occur with positive weight in the lifted mixture by using zero in $e$. No supporting facet can be tight on both. Thus the lift would be interior, as required for a contradiction.
\end{proof}

\subsection{No further parallel extension}\label{S7_Seam:ss2}
\begin{lem}\label{S7_Seam:num3}\label{S7_Seam:parallel}
For every $p\in V$ let $B_p=V\setminus\{p\}$. The only comparison of the form $A+T$ with facet $A+B_p$ and $D_T=D_V$ is $A+V$.
\end{lem}
\begin{proof}
Use the common row positions on $B_p$. If $t\in T\setminus B_p$, saturation and height one give integral barycentric coordinates
\[
           t=\epsilon p+\sum_{i\in B_p}g_i i ,
 \qquad \epsilon\in\{1,-1\},\qquad \sum_{i\in B_p}g_i=1-\epsilon .
\]
Indeed the five entries of $V$ form an affine lattice basis in $D_V$, and the first coordinate measures primitive height. A common origin may be chosen on $B_p$.

Two meeting pairs of tiles with differences congruent modulo $2\Lambda$ have translated contacts, because their contact midpoints differ by a lattice translation and lie in the respective relative interiors. An edge parity therefore determines its step up to sign. Two distinct sites of one cell cannot have the same parity, since their common contact would contain a lattice center.

If all four $g_i$ are even, then $t-i$ has the parity of $p-i$ for each $i\in B_p$. Hence $t-i=\epsilon(p-i)$ for each $i$, which gives $t=p$. If just two, say $g_i,g_j$, are odd, then $t-i$ and $t-j$ have the parities of $p-j$ and $p-i$. Thus
\[
              t-i=\epsilon(p-j),\qquad t-j=\epsilon(p-i).
\]
This requires $\epsilon=-1$ and $t=i+j-p$. Subtracting another entry of $B_p$ contradicts Lemma~\ref{S7_Seam:forbid}.

For any directed step from $i$ to $j$ in $B_p$, let $n$ be its wall covector normalized by $n(j-i)=1$. The strip $0\le n(z-i)\le1$ contains every point of $T$ and of $V$ by the tile inequalities at the corresponding common primal points. Its values at $p$ and at the two other vertices of $B_p$ are strictly intermediate, because in the simplex the steps from these vertices to either endpoint are also facet steps. Equivalently, equality would pair a vertex with its translate by the step inside the simplex. Thus the linear combination of the four strip values on $B_p$ with weights $g_i$ is strictly between $-1$ and $1$ for $\epsilon=1$, and strictly between $0$ and $2$ for $\epsilon=-1$. This uses only the weak inequalities at $t$.

Suppose now all $g_i$ are odd. They must have both signs by their sum. First take $\epsilon=1$. A single positive coefficient is impossible, by taking the strip from a negative to that positive. The value exceeds or equals the magnitude of the coefficient at the negative endpoint, hence is at least one. Reversing all coefficients excludes a single negative as well. Write the four coefficients as $a,b,-c,-d$ with $a\ge b>0$ and $c,d>0$. The strip from the third to the first gives
\[
                     a+\rho b-\sigma d<1,\qquad 0<\rho,\sigma<1 .
\]
It implies $d\ge a$ by integrality, and likewise $c\ge a$. By the zero sum all four magnitudes equal $a$. If $a\ge2$, the nonzero lattice vector $(t-p)/a$ is the sum of $(t-i)/a$ and $(i-p)/a$ for $i\in B_p$. This lies in $\operatorname{int}(2P)$ by radial contraction for $a>2$, and $a$ is odd. If $a=1$, subtract an entry with positive coefficient from $t$ to contradict Lemma~\ref{S7_Seam:forbid}.

For $\epsilon=-1$ the sum is two. A single positive is impossible by the same strip, whose value would exceed two. In the case $a,b,-c,-d$ the preceding inequality now has upper bound two, so $d\ge a-1$, hence $d\ge a$ by oddness. Likewise $c\ge a$, contrary to the sum. If there are three positives, the strip from the negative to each positive gives a value strictly exceeding that positive, so each equals one. The negative is then $-1$. Again subtracting any entry with positive coefficient from $t$ contradicts Lemma~\ref{S7_Seam:forbid}.

Thus every new entry is $p$. The comparisons with identical site sets are identical, since the primal face is the intersection of its incident tiles. This proves the lemma.
\end{proof}

\subsection{Forced boundaries}\label{S7_Seam:ss3}
\begin{lem}\label{S7_Seam:num4}\label{S7_Seam:force}
If a comparison $A+T\ne A+V$ extends $A+B_p$, then $T=U\setminus\{p\}$.
\end{lem}
\begin{proof}
Lemma~\ref{S7_Seam:parallel} gives different spans. Applying Theorem \ref{GlobalExt_Determinants:num1} to $V,T$ shows $T=B_p\cup\{z\}$ with $(\sum_{u\in V}u+z)/3\in\Gamma$. Subtraction gives $(z-w)/3\in\Gamma$. Take any $i\in B_p\cap B$. The decomposition
\[
                (z-w)/3=(z-i)/3+(i-w)/3
\]
uses two product differences with total weight $2/3$. The reduced lattice lift uses $e$ as before in every term, with remaining weight $1/3$ on $e$ itself. That term contains zero with positive weight and belongs to the ambient interior. Packing forces $z=w$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{S7_Seam:main}]

If two incident nonzero terms $V,V'$ have different spans, apply Lemma~\ref{S7_Seam:force} at all five facets. Closedness requires a second nonzero term at each, and that term is precisely $U\setminus\{p\}$. Each of these five simplices has a different span from $V$, so the same assertion applies to it with the same $U$. All six simplices therefore form an isolated component under adjacency along three-faces among nonzero terms. Every common three-face here is the same actual face on the two sides since it is specified by the same product sites. Their signed coefficients agree up to the incidence signs with a single multiple of the oriented boundary of the affine five-simplex on $U$. Indeed each shared face gives the same two-term cancellation as on that boundary. The realization by means of sites on barycentric subdivisions agrees with the affine realization on each simplex. In particular integration of every constant four-form over this component is zero by Stokes' formula.
\end{proof}

A finite component has trivial stabilizer under translations. For a cycle lifted from a quotient, removal of a translation orbit of such components therefore removes one copy of each oriented simplex term on passage to the quotient, counted with multiplicity. The integral of any constant four-form is unchanged.

\section{Periodic compatibility in dimension seven}\label{sec:S7_Periodic}
\noindent The vertex scalings in the following theorem may be chosen independently.

\begin{thm}\label{S7_Periodic:num1}\label{S7_Periodic:main}
Let $P=-P$ be a seven-dimensional parallelohedron. If every dual seven-cell admits a scaling, then $P$ is affinely equivalent to the Euclidean Voronoi cell of a lattice.
\end{thm}

We use the six-dimensional result only for reduction to the indecomposable case without a free direction and for an argument with a hyperplane section. The proof of Lemma~\ref{width}, including its application to a triangle, is independent of the existence of scalings in dimension seven.

\subsection{Preliminary reductions}\label{S7_Periodic:ss1}
Write $\Lambda$ for the canonical lattice. In the decomposable case use the lower-dimensional results through six, taking the direct sum of the metrics. In the case of a free direction use the dimension-six result on the projection and the lifting theorem \cite[Theorem~1.1]{I} and \cite[Section~3]{I}. We work henceforth with an indecomposable tile having no free direction. For the direction test we use \cite[Lemma 2.14]{G}. A nonzero vector is free when each dual triangle has a side whose wall is parallel to that vector.

Here and below two pairs of meeting tiles whose site differences have the same parity modulo $2\Lambda$ have translated contacts. Their midpoints differ by a lattice translation and lie in the respective relative interiors by central symmetry. Thus the site sets at those contacts are translates as well. In particular an edge parity fixes a step up to sign. Distinct sites at one point have distinct parities since the midpoint of two with equal parity would be a tile center in their contact.

There is no cubical dual five-cell. Indeed its sites would be subset sums of five generators, up to translation, since every two-face of a cube is a parallelogram. Its $32$ distinct parities then exhaust an affine binary five-plane. On an edge of its dual primal polygon there is a further incident tile. Its site paired with each of the cube sites gives the entire complementary coset in a binary hyperplane of differences. Together with the cube differences all $64$ parities of this hyperplane therefore have representatives at the indicated primal edge. Every facet step of such a parity has normal annihilating that edge direction. At least one side of each dual triangle has such a parity since the three sum to zero. This gives a free direction. In particular the maximum cubical dimension is at most four.

\subsection{The section at a triangle}\label{S7_Periodic:ss2}
Choose seven-cell scalings periodically and invariantly under inversion, by averaging log multipliers over any stabilizer. Join edges into scale classes using triangles and opposite sides of parallelograms. Classes with triangles are active. Differences of scalings on a common cell are constant within each class by the two-face equations. A supported comparison is a dual six-cell where the changes between its incident scalings are nonconstant on the union of its active classes.

By Section~\ref{sec:S7_Small} and Section~\ref{sec:S7_Square}, for \emph{arbitrary} choices of the scalings on the top cells every supported comparison has the form $A+T$, an actual product with $A$ a triangle and $T$ a four-cell having only triangular two-faces. The latter has a single active class since at each vertex the incident edges are connected through two-faces. Its three-facets are tetrahedra or octahedra. The two classes identify the triangle factor uniquely, including in any facet $A+B$ where $B$ is one of those three-facets. We use \cite[Theorem 7.1]{I} for the splitting of an interval class and the fact that a scaled cell without triangles is cubical.

Use the notation of Lemma~\ref{width}. Thus
\[
  A=\{0,a,b\},\quad E=\lin A,\quad W=\ker n_a\cap\ker n_b,\quad
  L=\Z a+\Z b,\qquad K=\Lambda\cap W .
\]
Write $h$ for the circumcenter in the metric on $E$ constructed there.
The projection of $P$ along $W$ is precisely the hexagon described
in that proof.
We have $\Lambda\cap E=L$. Indeed $2P$ contains $\operatorname{conv}(A-A)$, and a representative interior to this hexagon can be obtained modulo $L$ by rounding both coefficients into $[-1/2,1/2]$, with opposite signs at a double tie. Their magnitudes and the absolute value of their sum are then strictly below one. Such a representative belongs to $\operatorname{int}(2P)$ by radial contraction, so packing excludes a nonzero lattice representative.

Projecting $\Lambda$ along $E$ to $W$ now gives a full lattice $M$ of indices, since $E$ is rational. Each index $p$ has a well-defined additive shift $\phi(p)\in E/L$ given by any lift, with kernel $K$. For any $z\in E$ cut by $z+W$. The lifts of $p$ meeting this section are exactly those with horizontal coordinate nearest to $z$ in $\phi(p)+L$, by the projection equality. Their sections in $W$ agree by facet pairing across the tied steps, which connect all choices. Write $C_p(z)$ for the common section tile. These full-dimensional polytopes tile $W$ face-to-face. Indeed at a relative interior point of one, a tight facet inequality must annihilate $W$, hence lifts a hexagon side by dimension. If two different indices shared such an interior point, perturb $z$ slightly to make all nearest choices unique for these two groups. The chosen lifts were among the old ties, and now all their inequalities are strict at that point in $W$, contradicting packing. Intersections are faces by cutting the original common faces.

At $z=h$ write $C_p=C_p(h)$. The aligned indices $p\in K$ have precisely the three lifts $p+A$, and their section tiles are the actual common primal faces of the three tiles. Every subface of such a tile is a genuine primal face. At any section face with only aligned indices the local tiling fan is a product of the triangle fan with the section fan. Indeed no facet joins two rows at different triangle positions, by exchanging positions to get a second pair with the same midpoint. Across rows every facet between corresponding positions repeats at the other positions, so its normal annihilates $E$. Within rows the facets are just the triangle facets and their normals annihilate $W$. Intersect these inequalities in the tangent cone of each tile. The section walls also give the across-row facets directly, since their two other translates back into the same contact raise its dimension by two. Thus the ambient dual of an aligned edge is $A+T$ for a four-cell $T$, and that of an aligned vertex is $A+Y$ for an order-five cell $Y$. Conversely a comparison with this triangle factor is placed on such an edge by translating one of its rows to $A$. All its other row translations lie in $K$ since the triangle covectors annihilate them.

On each directed section edge take the change in log scale of $T$ minus that of $A$ from initial to terminal scaling when the comparison is supported of this type, and zero elsewhere. Denote this cochain by $b_A$. It is finite modulo $K$, since any supported edge lies on a translate by $K$ of the compact tile $C_0$. It is closed. Indeed a section polygon with a nonzero boundary edge has only aligned indices at its relative interior, and ambient dual $A+B$ with $B$ a tetrahedron or octahedron. Telescope around the polygon the difference of the scaling values on an $A$ edge and a $B$ edge. A nonzero summand requires separate active classes and hence a supported comparison. Its triangle must be the given $A$ by the facet description above. All such comparisons are aligned here by the triangle strips. This accounts for precisely the cochain summands.

\subsection{The periods and their side equations}\label{S7_Periodic:ss3}
Use the topological dual cells of the section tiling, realized by barycentric dual blocks. In $W/K$ let $Z_A$ be the finite four-cycle dual to $b_A$, with period functional $I_A$ given by integration of constant four-forms. For integration map each barycentric vertex to the mean of the indices of the section tiles at the corresponding face. This agrees across faces and is homotopic to geometric dual realization by translation-equivariant interpolation. All chains on quotients use incidences over occurrences, so regularity of the quotient cellulation is unnecessary.

By Theorem \ref{S7_Seam:num1}, adjacent terms of different spans form part of an entire component of the lifted cycle realized by the oriented boundary of a five-simplex. This application concerns only terms with nonzero coefficients, so every four-factor has triangular two-faces by Section~\ref{sec:S7_Square}. The affine realization by barycentric means agrees with the simplex realization on every face. Each such component has zero integral on constant four-forms by Stokes' theorem. Removing these components in translation orbits preserves $I_A$, since their stabilizers are trivial. The remaining terms split into cycles by the common span $D\subset W$ of their four-factor steps.

\paragraph{Covering a torus.}
Suppose $I_A\ne0$ and select one span $D$ with nonzero period. Each contributing four-cell $T$ is realized on its sites, its difference lattice is $L_D=\Lambda\cap D$, and $L+L_D$ is saturated by Section~\ref{sec:GlobalExt_RankSeven}. By the height-one assertion there, $T$ has a cover by lattice basis simplices. Cone from one vertex over all facets omitting that vertex and repeat in each facet. At every stage a facet of a face comes by restricting a facet inequality, whose primitive integral height takes only zero and one on the vertices. The restriction has the same property, hence height one, so each coning preserves the lattice basis property. Consequently every lattice point of $2\operatorname{conv}T$ is a sum of two entries, after translating an entry to zero. This follows from the integral barycentric coefficients of sum two in a doubled basis simplex.

All index means in the selected cycle lie in $D/L_D\subset W/K$ since each $T$ lies in a translate of $D$ by a member of $K$. Its mapped simplices give a four-cycle there, which covers that torus. Otherwise it would vanish in top homology by puncturing the torus, contrary to its nonzero period. In particular for every $u\in L_D$ one cell image contains $u/2$ modulo the lattice. Translating to the origin gives $u/2+\ell\in\operatorname{conv}T$ for some $\ell\in L_D$. The doubling assertion realizes $[u]$ as a difference parity of $T$. Here brackets mean reduction modulo $2\Lambda$. Adding the independent triangle differences proves that every class of the binary hyperplane
\[
              H_A=[L]+[L_D]
\]
is a difference parity in an actual product with this triangle.

\paragraph{Competing triangles.}
Suppose $I_{A'}\ne0$ also, where $A'$ shares a side step $q$ up to sign with $A$, but is distinct up to translation and inversion. Construct $H_{A'}$ as above. A facet step of parity in $H_A$ must occur in one of the actual products, by the translated contacts. It is either a side step of $A$, or has wall covector annihilating $E$ and itself belongs to $W$. The corresponding assertion holds for $A'$.

No side of $A$ except $q$ has parity in $H_{A'}$. Indeed its evaluation on $n_q$ is nonzero by strictness in the triangle strip, so it would be a step of $A'$. Two triangles sharing two unoriented steps agree up to translation and inversion. With $q$ from zero, the other vertex is strictly between those endpoint levels on $n_q$, leaving just one candidate at each end from the second step, related by inversion at the midpoint. In particular the hyperplanes are distinct.

The contact dual of any pair in an actual product is the smallest face containing that pair by reversal of incidences. If the difference parity has nonzero $[L]$ component, this face contains the corresponding side of $A$. If the parity also belongs to $H_{A'}$, every edge of this contact dual has parity in $H_{A'}$, by matching the two product representatives. Thus the $[L]$ component is zero or $[q]$, proving by dimension
\[
                H_A\cap H_{A'}=[L_D]+\langle[q]\rangle .
\]
All steps of the contributing $T$ therefore have parity in $H_{A'}$. They are annihilated by $n_q$, so cannot be sides of $A'$. Their wall covectors annihilate both $E$ and $E'=\lin(A'-A')$. These planes are distinct since otherwise $\Lambda\cap E'=L$ would put all side parities of $A'$ in $H_A$, already excluded. Choose a nonzero vector of $E+E'$ in the common kernel of the triangle covectors of $A$. It is annihilated by every facet covector with step parity in $H_A$, giving a free direction. This contradiction proves that at most one triangle type on a side, counted up to translation and inversion, has nonzero period.

\paragraph{The side sum.}
We shall compare all triangle types on one side. Here the exclusion of five-cubes is important. Fix a directed side $q=[a_i,a_j]$ of $A$, using $q$ also for its step. Take the plane of the facet between these two sites, with translation group $\Delta=\Lambda\cap\ker n_q$. Orient top dual cells consistently. For a comparison $O$ write $s(O)$ for the incidence-signed sum of the scalings on the two top cells there. In an interval product $O=q+Y$ with the indicated facet plane, $Y$ has order five. It has an active class since a scaled cell without triangles is cubical, and no five-cube occurs. All its active classes have the same value of $s(O)$ since a supported comparison cannot split off an interval. Denote the value by $s(O)_Y$. With the directed interval first in the product orientation form the finite chain
\[
         U_q=\sum_{q+Y}\bigl(s(q+Y)_Y-s(q+Y)_q\bigr)[Y]
\]
on the lower layers modulo $\Delta$, translating the original lower position by $-a_i$. Each orbit is used once. Finiteness follows by placing a lower site at the fixed position.

For every $q+R$ of order five in this plane, the four-cell $R$ has an active edge $r$. Indeed if it had no triangle, $q+R$ would be a five-cube. Telescope the relative scaling value on $r,q$ around the primal polygon of $q+R$. In a comparison where the class of $q$ is inactive, this interval splits by \cite[Theorem 7.1]{I}. These are precisely the terms accounted for by $U_q$, with incidence $[q+Y:q+R]=-[Y:R]$. If $q$ is active, a nonzero change requires a supported comparison, with the two active classes separated. Its facet $q+R$ can only result by reducing the triangle factor to its side, since reducing the other factor produces a triangle times a tetrahedron or octahedron with no interval class. Orient this triangle with $q$ as a positive boundary side and take it first in the product. Then the contributing incidence is $+1$. Thus $\partial U_q$ is exactly the sum of the lower-layer chains from all triangle types on the side, each weighted by the signed change on the four-factor minus that on the triangle.

Integrate using the maps on barycentric subdivisions given by site means. They agree on all shared faces. For one triangle type the contributing orbits correspond exactly to the aligned section edges of nonzero coefficient modulo $K$, by translating one row onto the specified triangle. Indeed all aligned row differences lie in $K$, and $K\subseteq\Delta$. The lower-layer site means thereby agree with the section index means, up to translation. The product fan identifies the orientations up to a fixed sign per triangle type. To see this, orient transverse directions by putting the directed primal edge first and using the ambient orientation. The transverse fan is the triangle fan followed by the transverse section fan in the decomposition $E\oplus W$. This identifies the oriented dual with the oriented triangle followed by the section dual up to a fixed sign, and the signed endpoint incidences give terminal minus initial up to a fixed sign. Reversing any edge changes its coefficient and the orientation of its dual together.

Inversion about the midpoint of $q$ exchanges the two inverse triangle types. The signed comparison contributes $(-1)^7$ under transport. Restoring the directed side $q$ reverses the triangle orientation, contributing $-1$. A constant four-form on the other factor contributes $(-1)^4$. The total sign is $(-1)^7\cdot(-1)\cdot(-1)^4=+1$, so the two integrals agree. Stokes' formula on $U_q$ gives
\[
               \sum_{\{A',-A'\}\ \mathrm{on}\ q} \pm 2 I_{A'}=0
\]
on ambient constant four-forms, which restrict onto all the constant forms in each section. At most one term can be nonzero, so every period vanishes. Figure~\ref{fig:seam} illustrates the three steps of the period argument.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
\begin{scope}
\node at (0,1.98) {\textit{A change of span}};
\coordinate (c1) at (-.98,1.03);
\coordinate (c2) at (.93,1.03);
\coordinate (c3) at (1.69,.13);
\coordinate (c4) at (.77,-1.14);
\coordinate (c5) at (-.84,-1.14);
\coordinate (c6) at (-1.69,.28);
\foreach \i in {2,...,6}{
  \foreach \j in {1,...,6}{
    \ifnum\j<\i\relax
    \draw[blue!55!black,thin] (c\i)--(c\j);
    \fi}}
\draw[orange!80!black,very thick] (c1)--node[above] {$B$}(c2);
\foreach \i in {1,2}\fill[orange!80!black] (c\i) circle (2.3pt);
\foreach \i in {3,...,6}\fill[blue!55!black] (c\i) circle (2pt);
\node[above left] at (c1) {$V$};
\node[above right] at (c2) {$V'$};
\node[right] at (c3) {$F_1$};
\node[below] at (c4) {$F_2$};
\node[below] at (c5) {$F_3$};
\node[left] at (c6) {$F_4$};
\node at (0,-2.12) {$F_i=U\setminus\{p_i\},\quad B=\{p_1,\ldots,p_4\}$};
\end{scope}
\begin{scope}[xshift=5.26cm]
\node at (0,1.98) {\textit{Half-periods in $D/L_D$}};
\foreach \x in {-1.22,1.22}{
 \begin{scope}[xshift=\x cm]
 \fill[blue!4] (-.91,-.91) rectangle (.91,.91);
 \foreach \s in {-.91,.91}{
   \draw[blue!55!black,thick] (-.91,\s)--(.91,\s) (\s,-.91)--(\s,.91);
   \draw[blue!55!black,thick,->] (-.22,\s)--(.10,\s);
   \draw[blue!55!black,thick,->] (\s,-.22)--(\s,.10);}
 \foreach \i in {-.455,.455}{
   \foreach \j in {-.455,.455}{
      \fill[orange!80!black] (\i,\j) circle (2.15pt);}}
 \end{scope}}
\node at (0,0) {$\times$};
\node at (0,-1.4) {$4\times 4=16$};
\node at (0,-2.12) {$H_A=[L]+[L_D]$};
\end{scope}
\begin{scope}[xshift=10.47cm]
\node at (0,1.98) {\textit{The boundary of $U_q$}};
\foreach \x/\a/\b in {-1.18/-.34/0,1.18/.25/1}{
 \begin{scope}[xshift=\x cm]
 \filldraw[draw=blue!55!black,fill=blue!5,thick]
 (-.93,0)--(\a,1.27)--(.93,0)--(-\a,-1.27)--cycle;
 \draw[->,very thick,orange!80!black] (-.93,0)--(.93,0);
 \fill[orange!80!black] (0,0) circle (1.65pt);

 \node[above,inner sep=1pt] at (.27,0) {$q$};
 \ifnum\b=0\relax
 \node at (-.18,.54) {$A$};
 \node at (.14,-.55) {$-A$};
 \else
 \node at (.10,.54) {$A'$};
 \node at (-.15,-.55) {$-A'$};
 \fi
 \end{scope}}
\node at (-1.18,-2.12) {$\pm 2I_A$};
\node at (1.18,-2.12) {$\pm 2I_{A'}$};
\end{scope}
\end{tikzpicture}
\caption{Left, the six facets of the five-simplex on $U$, joined across
their common tetrahedra. Each square represents
$[-\tfrac14,\tfrac34]^2$ with opposite sides identified.
Pairs of dots give the sixteen half-periods in lattice coordinates.
Right, two inverse pairs on $q$, drawn up to translation.
Each pair contributes twice the same signed period.}
\label{fig:seam}
\end{figure}

\subsection{Changing the scalings}\label{S7_Periodic:ss4}
The original cycle $Z_A$ bounds a finite cellular chain, since $W/K$ retracts to the torus $\lin(K)/K$ and constant forms detect its homology. Indeed constant forms on the torus generate its cohomology and extend to constant forms on $W$. We use ordinary homology with finite chains even if the quotient is noncompact. The coefficients on its top dual cells therefore give a potential $f$ of finite support modulo $K$, choosing the sign so $df=b_A$. Lift it periodically to the section.

\paragraph{The nonaligned tiles.}
The values of $f$ on the vertices of each $C_p$ for $p\notin K$ agree since $b_A$ vanishes on all its edges. Write $G=M/K$ and let $u$ on $G\setminus\{0\}$ give this common value. It has finite support since each vertex meets only finitely many tiles. The closed union of the nonaligned tiles carries a locally constant function given by their values, since meeting tiles share a vertex. Form the connected graph on $G$ by joining distinct indices having representatives whose tiles meet.

A class $r\in G$ is admissible if $\phi(r)$ has a representative in $-\operatorname{conv}A$. At least one of $r,-r$ is admissible by the two halves of a fundamental parallelogram. For each $p\in M\setminus K$ the set
\[
                    \bigcup_{z\in h-\operatorname{conv}A} C_p(z)
\]
is connected. Indeed the set of pairs $(z,y)$ with $y\in C_p(z)$ over this triangle is compact by local finiteness and boundedness of $P$, and has connected nonempty fibers. Any separation into compact parts would separate the triangle. Project this connected set to $W$. The displayed union lies in the closed union of nonaligned tiles at $h$, since $C_k\subseteq C_k(z)$ for all $k\in K$ by convex interpolation over the three corners $h-A$. A point outside that closed union would have a neighborhood covered by aligned tiles only, hence still covered by their sections at $z$, impossible for a point of the full-dimensional $C_p(z)$ by disjoint interiors. Thus the whole displayed set has the value $u(p+K)$.

Translating a meeting by a lattice lift of $r$ shifts the horizontal coordinate by $\phi(r)$ modulo $L$, and the indices by $r$ modulo $K$. The section tiles are unchanged on shifting $z$ by $L$. Thus for admissible $r$ and adjacent $p,p'\in G$ one has $u(p+r)=u(p'+r)$ if both arguments are nonzero.

For $s\ne0$ in $G$ put $D_s=\{p\ne0:u(p)=u(s)\}$. Choose $x,y$ with $y-x=s$ and both $-x,-y$ admissible, using $0,s$ or $-s,0$. On the graph with $x$ removed the function $u(p-x)$ is constant on each component, and likewise with $y$. Every vertex has a path to one of $x,y$ avoiding the other, by stopping at the first one reached. Hence
\[
                  G=(x+D_s)\cup (y+D_{-s}) .
\]
If $G$ is finite, distinct values at $s,-s$ would give disjoint unshifted classes of total size at most $|G|-1$. Thus the classes are equal and each value class has size at least $|G|/2$, allowing only one. If $G$ is infinite and $u(s)\ne0$, then $D_s$ is finite. The formula requires $D_{-s}$ infinite, but then it omits $D_s$ and zero. A translate of $D_s$ cannot fill that complement. This proves constancy in all cases.

\paragraph{Adjusting the triangle.}
Subtract this constant from $f$, or any constant if there are no nonaligned tiles. A vertex where $f$ can now be nonzero has all rows aligned and a top product $A+Y$ with $Y$ of order five. Every facet $R$ of $Y$ contains a triangle, since otherwise taking a side of $A$ with $R$ gives a five-cube. Varying the log scale of the top triangle factor alone would make $A+R$ supported for some choice of multiplier, with the scaling at its other end fixed. This reasoning uses \emph{arbitrary} scaling choices before imposing periodicity. By Section~\ref{sec:S7_Small} and Section~\ref{sec:S7_Square} the comparison must therefore have a square-free four-factor. Indeed its triangle is the specified $A$, since the classes of $A+R$ include that two-dimensional factor. Thus all facets of $Y$ are square-free and so is $Y$. There can be no second triangle factor in this top product.

Increase the triangle log scales by $f$ at the indicated vertices. The assignments propagate consistently by lattice translations since the group preserving the section is $K$. They cancel $b_A$ and affect no other triangle type, since reducing the triangle to a side in this top product leaves just one active class. Perform the reflected assignments for the inverse triangle, and do this for every type modulo translations and inversion. Inverse types cannot compete for the same top product since the three projected positions cannot simultaneously be translates of the triangle and its negative. This gives periodic, inversion-invariant scaling choices agreeing up to a common additive constant on all active classes of each comparison.

\subsection{Global agreement and the metric}\label{S7_Periodic:ss5}
We detail the final gluing from \cite[Section~13]{I}. On the barycentric dual subdivision upstairs consider the subcomplex of chains of noncubical dual cells. It is connected and simply connected. Indeed it is a deformation retract of the complement of the cubical subcomplex, by discarding the weights on cubical faces in each simplex and renormalizing. The excluded subcomplex has dimension at most four in dimension seven, so paths and filling disks can avoid it by piecewise linear general position. These constructions use only finitely many simplices on compact sets.

For every noncubical dual cell $D$ choose a scaling $h_D$ by restriction of an incident top scaling. Make these choices periodically and average with their inverses under inversion. Before averaging, any two such restrictions differ by a common constant on all edges belonging to triangles of $D$. Indeed the top cells through $D$ are connected across comparisons through $D$ by the face link, and such edges stay active in each comparison. This agreement persists under averaging. Each $D$ has a triangle by \cite[Section~7]{I}. On an inclusion $D\subset E$ the increment $h_E(t)-h_D(t)$ on any triangular edge $t$ of $D$ is therefore well defined. It is a cocycle on chains since a single such edge can be used on all members. Write it as $p(E)-p(D)$. The potential $p$ changes by a constant under inversion, necessarily zero since inversion has order two. Each translation changes it by a constant as well, and conjugation by inversion reverses the translation, so that constant is also zero. Subtracting $p(D)$ gives equivariant agreement on all triangular edges under inclusion.

To check equality across all occurrences of a fixed facet step $w$, use $n_w(w)=1$ and cut by $n_w=1/2$. Extreme sites of height zero and one are paired across their common facet in this plane. Other meeting sites have intermediate heights and full-dimensional sections there. Keeping one copy per paired facet gives a face-to-face tiling of the plane. Every wall between a paired and an intermediate cell is an ambient ridge with triangular dual. Indeed a square containing a $w$-edge would have the two other sites paired as well. Give each such wall its adjusted triangular log scale at $w$.

At a codimension-two section face incident to such a wall, all these labels agree. The face is an ambient codimension-three face since it belongs to an actual paired facet, and the labels come from one scaling on its dual three-cell. In a tetrahedron there are no repeated unoriented directions, in a square pyramid they occur on the base, and in a triangular prism corresponding triangle edges agree across squares. In an octahedron inversion about its center gives another scaling that differs by a single constant since all edges are connected by triangles. Applying inversion twice makes the constant zero. This exhausts the three-cell list with triangles.

Give a crossing from an intermediate to a paired cell increment equal to this wall label, with the negative in reverse and zero for crossings of the same type. These increments telescope around each codimension-two face. They integrate on the dual of the contractible plane to a potential on its cells. This potential is invariant under inversion $x\mapsto w-x$ and under translations by $\Lambda\cap\ker n_w$ by the same conjugation argument as above. The paired cells are all translates and have one potential value.

For two intermediate cells on labeled walls translate the triangles to $0,w,a$ and $0,w,b$. Let $g=n_w(a)$ and $h'=n_w(b)$, both in $(0,1)$. Equal heights give equal potential by translation. Inverting one cell covers $g+h'=1$ and inverting both reduces $g+h'>1$ to $g+h'<1$. In that last case $a+b$ is an intermediate site adjacent in the section to both. Indeed the facet $F_b=P\cap(P+b)$ meets the facet at $w$, so its maximum height is $1/2$ and its minimum is $h'-1/2$ by symmetry. Thus $a+F_b$ meets the section in its relative interior, and likewise with $a,b$ interchanged. Both crossings have zero increment. This proves that all labeled walls have the same label, without any full-rank assumption on the translation group in this plane. Every triangle with step $w$ yields such a wall after translation.

For a facet pair absent from triangles choose any positive scale. Write the scaled unit outward normals as $\lambda_t\nu_t$ with $\lambda_t=\lambda_{-t}>0$. The two-face equations hold on triangles by the construction and on squares by opposite-side cancellation. On the simply connected dual complex upstairs the increments integrate by translation invariance to a linear map $J$ with $Jt=\lambda_t\nu_t$ on every step. The divergence theorem with facet centroids $t/2$ gives
\[
   \vol(P) I=\sum_{\{\pm t\}} |F_t|\,t\nu_t^{\mathsf T},
   \qquad
   \vol(P) J=\sum_{\{\pm t\}} |F_t|\,\lambda_t\nu_t\nu_t^{\mathsf T}.
\]
Thus $J$ is symmetric positive definite. The lattice Voronoi cell in this metric satisfies all facet inequalities of $P$ and has the same volume by tiling. They coincide, so $J^{1/2}$ gives the required Euclidean realization. This proves Theorem~\ref{S7_Periodic:main}. \hfill$\square$

\section{Proofs of the main results}\label{sec:MainProofs}
\subsection{At a face of codimension five}\label{proof:five}
\begin{proof}[Proof of Theorem~\ref{fiveintro}]
Apply Theorem~\ref{OrderFiveMain} to $\D(J)$. Its proof is local to the
boundary sphere and the tiles through $J$. In particular it places no
restriction on the dimension of the span of their centers.
\end{proof}

\paragraph{Uniqueness in consecutive codimensions.}
Theorem~\ref{fiveintro} also gives the case $k=4$ of the
extension question in \cite[\S7, Problem~2]{GrO}. Suppose $d\ge5$
and every dual four-cell admits a scaling unique up to a common
factor. Take any dual five-cell. It admits a scaling by
Theorem~\ref{fiveintro}. Given two such scalings, their ratio is
constant on the edges of each four-facet. Adjacent four-facets
share a three-face and hence an edge, so the two constants are
equal. The facet adjacency graph is connected, and every edge lies
in a facet. Thus the ratio is constant on the five-cell. Under
the stated uniqueness hypothesis in order four, Grishukhin's
criterion \cite[Theorem~1]{GrO} now yields a global scaling.

\subsection{At a face of codimension six}\label{proof:edge}
\begin{proof}[Proof of Theorem~\ref{sixintro}]
Let $D=\D(J)$ have order six. By Theorem~\ref{fiveintro} every facet
of $D$ admits a scaling. Theorem~\ref{L7_RankSix:main} applies if the
sites span an affine space of dimension at most six over $\R$.
Theorem~\ref{L7_ParitySix:main} gives the assertion for binary rank
at most six. We use the latter theorem separately since a bound on the
binary rank need not give the same bound on real rank.

It remains to treat binary rank seven in ambient dimension seven.
Now $J$ is an edge. Choose scalings on the five-facets of $D$
minimizing the number of supported four-faces. The minimum exists
because this number is an integer in a finite range. Suppose it is
positive. By the classification of classes in \cite[Theorem~7.1]{I},
a supported four-face has the form $G=A+B$ for triangles $A,B$.
Choose origins so $0\in A,B$. Put
\[
       K=\lin_{\F_2}\{[x-y]:x,y\in G\}.
\]
All elements of $K$ are differences in the grid, since the differences
on a triangle fill its binary plane. The four generators are independent
by distinctness of parities in the grid. Thus there are eight cosets
of $K$. Group the sites of $D$ according to these cosets. The group
at zero is $G$ by the rectangle calculation in
\S\ref{sec:Endpoint_Groups}.

Theorem~\ref{Endpoint_Groups:main} supplies a further group containing
a translate of one of the triangles, say $A$. The use of both ends
of $J$ is essential here. A new site at an end avoids the triple sum
of the old parities. If new sites $x,y$ at opposite ends satisfy
$[x+y]=[r+s]$ for $r,s\in D$, the two forced sites are
\[
                 (x-y+r+s)/2,\qquad (y-x+r+s)/2.
\]
Theorem~\ref{Both_Ends:main} shows that at most one further group can
contain a translate of $A$. Theorem~\ref{L7_Mixed:main} gives
$Y_A=B$ or $Y_B=A$. The first is impossible by our choice of $A$,
so the second holds. In particular there is no further group
containing a translate of $B$. Theorem~\ref{Pyramid_Extension:main}
now forces $Y_A$ to be a tetrahedron. These are precisely the
hypotheses of Theorem~\ref{L7_TetraLayer:main}, which prohibits
support at $G$. This contradiction proves that our minimum is zero.
Theorem~\ref{Torus_Relations:step} gives the required scaling on $D$.
\end{proof}

\subsection{At a vertex in dimension seven}\label{proof:vertex}
\begin{lem}\label{top}
Suppose that $P$ is indecomposable, has dimension seven and admits
no free direction. Every cell $D$ dual to a vertex of the tiling
admits a local scaling.
\end{lem}
\begin{proof}
Every facet admits a scaling by Theorem~\ref{sixintro}. Suppose that
$D$ admits none. By Theorem~\ref{S7_Crossings:main}, every assignment
of scalings to these facets has a supported ridge of the following
type, where we have interchanged the names of the two factors.
\begin{equation}\label{marked}
 G=U+B,\quad Y_B=U,\quad Y_U=V,\quad
 B\text{ a triangular facet of }V .
\end{equation}
Here $U,V$ are ordinary three-cells and at least one is a tetrahedron.
Mark the ridges satisfying these geometric conditions, independently
of the choice of scalings. The quantifier in
Theorem~\ref{S7_Crossings:main} is important. Its proof supposes that
some assignment has no supported marked ridge and minimizes the
remaining support subject to that restriction. We will construct
just such an assignment.

Start with arbitrary scalings. A marked ridge determines the array
$U+V$. Call a triangular facet of a factor fixed if there is no
translate of it outside this array among the sites of $D$. A translated
triangle cannot mix old and exterior sites by facet pairing, and a
triangular facet in an ordinary three-cell has just one placement in
that cell. Thus $B$ is fixed by $Y_B=U$.

If a marked ridge is supported, we claim that its array is a genuine
six-facet. Moreover one change on this facet suffices for agreement
on every product of a fixed triangle with the opposite factor.
There are three cases.
\begin{enumerate}
\item If each factor has a fixed triangle, apply
Theorem~\ref{Fixed_Triangles:num1}. The comparison takes place across
a common product of triangles. In the equal-height case it uses the
inequality for six sites in Corollary~\ref{Six_Centers:num3}.
\item Otherwise all triangular facets of $U$ have exterior translates.
The two factor lattices have saturated direct sum and the exterior
sites have heights $\pm1$ by Lemma~\ref{S7_Prisms:columns} applied
with $(B,U)$ in the roles of $(A,T)$, since $Y_U=V$.
At either occupied height their projections to the $U$ factor belong
to one residue class modulo its lattice. The splitting argument in
Section~\ref{sec:GlobalExt_Height} excludes the integral residue.
Apply Theorem~\ref{L7_Fixed:num1} using any one exterior translation.
Its list excludes a square pyramid with all its triangular faces
translated. If $U$ is an octahedron, $V$ must be a tetrahedron,
and Theorem~\ref{Octahedral_Array:num1} applies.
\item If $U$ is a tetrahedron with all four faces translated,
Theorem~\ref{S7_AllFour:main} covers each possibility for $V$.
In particular the case of two occupied heights can leave six
sites $z+u_i+u_j$ on one side and one on the other. If the array
failed to be a face, the two ratios of the factor scales would then
agree, contrary to support.
\end{enumerate}

It remains to make the changes simultaneously. In a genuine product
$U+V$ with both factors ordinary, each ridge with two active classes
has the form $U+B'$ or $A'+V$, where $A',B'$ are triangular facets.
A square facet supplies only interval factors in addition to the
opposite factor. On a marked ridge the factors of dimensions three
and two are intrinsic. They are recovered from the two edge classes
through any one site and are distinguished by their orders. Thus the
factors agree with the ones just displayed up to opposite translations.
For $U+B'$ the layer of $U$ is exactly $V$, and for $A'+V$ the
layer of $V$ is exactly $U$ by Lemma~\ref{S7_Prisms:columns}, since
each layer already contains the indicated three-cell. Consequently
every marked ridge affected by a change on this facet determines this
very array. No marked ridge can be affected by changes on two distinct
such facets.

Group the initially supported marked ridges by their arrays and make
one change for each distinct array as above. The change makes all
the required differences zero there, including preservation of
those already zero. It may alter unmarked ridges. The resulting
assignment has no supported marked ridge, contrary to
Theorem~\ref{S7_Crossings:main}.
\end{proof}

\subsection{Passage to a metric}\label{proof:metric}
\begin{proof}[Proof of Theorem~\ref{main}]
For a product use \cite[Theorem~1.1]{I} and
\cite[Theorem~4.1 and \S1]{G} on the factors and take the orthogonal
direct sum. If $P$ has a free direction, the projection along it
is a six-dimensional parallelohedron. Apply \cite[Theorems~1.1 and
3.1]{I} to realize the projection and lift its metric. In the remaining
case Lemma~\ref{top} applies at every vertex.

These choices need not agree. Theorem~\ref{S7_Periodic:main}
supplies periodic agreement. In its proof
Theorems~\ref{S7_Small:main} and~\ref{S7_Square:main} apply to
arbitrary assignments, including ones obtained by changing a single
factor on one cell. The remaining differences are on products
of a triangle and a four-cell with triangular two-faces. In the
section for a fixed triangle the components with two different
four-dimensional spans have zero periods by
Theorem~\ref{S7_Seam:main}. For the other components the equation
along a common side forces the remaining periods to vanish.
The resulting periodic changes give one weight per facet pair.
Proposition~\ref{metric} gives the required lattice and affine map.
\end{proof}
\begingroup\small
\phantomsection
\endgroup
\end{document}